\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,tabularx,array,enumitem,xcolor,fancyhdr,needspace,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing,shapes.geometric}
\usepackage{titlesec}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2,open,openlevel=1}
\newcommand{\MSTitle}{Weighted Linear Delta-Matroid Intersection in Deterministic $O_\varepsilon(N^{5/2+\varepsilon}\log(2+W))$ Time}
\newcommand{\MSDisplayTitle}{Weighted Linear Delta-Matroid Intersection\\[3pt]in Deterministic $O_\varepsilon(N^{5/2+\varepsilon}\log(2+W))$ Time}
\newcommand{\MSPaperTitle}{Weighted Linear Delta-Matroid Intersection in Deterministic O\textunderscore\unichar{949}(N\textasciicircum(5/2+\unichar{949}) log(2+W)) Time}
\newcommand{\MSShortTitle}{Weighted Linear Delta-Matroid Intersection}
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSRecord}{Preprint}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:verification}
\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}
\hypersetup{pdfsubject={Deterministic weight scaling over arbitrary fields},
  pdfkeywords={linear delta-matroids, matroid parity, weight scaling, principal pivots, Lean 4}}
\colorlet{ink}{MSInk}
\colorlet{teal}{MSAccent}
\colorlet{rulegray}{MSRule}
\definecolor{soft}{HTML}{E1F1EE}
\definecolor{rust}{HTML}{963916}
\AddToHook{cmd/subsubsection/before}{\Needspace{6.5\baselineskip}}
\AddToHook{cmd/section/before}{\Needspace{7.5\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{6.5\baselineskip}}
\setlist{leftmargin=*,topsep=5pt,itemsep=2.5pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\corank}{corank}
\allowdisplaybreaks[2]
\begin{document}

\maketitle
\begin{abstract}
Given two projected linear delta-matroids over a common field, we seek
a common feasible set of maximum weight. Each side may add private
elements to complete the set. Let $N$ be one plus the total number of
shared and private elements. Matoya's earlier deterministic algorithm
uses $O(N^5)$ operations for weights in an ordered field. For signed
integer weights of magnitude at most $W$ and fixed $\varepsilon>0$,
our deterministic algorithm finds an optimum and both completions or
reports infeasibility in $O_\varepsilon(N^{5/2+\varepsilon}\log(2+W))$
arithmetic, comparison and array operations. We process the weights
one digit at a time. Giving each pair a small preference for its last
recorded state lets us bound the number of updates. Ordered bases of
Pfaffian cofactors let us revise earlier choices when the
contributions of simultaneous exchanges cancel. Lean 4 verifies
correctness, termination and the operation bound.
\end{abstract}
\MSGuide{Section~\ref{sec:idea} explains the algorithm.
Section~\ref{sec:finish} proves the time bound.
Appendix~\ref{app:integral} gives the matrix multiplication formulas.}

\section{Introduction}\label{sec:intro}

A matrix can specify an exponential family of sets by naming the
principal submatrices that are nonsingular. Suppose that two
specifications share some of their indices. What is the largest total
weight one can obtain on the shared indices if each specification may
use its own auxiliary indices? Even with no auxiliary indices, two
perfectly feasible individual choices need not be compatible.
Moreover, a pattern of nonzero entries sufficient to support a proposed
exchange can have zero determinant. Both difficulties arise in the
search for a single optimum.

\paragraph{Problem.}
Fix a field $\mathbb F$ and pairwise disjoint finite sets
$E,P_1,P_2$. For $i=1,2$ let $A_i$ be a matrix on $E\sqcup P_i$
satisfying $A_i^{\mathsf T}=-A_i$, and let $T_i\subseteq E\sqcup P_i$.
Write $A[J]$ for a principal submatrix and use $\det A[\varnothing]=1$.
We call $J$ \emph{regular} when this determinant is nonzero.
A twist changes membership on $T_i$ by symmetric difference.
Projection allows an arbitrary private witness $Z_i\subseteq P_i$.
Thus a public set $F\subseteq E$ is common feasible precisely when
there exist $Z_1,Z_2$ with
\begin{equation}\label{eq:public}
       \det A_i[(F\sqcup Z_i)\triangle T_i]\ne 0
       \qquad(i=1,2).
\end{equation}
These are the representations of projected linear delta-matroids
used throughout the paper. We allow a nonzero diagonal in characteristic
two. The more restrictive term \emph{alternating} will always require a
zero diagonal. For $w\in\mathbb Z^E$ put
\[
 w(F)=\sum_{e\in F}w_e,\qquad
 N=1+|E|+|P_1|+|P_2|,\qquad
 W=\max\bigl(\{0\}\cup\{|w_e|:e\in E\}\bigr).
\]

\begin{theorem}\label{thm:main}
For every $\varepsilon>0$ there is a deterministic algorithm which,
on every input as above, terminates and returns a triple
$(F,Z_1,Z_2)$ satisfying \eqref{eq:public} with $w(F)$ maximum,
or reports that no triple exists. Its worst-case cost in the arithmetic
and comparison model is
\[
                 O_\varepsilon\!\left(
                 N^{5/2+\varepsilon}\log(2+W)\right).
\]
For a given $\varepsilon$ the same program and bound apply to every
representation field equipped with a zero test.
\end{theorem}

A weight is an exact scalar. We count field operations and zero tests,
scalar arithmetic and comparisons on weights and prices, index
arithmetic, individual array accesses and control steps. In particular,
we count an integer multiplication or a halving with rounding down as
one arithmetic operation. We specify the implementation conventions in
Section~\ref{sec:arithmetic}. The dependence on $W$ is a count of
scaling steps. The bound concerns arithmetic cost and gives no bit-time
estimate. Taking $w_e=1$ gives deterministic maximum cardinality in
$O_\varepsilon(N^{5/2+\varepsilon})$ operations. Zero weights and an
empty public set require no special convention about the existence of
a solution.

\subsection{Related work}\label{sec:literature}

\paragraph{Parity and intersection.}
Bouchet introduced delta-matroids in the study of symmetric exchange
and developed their relation to matching~\cite{bouchet,bmatch}.
A useful distinction here is between minimizing the number of broken
pairs and optimizing over solutions with \emph{no} broken pair.
The former problem includes deciding if a union of pairs is feasible.
Geelen, Iwata and Murota~\cite{gim} gave a deterministic augmenting
path algorithm for linear delta-matroid parity. In dimension
$s$ the bounds are $O(s^4)$, or $O(s^{\omega+1})$ using fast
matrix multiplication~\cite[p.~62:2]{kw}, where $\omega$ denotes
the matrix multiplication exponent. Pairing the public copies
gives an intersection feasibility test. All common feasible sets
have zero broken pairs in that test. Kakimura and Takamatsu~\cite{kt}
studied matching with delta-matroid constraints, solved special
cases and raised the maximum-cardinality question for intersection.

Koana and Wahlstr\"om~\cite{kw} gave randomized algorithms for
projected linear delta-matroids over a common field. We quote their
bounds in their size parameter $s$. Finding \emph{some}
common feasible set takes $O(s^\omega)$ field operations with high
probability over a field of size $\Omega(s^3)$
\cite[Corollary~4]{kw}. For weights in $\{1,\ldots,H\}$ they compute
the optimum value in $O(Hs^\omega)$ operations with high probability
over a field of size $\Omega(s^2)$. Self-reduction then finds a
maximizing set in $O(Hs^{\omega+1})$ operations
\cite[Theorem~5 and Corollary~6]{kw}. This distinction between value
and search matters even for $H=1$.

A subsequent witness-recovery algorithm~\cite{matoyaWitness} uses a
single random labeling and polynomial matrix kernels to process many
decisions together. Its high-probability guarantee for signed integer
weights over an arbitrary common field costs
$\widetilde O(N^{\omega-1}(N+\sum_{e\in E}|w_e|))$ in a nonuniform
arithmetic model with square multiplication cost $O(b^\omega)$
in dimension $b$. It recovers both private witnesses. For small weights
this gives a particularly low exponent. Its dependence on the weights
comes from polynomial degrees.

\paragraph{Primal--dual methods.}
For ordinary linear matroid parity, Lov\'asz~\cite{lovasz}
established polynomial-time solvability. Gabow and
Stallmann~\cite{gs} gave a combinatorial augmenting path algorithm.
Iwata and Kobayashi~\cite{ik} developed a weighted algorithm in which
dual values and auxiliary coordinates describe contracted blossoms.
For projected linear delta-matroid intersection, Matoya~\cite{matoyaLDMI}
gave a deterministic strongly polynomial algorithm using $O(N^5)$
operations and $O(N^3)$ words, for weights from a separate ordered
field. It produces an optimum and both witnesses and uses ordered
routes through blossoms to certify regularity. We use the same
reduction to a single parity instance and give it here including the
diagonal case. A related formulation as a weighted edge constraint
satisfaction problem admits a strongly polynomial blossom algorithm
for explicitly listed even delta-matroid constraints
\cite{kolmogorov}. Explicit lists can be exponentially large relative
to a matrix representation.

Weight scaling has a long history in weighted matching, in particular
in the work of Gabow and Tarjan~\cite{gt}. Our use of scaling trades
the ordered-field weight generality of~\cite{matoyaLDMI} for a smaller
power of the dimension and a logarithmic factor in the maximum integer
weight. One needs a way to pass to the next digit after contracting
several nested sets. We use two trees for this step, one recording
a numerical lower bound and one describing exchanges that attain it.

\paragraph{Shortest augmentations and algebraic blocking.}
The idea of exhausting a shortest length before searching at a larger
length is classical in bipartite matching~\cite{hk}. Hamada and
Iwata~\cite{hi} developed a shortest augmenting path search for
linear matroid parity, obtaining $O(mr^2)$ operations for $m$ columns
and rank $r$ with fast matrix multiplication. Matoya~\cite{matoyaParity}
turned the search into a blocking phase for ordinary unweighted
linear matroid parity. For a full-row-rank matrix with $m$ columns
and $r\ge 1$ rows the bound there is
$O_{\mathbb F,\varepsilon}(mr^{3/2+\varepsilon}
 +m\sqrt r\log(2m))$. A crucial feature is to test the cumulative
exchange, since separate augmentations can cancel. In our setting
the contact matrix is an arbitrary alternating matrix. The middle
of a shortest augmentation can itself be an alternating matrix,
and the search also has to handle changing prices and return
particular maximal supports. The graphic specialization
in~\cite{matoyaGraphic} uses tree queries to evaluate contacts
between sparse cofactor vectors. Here the corresponding vectors
can be dense over the representation field.

\paragraph{What changes with integer weights.}
We give the bounds for the main search procedures separately.
The first computes a maximum gain on an arbitrary alternating matrix.
The second seeks a maximal exchange, possibly up to a prescribed
gain. Its time depends on how much gain we allow and on how many
pairs it actually changes. A scaling argument can pay for this latter
quantity only if the changed pairs are identified in the original
instance. We therefore construct bases whose priorities survive
substitution of real exchanges for auxiliary coordinates. The
maintenance of those bases, including the case of many equal
priorities, is part of the running-time proof. For the underlying
matrix calculations we use the all-field rectangular multiplication
bound of~\cite{oai}. Appendix~\ref{app:integral} gives the integral
upper-bound argument required here. No lower bound on a matrix
multiplication exponent is needed.

\section{How the algorithm works}\label{sec:idea}

There are two reasons for using a matrix throughout the search.
It tells us which simultaneous decisions are legal, and after a
successful decision a principal pivot gives exactly the same test
for changing our minds. We explain the algorithm in terms of those
two operations before introducing the data structures.

\subsection*{A common decision becomes one pair}

Take a copy of each matrix and pair the two copies of each public
decision. A private index has a partner that does not constrain its
choice. A few compulsory indices implement twists and enforce the
right parity. A last set of leaf pairs allows us to start even on
an infeasible input. They can delete a compulsory index at a penalty
larger than the entire possible saving. Thus we have one matrix, a
set of compulsory indices called \emph{singletons}, and optional pairs
with costs. Our goal is to cover all singletons with a regular
principal submatrix at minimum cost.

Start with the empty submatrix. Each step covers more singletons
and may toggle any number of pairs. We call a covered singleton
\emph{consumed}. A pivot makes the current choice the new origin,
so the next changes can again be sought in principal submatrices.
A pair keeps its two coordinates when it is toggled. Its cost for
the reverse change has the opposite sign.

\subsection*{Why a search has to remember alternatives}

Consider four singletons in the alternating matrix
\[
  K=\begin{pmatrix}0&C\\-C^{\mathsf T}&0\end{pmatrix},
  \qquad
  C=\begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
The exchanges $\{1,3\}$ and $\{2,4\}$ are disjoint and each consumes
two singletons. Their union is singular. The two terms of $\det C$
cancel over every field. In a large instance the same obstruction
can appear after several exchanges through disjoint sets of pairs.
The search keeps track of the determinant of the \emph{whole}
proposed change. A useful summary of a contracted set is a space
of cofactor vectors. Each outside test is linear on that space once
the other choices have been fixed. If one internal choice gives
zero, the basis records what else can be tried.

\subsection*{How to spend a digit}

Read the costs from the most significant digit down. The certificate
of optimality at the end of one digit provides a lower bound for the
next digit. Rounding leaves a small total gap even when the costs
themselves are very large. A tree of prices records the bound for
each possible set of newly consumed singletons. Use exchanges
attaining the bound, called \emph{tight} exchanges, as long as
possible. When none is available, change prices until a new exchange
becomes tight or a tree edge disappears.

A second tree describes the tight choices. At a positive edge the
useful information consists of a distinguished coordinate (the hub)
and a space of alternatives (the arms). For finding the largest
possible number of singletons it suffices to know that space. During
most of a digit we need more. We want to penalize future reversals
of the actual pair changes. To do so, record the state of a pair and
give that state a small preference. Later, update the preference
only on observing a change. The updates for one pair alternate in
sign. This keeps the disturbance of the objective small. A comparison
of the solutions at the two ends of an interval also bounds the
\emph{total number} of updates.

Suppose an exchange could have included another group of pairs
at the same price with the same singletons. After the pivot this
group could change for free, without reversing any recorded decision.
We exclude this possibility by seeking an inclusion-maximal pair
support. For this purpose we give the basis of arms a priority order.
Strictly extending a represented support moves its response into
the span of earlier alternatives. This is how a search on coordinates
can enforce a condition on the original pairs.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
 nodebox/.style={draw=ink,rounded corners=2.3pt,align=center,minimum height=9mm,
   inner xsep=5pt,inner ysep=4pt,text=ink},
 flow/.style={->,thick,draw=ink},note/.style={font=\footnotesize,fill=white,inner sep=2pt}]
\node[nodebox,fill=soft] (start) at (0,0) {Carry prices\\into the digit};
\node[nodebox] (test) at (4.6,0) {Search for a\\tight exchange};
\node[nodebox] (consume) at (9.6,0) {Pivot and consume\\singletons};
\node[nodebox] (move) at (4.6,-2.25) {Move prices};
\node[nodebox,fill=soft] (done) at (9.6,-2.25) {Close the digit};
\draw[flow] (start) -- (test);
\draw[flow] (test) -- node[note,above] {found} (consume);
\draw[flow] (test.south) -- node[note,right] {none} (move.north);
\draw[flow] (move.west) -- ++(-1.25,0) |- ([yshift=-2.6mm]test.west);
\draw[flow] (consume.south) -- node[note,right] {all covered} (done.north);
\draw[flow] (consume.north) -- ++(0,.70) -| node[pos=.25,note] {singletons remain} (test.north);
\end{tikzpicture}
\caption{One digit. A search can consume several pairs of singletons at
once. The price step can also contract edges of the numerical tree.
An empty initial set goes straight to the end of the digit.}
\label{fig:digit}
\end{figure}

\subsection*{Where the exponent comes from}

Write $n=O(N)$ for a bound on the internal dimension. While many
singletons remain, start with a small cap on the number of gains
in a search and double it whenever it is reached. If the cap is $G$
and the number of changed real pairs is $k$, the two principal costs,
up to arbitrarily small powers of $n$, are
\[
                 n^2\sqrt G \qquad\text{and}\qquad n^{3/2}k .
\]
The first comes from exhausting shortest lengths in batches.
The second is what it costs to update the matrix in strips of width
$\sqrt n$. Over a digit the sums of $\sqrt G$ and $k$ are at most
$O(\sqrt n)$ and $O(n)$, respectively, up to logarithmic factors.

Here is the idea behind the first sum. Divide the capped searches
into epochs, each starting with a fresh observation of all pairs.
Within an epoch, let $a_j$ count the gains in the search after
exactly $j$ common price moves. Each gain consumes two singletons.
Reaching a cap $G$ by doubling requires $G-1$ previous gains.
The geometric series of square roots of the caps therefore sums
to $O(\sqrt{1+a_j})$ for this search. Each of the $2a_j$ singletons
was present for all $j$ earlier moves. The movement budget thus
bounds the sum of $(j+1)a_j$. Cauchy--Schwarz with the reciprocal
weights $1/(j+1)$ then bounds the sum of $\sqrt{a_j}$. The
number of moves and epochs pays for unsuccessful searches.

The second sum is controlled by the preferences on real pairs.
To keep the bases within the same budget we show that a long sequence
of changes along a chain of nested sets forces a correspondingly
large real support. Once few singletons remain we can afford to
consume them two at a time. We then limit the amount of price motion
processed in one step or charge it against the few remaining searches.
Each digit consequently costs $O_\varepsilon(n^{5/2+\varepsilon})$.

\paragraph{Reading the proof.}
The reduction and algebraic preliminaries introduce the principal
tests. Section~\ref{sc:scale} gives the optimization algorithm and its
accounting, with the costs of its subroutines stated separately.
Section~\ref{bl:main} proves the unweighted blocking bound. The
remaining sections construct the price operations, the maximal
search and its ordered bases, and the implementations for large
and small numbers of live singletons. Section~\ref{sec:finish}
closes the recursion and proves Theorem~\ref{thm:main}.

\bigskip
\noindent
\begin{minipage}{\linewidth}
\normalsize
\renewcommand{\arraystretch}{1.28}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Question} & \textbf{Where it is answered}\\
\midrule
How do we test an exchange? &
Lemma~\ref{alg:pivot} gives the matrix at a new origin.
Lemma~\ref{sc:star} identifies the information that crosses
a positive branch.\\[6pt]
How do we pay for a digit? &
Proposition~\ref{sc:budget} bounds movements and observed
changes. Lemma~\ref{sc:caps} bounds the search caps.\\[6pt]
When is a price move safe? &
Lemma~\ref{sc:width} specifies the stopping point.
Theorem~\ref{alg:fastmove} finds the new representation
without scanning every intermediate price.\\[6pt]
How are many choices made at the same price? &
Theorem~\ref{bl:maximum} gives maximum consumption.
Theorem~\ref{rt:consume} imposes inclusion maximality
with a cap on consumption.\\[6pt]
What makes it possible to reuse a search table? &
Lemma~\ref{fl:count} charges repeated changes to real
pairs. Proposition~\ref{on:upper} includes every rebuild.\\[6pt]
What happens near the end? &
Theorem~\ref{tl:tail} treats the remaining singletons.
Proposition~\ref{sc:carry} supplies the next digit.\\
\bottomrule
\end{tabularx}
\end{minipage}

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*{\l@section}[2]{%
 \addvspace{.36em}%
 \@dottedtocline{1}{0em}{2em}{\bfseries #1}{{\bfseries #2}}}
\renewcommand*{\@dotsep}{10}
\renewcommand*{\@pnumwidth}{2em}
\makeatother
\pdfbookmark[1]{Contents}{papercontents}
\tableofcontents
\endgroup

\subsection*{Notation for a digit}
\begingroup
\small
\renewcommand{\arraystretch}{1.31}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
$N,\ W$ & Original dimension including private indices and one extra
unit, and maximum absolute input weight.\\
$n,\ m$ & Working dimension bound and number of optional pairs.\\
$I,\ t$ & Set of live singletons and its cardinality.\\
$X,\ K$ & Current set of pairs and the matrix of changes from $X$.\\
$U,\ D$ & Singletons consumed and pairs toggled in one change.\\
$\omega_i,\ \sigma_i$ & Current cost of pair $i$ and its signed
cost for a toggle from $X$.\\
$\lambda_i,\ \ell_e$ & Singleton price and edge length in the
numerical tree.\\
$q_i,\ l_C$ & Axis price and branch length in the price forest.\\
$G,\ g,\ k$ & Gain cap, gain $|U|/2$ and number $|D|$ of real pairs
changed.\\
$A\preceq B$ & Bound by $C_\eta n^\eta B$ for each fixed
$\eta>0$, as in Section~\ref{sec:arithmetic}.\\
\bottomrule
\end{tabularx}
\endgroup
\clearpage

\section{One alternating matrix with a guaranteed completion}
\label{sec:reduction}

We use a two-stage reduction. First make the weight a loss from an
unconstrained optimum, as in~\cite{matoyaLDMI}. Then give every
instance a completion, including instances whose only completions
will certify infeasibility. A \emph{pair} is a prescribed joint
choice of two indices. It need not correspond to a nonzero matrix
entry. For a set $D$ of pairs let $V(D)$ denote all their endpoints.

\subsection{Removing a diagonal by one private index}

An alternating form has even rank over every field. Indeed, if the
form is nonzero, a nonzero entry splits off a regular two-dimensional
space by taking its orthogonal complement. Induction proves the
assertion. Let $\phi(x)=x^2$ if $1+1=0$ in $\mathbb F$ and
$\phi(x)=x$ otherwise. This is an injective field homomorphism into
$\mathbb F$. For a skew-symmetric matrix $A$ put
\[
 d_j=A_{jj},\qquad K=\phi[A]-dd^{\mathsf T},\qquad
 \widehat A=\begin{pmatrix}K&d\\-d^{\mathsf T}&0\end{pmatrix},
\]
where $\phi[A]$ acts entry by entry. Both $K$ and $\widehat A$ are
alternating. Outside characteristic two, $d=0$.

For any original index set $J$, with new index $*$, we have
\begin{equation}\label{eq:lift}
 \phi(\det A[J])=\det K[J]+\det\widehat A[J\cup\{*\}].
\end{equation}
In the expansion of $\det(K[J]+d_Jd_J^{\mathsf T})$ by columns
all terms using two updated columns vanish. The terms using one
sum to $d_J^{\mathsf T}\adj(K[J])d_J$, exactly the bordered
determinant. The empty case holds directly. One of the determinants
on the right has odd order and vanishes. Consequently $J$ passes
its original test exactly when it admits a regular lift. Make $*$
private and untwisted on each side. A witness for the lift is
decoded by dropping that index. This costs $O(N^2)$ altogether,
including the test of $1+1$ and construction of both matrices.
We continue with alternating matrices and reuse the original names
for the enlarged private sets.

\subsection{Encoding the public and private choices}

Let $P_+=\{e:w_e>0\}$. Write
\[
 Y=F\triangle P_+,\qquad U_i=(T_i\cap E)\triangle P_+,\qquad
 R_i=Z_i\triangle(T_i\cap P_i).
\]
Then the test on side $i$ is on $(Y\triangle U_i)\sqcup R_i$, and
$w(P_+)-w(F)=\sum_{e\in Y}|w_e|$.

In a copy of $A_i$ make every $e\in U_i$ mandatory and attach to it
a new leaf with entry $1$ from $e$ and entry $-1$ in reverse. For $e$
use that leaf as its choice index. For $e\notin U_i$ use $e$ itself.
Pair the two sides' choice indices for $e$, giving this pair the cost
$c_e=2|w_e|$. Pair each private index with its own dummy at zero cost.
Finally add $(|U_1|+|U_2|)\bmod 2$ mandatory dummies. All dummies
together form a separate alternating block, in any fixed order,
with strictly upper entries all $1$. There are no entries between
the two sides or between either side and the dummy block.
Let the resulting matrix be $A^\circ$, its mandatory set $S_\circ$,
and its pairs $\Pi$.

Selecting a leaf deletes its neighbor from the residual test.
Indeed, expansion along the leaf row and column removes both
indices with factor $1$. Thus selecting the public pairs $Y$ and
private pairs $R_1,R_2$ leaves the two required principal tests.
If they succeed, the combined order on the two sides before
elimination,
\[
          |U_1|+|U_2|+2|Y|+|R_1|+|R_2|,
\]
is even. The selected dummy count is then even as well. Every
even principal restriction of the dummy block is regular. In a
kernel vector of positive even length the differences of successive
equations give $v_j+v_{j+1}=0$. The first equation now gives
$-v_1=0$. The converse follows from the direct sum. We have proved
that feasible triples for the lifted matrices correspond to the
sets $G\subseteq\Pi$ with
\[
   A^\circ[S_\circ\cup V(G)]\ \text{regular},\qquad
   c(G)=2(w(P_+)-w(F)).
\]
The factor two assigns the same loss to both endpoints. It makes
no field calculation and is harmless in characteristic two.

\subsection{A completion even on infeasible inputs}

Group the indices into slots of two. Give each pair in $\Pi$ its
own slot. The mandatory indices, even in number, may be paired
arbitrarily into the other slots. More generally one may put a
single mandatory index in a slot and add empty slots, filling the
holes with one independent dummy block of the type just proved
regular. The number of holes is even, since the total number of
positions and the number of old indices are both even. This latter
layout allows a fixed slot for every possible label. Use $O(N)$
slots in either case and call the matrix $H$.

For each slot make a new pair of leaves, one leaf at each of its
two positions. All old positions are now singletons, all new pairs
are optional. In singleton-first order the matrix and pair costs are
\begin{equation}\label{eq:completed}
 K^0=\begin{pmatrix}H&I\\-I&0\end{pmatrix},\qquad
 \widehat c_j=
 \begin{cases}
   -c_j &\text{for the slot of }j\in\Pi,\\
   1+\sum_{i\in\Pi}c_i &\text{otherwise}.
 \end{cases}
\end{equation}
A \emph{completion} selects all singletons and both endpoints of
each pair in a subset $X$ so that the selected principal submatrix
is regular. By leaf expansion this deletes exactly the slots in
$X$ from $H$. In particular all slots together give a completion.
A completion using a positive-penalty slot has positive cost. Every
completion avoiding such slots has nonpositive cost and is
equivalent to the feasible pair set $G=\Pi\setminus X$ at cost
$c(G)-c(\Pi)$. Every feasible $G$ gives this completion. Thus an
optimum uses a penalty slot exactly in the infeasible case.
Otherwise take the complement on the original pair labels, read
$Y,R_1,R_2$, undo the symmetric differences and drop the two extra
private positions.

\begin{proposition}\label{prop:reduction}
A minimum-cost completion algorithm for \eqref{eq:completed} suffices
for Theorem~\ref{thm:main}. The dimension is $O(N)$ and
$\max_j|\widehat c_j|\le 1+2|E|W$. Both transformations together
use $O(N^2)$ operations.
\end{proposition}
\begin{proof}
The preceding arguments prove the correspondences and bound the
costs. Store a bit for each input membership, assign consecutive
labels in fixed scans and keep the inverse lists. A single pass
gives the sum defining the penalty. Each matrix entry then takes
a constant number of label and input reads, field operations and
writes. The inverse transformations use a constant number of scans.
All statements include empty sets and empty matrices.
\end{proof}

\begin{corollary}\label{cor:parity}
The bound in Theorem~\ref{thm:main} also applies to finding a
maximum-weight feasible union of prescribed disjoint pairs in one
projected linear delta-matroid. It includes weighted linear matroid
parity, with $N$ one plus the number of columns and rows in the
representation.
\end{corollary}
\begin{proof}
Use as the second matrix a separate alternating $2$-by-$2$ block
with upper entry $1$ for each pair, with zero rows on all unpaired
indices and empty twist. Place the pair weight on one endpoint.
For ordinary independence of columns of a matrix $B$, take as
first matrix
$\left(\begin{smallmatrix}0&B^{\mathsf T}\\-B&0\end{smallmatrix}\right)$
and project out the row indices. A selected column set $J$ passes
with a row witness $R$ precisely when $B[R,J]$ is square and
nonsingular. Existence of such a minor is equivalent to independence.
Both embeddings are quadratic.
\end{proof}

\section{Principal tests and the information at a boundary}
\label{sec:linear}

Rows and columns have fixed orders. A \emph{contact} $ij$ is an
entry $K_{ij}\ne0$ of an alternating matrix. The support graph
forgets its field value. For columns $x,y$ we write
$K[x,y]=x^{\mathsf T}Ky$ when the arguments denote vectors. We
use the same bracket notation for submatrices when the arguments
are sets. An axis means one coordinate index. In particular a
single-entry test on an axis is different from a test on an entire
row.

\subsection{Exchanges as changes of coordinates}

\begin{lemma}[Principal pivot]\label{alg:pivot}
Let $K$ be alternating on $C$ and $X\subseteq C$ regular. In the
order $X,C\setminus X$ put
\[
 K=\begin{pmatrix}D&B\\-B^{\mathsf T}&A\end{pmatrix},\qquad
 K*X=\begin{pmatrix}
   D^{-1}&-D^{-1}B\\
   -B^{\mathsf T}D^{-1}&A+B^{\mathsf T}D^{-1}B
 \end{pmatrix}.
\]
Then $K*X$ is alternating and for every $Y\subseteq C$,
\begin{equation}\label{eq:pivot}
    \det (K*X)[Y]=\det K[X\triangle Y]/\det K[X].
\end{equation}
Two successive legal pivots compose by symmetric difference.
Deleting $X$ after pivoting leaves the Schur complement. One may
delete any subset of $X$ that will never be toggled again.
\end{lemma}
\begin{proof}
In the graph $H_K=\{(z,p):p=Kz\}$ exchange $z_i,p_i$ on $X$.
Solving for the new $p$ gives the displayed formula. The quadratic
form $z^{\mathsf T}p$ still vanishes, so the new matrix is
alternating. Coordinate exchanges commute and are involutions.
The linear map from $z$ to the exchanged first coordinates has
determinant $\det D$ by triangularity. Compose this map with the
corresponding map for $Y$ on the new graph, allowing the second
map to be singular. Taking determinants proves \eqref{eq:pivot}.
Deleting axes simply sets their new first coordinates to zero
and forgets the corresponding outputs. The surviving tests are
unchanged.
\end{proof}

\subsection{Pfaffians and cofactor columns}

For an ordered alternating matrix $B$ of even order write $\Pf B$
for the sum over perfect matchings of the products of the entries
on the edges, each with the sign of the permutation listing the
matched positions consecutively. The sign and entry change together
under reversing one edge, and transposing two whole edges has
positive sign. Set $\Pf\varnothing=1$. Use zero in odd order when a
scalar is requested. In particular a unique support matching proves
regularity.

We recall the identities behind this use of signs. For a matrix
$P$ with $2r$ columns,
\begin{equation}\label{eq:pf-cauchy}
  \Pf(P^{\mathsf T}BP)=
     \sum_{|J|=2r}\det P[J,:]\,\Pf B[J].
\end{equation}
The left side is multilinear in the columns and alternating. With
equal columns, terms matching them vanish and the remaining terms
cancel in pairs by switching their partners. Expand in coordinate
columns to obtain the formula. Applying it to a change of basis
splitting off regular two-dimensional blocks proves
$\det B=(\Pf B)^2$ in even order, since the formula holds on each
block and on a residual zero matrix. It also proves the Pfaffian
Schur identity by clearing the off-diagonal block with a unit
triangular congruence. In all these identities the order of the
blocks is understood, with the sign of a preliminary permutation
if necessary. Every cancellation is valid in characteristic two.

\begin{lemma}[Cofactor responses]\label{alg:pf}
For a set $Y$ of pairs let $J=V(Y)$ in pair order and $B=K[J]$.
If $J$ has $2r$ positions define the alternating matrix $L_Y$
by the following upper entries in that order, and extend by zero
outside $J$,
\[
       (L_Y)_{ij}=(-1)^{i+j}\Pf B[J\setminus\{i,j\}]
                  \quad (i<j).
\]
Here the labels in the formula stand for positions $1,\ldots,2r$.
Take $L_\varnothing=0$. The following properties hold.
\begin{enumerate}[label=(\roman*)]
\item For scalar $a_0$, source $f$ and test $g$, the Pfaffian on
two new axes followed by $J$ is
\begin{equation}\label{eq:pf-test}
 \Pf\begin{pmatrix}
   0&a_0& f_J^{\mathsf T}\\
   -a_0&0&-g_J^{\mathsf T}\\
   -f_J&g_J&B
 \end{pmatrix}
       = a_0\Pf B+g^{\mathsf T}L_Y f .
\end{equation}
In particular $L_Y f\in\ker f^{\mathsf T}$. For one pair $(h,u)$
the two terms after $a_0K_{hu}$ are $f_h g_u-f_u g_h$.
\item On $J$ one has $B L_Y=L_Y B=(\Pf B)I$. For $\corank B=2$,
$L_Y$ has rank two and image $\ker B$ on $J$. For larger corank
it vanishes.
\item In odd order $2r+1$ the signed column
$v_i=(-1)^{i-1}\Pf B[\widehat i]$, where the hat means omission,
is in the kernel. It is nonzero exactly at corank one. Appending
a last axis with column $g$ gives Pfaffian $g^{\mathsf T}v$.
\item Replacing the positions in a test by columns of a matrix $P$
pulls the contact matrix back to $P^{\mathsf T}KP$ and the source
to $P^{\mathsf T}f$. The response in the original coordinates is
$P L P^{\mathsf T}f$, where $L$ is computed in the pulled-back
matrix. All these tests are multilinear in the selected columns
when each appears in one position.
\end{enumerate}
\end{lemma}
\begin{proof}
Pair the first two axes to each other or to two old positions
$i<j$. Bringing $i,j$ to the beginning of the old list contributes
$(-1)^{i+j-3}$. The four-position expansion with the first pair
matched outside contributes $f_i g_j-f_j g_i$. This gives (i).
For the diagonal of $B L_Y$ expand $\Pf B$ at the given position.
An off-diagonal entry is the same expansion after replacing that
position by another position of $B$, hence zero by alternation.
Transpose to get $L_Y B$. If $B$ has rank $s$, it has a regular
principal submatrix of order $s$. Indeed, choose independent
columns spanning the columns. Their indices also select a spanning
set of rows by skew symmetry, so restricting the chosen columns to
those rows preserves rank. Thus in corank two some entry of $L_Y$
is nonzero and the image, contained in the two-dimensional kernel,
has dimension at least two by alternation. In larger corank every
displayed minor vanishes. Expansion at the last position in odd
order gives (iii), using a repeated position for the kernel identity
and the same rank argument. Part (iv) follows by evaluating (i) on
the pulled-back source and test and using \eqref{eq:pf-cauchy}.
\end{proof}

There is a useful convention for partial expansions. If some
positions remain unmatched inside a set, move them, in order, to the
end of that set with the corresponding sign and record the exterior
product of their coordinate vectors. Multiply by the Pfaffian on
the other positions. The coefficients of degrees zero, one and two
are respectively the scalar, odd column and two-position cofactors
above. A term $x\wedge y$ in degree two gives
$(f^{\mathsf T}x)y-(f^{\mathsf T}y)x$ on applying the source.
A matrix written $x\wedge y$ will mean
$xy^{\mathsf T}-yx^{\mathsf T}$, so this contraction is the
negative of its ordinary product with $f$. This fixes the sign
in \eqref{eq:pf-test}.

To combine disjoint sets, order them consecutively, expand the
internal matchings, then match the remaining positions across the
sets. Internal matched positions move past the remaining positions
in even blocks. The only signs are exactly the exterior signs and
the signs of the final matching. In particular the sum of terms
with $j$ cross edges between two fixed lists of $j$ positions is,
up to the common ordering sign, the determinant of their cross
matrix. A cross matrix of rank at most one permits at most one
such edge after summation. This observation explains why many of
the later boundary calculations reduce to single columns.
Exterior products in this proof express identities. The algorithms
will only compute the small-degree quantities explicitly specified
in each construction.

We will also use the following four-position identity. If $B$ has
even order on $J$, append four positions $a,b,c,d$ in this order.
Writing $p(X)$ for the Pfaffian on the concatenated list $J,X$,
we have
\begin{equation}\label{eq:pf-four}
 p(\varnothing)p(abcd)=p(ab)p(cd)-p(ac)p(bd)+p(ad)p(bc).
\end{equation}
When $B$ is regular, eliminate $J$ and use the four-position
expansion. The equality is a polynomial identity over the integers,
as can be seen by performing this verification over the rational
function field of independent upper entries. Specializing the
coefficients proves it also for a singular $B$ and in every
characteristic. This polynomial argument uses no sampling
in the algorithm.

\section{Arithmetic costs of the matrix operations}\label{sec:arithmetic}

A field operation, a zero test, an arithmetic operation or a
comparison on individual weights, prices or indices, a branch, or a
read or write of a single array entry costs one. Division in the
field is used only after establishing that the denominator is nonzero.
Weights and prices are separate from field elements. Fixed powers
of indices used in comparisons take a constant number of scalar
operations for fixed algorithm parameters. We can find the integral
part of a fixed rational power by doubling and binary search with
these comparisons. We use exact halving, or integer halving rounded
down where specified. The algorithm has no instruction for
evaluating a polynomial on many points at once, comparing whole
vectors, extracting many bits of a scalar, or manipulating a collection
of field elements packed into an integer.

An array row or a stored list can be named by its index. We charge
visits to its members. Thus copying $r$ entries takes $O(1+r)$
operations. Subsets of an ordered universe of size $a$ can be
intersected, differenced, or scanned for the first member in $O(a+1)$
by a loop on membership bits. Listing a sparse set with a membership
array also allows clearing just its entries on reuse. An array known
to be empty at allocation can use a list of the indices written and
an inverse array. Test an inverse position against the length and the
corresponding list entry before using it. This implements initial
zeros without a scan of unwritten entries. A queue or a list with
forward and backward links costs constant time per insertion or
deletion at a known position. A search of a graph given by lists
marks a vertex when enqueued, so its time is linear in the number
of vertices and entries visited. Scanning a dense table instead costs
quadratic time. Sorting $r$ scalar keys with accompanying labels
costs $O(1+r\log(2+r))$ by merging sorted halves in linear time on
each recursion level. Ties in any of our procedures are broken by
fixed input and creation orders unless a more specific order is given.

For a working dimension bound $n\ge2$, write $A\preceq B$ if for
every fixed $\eta>0$ the implementation has cost at most
$C_\eta n^\eta B$. For pure inequalities the notation has the same
meaning without choice of implementation. Factors logarithmic in
the input weight are always displayed. We use $\widetilde O$ in
our estimates for powers of $\log(2+n)$ only. Any fixed finite
chain of such estimates uses a split of the available slack.
Section~\ref{sec:finish} treats dependence on the time of a
recursive call separately.

\subsection{Fixed multiplication formulas}

For $x\ge y\ge z\ge0$ let
\begin{equation}\label{eq:U}
 U(x,y,z)=x+y+
 \frac{\bigl(\max\{0,(x+y)z-xy\}\bigr)^2}{4xyz}.
\end{equation}
The correction is zero for $z=0$. We extend $U$ by symmetry. A
product of shape $(a,b,c)$ multiplies an $a$-by-$b$ matrix by a
$b$-by-$c$ matrix. The following bounds include input preparation,
temporary arrays and output.

\begin{lemma}[Matrix operations]\label{alg:mm}
Over every field the following bounds hold with fixed algorithms
for each positive slack.
\begin{enumerate}[label=(\roman*)]
\item Products of shape $(O(n^x),O(n^y),O(n^z))$ cost
$\preceq n^{U(x,y,z)}$, uniformly for exponents in a bounded
range. One may also interpolate the bilinear formula bounds by
taking convex combinations of the three log dimensions and of the
log cost. In particular a square product costs $\preceq n^{9/4}$
and a product of shape $(n,n,\lceil\sqrt n\rceil)$, in any
orientation, costs $\preceq n^2$.
\item A matrix with at most $a$ rows and columns admits elimination
in $\preceq a^{9/4}$ operations. This gives the rank, row and column
bases in order, ranks of all prefixes of rows and of columns,
a generalized inverse, and bases of the two kernels. It gives the
inverse for a regular matrix.
\item A principal pivot of width $b\le n$, including a test of
legality and the entire updated matrix, costs
\begin{equation}\label{eq:pivotcost}
  \preceq n^2+\min\{n^{3/2}b,\ n^{7/4}\sqrt b\}.
\end{equation}
This bound also suffices for a constant number of products on
dimensions bounded by $n,n,b$ in any order.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) we use the integral tensor bound of~\cite{oai}, in the form
proved in Proposition~\ref{app:rank}. For positive fixed exponents and
$s>U(x,y,z)$ it gives an integer $m\ge2$ and a bilinear formula
over $\mathbb Z$ using $R<m^s$ products at dimensions
$A=\lceil m^x\rceil,B=\lceil m^y\rceil,C=\lceil m^z\rceil$.
Each output is a fixed integral combination of products of linear
forms, one in each operand. All the identities are polynomial
identities and therefore valid over $\mathbb F$. Integer constants
are made by additions and subtractions from $0,1$. Every loop over
a fixed table is allowed its actual length in the constant.

Use $j=\lceil\log_m n\rceil$ levels of block recursion, padding the
input with zeros to dimensions $A^j,B^j,C^j$. The bilinear
identities also hold with matrix blocks, since all products are
ordered with the left input first. Form the $R$ pairs of block
linear combinations, recurse, then combine the results entry by
entry. At a node with $l$ levels remaining the work outside the
children is $O((AB)^l+(BC)^l+(AC)^l+1)$. Each of $AB,BC,AC$ is
at most $R$ by flattening the multiplication tensor along that
factor. Explicitly, fixing one coordinate in that factor gives
a nonzero slice on a disjoint set of positions of the other two
factors, so all its slices are independent, while a simple tensor
contributes rank at most one. The total cost is $O((1+j)R^j)$.
Fixed dimension multipliers can be handled by a constant number
of blocks. Choosing $s$ with enough slack proves the estimate
for a fixed shape.

This choice can be made once for all shapes used by the program.
The correction in~\eqref{eq:U} is at most $yz/(4x)\le z/4$ when
$x>0$. Thus $U$ is continuous on the closed box in question.
Round each exponent up on a sufficiently fine finite rational grid,
using a positive minimum grid value. Uniform continuity makes the
loss smaller than the allotted slack. The least grid value $p/q$
admitting a side $b$ is found by comparing $b^q$ with $n^p$.
The grid has constant size. No real logarithms are evaluated.

For interpolation with coefficients $\theta_i\ge0$ summing to one,
use $\lceil\theta_i\log_{m_i} n\rceil$ levels of each corresponding
formula. Each dimension is at least the required geometric product
of dimensions. At any intermediate depth the number of subcalls
times their individual input and output lengths is bounded by a
constant times the product of all level ranks, by the same
flattening bound. The latter product is at most a constant times
$n^{\sum_i\theta_i s_i}$. To obtain finite programs for continuously
varying coefficients, round the coefficients on a finite simplex
grid and increase all dimensions by a small exponent to cover the
rounding error. Equivalently, tensor a fixed large number of levels
for a grid point, rounding each level count up, and use that one
fixed formula recursively. The constant excess in log rank per such
block, divided by its log scale, can be made arbitrarily small.
Integral-power comparisons select among the finitely many enclosing
shapes. Permuting the dimensions permutes the three tensor factors,
so all orientations have the stated cost.

\smallskip\noindent
For (ii), pad with zeros at the end of the two orders to a power of
two of size less than $2a$ for $a\ge1$. We describe elimination
which works at arbitrary rank. The residual after pivot rows $I$
and pivot columns $J$ of a matrix $A_0$ is
\[
   D=A_0-A_0[:,J]\,A_0[I,J]^{-1} A_0[I,:].
\]
It is initially $A_0$, and has zero rows on $I$ and zero columns
on $J$. To eliminate a square residual block, visit its four
quadrants in row-major order. Recursively solve a quadrant of the
\emph{current} residual. For returned pivot rows $P$, columns $Q$
and $H=D[P,Q]^{-1}$, perform the update on the entire current block
\[
                    D\ \longleftarrow\
                    D-D[:,Q]H D[P,:].
\]
At order one take any nonzero entry and skip a zero. Supplying
empty index lists requires no inversion. The recursion updates
the enclosing block once for the whole quadrant, using its residual
at entry. The block inverse formula shows that this has the effect
of the individual pivots in order. Indeed, for an already inverted
minor $E$ extended by a row block and a column block, the inverse is
\[
 \begin{pmatrix}E&F\\G&J_0\end{pmatrix}^{-1}
 =\begin{pmatrix}I&-E^{-1}F\\0&I\end{pmatrix}
  \begin{pmatrix}E^{-1}&0\\0&(J_0-GE^{-1}F)^{-1}\end{pmatrix}
  \begin{pmatrix}I&0\\-GE^{-1}&I\end{pmatrix}.
\]
The middle inverse on the new part is just the returned one.
This proves the residual formula, supplies the enlarged inverse,
and proves that each recursive visit can be charged to its own
block size.

Each completed quadrant is zero and stays zero. For a previously
cleared rectangle, either the rows into the next pivot columns or
the columns from the next pivot rows are already zero. For example,
when processing the bottom left, both top quadrants have been
cleared, and for the bottom right the whole top and left have been
cleared. The same reasoning from the enclosing quadrants down to
a scalar pivot shows that all earlier rows in its column and all
earlier columns in its row are zero. Thus a pivot drops the rank of
a row prefix by one if the prefix contains its row and leaves the
prefix unchanged otherwise. This follows by eliminating the pivot
column within the prefix using that row. The analogous assertion
holds for columns. The final residual is zero, so running counts of
the two returned masks give all the prefix ranks.

The final inverse on $I,J$, inserted at $J,I$ in a zero table,
is a generalized inverse $G_0$ satisfying $A_0G_0A_0=A_0$.
For a right kernel basis take the identity on the nonpivot
positions $J^c$ and put $-A_0[I,J]^{-1}A_0[I,J^c]$ on $J$,
using one matrix product for all the columns. The remaining
rows are satisfied since the chosen rows span. Use the transpose
for the other kernel. At side $a$ the cost outside four
half-size calls is a bounded number of square products, scans and
copies, $\preceq a^{9/4}$. Summation by depth has ratio at most
$4/2^{9/4}<1$, proving (ii).

\smallskip\noindent
For (iii), if $b\le\sqrt n$ pad to the thin shape from (i).
Otherwise put $b=n^z$ with $1/2<z\le1$. Then
\begin{equation}\label{eq:thin}
   U(1,1,z)=2+\frac{(z-1/2)^2}{z}
   \le \frac74+\frac z2 \le \frac32+z .
\end{equation}
Also $b^{9/4}\le n^{7/4}\sqrt b$ for $b\le n$.
Extract the pivot block and its cross rectangles by two scans of
the mask and indexed copies. Test the block, invert if regular and
apply Lemma~\ref{alg:pivot} using products of the indicated shapes.
Permuting back and scattering the result costs $O(n^2)$. This is
one procedure satisfying both bounds.
\end{proof}

In particular a nonzero odd cofactor vector, up to a common nonzero
factor, is obtained from a one-dimensional kernel. In even corank
two, two kernel columns $v,w$ give the cofactor matrix up to a
factor as $vw^{\mathsf T}-wv^{\mathsf T}$. Both are nonzero
alternating matrices on the same two-dimensional image. For a
regular block, tests up to a common factor use its inverse. Whenever
a scalar and a vector must be kept in the same ratio, divide the
entire response by the same nonzero coordinate. This can be done by
bordering the test as in~\eqref{eq:pf-test} and using a Schur
complement on a fixed nonvanishing minor.

\subsection{Chronological matrix updates}

A recurring operation is to read a row, use multiples of it to
change other rows, and later do the same with columns. Immediate
dense updates would charge for an entire matrix after each read.
The next lemma keeps the dependence on the \emph{order} of the reads.

\begin{lemma}\label{alg:time}
Suppose an $O(n)$-by-$O(n)$ table is subject to a known schedule
of row and column reads and outer-product additions $uw^{\mathsf T}$
or $wu^{\mathsf T}$. At issue, $w$ is available or is formed from
a bounded number of current rows or columns and $O(n)$ scalar work.
A group of reads may precede all writes of that group. There are
$O(n)$ ordinary additions, $m$ general additions, and $O(n+m)$
reads. For each ordinary addition the factor $u$ is supported in
a known interval of a fixed order. No position lies in more than
$H\ge1$ intervals. General additions have no support constraint.
Given the schedule, the support intervals and the rules for
forming the two factors from the preceding reads in $O(n)$ work
per update, all the reads and the final table can be computed for
$1/2\le y\le1$ in
\begin{align}
 &\preceq n^2\min\{H,n\}^{1/4}+R_y(n,m),\label{eq:ordercost}\\
 R_y(n,m)&=n^{2+\gamma(y)}(1+m/n^y),\qquad
                \gamma(y)=(y-1/2)^2/y .\notag
\end{align}
For $m=0$ one can take $y=1/2$. Independent entry additions at
specified times cost a further linear term in their number.
A polylogarithmic factor in the numbers of ordinary additions or
reads is harmless. Permutations of a bounded number of axes,
and simultaneous additions from a single hub to any subset of
its interval, are allowed.
\end{lemma}

\begin{proof}
First let the number of events be $O(n)$. Separate reading a
vector from using it. List all simultaneous reads before the
corresponding additions and append a read of the entire final table.
By a preliminary scan compute each requested vector using only the
initial entries and all independent additions so far. In this
sentence a requested vector means a row or column before applying
the rule forming $w$. Store an accumulator for each such read.
The independent entry additions have now been processed and are
left out of the event list. Bisect the remaining list, solve
the left half, add its contributions
to the right accumulators and solve the right half. A read-update
dependency crosses the split at exactly one node. In a leaf a rule
uses the now complete rows to form its vector. Thus the procedure
works even when the rows determine the later values of the
factors. The read positions for the right half are specified in
advance. We make no assumption that separate recursive intervals
can be run independently.

With $k$ additions in the left half and $p$ reads in the right
half, a constant number of products on dimensions $n,k,p$ suffices.
For example a row being read at $i$ receives $u(i)w^{\mathsf T}$
or $w(i)u^{\mathsf T}$ per addition. We gather the appropriate
factors by direct indexing. Transpose for column reads. Zero sizes
are omitted. At one depth $\sum p=O(n)$.

For general additions split the inner widths at $n^y$. Full strips
cost $\preceq n^{2+\gamma(y)}$ each. Group the residual widths
for analysis only, closing a group as soon as its total reaches
$n^y$. There are $O(1+m/n^y)$ groups, each of total width $O(n^y)$.
In one group classify intervals by dyadic ranges of $k,p$. If
$r=n^z$ intervals have the same ranges, each has
$p=O(n^{1-z})$, $k=O(n^{y-z})$. Put $a=1-z$, $b=y-z$,
absorbing constant factors at the endpoints. Then $1\ge a\ge b\ge0$
and
\[
 U(1,a,b)=1+a+\frac{\max\{0,ab-(1-y)\}^2}{4ab}
                \le 1+a+\gamma(y).
\]
The correction increases with $ab\le y$ and is zero at $ab=0$.
Since $z+1+a=2$, this proves the general term even with a separate
product in each interval. The grid in Lemma~\ref{alg:mm} makes the
bound uniform for these varying sizes.

For ordinary additions replace $H$ by $\min\{H,O(n)\}$.
First suppose the interval support is on the side restricted to
read positions. Sort the $p$ positions, with repetitions, and
block them by $b=\min\{k,p,H\}$. If $k_I$ update intervals meet
a block $I$, then
\[
             \sum_I k_I\le 2k+p\min(H,k)/b=O(k+p).
\]
An interval meets at most two end blocks and contributes at
least $b$ incidences per full interior block. If $b=p$ use just
one block. The incidence lists are built by locating endpoints
in the sorted order and traversing block ranges. Split the
$b$-by-$k_I$ by $k_I$-by-$O(n)$ product into squares of side $b$,
padding only boundary blocks. Over all $I$ this costs
$\preceq n(p+k)H^{1/4}$.
If the interval support is on the unrestricted side, instead block
the $O(n)$ output positions by $b'=\min\{k,H,n\}$. Then
$\sum k_I=O(n+k)$. Square blocking costs
$\preceq(p+b')(n+k)H^{1/4}\preceq n(p+k)H^{1/4}$.
All gather and scatter loops fit these bounds, including repeats.
Summing over one depth and then the logarithmically many depths
gives the first term.

For a longer history cut into lists of $O(n)$ events, retaining the
final table of each. A read used later can be saved in an array
at its issue time. A set of simultaneous updates can thus straddle
a boundary. The first list has the stated ordinary cost and all
subsequent lists can charge even unrestricted work
$\preceq n^{9/4}$ per $n$ events. There are $O(m/n)$ additional
lists if the first list accommodates the constant multiple of $n$
ordinary events and independent reads. Since
$\gamma(y)\ge y-3/4$, this expense fits $R_y(n,m)$.
For a polylogarithmic excess of ordinary events one can instead
split the ordinary list into $O(n)$-event pieces, applying the
ordinary bound to each and partitioning off any more numerous
general events as before. A swap uses the row difference with
opposite coefficients on the two rows, and likewise for columns.
The two-point support can be split into singletons, counting
each in the interval overlap, or charged as a general addition.
A hub addition has one outer product for
each side of the congruence. These implementations include
both reads and writes.
\end{proof}

The same argument with $H=n$ gives a convenient dense bound
$\preceq n^{9/4}$ for $O(n)$ scheduled row and column operations
of this type. Another useful bound concerns \emph{online} updates.
For $O(n)$ outer products and $O(n^2)$ adaptively chosen entry
reads, keep a materialized table and a list of at most
$\lceil\sqrt n\rceil$ unapplied products. Read an entry by summing
the pending corrections. Refresh at the width limit by one thin
product and a full addition. The total is $\preceq n^{5/2}$,
including formation of the updates from a bounded number of row
or column reads each. This last implementation does not need
a schedule.

\section{One shortest augmentation}\label{sec:shortest}

This section gives the search used both to start a blocking phase
and to recover choices inside a contracted set. It follows the
synchronized search of Hamada and Iwata~\cite{hi} and the ordered
matching argument of~\cite{matoyaParity}. We give the details for
an arbitrary alternating matrix. In particular we must scan the
middle of an even length and handle discovery of both endpoints at
the same time.

\begin{proposition}\label{alg:short}
Let $K$ be alternating on $n$ indices partitioned into singletons
$S$ and $m$ disjoint pairs. In $O(n^2+1)$ operations one can find
distinct $s,t\in S$ and a set $J$ of pairs minimizing $|J|$ subject
to $K[\{s,t\}\cup V(J)]$ being regular, or report that this is
impossible. In the same bound one can obtain the action of the
inverse of this principal submatrix on any one prescribed column.
Contacts inside a pair and between singletons are allowed.
\end{proposition}

\subsection{The search forest}

Keep a working copy $Z$ of $K$, to which we shall add auxiliary
pairs. Call the input pairs real. An index is also called a vertex.
A discovery finds both ends of a real pair at once, designates
one end $x$ as upper and its mate $\bar x$ as lower, and gives
$x$ a predecessor $\rho(x)$. In an auxiliary pair the upper end
is a \emph{bud} and the lower end a \emph{tip}. The designations
are permanent.

The discovered vertices are partitioned into current blocks.
Each singleton is a separate root block. A nonroot block is a
union of pairs. Exactly one upper end there is unlabeled, its
\emph{entrance} $a$. The block containing $\rho(a)$ is its
parent. A label has an integral level $\ell$ and a position in
that level. Order labels by increasing level then by position,
writing $x<y$ for this order. Default insertion is at the end of
the level. The active lists contain singletons, discovered lower
real ends, and upper ends which were not retired when labeled.
Tips and retired ends have labels but are inactive.
No active vertex is ever retired. For active vertices and
tips store sets $R_z$ in the disjoint union of the singleton
and real-pair labels. Here $\oplus$ on such sets means
symmetric difference.

If $|S|<2$, report failure. Otherwise label the singletons
in input order at level zero with $R_s=\{s\}$. Initially all
real pairs are unseen. Run rounds $D=0,1,\ldots,m$ in order.
Let $i=\lfloor D/2\rfloor$.
\begin{enumerate}[label=\arabic*.]
\item If $D$ is odd, take the active vertices $v$ at level $i$
in order. For each, scan the real pairs in fixed order. When
$v$ touches an unseen pair $e$, choose the first end touched
as its upper end $g$ and call the other end $u$. Make a block
with entrance $g$ and $\rho(g)=v$. Append $u$ to level $i+1$
as active, setting $R_u=R_v\oplus\{e\}$. If $v$ touches $u$
as well, perform an \emph{immediate merge} on $u,v$ before
continuing the scan.
\item For $j=\lceil D/2\rceil,\ldots,D$, visit the active
vertices $u$ at level $j$ in order, including those appended
during the scan. For each $u$ visit the active vertices $v$
at level $D-j$ in order, stopping just before $u$ when the
two levels agree. Skip equal blocks and zero entries $Z_{uv}$.
For a contact across blocks, return $R_u\oplus R_v$ if the
two roots differ. Otherwise perform an \emph{ordinary merge}
on $u,v$ and continue.
\end{enumerate}
After the last round report failure.

\paragraph{Merge.}
Let $W$ be the lowest common ancestor of the blocks of $u,v$.
Let $P,Q$ be the branches down from it, excluding $W$, towards
$u,v$ respectively. Their exits $c,d$ in $W$ are the predecessors
of the first entrances on the branches, or the corresponding
vertices $u,v$ themselves for empty branches. Write $H$ for
the union of their old vertices and $X$ for the list of their
old entrances. An immediate merge has just the newly discovered
pair on $P$, an empty $Q$ and $c=d=v$.

If $c\ne d$, unite $W$ and both branches. Keep the entrance of
$W$ and make no matrix change. There is no retirement.

If $c=d$, leave $W$ alone. Unite both branches and one new
auxiliary pair $(b,r)$ into a child block with entrance $b$ and
$\rho(b)=c$. Retire the first entrance $g$ of $P$. With
$w=Z_{cg}$, make the following replacements, using the old values
on the right, for $x\in H$, $y\notin H$ old, including unseen $y$,
\begin{equation}\label{eq:merge}
\begin{aligned}
 Z'_{xy}&=Z_{xy}-Z_{cx}Z_{gy}/w, & Z'_{xr}&=Z_{cx},\\
 Z'_{by}&=-Z_{gy}/w,              & Z'_{br}&=1 .
\end{aligned}
\end{equation}
Use negative transposes for opposite entries, zero for unspecified
new entries and keep the remaining old entries. Insert $r$
immediately after $c$ at its level with $R_r=R_c$. Redirect to $r$
the predecessors of exactly those $x\in X$ with $\rho(x)=c$.

In either case, label every $x\in X$ at
$\ell(x)=D-\ell(\rho(x))$. In an immediate merge insert $g$
just after $u$. In an ordinary merge append the new labels in
decreasing order of their \emph{new} predecessors, putting $g$
first if two share $r$. Make each of them except the retired
one active and set
\begin{equation}\label{eq:routebits}
                    R_x=R_u\oplus R_v\oplus R_{\rho(x)} .
\end{equation}
Parent pointers are determined by the current blocks of the
entrance predecessors.

Eliminating $b,r$ in~\eqref{eq:merge} by Schur complement restores
$Z$ exactly. The off-block correction is $+Z_{cx}Z_{gy}/w$,
and there is no correction within either side. This holds on every
restriction of the old indices. Hence at all times elimination of
the auxiliary pairs in reverse order restores the input test.

\subsection{Why the order is respected}\label{sec:hiorder}

We verify three invariants. Treat a discovery that calls for an
immediate merge together with that merge as one operation.
\begin{enumerate}[label=(\alph*)]
\item An entrance predecessor is active and earlier than every
label in the block. The predecessor of any other upper end is
active or a tip in its own block and is fixed after labeling.
For every upper end $x$, its predecessor touches it, and no earlier
label touches either $x$ or $\bar x$. The predecessor does not
touch $\bar x$, with the sole possible exception of an immediate
retirement.
\item No vertex whose discovery scan is complete touches an unseen
pair. The contacts of each tip and retired end are confined to
its block at creation or retirement and thereafter unchanged.
\item During round $D$, labeled contacts across different blocks
have level sum at least $D$. Already scanned pairs of labels in
this round have no contact across different blocks.
\end{enumerate}

First note a consequence of (a). For a block with entrance $a$,
an outside label $z\le\rho(a)$ can touch it only at $a$ and then
only if $z=\rho(a)$. Indeed the other upper ends have predecessors
inside. Moreover $z$ touches no proper descendant, since entrance
predecessors increase strictly down the forest. It follows that
in an ordinary merge all the old predecessors on $P,Q$ precede
$v$. For $P$ this follows at its last block from the outside
contact to the active $u$, and for $Q$ from $v$ being internal.
Go up the branches for the rest. In particular when $c=d$ both
branches are nonempty in an ordinary merge, since the exit itself
cannot contact an active label below it. When $c\ne d$, $W$
has two active exits. It can be neither a singleton nor a
one-pair block, and thus has a bud as its entrance. These
facts also justify the two merge cases and preservation of
singleton roots.

For $c=d$, the only vertices touched by $c$ in $H$ are the two
first entrances in the ordinary case, or both ends of the new
pair in the immediate case. This proves $w\ne0$ and shows that
\eqref{eq:merge} changes only two old rows and their transposes.
All contacts from $g$ to the outside and from $c$ to the inside
disappear. The bud touches $c$, and the tip touches just the
two indicated vertices and the bud. Each earlier creation or
retirement block lies entirely on one side of this operation.
An old inactive label inside is not touched by $c$, and one
outside is not touched by $g$. This proves the claim on inactive
contacts.

At discovery all earlier active vertices have finished their
discovery scans, and inactive labels do not touch unseen pairs.
A single contact therefore gives (a) at once. In a merge with a
new tip, every outside label that touched $g$ was at or after $c$,
by (a) or the order of discovery. No earlier one gains a contact
in the correction. The redirected entrances have lost contact to
$c$ and now touch $r$, which immediately follows $c$. Their mates
are untouched by $r$ except for the lower end in an immediate
merge. The changed old rows belonged to unlabeled entrances or to
the newly discovered pair, so none was acting as a predecessor
for another pair. The correction cannot change a completed
discovery scan on unseen pairs.

At round $2i+1$ every predecessor level is at most $i$ and at
round $2i>0$ it is at most $i-1$. A bud inherits the level of
the predecessor of $g$, redirections preserve it, and a real
predecessor got its role in a discovery scan. Consequently all
new labels other than tips have level at least $i+1$. They cannot
create a neighbor earlier than a previously required predecessor.
When a new entrance is created, $c$ precedes all labels of its
new block. In the other case the predecessor of the retained
entrance precedes all labels of $W$ and its descendants.
Attaching children according to their entrance predecessors
thus preserves a forest and completes the verification of (a),(b).

At round zero the contacts of singletons have the required
level sum. A newly discovered lower end at round $2i+1$ can
touch only labels of level at least $i$. A newly labeled upper
end has the required sum by (a) and its level formula. A tip has
no outside contact. No new contact between previously labeled
vertices across blocks is made. In an ordinary merge even a
redirected predecessor precedes $v$, since $r$ is inserted just
after $c<v$. Thus the new upper labels have
$\ell(x)=D-\ell(\rho(x))\ge\ell(u)$ and follow $u$ even at equality.
In the middle scan of round $2i$ all new active labels have level
at least $i+1$. The middle list therefore stays fixed, as does
the lower list when levels are unequal. The scan of appended
entries suffices, and coalescing blocks never separates endpoints
again. This proves (c) and raises the lower bound on level sums
to $D+1$ at the end of the round.

\subsection{The lower bound before a round}

The lower bound uses the state \emph{before} the successful round.
One can obtain it by replaying up to that round once its number is
known. We give the full data needed later for blocking.

\begin{lemma}[Frozen forest]\label{alg:freeze}
Suppose rounds $0,\ldots,d-1$ finished without success,
$0\le d\le m+1$. Make a node $R$ of time $D_R=d$ on all
vertices. For each merge record the block formed at that time,
minus its entrance bud, with the merge time $D_H$. These sets
form a laminar family. Omit sets having the time of their parent
and call the remaining proper nodes \emph{shells}. Each shell $H$
contains at least one real pair, splits no real pair and splits
exactly one auxiliary pair, with tip $t_H$ inside and bud $b_H$
outside. The number of real pairs increases strictly from a shell
to any larger shell.

Write $H(x),H(x,y)$ for the least nodes containing the indicated
vertices. Put $D_x=D_{H(x)}$ and
\[
 f_x=\begin{cases}
       \ell(x)&\text{on labeled vertices},\\
       d-\ell(\rho(x))&\text{on unlabeled entrances},\\
       (d+1)/2&\text{on unseen real ends}.
      \end{cases}
\]
The level sum is $D_x+1$ on a real pair, whose ends are at the
same node, and $D_{H(b,r)}$ on an auxiliary pair $(b,r)$.
Singletons are directly at $R$ and have level zero. At every contact
\begin{equation}\label{eq:freeze}
                         f_x+f_y\ge D_{H(x,y)} .
\end{equation}
All levels inside a shell $H$ are integral in $[p_H,D_H-p_H]$,
where $p_H=f_{t_H}$ satisfies $0\le p_H\le (D_H-1)/2$
and $p_C\ge p_H$ in a child shell $C$. Every augmentation in the
input uses at least $d$ real pairs.
\end{lemma}

\begin{proof}
The excluded bud is new or inherited from one old block.
Consequently the sets recorded earlier remain whole in every
later union. The omitted entrance is the only split pair's bud.
An immediate merge uses one real pair, and an ordinary merge
unites at least two nonroot blocks. These facts prove the
laminarity, parity and strict increase. Dropping equal-time
nodes leaves all least-node times unchanged.

For an upper real end with predecessor level $i$ the lower end
has level $i+1$. A real entrance cannot be inherited in a merge,
so its upper end receives level $D_x-i$ on first joining a
recorded set, or at the root by definition. Unseen pairs also
give the stated sum. A bud with predecessor level $i$ has tip
level $i$ and stays out of recorded sets until it ceases to be
an entrance, giving the auxiliary sum. At creation of a shell,
the predecessor level of its entrance is at most
$\lfloor(D_H-1)/2\rfloor$. Predecessor levels do not decrease
down branches and a redirection changes no such level. Induction
on merges therefore gives $p_C\ge p_H$. Inside $H$, levels are
tip levels $i$, lower levels $i+1$ or upper levels $D'-i$ for a
formation or labeling time $D'\le D_H$ and
$p_H\le i\le \lfloor(D'-1)/2\rfloor$, where one uses the discovery
time for a lower real end. This proves the range assertion.

Consider the first recorded set containing both ends of a contact.
Entries already internal to one block never change again.
For two labels formerly in different blocks use (c). For a newly
labeled upper end use (a) against old labels and the lower bound
on new levels against another new end. Two old vertices in one
block entering a recorded set together for the first time are
either the ends of a real pair or include a previously excluded
bud, covered by the pair sum or the new-label argument. A new
tip, apart from its own bud, touches only the two vertices of
level $D_H-p_H$, including the new lower end in an immediate
merge. Its contact with its own bud has the auxiliary sum.
At $R$ the completed scans handle old labels across blocks, and
(a) handles entrances against them. Two entrances have sum at
least $d$. For $d=2i$ or $2i+1$, any label touching an unseen
pair has level at least $i$ by (b), and $i+(d+1)/2\ge d$.
The absent earlier rounds when $d=0$ require only nonnegativity.
This proves~\eqref{eq:freeze}.

Select two singletons, $l$ real pairs and all auxiliary pairs.
If the original selection was regular, so is the enlarged one
by~\eqref{eq:merge}. Choose any nonzero matching term $M_0$ in
its Pfaffian. For each shell let $\Delta_H$ be its parent time
minus its time, and $c_H$ the number of matching edges crossing
it. Sum $2f_x-D_x$ over selected vertices. The two singletons
contribute $-2d$ and the real pairs $2l$. Each auxiliary pair
contributes the sum of $\Delta_H$ over the shells it splits.
Summing instead along matching edges gives
\begin{equation}\label{eq:length}
 2(l-d)=2\sum_{xy\in M_0}(f_x+f_y-D_{H(x,y)})
                +\sum_{H\ne R}\Delta_H(c_H-1).
\end{equation}
Indeed the time differences on the paths from the two ends
to their least common node count exactly the separating shells.
Each shell contains an odd number of selected vertices, so
$c_H\ge1$. All terms are nonnegative, proving $l\ge d$.
\end{proof}

In particular failure after round $m$ certifies impossibility.
The remaining issue is that the sets returned on success really
do give regular submatrices.

\subsection{Certifying a successful contact}

The following lists will certify the sets $R_z$. For each active
$z$ in a nonroot block of entrance $a$ construct within that block
a list of pairwise disjoint positions
\[
               e_1,L_1,\ldots,e_k,L_k ,
 \qquad e_1=a,\quad z_0=\rho(a),\quad z_i\in L_i,\quad z_k=z .
\]
Each $e_i$ is one vertex, called a separator here, and each
$L_i$ is an odd set with end $z_i$. The properties required are
as follows.
\begin{enumerate}[label=(\roman*)]
\item The separator $e_i$ is an upper end, never an immediate
retirement, with $\rho(e_i)=z_{i-1}<z_i$. Each $z_i$ is active
or a tip. The set $L_i$ consists of $\bar e_i$ and whole pairs
whose upper ends have predecessors later than $z_{i-1}$.
\item All members of $L_i$ are labeled and at most $z_i$ in
order, except that an immediately retired end with every
neighbor inside $L_i$ may be later. The subgraph on
$L_i\setminus\{z_i\}$ has a unique perfect matching.
\item The list contains $\ell(z)-\ell(z_0)$ real pairs.
If it uses any vertex of the block in which an auxiliary pair
was created, it includes that pair.
\end{enumerate}
Join such lists along a branch by first taking the parent's list
to the predecessor of the entrance, using its already chosen list.
The level differences telescope and the ends increase strictly.
At a root start with the odd singleton set $\{s\}$, end $s$,
with no preceding separator. We use these lists for the proof
before describing their economical storage.

\begin{claim}\label{cl:join}
At the instant of an ordinary scan contact $uv$ between distinct
blocks, take lists to $u$ and $v$ and in each take a suffix
beginning at an odd set, omitting the separator just before it.
If the current blocks used by the two suffixes are disjoint
from one another, the union of the suffixes has a unique
perfect matching.
\end{claim}
\begin{proof}
In one list there is no contact between $L_i$ and $L_j$ for
$i<j$. A nonexceptional point of $L_i$ is at most $\rho(e_j)$.
It cannot touch $\bar e_j$ since $e_j$ was never immediately
retired, and the other pairs have later predecessors.
An exceptional point has no neighbor outside its own set.

Between odd sets on different lists only active vertices can
touch, since their blocks differ. Such a contact $z w$ has
$z\le u$, $w\le v$ and by (c) the levels must be exactly the
two current levels. If the levels differ, an earlier $z$ has
already had its turn, and with $z=u$ an earlier $w$ was already
tested. For equal levels $v<u$. If $z<u$ then
$\max(z,w)<u$, and otherwise a smaller $w$ was tested in
the present turn. By (c) the only possible contact is $uv$.

Join the last two odd sets first. Their sole crossing $uv$
is forced and their remainders have unique matchings.
Then insert each unused odd set with the separator immediately
\emph{following} it, in decreasing order of ends across both
lists. The inserted odd set has no contact to an existing
odd set or separator, the latter because its predecessor
is later. Only its end can touch the new separator and does
so. This edge is forced by odd cardinality. Any other contacts
from that separator to the existing graph are now immaterial.
Induction proves uniqueness.
\end{proof}

\paragraph{Maintaining the lists.}
Use $g,\{u\}$ on discovery with a single contact. In an immediate
merge use $b,\{r,g,u\}$ with end $u$. The exception in (ii)
applies to $g$, and after removing $u$ the edge $rg$ is the
unique matching, even when $gu$ is present.

In an ordinary merge first extend the lists to all old active
vertices by concatenating along the former parent paths inside
the new block. For coincident exits start with $b,\{r\}$.
The two redirected predecessors are now $r$, and everything
previously later than $c$ is later than the newly inserted $r$.
The retired $g$ can still be a separator. The level of $r$
equals that of $c$, and all entries within $H$ are unchanged.
For different exits simple concatenation suffices. A used old
block is entered at its entrance, and the new auxiliary pair,
if present, is included. Hence these lists retain (i)--(iii).

Now consider an upper end $x$ becoming active. Write $u'$ for
the end of the branch through $x$ and $v'$ for the other end,
so $\{u',v'\}=\{u,v\}$. Let $F,G$ be the lists just obtained
in the new block to $u',v'$ respectively. The old entrance
$x$ occurs as a separator of $F$. Let $F_x$ start \emph{at}
$x$, including it and the rest of $F$. It lies on one branch
strictly below $W$, and is disjoint from $G$. If $a$ is the new
block's entrance, the number of real pairs of $G$ and $F_x$
together is
\[
 \ell(v')-\ell(\rho(a))+\ell(u')-\ell(\rho(x))
      =\ell(x)-\ell(\rho(a)).
\]
The suffix uses whole old lists starting at their entrances,
and $G$ includes any new auxiliary pair.

Take the last separator $y$ of $G$ with $\rho(y)<\rho(x)$.
It exists. The predecessor of an inherited entrance precedes
every label of $W$, and for a new entrance
$\rho(b)=c<r\le\rho(x)$. Keep $G$ up to and including $y$,
then make a single odd set $L$ from the rest of $G$ together
with $F_x$, giving it end $x$.
\begin{itemize}
\item This set contains $\bar y$ and whole pairs. The absorbed
separators have predecessors at least $\rho(x)$, and the
pairs inside the former odd sets satisfy the required strict
inequality with $\rho(y)$ by (i).
\item Every old odd-set end is at most $u$ or $v$, both earlier
than $x$. The exceptional vertices keep their whole neighbor
sets. Each absorbed separator $w\ne x$ is earlier than $x$
as well. If previously labeled, its labeling round $D'\le D$
and $\rho(w)\ge\rho(x)$ give
$\ell(w)=D'-\ell(\rho(w))\le\ell(x)$, with earlier insertion
at equality. If labeled now, use decreasing predecessor order
and the rule placing the retired $g$ first on a tie.
\item Removing $x$ gives the union of the two suffixes starting
just after $y$ and $x$. For old vertices only, apply
Claim~\ref{cl:join} before the merge. One suffix uses only
one branch below $W$. The other uses the other branch and
possibly $W$ for different exits. When $c=d$, the only case
involving the new $\{r\}$ is $y=b$. Then $\rho(x)=r$, since
otherwise the first entrance on the other branch would
have qualified after $b$. As $x\ne g$, the list $G$ starts
$b,\{r\},g$. The only neighbors of $r$ are $b,g,x$.
Here $b,x$ are absent, so $rg$ is forced and its deletion
leaves two old suffixes. All their entries are internal
to $H$ and hence unchanged by~\eqref{eq:merge}.
\end{itemize}
This proves all requirements for the new list.

\paragraph{Returned labels.}
Along the list from a root to $z$, discard the auxiliary pairs
and retain one label for each real pair and the root. This gives
$R_z$. Indeed the assertion is immediate on discovery, and the
prefix ending at a new ordinary tip $r$ contributes exactly
$R_c$. Old active ends are handled by concatenation. In forming
the list at $x$ the prefix before $F_x$ on the route to $u'$
was precisely the chosen route to $\rho(x)$, up to the indicated
redirection by a tip. Thus $F_x$ contributes
$R_{u'}\oplus R_{\rho(x)}$. It is disjoint from the whole route
to $v'$, giving~\eqref{eq:routebits}. This argument requires the
prefix property only at the old entrance at the instant of the
construction.

At success the two routes from their distinct roots meet the
hypothesis of Claim~\ref{cl:join}. They use exactly
$\ell(u)+\ell(v)=D$ real pairs. Add any omitted auxiliary pairs
in reverse creation order. At each insertion the old vertices of
its creation block are absent by (iii), and auxiliary pairs added
later in time were not in that block. The tip therefore has only
its bud as a neighbor in the enlarged selection. This preserves
uniqueness. The enlarged Pfaffian now has one nonzero term.
Eliminating all auxiliary pairs proves regularity of the original
selection. Lemma~\ref{alg:freeze} applied just before round $D$
proves minimality.

\subsection{Quadratic implementation and an inverse column}

There are at most $m$ discoveries and as many immediate merges.
Each ordinary merge strictly decreases the number of current
nonroot blocks. This uses nonemptiness of both branches when
$c=d$. There are $O(n)$ vertices including all auxiliary ones,
and each upper end receives a label at most once. Store $Z$ in
an array, block numbers at the vertices, and the ordered active
lists in arrays supporting append. Trace parents for a root test
or a common ancestor only after seeing a nonzero entry across
blocks. Each such test succeeds or causes a merge. Scanning all
vertices to update labels and memberships then costs $O(n)$
per merge. The matrix correction also costs $O(n)$, since only
two rows and their transposes change besides the new axes.
Scan labels backwards to list the affected entrances by predecessor,
retrieving at most two for a given predecessor along the branches.
Construct each new $R$ by an $O(n)$ bit-array scan. The total is
$O(n^2)$. Each active vertex makes at most one discovery scan.
There are $O(n^2)$ pairs of levels to consider, including empty
lists. Each outer vertex is visited at most $O(n)$ times and
each unordered pair of active vertices is tested at most once,
since their levels fix the round and the order fixes the direction.

For the inverse assertion keep a binary decomposition of the
matched sets just constructed. Leaves are individual matching
edges. At every join the cross block between the children has
rank at most one. To see this, attach to each $L_i$ the tree for
$L_i\setminus\{z_i\}$, omitting empty trees.
In Claim~\ref{cl:join} start with the edge $uv$ and join the two
last remainders to it one at a time. Each touches the rest only
through its end. When inserting an earlier $L_i$ and the following
separator, first join its remainder to the new edge at $z_i$,
then join this set to the existing tree. Only the separator can
touch that tree. The immediate merge contributes the leaf $rg$.
In the exceptional case $y=b$ above, join the leaf $rg$ after
the two old suffixes. Here $r$ touches only $g$. A restored
auxiliary pair has the same property. Later merges preserve
each constructed internal block.

Store for each vertex only the local list made when it became
active, with references to old trees, and for a new ordinary tip
store $b,\{r\}$. If the first separator of a stored list is no
longer the desired entrance, prepend the stored list ending at
its current predecessor, continuing up to that entrance.
Only the first separator could have had a redirection after the
list was made, since the others had already ceased to be
entrances. Such a redirection simply inserts the new tip list.
At a singleton root the traversal stops with $\{s\}$. The tip
of an immediate merge becomes predecessor only of the immediately
retired $g$, so no list for it has to be prepended at another
entrance. The traversed lists are disjoint. For each new active vertex
assemble the two required lists, find the cut at $y$, merge
the decreasing lists of ends and create the prescribed tree
nodes. This costs $O(n)$ per new vertex and for the final
success, without reexamining old subtrees.

Let $A,B$ be the children at a join, $|A|\le |B|$, with the
cross block $uv^{\mathsf T}$. Write $Z_A,Z_B$ for their matrices
and $w=Z_A^{-1}u$. Both children are regular by the construction.
With $U=\left(\begin{smallmatrix}I&wv^{\mathsf T}\\0&I\end{smallmatrix}\right)$,
\[
                 Z_{A\cup B}=U^{\mathsf T}(Z_A\oplus Z_B)U
\]
in this order, since $w^{\mathsf T}Z_A w=0$.
Find a cross factorization by scanning for a nonzero entry,
taking its column and the normalized row, using zero factors if
necessary. This costs $O(|A||B|)$. Apply the previously constructed
decomposition on $A$ to get $w$ in $O(|A|^2)$. Indeed a single
right-hand side requires one application of each inverse transpose
and inverse shear and the leaf solves, costing at most the sum
of node sizes. Both construction charges sum to $O(n^2)$ since
each unordered cross pair is counted just at its least common
node and $|A|^2\le |A||B|$. Extend the requested right-hand side by
zeros on auxiliary positions and restrict the solution back.
The Schur identity gives the desired column in the original
selection. This completes the proof of Proposition~\ref{alg:short}.
\hfill$\square$

\section{Tight exchanges and integer scaling}\label{sc:scale}

We describe the optimization after completion. There are two kinds of
prices. A tree on the remaining singletons gives a lower bound on the
objective. A forest on the pairs describes \emph{which} changes can
attain equality. Even the underlying trees are different. At the end of
a digit we turn the second structure into the first one for the next
digit. This keeps the initial error small without keeping any of the
old mandatory coordinates.

The main accounting issue is that a gain of two singletons can
require changing many pairs. We make an observed change slightly
more expensive to undo. The resulting lower bound can decrease.
The comparison in Proposition~\ref{sc:budget} uses an actual
origin at the end of an interval to bound all such decreases.
The procedure itself is in Section~\ref{sc:digit}, with the
entrances and final comparison in Theorem~\ref{sc:scaling}.

Let $K^0$ be an alternating matrix on mandatory singletons $S^0$ and
the endpoints of a set $\mathcal I$ of $m$ pairs. The submatrix on
all pair endpoints is zero in the initial instance. A \emph{completion}
is a set $X\subseteq\mathcal I$ for which
$K^0[S^0\cup V(X)]$ is regular. We assume that there is a completion,
and seek one minimizing $c(X)$, where $c_i$ are the given integral
costs. For a vector $b$ on any index set we use
$b(Y)=\sum_{i\in Y}b_i$. The costs may have either sign.
The size parameter $n\ge 2$ bounds all axis counts in a digit, after a fixed
factor enlargement specified below. In particular $m\le n$.
All sets of coordinates have fixed orders.

We first analyze a digit with current integral costs $\omega_i$,
divisible by four. These can change slightly during the digit. We
give the exact rules for these changes before specifying the control
of a digit. The proofs use the full physical matrix for the current
origin. A routine may use a smaller representation provided it has
the stated effect on that matrix. In particular the argument will
allow several equally good physical realizations of a stored state.
The minima and spaces in our proofs will give specifications for the
searches, with no unit-time optimization or subspace operations
assumed.

\subsection{The origin and a two-singleton criterion}\label{sc:origin}

Write $A$ for the alternating matrix at the entrance to a digit and
$S$ for its mandatory set. It will have the same family of completions
as $K^0$. During the digit $I\subseteq S$ is the set of live singletons,
$t=|I|$, and $X\subseteq\mathcal I$ is an origin. This means that
$(S\setminus I)\cup V(X)$ is regular in $A$. We start every digit with
$I=S$ and $X=\varnothing$. The exchange matrix $K$ is obtained by
pivoting $A$ on the origin and deleting the consumed singletons.
The pairs retain both endpoints even when in $X$. A change
$(U,D)$ with $U\subseteq I$, $D\subseteq\mathcal I$ is feasible if
$K[U\cup V(D)]$ is regular. By Lemma~\ref{alg:pivot} this is precisely
the condition for consuming $U$ and using $X\triangle D$ as the new
origin. We can pivot on $U\cup V(D)$ in $K$ and delete $U$ to get the
new exchange matrix. In particular every completion remains accessible.

\begin{lemma}[Refinement in one matrix]\label{sc:refine}
A regular set of singletons and whole pairs is a disjoint union of
sets, each regular in the original matrix, which do not split pairs
and each contain zero or two singletons.
\end{lemma}

\begin{proof}
The empty set requires no pieces. For any other such set expand its
Pfaffian in perfect matchings. To each matching add the given edges
of the pairs, keeping parallel edges. At each singleton the degree
is one and elsewhere it is two. Thus the components are cycles
and paths with two singleton ends. Group the signed terms by the
partition of the axes into these components. Some partition has
nonzero sum. Choose one with the largest number of parts among those
with nonzero sum.

Set all entries between different parts of this partition to zero.
The surviving terms are precisely the terms for partitions refining
the chosen one, since the added pair edges are internal. The total
for each proper refinement is zero. Hence the block diagonal matrix
still has nonzero Pfaffian. Each of its diagonal blocks is regular,
as desired. This proof accounts for cancellations, including in
characteristic two. It asserts separate regularity of the pieces,
and makes no assertion about arbitrary unions of them.
\end{proof}

Give each live singleton $i$ an integer price $\lambda_i$. Put
$\kappa=\omega(X)$ and set
\begin{equation}\label{sc:gap}
 \sigma_i=(-1)^{[i\in X]}\omega_i,\qquad
 \gamma(U,D)=\sigma(D)-\lambda(U)
            =\omega(X\triangle D)-\kappa-\lambda(U).
\end{equation}
Here and below a bracket denotes a zero-one indicator. The prices
and indicators in cost formulas have their ordinary integer meanings
irrespective of the field. We call a feasible change \emph{tight} if
$\gamma(U,D)=0$. A \emph{neutral} is a tight $(\varnothing,D)$ with
$D\ne\varnothing$.

Place the live singletons at vertices of a tree with nonnegative
integer lengths $\ell_e$. Write $d$ for its path distance, also
evaluated on singletons by their positions. The tree may temporarily
have edges of length zero. For each edge let $I_e$ be the singletons
on either one side. The numerical invariants are
\begin{align}
 \gamma(U,D)&\ \ge\ \Phi(U)
   :=\sum_e\ell_e[\,|U\cap I_e|\text{ is odd}\,]
       &&\text{for every feasible $(U,D)$},\label{sc:bound}\\
 |I_e|&\ \equiv\ 1\pmod 2
       &&\text{if $\ell_e>0$},\label{sc:odd}\\
 \lambda_i+\lambda_j&\ \equiv\ d(i,j)\pmod 2
       &&\text{for $i,j\in I$}.\label{sc:parity}
\end{align}
The number $t$ is even because some completion is accessible.
Likewise $|U|$ is even for every feasible change. Thus the choice
of side does not affect either cut test. Let
\begin{equation}\label{sc:potential}
 \mathcal L=\sum_e\ell_e,\qquad
 \mathcal F=\kappa+\lambda(I)+\mathcal L .
\end{equation}
Applying \eqref{sc:bound} to $U=I$ shows that $\mathcal F$ is a
lower bound on the current cost of every completion.

\begin{lemma}[Dual test and tight pivot]\label{sc:dual}
For distinct $i,j\in I$ put
\[
 \mu_{ij}=\min\{\sigma(D):(\{i,j\},D)\text{ is feasible}\},
 \qquad \min\varnothing=+\infty.
\]
The bound \eqref{sc:bound} is equivalent to nonnegativity of
$\sigma(D)$ on feasible changes with $U=\varnothing$ together with
\begin{equation}\label{sc:two}
 \mu_{ij}\ge\lambda_i+\lambda_j+d(i,j)
       \quad(i,j\in I,\ i\ne j).
\end{equation}
Under the bound, the existence of a tight change consuming any
positive number of singletons is equivalent to the existence of
one consuming two. A tight pivot, followed by deletion of the
consumed singletons, preserves \eqref{sc:bound}--\eqref{sc:parity}
and $\mathcal F$ at unchanged costs.
\end{lemma}

\begin{proof}
The tests follow by restriction. Conversely, refine a feasible
change by Lemma~\ref{sc:refine}. Gaps add on the pieces. Every cut
with odd total count in $U$ is crossed by at least one two-singleton
piece, so its length is included at least once in the sum of the
pairwise bounds. If the total gap is zero each piece is tight.

For a tight $(U,D)$, every positive edge has even count in $U$
on each side. In particular oddness survives deletion. For a
subsequent change $(Y,E')$ disjoint from $U$ in its singleton
coordinates, its new gap is
\[
 \gamma(U\cup Y,D\triangle E')-\gamma(U,D).
\]
The cut sum for $U\cup Y$ equals that for $Y$. This proves the
bound at the new origin. The parity condition restricts to the
surviving singletons, and $\kappa$ increases by $\lambda(U)$,
exactly the amount removed from the singleton sum.
\end{proof}

Call a state \emph{stopped} if it admits no positive tight consumption.
This can be tested by looking for just two singletons. A useful
stronger conclusion holds if we compare different choices at one
price.

\begin{lemma}[Maximum consumption at a position]\label{sc:localmax}
Under \eqref{sc:bound}, take a tight change $(U,D)$ and keep the
costs fixed. The resulting state is stopped if and only if $|U|$
was maximum among tight changes. In that case for every other tight
$(U',D')$ and every zero-distance class $C$ of live singletons
before the change,
\[
                         |U'\cap C|\le |U\cap C|.
\]
\end{lemma}

\begin{proof}
A further positive tight change composes to give a larger tight
choice, so maximal cardinality implies stopping. For the other
direction pivot on $U\cup V(D)$ but temporarily keep the coordinates
of $U$. On these coordinates use the negative of the old singleton
prices, allowing a return of a consumed singleton. On the flipped
pairs use the negative of the old fees. By the pivot identity the
gap for $(Y,E')$ in this table is
\[
 \gamma(U\triangle Y,D\triangle E')-\gamma(U,D)
    \ \ge\ \Phi(Y),
\]
since the cut parities of $U$ on positive edges are zero. The
change $(U\triangle U',D\triangle D')$ has gap zero. Refine it
in this table. Every piece has gap zero, so the two singletons
of each two-singleton piece are at distance zero. Such a piece
cannot add two singletons outside $U$, since it would still be
available after deleting $U$. Thus in each class every new
singleton of $U'\setminus U$ is paired with a distinct singleton
of $U\setminus U'$. This proves the displayed bound, and summing
it gives maximal cardinality.
\end{proof}

Here is a sufficient condition at an entrance. Put all the axes of
$A$ on the numerical tree, keeping each pair at a common position.
Give the axes prices $a_i$ with sum $\omega_j$ on pair $j$, such that
\begin{equation}\label{sc:initial}
  A_{ij}\ne0\quad\Longrightarrow\quad a_i+a_j\ge d(i,j),
  \qquad a_i+a_j\equiv d(i,j)\pmod 2\quad\text{for all }i,j .
\end{equation}
We require the odd-cut condition on $S$. At the empty origin set
$\lambda_i=-a_i$ for $i\in S$. For every regular choice take a
nonzero matching term in its Pfaffian. Adding the contact
inequalities counts every odd cut at least once since pairs
contribute an even number of axes on each side. This gives
\eqref{sc:bound}. The other two conditions hold by construction.

\subsection{The price forest and its exposed coordinates}\label{sc:prices}

We give the algebra used to maintain tightness. It handles arbitrary
internal contacts, including a contact within a pair. For an axis
set $C$ use the split space
$\mathbb F^C\oplus(\mathbb F^C)^*$ with coordinates $(z,p)$ and
quadratic form $z^\top p$. Its polar pairing is
$\langle(z,p),(z',p')\rangle=z^\top p'+(z')^\top p$.
For $J\subseteq C$ put
\[
 M_J=\{(z,p):\supp z\subseteq J,\ \supp p\subseteq C\setminus J\}.
\]
The space $H_K=\{(z,Kz)\}$ meets $M_J$ trivially just when $K[J]$
is regular. Both are totally singular spaces of dimension $|C|$.
A coordinate change below preserves the quadratic form, including
when the characteristic is two.

We assign an integer price $q_i$ to $z_i$ and $-q_i$ to $p_i$.
The level of a vector is the maximum price of a nonzero coordinate,
with level $-\infty$ for zero. A linear map is \emph{filtered} if it
does not increase level. Equivalently, each nonzero entry goes from
an input to an output of no higher price. An invertible map is an
isomorphism of the filtrations when it and its inverse are filtered.
This just says that it preserves levels. For a subspace we use
the restricted level. In a quotient we use the least level of a
representative. This minimum exists because there are finitely
many levels.

A basis matrix $P$ has its columns in physical $z$ coordinates.
To clear the graph on $C$ and write the result in this basis is
to use the display
\begin{equation}\label{sc:display}
 R_C(z,p)=\big(P^{-1}z,\ P^\top(p-K[C]z)\big).
\end{equation}
The first step at a join of children is to use their displays
independently. If $P$ is now the direct sum of the child bases,
the uncleared contacts between children are
\[
 A_{CD}=P_C^\top K[C,D]P_D\quad (C\ne D),\qquad A_{CC}=0 .
\]
Here $C,D$ denote distinct children. Clearing these contacts means
$p\gets p-Az$ in their displayed coordinates. It gives
\eqref{sc:display} on their union with the direct sum basis.
This shear and its inverse are filtered precisely when
$A_{ij}\ne0$ implies $q_i+q_j\ge0$.

\begin{definition}[Price forest]\label{sc:forest}
There is one leaf per real pair. An internal component is a union of
at least two disjoint children. Each such component has a positive
integral branch length. The components at the top of the forest
and the live singletons are joined at a common root with no upward
branch. The information at each level is as follows.
\begin{enumerate}[label=(\roman*)]
\item Each singleton has basis $1$ and price $-2\lambda_i$. A pair
$i$ may have any invertible two-dimensional basis. The two leaf
prices sum to $2\sigma_i$. Clear the contact within the pair in
that basis. If it is nonzero its price sum must be nonnegative.
The factor of two here and on singleton prices is used only in the
physical forest.
\item At every join, including the root, require nonnegative price
sum on all contacts to be cleared. For a positive branch first
clear them in the child coordinates. Choose a hub $j$ and a row
$f^\top$ with $f_j=1$. Make the basis change
\begin{equation}\label{sc:fan}
 e_i\gets e_i-f_i e_j\quad(i\ne j),\qquad
 f_i\ne0\ \Longrightarrow\ q_i\ge q_j .
\end{equation}
The hub is unchanged. In coordinate values this is
$z\gets Fz$, where $F$ is the identity with row $j$ replaced by
$f^\top$, and $p\gets F^{-\top}p$. Thus $P$ is replaced by
$PF^{-1}$. We call this operation a fan. It is an isomorphism
of the filtrations. Along the branch of length $l$ set
\begin{equation}\label{sc:rise}
              q_i^+=q_i+(2[i=j]-1)l .
\end{equation}
The child prices at the base of the branch must have one common
parity. Consequently all prices at the top of each component
have one common parity, which may differ between components.
\item At each pair and each positive branch we impose the full
span condition in Lemma~\ref{sc:star} below. At a pair either
axis can be designated as hub.
\end{enumerate}
\end{definition}

At an entrance satisfying \eqref{sc:initial} we use only pair
leaves, with identity bases, and take all physical prices equal to
$2a_i$. For a pair leaf their sum is $2\omega_i$ since the origin
is empty. All contact tests hold. The leaf span condition will be
immediate.

\subsubsection{A projection test}

We give a short calculus for following the coefficients of a
Pfaffian through these operations. The exterior algebra in the
proof is never stored. Let $\mathbf e_J$ be the product of the
$e_i$ for $i\in J$ in increasing order, with
$\mathbf e_\varnothing=1$. Define
\[
  c(z,p)v=z\wedge v+\iota_p v,\qquad
  \iota_p \mathbf e_{\{i_1,\ldots,i_r\}}
      =\sum_{a=1}^r(-1)^{a-1}p_{i_a}
                 \mathbf e_{\{i_1,\ldots,i_r\}\setminus\{i_a\}}
                 \quad (i_1<\cdots<i_r).
\]
Thus $c(x)^2=z^\top p\,\id$ for $x=(z,p)$, and
$c(x)c(y)+c(y)c(x)=\langle x,y\rangle\id$.
A nonzero vector killed by every $c(x)$ for $x\in M_J$ is a
multiple of $\mathbf e_J$. The exterior multiplications force
every index in $J$ to be present, and the contractions exclude
every other index.

For a composition $R$ of displays, basis changes and interchanges
of $z_i,p_i$, use an invertible operator $U_R$ satisfying
\begin{equation}\label{sc:spin}
             U_R c(x)U_R^{-1}=c(Rx).
\end{equation}
It is unique up to a common nonzero factor. Indeed, an operator
commuting with every $c(x)$ takes $1$ to a multiple of $1$ and
then takes the same multiple on each $\mathbf e_J$. The following
formulas establish existence and fix the normalizations we need.
\begin{enumerate}[label=(\roman*)]
\item For $(z,p)\mapsto(Lz,L^{-\top}p)$ take the exterior action of
$L$. This follows by applying both sides of \eqref{sc:spin} to
products of vectors.
\item For $p\gets p-Az$ with $A$ alternating, take
\begin{equation}\label{sc:contraction}
             \prod_{i<j}(1+A_{ij}\iota_j\iota_i),
             \qquad \iota_i=\iota_{e_i^*}.
\end{equation}
The factors commute and their inverses use $-A_{ij}$. Conjugating
exterior multiplication by $e_i$ by one indicated factor adds
$A_{ij}\iota_j$, and conjugating multiplication by $e_j$ adds
$-A_{ij}\iota_i$. All other generators are unchanged.
\item For an interchange at $i$, first apply $c(e_i,e_i^*)$,
whose square is the identity. Its conjugation interchanges the
two generators at $i$ and negates the others. Follow it with the
exterior action of the diagonal matrix negating all axes except
$i$. This toggles membership of $i$ in a monomial, up to sign.
By interchanging all axes one can also implement a shear
$z\gets z-Bp$ with $B$ alternating.
\end{enumerate}
For displays and their products without interchanges, $U_R$ fixes
$1$, so composition is exact. The term obtained from $\mathbf e_H$
by removing a set $Z$ in \eqref{sc:contraction} has coefficient
$\Pf A[Z]$ times the sign for ordering $H$ as $Z,H\setminus Z$.
Indeed each matching of $Z$ occurs once and its sign is that of
the ordered removals. We take the Pfaffian of an odd order to be
zero. In particular the constant term after applying a display
for $K$ to $\mathbf e_H$ is $\Pf K[H]$.

\begin{lemma}[Projection]\label{sc:projection}
The coefficient at $\mathbf e_J$ in $U_R\mathbf e_H$ is nonzero
if and only if the projection of $R M_H$ onto $M_J$ along
$M_{C\setminus J}$ is invertible. If $R$ is filtered from prices
$q$ to prices $r$, nonvanishing implies
\begin{equation}\label{sc:score}
             s_r(J)\le s_q(H),\qquad
             s_q(H)=q(H)-q(C)/2.
\end{equation}
\end{lemma}

\begin{proof}
Interchange $z_i,p_i$ for $i\in J$ at the output. This reduces the
first assertion to $J=\varnothing$. The transformed vector is
annihilated by the $c(x)$ of the transformed space. If projection
to $p$ is singular there is such an $x=(z,0)$ with $z\ne0$.
The degree-one term of the product by $z$ forces the constant to
vanish. If projection is invertible, each $p$ occurs. Were the
lowest nonzero degree of the transformed vector positive, contraction
by every $p$ would annihilate that homogeneous part by looking
one degree below it. This is impossible, since a coefficient of
a nonempty set can be read using contraction at any of its indices.

Before these interchanges, the projection matrix has a nonzero
determinant term. Add the price inequalities on the entries of
that term. The respective totals for $M_J$ and $M_H$ are $2s_r(J)$
and $2s_q(H)$, proving \eqref{sc:score}.
\end{proof}

\subsubsection{Equality and the local star}

For a component on axes $C$, let $Y$ be a set of real pairs in it.
The equality response of $Y$ is the part of
$U_{R_C}\mathbf e_{V(Y)}$ on monomials $\mathbf e_J$ with
$q(J)=2\sigma(Y)$, using the prices at the top of the component.
We use whole pairs throughout the forest. The root can also take a
set $U$ of singletons, contributing the input $\mathbf e_U$ and
the amount $-2\lambda(U)$.

\begin{lemma}[Star]\label{sc:star}
Under the contact and fan conditions of Definition~\ref{sc:forest},
every monomial with nonzero coefficient at a component has
$q(J)\le 2\sigma(Y)$. At the root the bound is $2\gamma(U,Y)$.
The equality response at a pair or a positive branch has the form
\begin{equation}\label{sc:form}
              d+h\wedge v,\qquad h=e_j,\qquad
              v\in\Span\{e_i:i\in C\setminus\{j\}\}.
\end{equation}
We call this space a star, with hub $h$ and arm space the indicated
span. The full span condition is that the equality responses span
the entire space \eqref{sc:form}. It always holds at a pair.

To get an equality response, keep only the equality responses of the
children, contacts of sum zero, and fan entries between equal prices.
After a positive branch keep only \eqref{sc:form}. At the root the
constant term computed by this rule is nonzero exactly for tight
changes.
\end{lemma}

\begin{proof}
Start a pair with the exterior action of its inverse basis matrix.
On the full pair this contributes a nonzero determinant times that
pair. On the empty input it gives $1$. Clearing the pair can only
remove axes of nonnegative total price. The full-pair term is
retained in equality whatever the scalar, proving fullness.
For a join take exterior products on the disjoint axis sets.
One can always order whole pairs consecutively and place singletons
first, so permuting the pair components contributes no sign.
Clearing a contact subtracts a nonnegative price sum by
\eqref{sc:contraction}. The fan cannot increase the sum in an
exterior product, and its terms of unchanged sum use only
equal-price entries. Every monomial at a branch has even degree
and the change of its sum on the branch is
\begin{equation}\label{sc:loss}
                   (2[j\in J]-|J|)l\le0.
\end{equation}
For $l>0$ equality is possible precisely for the empty monomial
and the two-axis monomials containing $j$. Thus a strict loss
cannot be recovered later. This proves the inequalities and
the equality rule, including the possibility of cancellation
among equal terms. The root constant has price zero, and its
unrestricted coefficient is the physical Pfaffian. This gives
the tightness assertion.
\end{proof}

The empty input gives $1$. A nonzero scalar $d$ can occur only at
fee zero. A nonzero coordinate $v_i$ requires
$q_j+q_i=2\sigma(Y)$ at the output. Thus, under fullness, a pure
coordinate of the star can be expressed using only real inputs at
its own price. To see this, express it in the full span and project
onto that price. Every real response is already homogeneous for
this grading. The scalar may be subtracted using the empty input.

\begin{lemma}[Reading and substituting responses]\label{sc:response}
At a join use the alternating table of contacts of sum zero between
distinct children. Include singletons in this table at the root.
Each child may be replaced by the empty input and the pure pairs
$(h,v)$ for any basis of its arm space, provided its responses
span the star. This preserves spans of outputs and nonvanishing
of tests for some input, in both directions. The same holds with
a fixed set of singletons.

At a branch let $f^0_i=[q_i=q_j]f_i$ at the base. For the table of
children, let $d$ and $W$ denote the degree-zero and degree-two
parts after clearing the zero-sum contacts of the chosen inputs.
Put
\[
 w=\iota_{f^0}W,\qquad v=(w_i)_{i\ne j}.
\]
Here we use a column in the subscript of $\iota$ to denote the
corresponding row. The output is $d+h\wedge v$ in the new coordinates.
The readout $w\mapsto v$ is an isomorphism from $\ker (f^0)^\top$
to the arm space. Fullness at this branch is equivalent to the
span of the $w$ being all of $\ker (f^0)^\top$.
\end{lemma}

\begin{proof}
The response is multilinear in the child responses by the exterior
product rule. The substituted vectors and the real responses span
the same space at each child. Expanding multilinearly in each of
the two generating families proves the substitution claims.
They apply to arbitrary bases for a table already restricted to
contacts of sum zero. If one must preserve individual prices as
well, choose bases homogeneous in the grading.

The equality part of the fan replaces row $j$ of the identity by
$(f^0)^\top$. On a two-vector $x\wedge y$ the coefficients with
$e_j$ first and the other index $i\ne j$ are therefore
\[
                   ((f^0)^\top x)y_i-((f^0)^\top y)x_i .
\]
This is the indicated contraction. Its value lies in
$\ker(f^0)^\top$, and the missing coordinate is recovered by
$w_j=-\sum_{i\ne j}f^0_i w_i$. The claim about fullness follows
by also using the empty input.

More explicitly, to test by $a_0d+g^\top w$, prepend two axes
$F_0,R_0$ to the table, giving them rows $(f^0)^\top,-g^\top$
on the old space and mutual entry $a_0$ in that order.
For a test of $v$ use $g_j=0$. A child contributing $d_b+h_b\wedge v_b$
can be written as two axes evaluating contacts against $h_b,v_b$
and having mutual entry $d_b$. Pairing them together uses the
scalar. Pairing them outside uses the two-vector. This also works
for $v_b=0$, including the empty input. With $F_0,R_0$ first,
the terms pairing them to $x,y$ give
$((f^0)^\top x)g^\top y-((f^0)^\top y)g^\top x$, which fixes
the sign. The Pfaffian is consequently the claimed test.
On pure input pairs $Y$ this is the cofactor response with
source $f^0$ of Lemma~\ref{alg:pf}, pulled back to the chosen
columns and mapped back on output. Taking all tests determines
the vector.
\end{proof}

\begin{lemma}[Absence of neutrals]\label{sc:neutral}
Suppose the current origin admits no neutral. At every component
the scalar part of the equality response to a nonempty real input
vanishes. In every local table of zero-sum contacts, choosing at
most one pure pair per child and no singletons never gives a
regular nonempty choice.
\end{lemma}

\begin{proof}
Use a purported nonzero scalar response as the sole nonempty
input below the root. At every higher join contacts within a
single child have already been cleared. Therefore no new scalar
can come from that child's two-vector. Basis changes preserve the
constant term and so does ascent of a branch. The response at
the root would have nonzero constant with no singleton used,
a neutral by Lemma~\ref{sc:star}. Now each pure pair at a child
is a linear combination of responses of nonempty inputs by
fullness and the scalar assertion. A regular nonempty local
choice has a nonzero constant in the local contraction. Expand
all its pure pairs in those real responses. Some term has
nonzero scalar and uses nonempty real inputs. Its scalar at the
root is again unchanged, a contradiction.
\end{proof}

Two maintenance facts will be useful. Changing the length of a
positive branch while keeping it positive does not affect the
equality response at that branch, by \eqref{sc:loss}. Further
fan operations with the same hub made at positive height can be
combined with \eqref{sc:fan} by adding the off-hub entries of
the rows. An addition using $i\ne j$ that is filtered at height
$u>0$ has $q_i\ge q_j+2u$ at the base. It therefore has no effect
on the equality response, even if the branch is subsequently
shortened. When a branch of length zero is opened, undo its fan
to present the child bases. Contacts to the outside still have
nonnegative sums since the inverse change is filtered.

Suppose also that in the current displayed basis a component
acquires an additional alternating internal block $Z$ with
nonnegative sums on its contacts. Clearing this block changes
the equality star by
\[
                 (d,v)\longmapsto (d+Z_0[h,v],v),
\]
where $Z_0$ retains the contacts of sum zero. Indeed only an old
equality term could contribute, and it has degree at most two.
This is an invertible change on the star. To incorporate $Z$
in the physical table below the component, move it to the base.
Sums of two distinct prices can only increase or stay the same
when descending. Undoing the fan replaces the matrix by
$F^\top ZF$, whose nonzeros still have nonnegative sums since
$F_{ai}\ne0$ requires $q_a\le q_i$. Use the cross blocks at the
join and pass each self block to its child. Repeating the argument
at a child, down to a pair, proves preservation at every level.
Only the specified internal contacts are changed.

\subsection{Repair after a tight pivot}\label{sc:pivot}

We need to keep the branches and their lengths even if some
intermediate restrictions of the pivot set are singular. In
particular, a principal pivot at every component separately would
not be a valid procedure.

\begin{proposition}[Repair]\label{sc:repair}
Let $(U,D)$ be tight, $H=U\cup V(D)$, and put $K'=K*H$, temporarily
keeping the consumed singletons. A price forest for $K'$ can be
made with the same component sets and lengths, reversing the price
on each selected singleton and both prices on each selected pair
at the leaves. The basis of a selected pair with old basis $P$
can be taken to be $P^{-\top}$. All full span conditions survive.
The choice of basis at a component uses only its old data, the
restriction of $H$, and the new child bases and prices. In particular
the new hub can be found by the one-dimensional kernel
\eqref{sc:border} below. Deleting $U$ at the end leaves a price
forest for the required exchange matrix.
\end{proposition}

\begin{proof}
Write $H_C=H\cap C$. We first choose simultaneous coordinates for
the base and the top of each branch. In this proof the base uses
the display after the fan, before the price change. At a pair, a
singleton or the root there is just one price list.

\smallskip
\noindent\emph{Straightening the selected space.}
The vector $U_{R_C}\mathbf e_{H_C}$ has a nonzero equality term
at every component. Otherwise the multilinear calculation of
Lemma~\ref{sc:star} would give zero constant at the root, contrary
to tightness. At a branch choose any such $\mathbf e_J$ at the
top. It has equality also at the base and $J$ is empty or
$\{j,i\}$ with $j$ the old hub. At a leaf choose $J=H_C$, and at
the root choose $J=\varnothing$.

In displayed coordinates interchange $z_a,p_a$ for $a\in J$ and
negate the corresponding $q_a$ to obtain prices $r$ at the
respective ends. This is an isomorphism of the filtrations.
By Lemma~\ref{sc:projection}, the image of $M_{H_C}$ now projects
invertibly to $p$. It is thus a graph $z=Bp$ with $B$ alternating,
since the quadratic form vanishes there. At each end we have
\begin{equation}\label{sc:glide}
                    B_{ab}\ne0\quad\Longrightarrow\quad
                    r_a+r_b\le0 .
\end{equation}
In fact $B_{ab}\ne0$ gives a regular restriction on $\{a,b\}$.
Projection to $M_{\{a,b\}}$ is then invertible. By the projection
test the monomial indexed by $J\triangle\{a,b\}$ had nonzero
coefficient before the interchanges. Its price sum is that
of $J$ plus $r_a+r_b$, and $J$ already attained the bound. This proves \eqref{sc:glide}.

Perform $z\gets z-Bp$. This takes the selected space to the
vertical space $z=0$ and preserves levels at both ends by
\eqref{sc:glide}. We call the resulting coordinates straightened.
There is still just one rising $z$ price along a branch. Its index
$b$ is $j$ for $J=\varnothing$ and $i$ for $J=\{j,i\}$. All
other $z$ prices fall by the length $l$.

\smallskip
\noindent\emph{A quotient basis made from the children.}
In physical coordinates interchanging the axes in $H_C$ identifies
the quotient by $M_{H_C}$ with the new $z$ space. Give this quotient
the levels coming from the old display. At a join the base levels
before and after clearing and applying the fan coincide, since
these operations preserve level in both directions. Also $M_{H_C}$
in physical coordinates is the direct sum over children. Consequently
the quotient levels at the base are the direct sum of the child
quotient levels at their tops. Indeed representatives in distinct
children can minimize level independently, and the level of their
sum is their maximum.

In straightened coordinates the quotient has the displayed $z$
prices $r$. At an unselected leaf its $z$ basis is the old one.
At a selected pair both coordinates were interchanged. In this
case its quotient coordinate is $P^\top p$ in the old physical
variables. To check this, before the interchange the display is
$(P^{-1}z,P^\top p-P^\top K[C]z)$. After the interchange the image
of $p=0$ is the graph $z_{\rm new}=-P^\top K[C]Pp_{\rm new}$
in those coordinates. Straightening removes exactly the second
term, proving the claim. Thus the new physical basis is $P^{-\top}$.
A singleton uses basis $1$ in either case.

Consider a positive branch. In its straightened coordinates let
$\beta$ denote the rising $z$ coordinate as a form on the quotient
and let $\eta$ be its base price. The quotient levels $P_0,P_1$
at the base and top satisfy
\begin{equation}\label{sc:quotient}
 P_1(x)=\max\{P_0(x)-l,\ \eta+l\text{ if }\beta(x)\ne0\},
\end{equation}
omitting the second argument when the condition fails.
The least base level where $\beta$ is nonzero is $\eta$.
Use the already constructed child bases, writing their direct
sum as $P_*$. In these bases a least-price coordinate with
nonzero coefficient in $\beta$ therefore has price $\eta$.
Choose it as new hub $b'$ and divide the row by this coefficient
to get $f'$. It obeys \eqref{sc:fan}. The basis $P_*(F')^{-1}$
with this fan preserves the base levels, and \eqref{sc:quotient}
proves that it also gives the top levels under \eqref{sc:rise}.
Ties can always use the first eligible index. The base parity
condition follows by induction, since reversing leaf signs does
not change parity and all branch lengths are unchanged.
At the root just take the direct sum.

Here is a direct way to compute $\beta$, without knowing $J$ or
$B$. In the old displayed split space the decreasing coordinates
span the space on $p_j$ and $z_a$ for $a\ne j$. The interchange
on $J$ takes this space to the one on $p_b$ and $z_a$ for
$a\ne b$. Straightening preserves the latter since $B_{bb}=0$.
Its intersection with the straightened selected space is precisely
the line on $p_b$. Pairing with a nonzero vector of this line
gives $\beta$ up to a nonzero scalar. Since all transformations
preserve the polar pairing, we may find the line in the old
physical coordinates. Write $P_C$ for the old basis,
$f_C=P_C^{-\top} e_j$. The decreasing space there has equations
$f_C^\top z=0$, $p=K[C]z+\alpha f_C$ by \eqref{sc:display}.
Membership in $M_{H_C}$ adds that $z$ vanishes off $H_C$ and
$p$ vanishes on $H_C$. Consequently the matrix in \eqref{sc:border} has nullity one,
even for $H_C=\varnothing$.
\begin{equation}\label{sc:border}
 \begin{pmatrix}
    K[H_C] & f_C[H_C]\\
    -f_C[H_C]^\top & 0
 \end{pmatrix}
 \binom{z_{H_C}}{\alpha}=0 .
\end{equation}
Indeed the displayed solution space maps bijectively to the
intersection, by extending $z$ by zero and computing $p$ as
above, with $\alpha$ uniquely determined because $f_C\ne0$.
For any nonzero solution interchange the physical $z,p$ coordinates
on $H_C$ to get $(0,p')$. Then $P_*^\top p'$ is the required
column of coefficients for $\beta$ in child coordinates. This
calculation uses the entire old hub form, including its entries
between unequal prices.

\smallskip
\noindent\emph{The section given by the new physical matrix.}
It remains to show that the quotient bases just constructed can
be used with the actual contacts of $K'$. A section of the quotient
will be called filtered if its representative has the minimum
possible level for every quotient vector. In the straightened
coordinates one can replace the $z$ basis by the constructed
quotient basis and use the inverse transpose on $p$. This preserves
the filtrations at both ends. Indeed in $z$ it does so by
construction. If a column of a change in $z$ uses only rows of no
higher price, the transpose satisfies the reverse price condition
on $p$, where the prices have been negated. Apply this observation
to the change and its inverse.

In these coordinates a totally singular section is a graph
$p=Zz$ for an alternating $Z$, and the section is filtered just
when $Z$ has nonnegative price sums at its nonzero entries.
In particular if it is filtered at the top of a branch it is
filtered at its base, since distinct price sums can only
increase or stay the same on descent.

The section $(z',K'z')$ in new physical coordinates is filtered
at the root. It is the old $H_K$ written after the physical
interchange. At the root the old display takes $H_K$ to $p=0$,
the chosen $J$ was empty, and straightening preserves $p=0$.
Proceed downwards. When a parent section for its principal
matrix is filtered at the base, put zero in all but one child's
quotient coordinates and project its representative onto that
child. This gives exactly the section for $K'[C]$, and the
direct sum property of the levels and quotient levels shows it
is filtered at that child's top. The preceding paragraph then
gives the assertion at its base. This proves the assertion at
every vertex.

At a selected leaf the straightened coordinates are the new
physical basis coordinates before clearing any new internal contact.
At an unselected leaf the old contact was cleared, a change that
preserves levels in both directions. Thus in either case filtering
of its section gives the required contact test. At a join compare the section for the parent
with the direct sum of child sections. Both are filtered. Their
difference, a map from the quotient to the selected space, is
filtered as well. In the new child bases this difference has
matrix $P_*^\top(K'_{\rm parent}-\bigoplus_C K'[C])P_*$.
Indeed the vertical space after the physical interchange pairs
with the quotient by the standard pairing, so its coordinates
dual to the quotient basis use $P_*^\top$. This proves precisely
the contact tests between children.

Let $R'_C$ denote the resulting new display and let $\tau_C$
denote the physical interchange on $H_C$. It follows also that
\begin{equation}\label{sc:comparison}
                         R'_C\tau_C R_C^{-1}
\end{equation}
is an isomorphism of the filtrations at both ends. To see this,
use the straightening and quotient basis change and then clear
the filtered section, a filtered shear with filtered inverse.
The resulting isometry has the prescribed quotient coordinates
and sends this section to $p=0$. Those two requirements uniquely
determine it. They fix its action on the section, and the dual
pairing then fixes its action on the selected space. This is
exactly the map \eqref{sc:comparison}.

\smallskip
\noindent\emph{Fullness.}
At a branch write $D_C$ for the pairs of $D$ in $C$. Reversal
of the fees changes the bound $2\sigma(Y)$ for input $Y$ to
$2\sigma(Y)-2\sigma(D_C)$ for input $Y\triangle D_C$. At each
end of the branch the sum of all $z$ prices changes by
$-4\sigma(D_C)$. This follows at the leaves by sign reversal and
then at successive branches because the increment in the sum is
$(2-|C|)l$ in both displays. Consequently the score bound in
\eqref{sc:score}, obtained by subtracting half the total price
from the input bound, does not change.

The exterior action of \eqref{sc:comparison} takes the old vector
for $Y$ to a nonzero multiple of the new vector for $Y\triangle D_C$,
by \eqref{sc:spin} and the interchange formula. It preserves even
parity. Both this action and its inverse can only decrease or
preserve scores at either end, by Lemma~\ref{sc:projection}.
Retain just the entries preserving the top score. The resulting
linear maps are still inverses, since in a product a term preserving
score has to preserve it at both steps. Moreover these maps send
the old star into the new star and conversely. In fact the difference
of the top score and the base score for an even monomial is
\[
                  \big(2[j\in J]-|J|+|C|/2-1\big)l.
\]
Its maximum is attained exactly on the star monomials. An entry
from such a monomial preserving the top score while not increasing
the base score must again attain that maximum. This proves the
claim in each direction. The score bounds agree, so the restricted
invertible map carries the old equality responses onto the new ones
up to individual nonzero factors. This proves fullness. Pair leaves
have fullness independently. Finally deleting the consumed
singletons just removes some rows and columns at the root and
does not change any branch.
\end{proof}

For a pivot whose restriction to a whole component and all its
descendants is empty, the repair can leave that component's bases
unchanged. In \eqref{sc:border} the solution has $z=0$ and the
old row is recovered. The old hub is eligible among the minimum
prices and can be kept. Any change in its internal matrix then
has the nonnegative contact property used above.

\subsection{Positions and contraction of the numerical tree}\label{sc:sites}

An extra invariant lets us localize long movements. A \emph{site}
is a point of the numerical tree, including points at integral
distances along an edge. Distinct sites are at positive distance.
Each real pair is assigned to one site, and each top component
lies entirely at one site. The live singletons are at their given
positions. Group the children of the root by site. Within each
site first clear all remaining internal contacts, as at a root.
The remaining table $A$ consists of contacts between sites in
their top bases. Impose
\begin{equation}\label{sc:local}
   A_{ij}\ne0\quad\Longrightarrow\quad
          q_i+q_j\ge 2d(x,y)
          \qquad(i\text{ at }x,\ j\text{ at }y,\ x\ne y).
\end{equation}
The entrance construction \eqref{sc:initial} gives this condition.

\begin{lemma}[Locality]\label{sc:metric}
Condition \eqref{sc:local} implies \eqref{sc:bound}. A change is
tight exactly when its restrictions to the sites are tight.
After a tight pivot the repair can preserve \eqref{sc:local}.
\end{lemma}

\begin{proof}
Compute the constant term by the exterior calculation. A nonzero
contribution to the Pfaffian uses internal operations that do
not increase the price sum and a final matching of exposed axes
between sites. Each contact in the matching costs at least twice
its distance, by \eqref{sc:local}. The parity of the exposed count
on either side of an edge equals the parity of the singletons used
there, since pairs have two endpoints and internal contractions
remove two axes. Every odd cut requires at least one crossing.
Thus $2\gamma$ is at least $2\Phi$. If the gap is zero, no
nonzero contribution can use a contact between sites. The constant
term factors, up to sign, as the product of the site Pfaffians.
Each regular site choice has nonnegative gap. This proves both
directions of the assertion about tightness.

For the repair keep the consumed singletons for now. In the
coordinates just before clearing $A$, the old graph is $p=Az$.
In each site's display the selected space is of the form $z=B_xp$
with $B_x$ alternating and $(B_x)_{ij}\ne0$ only if $q_i+q_j\le0$.
Indeed the selection at that site is tight, so the root argument
for \eqref{sc:glide} applies to the site by itself. With
$B=\bigoplus_x B_x$, set $y=z-Bp$. In the coordinates $(y,p)$
the global graph is
\begin{equation}\label{sc:walk}
                    p=A(\id-BA)^{-1}y .
\end{equation}
To justify the inverse, a contribution from $z_j$ through $A$ to
$p_i$ lowers the coordinate price by at least twice the distance
between the sites. A step through $B$ does not increase the
coordinate price. Thus $BA$ strictly decreases the price between
$z$ coordinates at each step. Such a sequence has bounded length,
so $BA$ is nilpotent. In the resulting finite expansion of
\eqref{sc:walk} the price drop on a nonzero term is at least twice
the sum of the distances traveled, hence at least twice the
distance between the endpoints.

Repair each site first for its isolated pivot. From $(y,p)$ to
the repaired local displays we have just filtered changes of the
quotient bases with their inverse transposes. In fact the selected
space is vertical in each display, and the isolated graph is
horizontal in both, since $p=0$ is unaffected by $y=z-Bp$.
The quotient levels were identified in Proposition~\ref{sc:repair}.
Thus the price-drop condition for \eqref{sc:walk} survives these
changes of basis. In particular the blocks returning to the same
site add only internal contacts with nonnegative sums. Incorporate
them as after Lemma~\ref{sc:neutral}. This gives the display for
the actual global pivot and proves \eqref{sc:local}. The calculation
with the finite expansion is only a proof. One can pivot in
the physical table and obtain each new basis by \eqref{sc:border}.
Deletion of the consumed singletons preserves the result.
\end{proof}

Here are the precise properties of two other forest operations
used below. The underlying rules are given in
Lemmas~\ref{alg:flow} and~\ref{alg:reprice}.
\begin{enumerate}[label=(\roman*)]
\item Repricing raises one or more signed fees by $4$ each, hence
the respective leaf sums by $8$. It preserves the current physical
matrix, forest validity and the singleton prices. In each new top
basis vector every contributing old basis vector has price at most
the new price.
\item Movement raises $\lambda_i$ at specified singletons by
prescribed nonnegative integral amounts, given that the new
bound \eqref{sc:bound} is valid. It updates the forest for the
same physical matrix and signed fees with the new singleton
prices. If run within one site, raising the prices of its live
singletons by $d_0$, the new price of a top basis vector is
at least each contributing old price minus $2d_0$. For a local
call it suffices that the fee bound without cut terms hold on
all feasible changes within that site.
\end{enumerate}
For our applications the physical operations may change the
internal components. No pivot or change of origin is part of either
operation. In the local case the hypotheses on top vectors are
understood including unchanged axes with coefficient one.

During the upper part of the algorithm, use repricing separately
at the sites. Then \eqref{sc:local} remains true by expanding
each entry of the transformed table in old entries. For movement,
choose nonadjacent vertices of the current tree and at a chosen
$v$ raise all its singleton prices by $\delta_v$, reducing each
incident edge by the same amount from its end at $v$. Suppose
for now that no edge becomes negative and no interior site is
passed. Put $\delta_v=0$ elsewhere. For distinct occupied sites
$x,y$ the distance decreases by at least $\delta_x+\delta_y$,
counting the two end segments alone. The expansion of a contact
in the new bases loses at most $2\delta_x+2\delta_y$ from its
price sum. This proves \eqref{sc:local} again, including the
nonnegativity needed when positions coincide. Merge coinciding
sites by joining their forests at the common root. No change to
any positive branch is needed.

\subsection{The four rules for numerical movement}\label{sc:rules}

When $t>0$, contract all edges of length zero and suppress
degree-two vertices with no live singleton, adding the lengths
of the two incident edges. We call the result the reduced tree.
Contraction does not affect the conditions with cut lengths, and
suppression just combines two cuts with the same singleton
partition. Remember the sites of the pairs along the resulting
edges as needed for \eqref{sc:local}. For $t=0$ all lengths are
zero by \eqref{sc:odd} and movement is unnecessary.

Let $\nu$ be the number of reduced vertices, $f_v$ their singleton
counts and $d_v$ their degrees. Then
\begin{equation}\label{sc:vertices}
        f_v\equiv d_v\pmod 2,\qquad \nu\le 2t .
\end{equation}
Indeed each of the $d_v$ sides away from $v$ has odd count and
the total is even. For $\nu>1$, a leaf has at least one singleton
and a degree-two vertex has at least two. The number of vertices
of degree at least three is at most the number of leaves minus two
by the degree sum formula. This proves the bound, which holds
also for $\nu=1$. In particular at least half the vertices have
degree at most two.

Suppose the state is stopped. Properly color the reduced tree
with two colors. This coloring is independent of price parities.
Use the first applicable rule in the following list. Selection
within a candidate set uses just one color, taking the larger
count unless otherwise specified, and resolving a tie by the
fixed order of the colors.
\begin{enumerate}[label=\textbf{Rule \arabic*.}]
\item If $\nu=1$, select its vertex.
\item If $t\ge4\nu$, take as candidates all vertices with
$f_v>d_v$. Select by the larger \emph{sum} of $f_v-d_v$.
\item If there are at least $\nu/4$ vertices with $d_v\le2$
and $f_v=d_v$, take these as candidates, subject to the size
restriction below.
\item Otherwise take the vertices with $d_v\le2$ and $f_v>d_v$
as candidates.
\end{enumerate}

Set $M=\lceil\sqrt n\rceil$. We use the upper band when
$t>128M$. In that band only, impose a size test in Rule~3.
For $v$ let $b_v$ be the shortest incident length, with value
$+\infty$ for an isolated vertex. The region of a Rule~3
candidate consists of the axes at $v$ and those at interior
sites at distance strictly less than $b_v$ along the incident
edges. Keep the candidate only when this number $a_v$ is at
most $M$. Every axis is counted at most twice, once for each
possible end of its edge. Thus $\sum a_v\le2n$. For Rule~3
in the upper band, $128M<t<4\nu$, so at most $2n/M\le 2M<\nu/16$
candidates are lost. In particular at least $\nu/16$ vertices
are selected after the color test in either band, and the selected
regions are disjoint.

Let $P$ be the selected set. In Rules~1, 2 and 4 we have
\begin{equation}\label{sc:excess}
                     \sum_{v\in P}(f_v-d_v)\ge t/16 .
\end{equation}
In Rule~1 the sum is $t$. In Rule~2 the positive excesses
sum to at least $t-2(\nu-1)\ge t/2$, and the selected color has
at least half of this. In Rule~4 more than $\nu/4$ vertices of
degree at most two have positive excess. Each excess is at least
two by parity. Selecting at least half gives more than $\nu/4$,
which exceeds $t/16$ since Rule~2 did not apply.

\begin{lemma}[Width]\label{sc:width}
For $v\in P$ define the event distance
\begin{equation}\label{sc:delta}
        \Delta_v=\min\left\{b_v,\
        \min_{\substack{i\ne j\\i,j\text{ at }v}}
                 \frac{\mu_{ij}-\lambda_i-\lambda_j}{2}
                          \right\}.
\end{equation}
At a stopped state this is a finite positive integer. Use any
integer $0\le\delta_v\le\Delta_v$ on $P$ and zero elsewhere.
Raise the singleton prices at $v$ by $\delta_v$ and shorten
each incident edge there by $\delta_v$. This preserves the
numerical invariants. At fixed costs and origin the increase of
$\mathcal F$ is
\begin{equation}\label{sc:gain}
                \Gamma=\sum_{v\in P}(f_v-d_v)\delta_v.
\end{equation}
In Rules~1, 2 and 4 use a common move, setting
$\delta_v=\delta$ on $P$, with
$\delta=\min_{v\in P}\Delta_v$ possibly reduced to a prescribed
positive integral cap. Thus $\Gamma\ge t\delta/16$. If no cap
is reached, an edge contracts or a positive tight choice is
available immediately after the move.
\end{lemma}

\begin{proof}
The signed fees are even. By \eqref{sc:parity} the prices of
two singletons at $v$ have the same parity, so all finite
half-gaps are integers. They are positive by the test
\eqref{sc:two} and stopping. A nontrivial reduced tree has
positive finite shortest incident lengths. For one vertex use
the existence of a completion and refine its change. Since $t>0$
there is a feasible two-singleton piece, giving a finite upper
bound.

No edge is shortened from both ends. For distinct vertices
the endpoint price increases in \eqref{sc:two} are canceled
by at least the same amount of shortening along the path.
For two singletons at a common vertex the test follows from
\eqref{sc:delta}. Pair-only changes are unaffected, so
Lemma~\ref{sc:dual} proves \eqref{sc:bound}. The counts across
positive edges have not changed. For parity, each internal vertex
of a path changes the distance by an even amount, and the price
increments account for both endpoints. The increase of the
singleton sum less the decrease of total length is
\eqref{sc:gain}. Finally attaining \eqref{sc:delta} gives either
a zero-length edge or a feasible two-singleton choice of gap zero.
\end{proof}

\begin{lemma}[Individual movements]\label{sc:individual}
In Rule~3 take $\delta_v=\Delta_v$ for each $v\in P$. Then take
a tight change of maximum singleton count, with no interim change
of the costs. After reduction either $t=0$ or the new vertex count
is at most $15\nu/16$. The move has $\Gamma=0$. In the upper band
the individual widths can be found and executed using only
movements within the selected regions, followed by joining sites
and updating exterior contacts.
\end{lemma}

\begin{proof}
At a selected leaf the motion must contract an edge. At a selected
degree-two vertex either an edge contracts, or there is a tight
consumption of its two singletons and that vertex is its own
zero-distance class. The maximum choice removes both singletons
there by Lemma~\ref{sc:localmax}. Such a vertex still has degree
two after contracting zero edges elsewhere, since the graph is
a tree. Each selected vertex therefore gives a contraction or
a suppression. The contractions use distinct edges because the
vertices are nonadjacent. This proves the claimed decrease using
$|P|\ge\nu/16$, and $\Gamma=0$ follows from $f_v=d_v$ on $P$.

Here are the details of localization. Keep the interior sites
along the incident edges and work from $v$ in successive steps.
Let $b$ be the current shortest distance to the next occupied
interior site or to an opposite endpoint, counting endpoints
whether occupied or not. With one singleton move by $b$. With
two, use the smaller of $b$ and the half-gap for those two
computed in the table of the current site alone. A zero half-gap
after absorbing another site means immediate termination. For a
positive step carry out the local price motion, shortening the
incident segments from the end $v$. On reaching an opposite
endpoint stop. Otherwise, if the step was $b$, absorb all sites
at that distance, keeping their contacts, and continue. A step
shorter than $b$ ends the procedure.

To verify the local minimum, consider a feasible change
consuming just the two singletons at $v$ and having gap less
than $2b$. In the expansion of its nonzero constant term it
cannot use a contact leaving $v$. Such contacts would come
in an even positive number, each accounting for at least $2b$
of the available $2\gamma$. Therefore the Pfaffian factors
between $v$ and the rest up to sign. The restriction to $v$ is
regular and its gap is no larger, since the other restriction
is feasible without singletons. Conversely every local choice
is permitted globally. Hence truncation at $b$ gives exactly
the same half-gap locally and globally. For a local motion the
nonnegative fee condition at the target follows from the local
gap and nonnegativity on changes using no singleton. By the
movement property after Lemma~\ref{sc:metric}, \eqref{sc:local}
survives each step.

No step changes the physical matrix or any pair fee. Thus the
global half-gap at $v$ decreases by exactly the accumulated
motion there, with the convention that infinity stays infinite.
The distance to the nearest opposite endpoint decreases by
the same amount. This proves that the procedure realizes
\eqref{sc:delta} exactly. Distinct selected vertices can do this
independently. Their incident edges are disjoint, and when several
reach one common endpoint, their sites need be joined only after
all the motions. One can equally join at once, since that endpoint
is not selected and the other motions will stop upon reaching it.
In particular axes at distance exactly $b_v$ from the initial
$v$ need not be included in its region.
\end{proof}

Use Lemma~\ref{alg:width} for each local width trial and its actual
motion. On $a$ axes, including the action on $a$ extra rows,
the cost is $\preceq a^3$, independently of the lengths. In each
region give the routine all $a_v$ local columns, keeping the
unabsorbed part outside the active table until it is reached.
Apply the column operations to an identity matrix on the region
as well. Only $O(a_v)$ trials are needed because apart from
the last one, every trial absorbs at least one pair. Use the
resulting product on external rows just once, with the transpose
action on the other side, including both sides for contacts
between regions. Ordinary multiplication by this product costs
$O(na_v^2)$ per region. The resulting upper-band Rule~3 cost,
before maximum consumption, is bounded by
\begin{equation}\label{sc:regions}
 \preceq \sum_{v\in P}(a_v^4+na_v^2)
       \le n M^3+n^2 M=O(n^{5/2}).
\end{equation}
Here a nonempty selected region contains at least one singleton.
Width one in the upper band can use the same site discipline at
all selected vertices, since every initially positive distance
to another site is at least one.

Tree bookkeeping takes $O(n^2)$ per selection or reduction. For
example store an incident list at each vertex and a list of
ordered sites along each edge. One contraction or suppression
can update all positions by a scan in $O(n)$ time, by translating
or reversing distances on a concatenated edge. Initially one
can order sites by successive scans. A color class and its score
can be found by traversing the tree and counting the singleton
and pair indices at its sites, also allowing a full scan per
vertex. These costs cover all absorptions within a Rule~3
movement as well. The tree never acquires a vertex when a site
on an edge is absorbed by a moving end.

\subsection{Marks and the control of one digit}\label{sc:digit}

Define the integer parameters
\begin{equation}\label{sc:constants}
        b(n)=1+\lfloor\log_2 n\rfloor,\qquad
        J=256b(n),\qquad Z=2J+2,\qquad
        \Lambda=10n(Z+J+1).
\end{equation}
The costs for a digit will come from a fixed integer vector
$\alpha$, a signed binary prefix of $\Lambda c$. The number
$b(n)$ can be found by counting doublings of one up to the first
value exceeding $n$. For each pair store an integer mark $z_i$,
initially $Z$ in this digit, and use the current cost
\begin{equation}\label{sc:mark}
                          \omega_i=4(\alpha_i-z_i).
\end{equation}
The marks stay with their real pair indices regardless of basis
changes.

\paragraph{Observation.}
An epoch starts with no remembered memberships. The operation
of observing $i$ reads whether $i\in X$. If this is the first
observation of $i$ in the epoch, or the value differs from its
previous observation, do the following and remember the value.
Add one to $z_i$ for membership and subtract one for nonmembership.
Otherwise leave the mark and record unchanged. We call an actual
increment or decrement a mark change. Starting another epoch
resets only the remembered memberships, leaving the marks in place.

In both cases of a change the signed fee $\sigma_i$ at the current
origin increases by four. Equivalently the cost of any competitor
relative to this origin increases by four if it differs there
and stays the same otherwise. Thus all the numerical invariants
survive. Use repricing on the changed pairs to maintain the
physical forest. The potential $\mathcal F$ falls by four for
each increment and is unchanged by decrements. During one
epoch the nonzero changes at an index alternate, so for every
prefix of the epoch the net mark displacement at any coordinate
has absolute value at most one.

A state describing several possible origins must support the
following interpretation. Each change of the stored data can
be witnessed by actual changes of origin, tight pivots and
observations according to this rule. A choice of witness at one
step must admit continuation at the next, or one must prove the
existence of a consistent history for every finite prefix. In
particular observations within one simultaneous update read a
single realization on all the indices involved. One may change
to another realization at the same live set, without changing
marks or singleton prices, by a neutral pivot. Such a pivot cannot
change which singleton sets can be consumed tightly. Indeed it
just translates the corresponding supports by symmetric difference
and changes the cost of the origin by zero. The same argument
preserves the minimum gap for each prescribed singleton set.
Observations can only
remove tight possibilities. Therefore a stopped state remains
stopped under these operations.

\paragraph{Bands.}
Let $t_0>0$ be the live count at entry to an epoch, and let
$T$ be the largest power of two at most $t_0$. Fix a sufficiently
large integer $d$ independent of the input, to be chosen according
to the exponent slack. Set
\begin{equation}\label{sc:threshold}
 \begin{gathered}
   u=\lceil\sqrt M\rceil,\qquad R=300b(n),\qquad
   \rho=\min\{2^a:a\in\mathbb Z_{\ge0},\ (2^a)^d\ge n\},\\
   s_*=8R\rho,\qquad Q=256s_*u .
 \end{gathered}
\end{equation}
The three bands and their caps on \emph{common numerical movement}
are given by
\[
\begin{array}{lll}
 \text{upper}&t_0>128M&1,\\
 \text{medium}&t_0\le128M,\ T\ge Q&L=\lceil n/T^2\rceil,\\
 \text{smallest}&t_0\le128M,\ T<Q&\text{no cap}.
\end{array}
\]
The last two together form the lower band. All band parameters
can be computed by scalar loops. Double to find $T$ and $\rho$,
using at most $d$ multiplications per power test. For the ceilings
increment a counter until its square reaches the target, or until
its product with $T^2$ reaches $n$ for $L$. These take $O_d(n)$
operations or fewer. In the medium band
\begin{equation}\label{sc:fit}
                           s_* L\le M .
\end{equation}
In fact $256s_*u\le T\le128M$ gives $2s_*\le M$ and
$T^2\ge2s_* M$. Hence $s_*n/T^2\le M/2$ and rounding costs at
most another $M/2$.

\paragraph{Upper search at fixed singleton prices.}
At the start of an upper epoch observe every real pair, so the
remembered memberships agree with the origin. This removes all
neutrals. At a search start with $G=1$. If there are no live
singletons, finish the search. Otherwise use the following
capped selection, proved in Theorem~\ref{rt:consume}, at the
current prices.
\begin{enumerate}[label=(\roman*)]
\item Find a tight $(U,D)$ with $|U|=2g\le2G$. At fixed $U$
no strict superset of $D$ is tight. If $g<G$ there is also
no tight $(U',D')$ with $U\subsetneq U'$ and $D\subseteq D'$.
\item If $g=0$, report failure and finish this search. Otherwise
pivot on the change, delete the consumed singletons and observe
all the flipped pairs $D$. These are the only observations at
this step. If $g=G$ double $G$. If $0<g<G$ set $G=1$. Repeat.
\end{enumerate}
Every new cap is at most $n$ since doubling requires having just
consumed $2G$ singletons. The cap may exceed the number of
remaining possible gains.

\begin{lemma}[Support within one search]\label{sc:blocks}
Every upper selection is made without neutrals and with current
memberships recorded. A failure certifies stopping, and the
search ends stopped. The sets of real pairs flipped in a single
search are pairwise disjoint. A positive result below the cap
cannot be followed by another positive result in that search.
\end{lemma}

\begin{proof}
All flipped pairs change their marks since the records agreed
before the pivot. After pivoting but before the observations
every feasible change has nonnegative gap. After observing $D$,
any tight change must therefore avoid $D$ and already have been
tight before the observations. A new neutral with support $E'$
would compose with the pivot to give a tight change at the old
origin with singletons $U$ and support $D\cup E'$, contradicting
maximality. Thus no neutral is present and the records agree again.
Movements between upper searches preserve this property, since
they change no pair cost, physical matrix or origin. In particular
$g=0$ forces $D=\varnothing$, so the second maximality condition
certifies stopping. The search is finite by the live count.

Take any finite succession of successful steps of a search.
Induct backwards. The suffix after a step, composed into a
single change, is tight at its own entrance and its support
is the disjoint union of its flips, with the empty suffix as
base case. At the step in question, that suffix change is tight
after the observations. Hence it avoids $D$ and is tight just
before them. Composing with the present pivot adds the singleton
sets and takes the disjoint union of supports, giving a tight
change at the preceding entrance by \eqref{sc:gap}. This proves
disjointness. If $g<G$, a nonempty successful suffix would give
the forbidden simultaneous extension.
\end{proof}

\paragraph{Lower search and preparation.}
In the lower band a search takes just one tight change consuming
two singletons or certifies stopping. When successful it commits
the change. In the medium band it may then observe a subset of
the flipped pairs. There is no observation in the smallest band.
In the medium band there is also a preparation step before a
common move. While maintaining the current singleton set and
prices, make tight changes without singletons as needed for
the representation, and then observe a subset of the pairs at
the resulting origin. Consequently stopping survives preparation.
The allowed subsets and the choice of representatives used for
the time bound are specified in the proof of
Theorem~\ref{tl:tail}.
In both bands a release of the representation at the end of
an epoch restores an explicit ordinary forest and origin, with
at most a tight change without singletons and no observation.
All these requirements concern genuine physical witnesses, even
when some choices have been deferred.

\paragraph{Algorithm for a digit.}
Start with the numerical entrance, the empty origin, marks $Z$
and an ordinary forest as above. Reduce the numerical tree. If
$t=0$, the digit is finished. Otherwise start an epoch, choosing
its band, resetting the membership records and performing the
initial full observation in the upper band. Repeat the following
stages.
\begin{enumerate}[label=\arabic*.]
\item Execute one search of the current band, including the
whole sequence of capped selections in the upper band. Reduce
the numerical tree.

\item Continue in this epoch only if the new $t$ satisfies
\begin{equation}\label{sc:stay}
       64t\ge63t_0,\qquad t\ge T,\qquad
       t>128M\quad\text{if the epoch is upper}.
\end{equation}
If any required test fails, release and end the epoch immediately.
In the lower band, if the search succeeded and the tests hold,
go to the next stage. In all remaining cases the state is
stopped and $t>0$.
\item Choose the rule and the vertices by Section~\ref{sc:rules}.
For Rule~3, release first. Use the individual widths and the
unmarked maximum consumption of Lemma~\ref{sc:individual}.
Reduce the tree and end the epoch.
\item In Rules~1, 2 and 4 make one common move. In the upper
band the width is one without a query, by Lemma~\ref{sc:width}.
In the medium band perform preparation, then determine the
width with cap $L$ at the updated costs. In the smallest band
determine it without a cap. Corollary~\ref{wm:common} supplies
these lower-band movements. Apply the movement, reduce the tree
and go to the next stage.
\end{enumerate}
After each epoch finish the digit if $t=0$ and otherwise start
another epoch. In particular the crossing test \eqref{sc:stay}
is outside a fixed-price upper search. The crossing search still
uses the procedures of the epoch that started it. All searches
and choices below are deterministic, using the indicated
algorithms and fixed tie orders.

\subsection{Finite-prefix bounds}\label{sc:account}

We will prove that the following entrance condition suffices.
There is one completion $X_*$ with
\begin{equation}\label{sc:allow}
       \omega_{\rm in}(X_*)-\mathcal F_{\rm in}
                    \le 4n(1+Z+2J).
\end{equation}
It need not be known to any procedure of the digit.

\begin{proposition}[Movement and marks]\label{sc:budget}
For every finite prefix of the digit there are at most $J$
epochs, and $Z-J\le z_i\le Z+J$. Under \eqref{sc:allow},
\begin{equation}\label{sc:rent}
 \sum_{\rm common} t\delta
       +\#\{\text{mark changes}\}\le 1024(J+1)n ,
\end{equation}
where the live count is taken at the corresponding move.
The digit terminates and gives a minimum-cost completion at
its final marked costs.
\end{proposition}

\begin{proof}
First count completed epochs of any prefix. In the absence of
Rule~3 each ending entails either a decrease to at most $63/64$
of the initial live count, a drop in $\lfloor\log_2 t\rfloor$
for $t>0$, or leaving the upper band. Reaching zero is counted
as a fractional decrease. Rule~3 reduces $\nu$ to at most
$15/16$ of its count at the start of that rule, unless it ends
the digit. Neither $t$ nor $\nu$ can increase. For a positive
integer count initially at most $a$, there are at most
$k b(a)$ fractional decreases by a factor at most $1-1/k$
for $k\ge2$, counting a possible final drop to zero. Indeed
$(1-1/k)^k<1/2$, as follows by expanding
$(1+1/(k-1))^k>2$. The counts here start at most $n,2n$
respectively. Including the current epoch and an allowance for
the last one gives at most
\[
       64b(n)+16b(2n)+b(n)+3\le J.
\]
The mark bound now follows from one unit of possible net
displacement per coordinate per epoch.

Consider the part of one epoch from just before its opening
observations at state $x$ to a state $y$ before any Rule~3,
with $64t_y\ge63t_x$. Let $p$ be the number of mark increments,
$r$ the number of decrements, $D_0=\sum\delta$ the sum of the
common widths, and $H_0=\sum\Gamma$ their total potential gain.
Tight pivots preserve $\mathcal F$, so
\begin{equation}\label{sc:flow}
              \mathcal F_y-\mathcal F_x=H_0-4p,\qquad
              t_yD_0\le\sum t\delta\le16H_0 .
\end{equation}
Put $U_0=I_x\setminus I_y$. We have $32|U_0|\le t_y$ and hence
$|U_0|D_0\le H_0/2$. Apply the bound at $x$ to the actual origin
$X_y$ with additional singletons $U_0$. This is possible because
its realization is in the same digit matrix. Each pair cost
changes by at most four from $x$ to $y$. We get
\begin{align*}
  \kappa_x+\lambda_x(U_0)
     &\le\omega_x(X_y)\le\kappa_y+4n,\\
  \kappa_y&\le\kappa_x+\lambda_x(U_0)+|U_0|D_0-4p .
\end{align*}
For the last inequality, at each tight pivot add the prices at
consumption of the singletons deleted. Each such price exceeds
its value at $x$ by at most $D_0$. An increment decreases
$\kappa$ by four, and a decrement leaves it unchanged. This also
proves the inequality when some changes use no singletons.

Consequently $4p\le H_0/2+4n$ and $r\le p+n$, the latter
by summing mark displacements. In particular
$0\le H_0\le 2(\mathcal F_y-\mathcal F_x)+8n$. Using
$16+1/4\le 33/2$ before this substitution gives
\[
  \sum t\delta+p+r
       \le 16H_0+H_0/4+3n
       \le 33(\mathcal F_y-\mathcal F_x)+135n .
\]

The only possible part past the survival threshold is a final
search or a prefix of it, with no common move. In an upper
search at most $n$ marks change by Lemma~\ref{sc:blocks}, and
the same bound in a lower search follows from its single step.
Thus this final part can add at most $n$ to the left and decrease
$\mathcal F$ by at most $4n$. An extra $133n$ on the right
suffices. Rule~3, the unmarked maximum and release have no
net effect on $\mathcal F$ or the marks. Thus, over the whole
prefix ending at $y$, telescoping gives a bound of
$33(\mathcal F_y-\mathcal F_{\rm in})+268Jn$. At the same time
\[
 \mathcal F_y\le\omega_y(X_*)\le\omega_{\rm in}(X_*)+4Jn .
\]
Using \eqref{sc:allow} and $Z=2J+2$ gives \eqref{sc:rent}.
All these arguments concern mathematical changes of state. A
prefix ending within a subroutine may be counted by completing
that single call, which is finite on its legal inputs.

By \eqref{sc:rent} only finitely many common moves are possible,
since each has positive width and $t>0$. A continuation without
a common move within the same epoch consumes at least two
singletons. The epoch bound now proves termination. When $t=0$
we have $\mathcal L=0$ and $\mathcal F=\kappa$, which proves
optimality by the lower bound for every completion.
\end{proof}

The bound uses neither a guess of the final origin nor a monotonicity
assumption on the marked lower bound. In particular it charges
all upper real flips, since every such flip is followed by a mark
change. It permits many changes at a coordinate as long as the
successive recorded memberships alternate on changes.

\begin{lemma}[Gain caps]\label{sc:caps}
The upper selections, including failures, satisfy
\begin{equation}\label{sc:cap-sum}
       \sum\sqrt G=\widetilde O(\sqrt n),\qquad
       \sum k=\widetilde O(n),\qquad \sum 2g\le n,
\end{equation}
where $k$ is the number of flipped pairs of a selection.
There are $\widetilde O(\sqrt n)$ upper common moves.
\end{lemma}

\begin{proof}
The flip bound is \eqref{sc:rent}, and each singleton is
consumed at most once. Since each upper common move has
$t>128M$ and width one, their number is
$O((J+1)n/M)$. Within one search of total gain $a$, caps run
through successive powers of two up to a last cap, with at
most one further call at one. This follows from
Lemma~\ref{sc:blocks}. A cap $2^h$ requires at least
$1+2+\cdots+2^{h-1}=2^h-1$ earlier gains in the same search.
Summing the geometric series gives $O(\sqrt{1+a})$ for that
search.

Index searches within an epoch by the number $j\ge0$ of
preceding common moves in the epoch. Write $a_j$ for the total
gain. For every gain both singletons were live at every one
of those $j$ moves. Summing over all upper epochs gives
\[
       \sum (1+j)a_j
          \le \frac12\left(n+\sum_{\text{upper common}}t\delta\right).
\]
The sum of $1/(1+j)$ is logarithmic in the number of searches
within each epoch, so their combined sum is $O(J\log(2n))$.
Cauchy--Schwarz gives $\sum\sqrt{a_j}=\widetilde O(\sqrt n)$.
The number of searches is at most the number of upper common
moves plus the number of epochs. This pays the additional one
per search, proving the first bound.
\end{proof}

\begin{lemma}[Upper depth]\label{sc:depth}
In the upper band count a branch as large when it has more
than $M$ axes. Let $H_>$ be the maximum, over paths in the
price forest, of the sum of the lengths of the large branches
on the path. Suppose repricing never increases $H_>$, and in a
common movement the increase is at most twice the numerical width.
Then throughout the upper band
\begin{equation}\label{sc:path}
 H_>\le2\sum_{\text{upper common}}\delta
              =\widetilde O(\sqrt n),\qquad
 \max_{\text{path}}\#\{\text{branches on the path}\}
              \le H_>+M .
\end{equation}
\end{lemma}

\begin{proof}
The initial forest has no positive branches. Tight pivots keep
the lengths and supports, and joining two sites does not create
a branch. In an individual movement all changes to the forest
before the pivot are confined to disjoint regions of at most
$M$ axes. Thus no large branch can be formed or lengthened by
such a movement. Together with the stated properties and
Lemma~\ref{sc:caps} this proves the first bound. Positive lengths
are integral, so the large branches on a path number at most
$H_>$. Once the size is at most $M$, the remaining component
sizes decrease strictly along a path. This proves the second
bound even if the lengths on this part are very large.
\end{proof}

\begin{lemma}[Lower stages]\label{sc:tail}
In each lower epoch with dyadic endpoint $T$ the number of stages
is $\widetilde O(T)$ and the common widths sum to
$\widetilde O(n/T)$. In the smallest band there are at most
$\widetilde O(Q)$ stages in all. Over lower common moves we have
$\sum\sqrt\delta=\widetilde O(\sqrt n)$.
\end{lemma}

\begin{proof}
Common moves have $t\ge T$ at their start, giving the width
sum by \eqref{sc:rent}. Successes number at most $t_0/2<T$.
Every common move ending before its cap, or made without a cap,
contracts an edge or forces success at the immediately following
search. This uses Lemma~\ref{sc:width} and the fact that no marks
change between the move and that search. The initial number
of vertices is at most $2t_0<4T$. Cap attainments in a medium
epoch number at most $\widetilde O(n/(TL))=\widetilde O(T)$.
There is at most one last stage requiring separate allowance.
This proves the stage bound. There are at most $J$ epochs and
$T<Q$ in the smallest band. Finally, Cauchy--Schwarz in each
epoch gives
\[
                   \sum\sqrt\delta
                       \le\sqrt{(\#\text{moves})\sum\delta}
                       =\widetilde O(\sqrt n),
\]
and summing over epochs retains the estimate.
\end{proof}

\subsection{From an exit forest to the next entrance}\label{sc:carry-section}

We now explain why \eqref{sc:allow} can be arranged at every
digit. We first work at the exit of a digit. Write $X$ for the
completed set of pairs, $\omega$ for the final marked costs and
$K$ for the remaining physical matrix on the pair endpoints.
The next entrance will have prescribed costs $\omega'_i$,
multiples of four with $\omega'_i\ge 2\omega_i$. All the old
mandatory coordinates have been consumed.

\begin{proposition}[Carry]\label{sc:carry}
One can construct an entrance $A',S'$ at the empty origin
satisfying \eqref{sc:initial} and oddness of every positive cut.
It has the same family of completions, and its initial lower
bound is
\begin{equation}\label{sc:carry-floor}
                    \mathcal F'_{\rm in}=2\omega(X).
\end{equation}
All axes and tree vertices together number $O(1+m)$. Given the
effective contacts at the joins of the exit forest, the leaf
bases and the fan rows, the construction takes $O((1+m)^2)$
operations. After pivot on $S'\cup V(X)$ and deletion of $S'$,
the resulting chart is congruent to $K$ by invertible two by
two changes within the pairs, with a known optional common
sign on the matrix.
\end{proposition}

\begin{proof}
We give a direct construction, avoiding repeated changes to an
entire external block along a long path. The new numerical tree
is built from the price forest. The units of its lengths and of
the new entrance prices $a$ are those of the \emph{old physical}
forest. Thus each old leaf pair has price sum $2\sigma_i$ in
these units. The new physical prices will be twice the new $a$.

\smallskip
\noindent\emph{Representing the fans.}
Begin with the leaf coordinates in their exit bases. Write $P$
for the direct sum of those two by two basis matrices. Assign
the two axes of a pair to a common center with their leaf prices.
Give each current logical coordinate a pointer to an axis,
initially its own leaf axis. At any stage of the construction
of a component the pointers are distinct and the price of the
axis at the pointer is
\begin{equation}\label{sc:pointer}
                  q_i+\text{distance from its current center}.
\end{equation}
Here $q_i$ is the logical price at this stage. Record the
effective internal contact at each leaf using its two pointers.

At a branch $C$ of length $l$ identify the current centers of its
children as the lower endpoint. Record all effective contacts
between different children at their pointers. Let $r(i)$ be the
pointer before the fan. Create a new upper endpoint at distance
$l$ and add two mandatory axes $h_C,t_C$, one at the upper and
one at the lower endpoint. For the base prices, hub $j$ and
row $f^\top$ use
\[
        a_{h_C}=q_j+l,\qquad a_{t_C}=-q_j .
\]
The row at $t_C$ is the equation
\begin{equation}\label{sc:equation}
                       z_{h_C}-\sum_i f_i z_{r(i)}=0.
\end{equation}
That is, the entry at $h_C$ is $1$ and the entries at the
pointers are $-f_i$. Use alternating transposes, with all
unspecified contacts zero. Replace $r(j)$ by $h_C$ and keep
the other pointers. The upper endpoint is now the center.
Equation~\eqref{sc:pointer} holds at it since the new hub price
has increased by $l$, while all other logical prices have
decreased by $l$ and their distances increased by $l$.

At the root identify centers of equal price parity. If both
parities occur, connect the two centers by a unit edge and put
one mandatory singleton at each endpoint with prices zero
and one, respectively, matched to the parities. Give the two
singletons a unit contact only with each other. Record the
remaining intercomponent contacts of the root at their pointers.
With no real pairs a single center suffices.

All recorded effective contacts are taken with one common
sign $\eta\in\{1,-1\}$ chosen consistently. The choice $1$
gives the direct matrix convention. Taking $-1$ instead
corresponds to storing the negatives of the internal tables.
This sign does not change the coefficients of the defining
equations \eqref{sc:equation}.

To verify \eqref{sc:initial}, observe that each center has the
parity of its logical prices. On ascending an edge that parity
changes by the parity of its length, by \eqref{sc:rise}.
The assigned prices have the resulting vertex parities, giving
the parity test on every pair of axes. For two pointers meeting
at a join their distance is at most the sum of their distances
to the center. Their logical price sum is nonnegative on a
contact, so \eqref{sc:pointer} gives the contact bound. This
also applies at the root when the two centers differ, because
a nonnegative odd sum is at least one. In the equation row the
contact to $h_C$ pays exactly $l$. For every $i$ used, $q_i\ge q_j$,
so the contact to $r(i)$ pays its distance to the lower endpoint.
Every tree edge has a dedicated pair of mandatory axes, one at
each end, whose prices sum to the length. Across a cut of one
edge only its own such pair is separated. Thus each side has
odd count, and so far the total of the mandatory prices equals
the total length.

\smallskip
\noindent\emph{Elimination identity.}
Eliminating all mandatory axes so far by a Schur complement
gives exactly
\begin{equation}\label{sc:pull}
                         K_1=\eta P^\top K P
\end{equation}
on the leaf axes. Here is a verification including singular
leaf restrictions. The separate unit contact, if present, can
be eliminated immediately. Write $C_0$ for the alternating
matrix of the recorded contacts on leaf and upper axes, with
their common sign included. With those axes first and the
lower ones last, the matrix is
\[
                  \begin{pmatrix}C_0&-D^\top\\ D&0\end{pmatrix},
\]
where $D$ consists of \eqref{sc:equation}. Its submatrix on
upper columns is unit triangular in a children-first order.
For each vector $x$ on the leaves there is exactly one vector
$Lx$ on leaves and upper axes extending it with $DLx=0$.
The upper equations then determine the lower variables
uniquely, since their coefficient matrix is the negative
transpose of that same unit triangular matrix. With $x=0$
this proves regularity on the mandatory axes.

Multiplying the remaining equations by $L^\top$ kills the
lower-variable terms and leaves the leaf output unchanged
because the upper outputs are zero. Hence the Schur complement
is $L^\top C_0 L$. For two leaf inputs $x,y$ the values at
the pointers in $Lx,Ly$ are exactly the displayed $z$
coordinates at their joins. This follows inductively from the
fan direction $z\gets Fz$ and \eqref{sc:equation}. Evaluation of
a recorded block between children $C,D$ therefore gives, apart
from $\eta$, the bilinear form of $K[C,D]$ on the physical
restrictions of $Px,Py$. Every off-leaf block is counted at
the unique join of its two children and each within-pair block
at its leaf. This proves \eqref{sc:pull} on the entire space.

\smallskip
\noindent\emph{Restoring the orientation.}
For each $i\in X$, turn both its leaf axes into mandatory axes
and add a fresh optional pair at their position. Give the latter
the negatives of the two old prices. The only contacts of the
fresh pair are a two by two identity from the corresponding
old rows to the new columns, and its alternating transpose.
For $i\notin X$ leave the leaf pair optional. Thus every
optional pair now has price sum $2\omega_i$. Add the nonnegative
multiple of four $\omega'_i-2\omega_i$ to the first axis of each
optional pair. These changes preserve the contact inequalities
and the parity tests. The newly mandatory axes come in two at
one site, preserving cut parity. They have total price
$-2\omega(X)$, proving \eqref{sc:carry-floor} by
\eqref{sc:potential} at the empty origin.

To check the new chart, take all the mandatory axes and exactly
the optional pairs $X$. After the preceding auxiliary elimination,
the additional pivot block and its inverse are
\[
         \begin{pmatrix}D_1&\id\\-\id&0\end{pmatrix},
   \qquad\begin{pmatrix}0&-\id\\\id&D_1\end{pmatrix},
   \qquad D_1=K_1[V(X)] .
\]

If $C_1$ is the external block of $K_1$ from $V(X)$ to the
other pairs, the new pivot block has external block
$\binom{C_1}{0}$. By the graph formula for principal pivot,
the block out of the fresh axes is now $-C_1$, and the
restriction on the other pairs stays unchanged. The restriction
on the fresh axes is $D_1$. Thus after deleting all the mandatory
axes the result is $K_1$ with both axes of each pair of $X$
negated by a diagonal congruence. For the earlier Schur
complement one may delete the eliminated axes immediately,
since setting their pivoted $z$ variables to zero commutes
with a later interchange on a disjoint set. This justifies
the order of elimination. From the chart now at $X$, feasibility
of any $Y$ is tested by regularity on $V(X\triangle Y)$.
An invertible block diagonal congruence respecting the pairs
and an overall sign preserve all these tests. Hence the family
of completions is exactly preserved.

\smallskip
\noindent\emph{Size and cost.}
There are at most $m-1$ positive branches for $m>0$, since each
joins at least two children. In addition to their axes there
are at most two parity axes and $2m$ axes for reorientation.
In particular $O(1+m)$ axes suffice, with no accumulation of
earlier mandatory sets. If fixed dimensions are desired, reserve
$2m+2$ edge slots, each with two mandatory axes, and two mandatory
axes per real pair for reorientation. Fill each unused slot
by two mandatory singletons with a unit contact only to each
other, at one common site with prices $a,-a$ of the site's
parity. This affects none of the conclusions. The sign entrance
can be padded the same way with prices zero. For $|S^0|=2m$
one can use $n=64(4m+1)$ throughout. More generally take $n$
of order $1+|S^0|+m$ large enough for all these arrays of
coordinates.

To write the new matrix, initialize all entries, visit components
in children-first order and use the current pointer table for
the contacts and equations above. Each pair of leaf coordinates
is involved at just one join for the contact calculation,
since it is then in different children for the first time.
The pointer arrays at all joins have total length $O((1+m)^2)$
even if copied at each ancestor. The same bound covers all fan
coefficients and the work of placing and pricing the new axes.
No Schur complement or multiplication by $L$ is required by the
algorithm.
\end{proof}

\begin{theorem}[Scaling]\label{sc:scaling}
On the completed problem, the digit algorithm with the following
entrances returns a minimum-cost completion for the original
integers $c_i$. The number of digits when $|c_i|\le1+nW$ is
\[
                          O(\log(2+n(1+W))).
\]
This includes negative costs, zeros and $W=0$.
\end{theorem}

\begin{proof}
Compute $a_i^*=\Lambda c_i$ and start with a place value $p=1$.
While some $a_i^*$ is outside $[-p,p)$, double $p$. On a full
scan each comparison is individual. For the sign digit set
$\alpha_i=-1$ for $a_i^*<0$ and $\alpha_i=0$ otherwise, and set
$r_i=a_i^*-p\alpha_i$. Thus
\begin{equation}\label{sc:digits}
              a_i^*=p\alpha_i+r_i,\qquad 0\le r_i<p .
\end{equation}
At every digit reset the marks to $Z$ before running the algorithm.
For the sign digit use $K^0$ with all axes at one site, with any
padding described above. Use entrance prices $a=2(1+Z)$ on
$S^0$ and $a=\omega_i/2=2(\alpha_i-Z)$ on both endpoints of
pair $i$. The prices are even, and since the initial pair block
is zero all contact sums are nonnegative. This gives the required
entrance. Any completion has cost at most zero at these initial
costs and $\mathcal F_{\rm in}=-2(1+Z)|S^0|$. Thus
\eqref{sc:allow} holds. This is the only digit in which the
zero initial pair block is needed.

After finishing a digit with $p>1$, halve $p$ exactly. With
this new $p$, compare each old residue to $p$ and set
$\epsilon_i=[r_i\ge p]$. Replace
\[
                \alpha_i\gets 2\alpha_i+\epsilon_i,\qquad
                r_i\gets r_i-p\epsilon_i .
\]
This restores \eqref{sc:digits}. With $z_i$ denoting the marks
just before the reset, the costs on exit and at the next entrance
satisfy
\[
  \omega'_i-2\omega_i=4(\epsilon_i+2z_i-Z)
                       \ \in\ [\,0,\ 4(1+Z+2J)\,].
\]

Indeed $z_i\in[Z-J,Z+J]$ by Proposition~\ref{sc:budget}, and
$Z\ge2J$. Use the carry of Proposition~\ref{sc:carry}. The last
completion $X$ is still feasible. Its cost at the new entrance
exceeds $2\omega(X)$ by at most $4n(1+Z+2J)$, so
\eqref{sc:carry-floor} proves \eqref{sc:allow} for it. This
justifies the induction without knowledge of any future
completion.

At $p=1$ we have $\alpha_i=\Lambda c_i$. At the end of that digit
every strict inequality between two original support costs
persists. In fact
\[
   \omega(Y)-\omega(X)=
          4\big(\Lambda(c(Y)-c(X))-(z(Y)-z(X))\big),
     \qquad |z(Y)-z(X)|\le n(Z+J)<\Lambda .
\]
Use integrality of $c(Y)-c(X)$ and
Proposition~\ref{sc:budget} to conclude.

Since $b(n)\le 2n$, \eqref{sc:constants} gives
$\Lambda(1+nW)\le 2^{14}n^3(1+W)$. Hence the initial doubling
count, and then the number of halvings plus one, have the
asserted order. The per-coordinate arithmetic of this part
takes $O(n)$ operations per digit, including the corresponding
initial scans. The algorithm uses each residue only for its own
coordinate. It never performs operations on an encoded array
of digits.
\end{proof}

\begin{corollary}[The chart for a recursive pair problem]\label{sc:gauge}
Let $K_0$ be alternating on the endpoints of ordinary pairs,
and suppose it has no nonempty regular union of pairs. Given
integers $r_i$, use cost $c_i=r_i$ on the optional pairs of
\[
                          \begin{pmatrix}
                           K_0&\id\\-\id&0
                          \end{pmatrix}
\]
with the first block mandatory. At the end the exchange chart is
$\eta_0 P_0^\top K_0 P_0$, where $\eta_0=\pm1$ is known and
$P_0$ is invertible and block diagonal on the pairs. They can be
kept with $O((1+m)^2)$ additional operations per digit. The
returned forest has leaf sums $2\sigma_i$ with
\[
                \sigma_i=-4(\Lambda r_i-z_i),\qquad
     r(Y)<r(Y')\ \Longrightarrow\ \sigma(Y)>\sigma(Y') .
\]
If fees in the order of $r$ are wanted one may instead use
$c_i=-r_i$.
\end{corollary}

\begin{proof}
Expanding on the optional axes shows that a choice of optional
pairs is a completion exactly when the complementary original
pairs are regular in $K_0$. So every digit must end with all
optional pairs. The first exit chart is $K_0$, by the bottom
right block of the inverse in the carry proof. At a later carry
the completion used to check the congruence in that proof is
again the only possible exit. The matrix of the exit at a
fixed origin is independent of the route of pivots, since
interchanges compose by symmetric difference. Consequently
multiply the accumulated two by two changes on the right by
the leaf bases and the indicated diagonal signs, and multiply
the common signs. These two by two products use only constant
work per pair. Even if leaf data are recovered by traversing
stored forests with one scan per vertex, the stated time suffices.
The signed fees and strict order follow from the final comparison
in Theorem~\ref{sc:scaling}.
\end{proof}

\subsection{The costs required of the implementations}\label{sc:contracts}

We summarize the accounting interface of the digit algorithm.
This separates the dependence on the cost of solving smaller
instances from the purely numerical part. The multipliers below
are upper bounds for the analysis. They are not arguments to a
routine.

\begin{proposition}[Composition of the costs]\label{sc:costs}
Let $C_0,C_1\ge1$ be multipliers, possibly depending on the
dimension, and use the following implementation bounds at size
$n$. Aggregate bounds with the indicated right sides summed over
the actual calls are sufficient.
\begin{enumerate}[label=(\roman*)]
\item Each initialization, full observation, reconstruction
at an epoch boundary, Rule~3 operation with its unmarked maximum
consumption, and extraction of exit data for the carry costs
$\preceq C_0 n^{5/2}$. These bounds include the preparation and
release of representations at such boundaries.
\item Each upper capped selection costs
$\preceq C_1 n^2\sqrt G+C_0 n^{3/2} k$, including recovery of
its real support. For an upper epoch with $a$ such calls and
$b$ common moves, the additional maintenance of representations,
pivots, repricing and movements costs at most
\begin{equation}\label{sc:upper-cost}
 \preceq C_0\left(n^2(1+H_{>,0}+a+b)
                      +n^{3/2}\sum(k+2g)\right)
\end{equation}
in addition to the boundary costs. Here $H_{>,0}$ is the
initial large depth. The depth assumptions of
Lemma~\ref{sc:depth} are required.
\item In the lower band allow $\preceq C_0n^{5/2}$ per epoch
for opening, release and aggregate work independent of the
individual stages. For a medium stage allow
$\preceq C_0 (n^2\sqrt{s_* L} + n^{3/2}p)$, where $p$ is its
number of mark changes. For a smallest-band stage allow
$\preceq C_0n^2(1+u+\sqrt\delta)$, taking $\delta=0$ if
there is no common move. These include the preparation and
width trials where applicable, and unsuccessful calls.
\end{enumerate}
Then the cost per digit, including all control operations, is
\begin{equation}\label{sc:total-cost}
                  \preceq (s_* C_0+C_1)n^{5/2}.
\end{equation}
\end{proposition}

\begin{proof}
Initialize and release only $O(J+1)$ times, since a Rule~3
operation ends its epoch. For the upper costs substitute
\eqref{sc:cap-sum} and \eqref{sc:path} and sum over epochs.
This gives $\preceq (C_0+C_1)n^{5/2}$. For the medium costs,
each epoch has $\widetilde O(T)$ stages and
\[
                   T\sqrt L\le\sqrt{n+T^2}=O(\sqrt n)
\]
since $T\le128M$. The extra factor $\sqrt{s_*}$ is at most
$s_*$. The total of $p$ is covered by
\eqref{sc:rent}. In the smallest band use Lemma~\ref{sc:tail}
and $Q(1+u)=O(s_* M)$. This gives the required bound for (iii).

All additional decisions, including reduction, counting and
testing the epoch conditions, require at most $O_d(n^2)$ scalar
work per call or stage. Mark operations, listing the changed
indices and counting new gains can use full scans of the pairs
and live indices. The geometric progress argument in
Lemma~\ref{sc:individual} also covers the intermediate tree
operations within that rule. The number of calls and stages
charged this way is $\widetilde O(\sqrt n)$, since each lower
epoch starts with at most $128M$ singletons. Finally
Proposition~\ref{sc:carry} and Theorem~\ref{sc:scaling} include
the matrix construction and scalar work at the digit boundaries.
\end{proof}

In applying \eqref{sc:total-cost}, the factor $s_*$ satisfies
$s_*=O_d(n^{1/d}\log(2n))$. We can choose $d$ as large as
necessary for the desired slack. Section~\ref{sec:finish} will
close the dependence on the smaller instances in the upper
selection bound.

\section{Blocking shortest augmentations on an alternating matrix}
\label{bl:main}

We first solve a cardinality problem. Let $K$ be alternating on a set of
singletons $S$ and the endpoints of a set of pairs $I$. We allow arbitrary
contacts, including those between the two endpoints of a pair. Call
$(T,D)$ regular if $T\subseteq S$, $D\subseteq I$ and
$K[T\cup V(D)]$ is regular. Its gain is $|T|/2$, an integer. Throughout
the section $n\ge 2$ bounds $|S|+2|I|$.

\begin{theorem}[Maximum consumption]\label{bl:maximum}
Given $K$ and a nonnegative integral cap $G$, one can find a regular
$(T,D)$ of maximum gain subject to $|T|\le 2G$. With $g=|T|/2$, the
deterministic cost is
\[
 \preceq \min\{n^{5/2},\ n^2(1+g)+n^{9/4}\sqrt g\}.
\]
The cap $G=\lfloor |S|/2\rfloor$ gives the unrestricted maximum.
\end{theorem}

The blocking method of \cite{matoyaParity} uses a search at a fixed
distance, followed by a sweep through a sequence of rectangular matrices.
Here we need both parities of the distance. In one parity the sweep ends
at an arbitrary alternating matrix whose entries can change during the
sweep. We give the construction, including the sparse processing of the
sets produced by the search.

\subsection{The phase invariant}

From a regular choice, pivot on its entire support and omit the consumed
singletons. Continue to use both endpoints of every pair. By
Lemma~\ref{alg:pivot}, choosing a regular support in the resulting table
adds its singletons and takes symmetric difference on the pairs. An
\emph{augmentation} adds two singletons. Its length is the number of
pairs flipped. If a larger gain is possible, an augmentation exists in
the remaining table. Indeed, pivot without yet omitting the consumed
singletons and compare with a choice of larger gain. The symmetric
difference gives a regular principal submatrix. Refine it by
Lemma~\ref{sc:refine} into separately regular pieces, each with zero or
two singletons, respecting the pairs. At least one piece contributes
two new singletons and loses none.

Write $K$ now for the table at the beginning of a phase. Use
Proposition~\ref{alg:short} to find the shortest augmentation length $d$,
stopping if there is no augmentation. A regular choice of gain $u$ in
this table must use at least $ud$ pairs, by the same refinement. Call
equality a shortest choice. Suppose that $P$ is the pair set of a
shortest choice and an additional augmentation flips $P'$. Then
\begin{equation}\label{bl:length}
 (u+1)d\le |P\triangle P'|\le ud+|P'|.
\end{equation}
Consequently the shortest distance cannot decrease, and an augmentation
of length $d$ would be disjoint from $P$ and give a shortest choice of
gain $u+1$ by inclusion.

\begin{lemma}[One short phase]\label{bl:phase}
Suppose $d^2\le n$. For a positive integral limit $a$, one can find a
shortest choice of gain $u$ with $1\le u\le a$ in time
$\preceq n^2\sqrt{1+u}$, including the shortest search. If $u<a$, after
this choice no augmentation of length $d$ remains. The cost excludes
the pivot on the input table at the end of the phase.
\end{lemma}

We prove the lemma through Section~\ref{bl:sweep}. The proof uses the
search just before round $d$ starts, saved by a second run to this point
if necessary. All coordinates and levels below refer to this one instant.

\subsection{The equality calculation}\label{bl:equality}

We recall the notation needed from Lemma~\ref{alg:freeze}. The root $R$
has time $D_R=d$. Its proper descendants, called shells, are the
laminar odd sets left after dropping sets at the time of their parent.
Times increase strictly towards $R$. Each shell $H$ splits one auxiliary
pair with tip $t_H$ inside and bud $b_H$ outside. The same tip can persist
through several shells. Singletons belong directly to $R$. Write $H(x)$
and $H(x,y)$ for the smallest nodes containing $x$ and containing both
$x,y$, respectively. For the levels $f_x$ of the lemma, every contact
satisfies
\begin{equation}\label{bl:contact}
 f_x+f_y\ \ge\ D_{H(x,y)} .
\end{equation}
The sum of the levels in a real pair directly at $H$ is $D_H+1$,
and that of an auxiliary pair is the time of its smallest common node.
Singletons have level zero. If $H$ is proper and $p_H=f_{t_H}$, then
$0\le p_H\le(D_H-1)/2$, and all its levels are integral and in
$[p_H,D_H-p_H]$.

\paragraph{Removal of unsplit auxiliary pairs.}
Mark the auxiliary pairs split by some shell and Schur eliminate all
unmarked ones in reverse order of creation. At creation a tip touches
its own bud and at most two older axes, and it has no contact with
another tip or with a subsequently created pair. The tip row of each
pair about to be eliminated is therefore still its original row on the
remaining axes. Its pivot is nonzero. The two-axis Schur correction
changes at most two rows and their transposes, so these eliminations
cost $O(n^2)$. Every subfamily of the auxiliary pairs alone had a
regular principal submatrix before the eliminations. Its oldest tip
was forced to match its own bud, and this argument repeats. Thus the
retained auxiliary endpoints $A$ have regular principal submatrix in
the new table $\widehat K$, with every tip still touching its own bud,
by the Schur determinant identity applied also to one retained pair
at a time. Elimination of $A$ gives back $K$ by the search identity.

Set
\[
 \pi_x=f_x-D_{H(x)}/2,\qquad
 \lambda_H=(D_{\operatorname{par}(H)}-D_H)/2\quad(H\ne R).
\]
With the latter lengths on the tree, \eqref{bl:contact} says that
$\pi_x+\pi_y$ is at least the distance between $H(x)$ and $H(y)$.
The members of each removed pair have the same node and opposite
$\pi$'s. The triangle inequality along the two contacts in a Schur
correction proves \eqref{bl:contact} in $\widehat K$. No tip-to-tip
contact is produced. Also a tip inside a shell can still touch the
outside only at its own bud. This holds initially by the search
construction. For a new contact of that tip the removed bud must
have touched the tip and so been inside the shell. The removed tip
was then inside as well and had no remaining outside neighbor.
We may delete the removed axes from all sets. The tree is unchanged
because every proper node contains a real pair and strict containment
of proper nodes strictly increases their real pair sets.

When $d$ is even, each unseen real pair has both levels $(d+1)/2$.
Those are the only nonintegral levels. No incident contact attains
equality in \eqref{bl:contact}, since two such levels add to $d+1$.
We omit these pairs from the equality calculation, also when $d=0$.

\paragraph{A signed sum.}
Select $2u$ singletons, $l$ real pairs and all of $A$. In a nonzero
matching term $J$ of the Pfaffian on these axes let $c_J(H)$ count
edges crossing the boundary of $H$. We have
\begin{equation}\label{bl:slack}
 l-ud =
 \sum_{xy\in J}(f_x+f_y-D_{H(x,y)})
 +\sum_{H\ne R}\lambda_H(c_J(H)-1).
\end{equation}
Indeed the total of $\pi$ over the axes is $l-ud+\sum_{H\ne R}\lambda_H$
by pairing the endpoints, since each tree edge separates just one
auxiliary pair. Summing along $J$ gives the first sum plus
$\sum_{H\ne R}\lambda_H c_J(H)$. The selected axes inside each shell
are odd in number, so all summands on the right of \eqref{bl:slack}
are nonnegative. When $l=ud$ we need only equality contacts and exactly
one crossing per shell. We must compute their signed sum, since terms
can cancel. By the Schur identity, its nonvanishing is equivalent to
regularity of the chosen singletons and real pairs in $K$.

\subsection{Messages of the shells}\label{bl:messages}

Let $I(H)$ be the set of real pairs in $H$, and $I_0(H)$ those
directly there. Let $A_H$ retain the entries $\widehat K_{xy}$ for
$H(x,y)=H$ and $f_x+f_y=D_H$, with all others zero. Write
$A_H[v,w]=v^\top A_H w$.

For a proper shell $H$ and $Q\subseteq I(H)$, list $V(Q)\cup(A\cap H)$
in an order $x_1,\ldots,x_{2b+1}$ in which every descendant is
consecutive. Define a column $w_H(Q)$ supported there. At $x_i$ take
$(-1)^{i-1}$ times the signed Pfaffian sum on the other axes, requiring
equality contacts and a single crossing at every proper descendant
when an extra edge from $x_i$ to the outside of $H$ is counted.
Set the coordinate of every tip with bud in $H$ to zero in the
\emph{output} column. Such a tip cannot be used outside. It is still
used in the internal calculation.

Each child $C$ can be replaced by one position carrying
$w_C(Q\cap I(C))$. To see this, append a test axis last to read an
output, with contact $z_x$ from axis $x$ and zero at hidden tips.
Expanding along the test gives $z^\top w_H(Q)$. Move the one exposed
axis of each odd child to the end of the child. Moving its $i$th
axis gives the sign $(-1)^{i-1}$. The rest of that child has even
length and can pass other positions as a block without a sign change.
Summing over the exposed axes thus gives exactly the bilinear entries
$A_H[v,w]$ between the resulting positions, and $z^\top v$ into the
test. An initial change of order affects only a common sign.

We spell out the positions left by this rule.
\begin{itemize}
\item Both axes of each selected pair in $I_0(H)$ occur.
\item For a child $C$ whose tip differs from $t_H$, the column of $C$
occurs with the bud $b_C$ as a separate position. This bud belongs
directly to $H$ and has level $D_H-p_C$.
\item There is one start position. It is the column of the child
containing $t_H$ if there is such a child, and the axis $t_H$ otherwise.
\end{itemize}
Indeed a node containing a bud always contains its tip, and the only
tip in $H$ with bud outside is $t_H$. In the root the start is replaced
by the selected singletons and every child has its bud. An axis in
these lists carries its unit vector.

By induction $w_H(\varnothing)$ is a nonzero multiple of the unit
vector at $t_H$. For an empty child other than the start, its tip is
hidden in the output of $H$ and can only match its own bud, with a
nonzero equality entry. Removing all these forced matches leaves the
start alone. The same forced matches may be removed for any $Q$.
Here and below, rescaling a child column by a nonzero scalar has no
effect on regularity.

\begin{lemma}\label{bl:sparse}
A nonzero $w_H(Q)$ lies entirely at level $p_H+|Q|$ and has at most
two nonzero coordinates.
\end{lemma}
\begin{proof}
Put $D=D_H$, $p=p_H$, and argue up the tree. A scalar level $i-D/2$
attached to a position of level $i$ cancels across a matched contact.
The total when all choices are empty is $p-D/2$. Each direct pair
adds one. By induction the child at $C$ changes level from $p_C$ to
$\mu_C=p_C+|Q\cap I(C)|$. A zero child column would already give zero
output. Thus the exposed position has level $f=p+|Q|\le D-p$.

For the support bound use rational counting vectors, independently of
the characteristic. For $1\le j\le D$ set
\[
 F(j)=\min(j,D+1-j),\qquad
 v(i)=\sum_{j=1}^i e_{F(j)}-\frac12\sum_{j=1}^D e_{F(j)}
 \quad(0\le i\le D).
\]
Then $v(i)+v(D-i)=0$, and $v(i)+v(D+1-i)=e_{F(i)}$ when
$1\le i\le D$. The same summation, writing $j_e$ for the smaller
level in a direct pair $e$, now gives
\begin{equation}\label{bl:fold}
 \sum_{e\in Q\cap I_0(H)} e_{j_e}
 +\sum_{C\text{ child of }H}\ \sum_{j=p_C+1}^{\mu_C}e_{F(j)}
 =\sum_{j=p+1}^{f}e_{F(j)} .
\end{equation}
Every child with a positive choice has $\mu_C\le f$. For
$\mu_C\le (D+1)/2$ the first occurrence of $F(\mu_C)$ is at $\mu_C$.
Otherwise $j=D+1-\mu_C>p_C$ since
$\mu_C\le D_C-p_C\le D-1-p_C$. Its two occurrences in the child's
interval require the right side to reach the second, at $\mu_C$.

Suppose $f>p$. After empty children have been removed, a child at
$\mu_C=f$ uses every occurrence of $F(f)$ on the right. Its own bud,
if present, has level $D-p_C>f$. Every other possible exposed position
would require another occurrence of $F(f)$, since a direct pair at
level $f$ uses one and a bud at $D-p_C=f$ requires the occurrence at
$p_C+1$ from its nonempty child. Hence in this case the output is a
multiple of that child column and the induction applies. Without such
a child only direct pairs and buds can supply the output, accounting
for at most two positions. A direct pair with both levels $f$ can
occur only at $f=(D+1)/2$, where there is just one occurrence and it
accounts for both positions. The empty choice was handled above.
\end{proof}

For each proper shell we will compute bases
\[
 W_H(f)=\Span\{w_H(Q):Q\subseteq I(H),\ p_H+|Q|=f\},\qquad f>p_H .
\]
Every basis direction will have an explicit realizing $Q$, up to
nonzero scalar. To pass any nonzero scalar test on a parent we can
replace a child's output by some basis vector at the same level
because the test is linear in the child's position after the other positions
have been fixed. We will use this observation even when we need to
retain a previous selection of \emph{positions} at the parent.

\subsection{Records and the calculation at one node}
\label{bl:records}

At a proper $H$ use $D,p$ as before. A record has two positions,
paired by $x\mapsto\bar x$. Each position carries a level $f_x$ and a
column $v_x$. These levels are local to the record table. Add a start
$o$ at level $p$ carrying the unit vector of $t_H$.
\begin{enumerate}
\item Use one record for each direct pair, with its original levels and
unit vectors.
\item For each child $C$ take the largest $l_C\ge1$ such that
$W_C(p_C+l_C)\ne0$, or zero if there is none. For $i=1,\ldots,l_C$
make one record per basis direction of $W_C(p_C+i)$. At a missing
intermediate level use one record with zero exit column. Entry and
exit have respective levels
\[
                    D-p_C-i+1,\qquad p_C+i .
\]
The exit carries the basis column when present.
\item For $i=1$ the entry carries the unit vector at $b_C$, except
when $C$ contains $t_H$. In this exception its column is zero and it
has a special entry $1$ into $o$. For $i>1$ the entry carries zero
and has special entries $1$ into all exits at step $i-1$ of this
child.
\end{enumerate}
The alternating matrix $M$ of positions has entries $A_H[v_x,v_y]$
apart from the special entries and their negatives in reverse order.
All contacts have level sum $D$. Record levels add to $D+1$ and are in
$[p+1,D-p]$. For the latter assertion use $p_C\ge p$,
$p_C+l_C\le D_C-p_C$, and the corresponding level bound on direct
pairs. To test level $f>p$, append $*$ of level $D-f$ with
$M_{x*}=z^\top v_x$ at level $f$, zero otherwise. We take $z$ zero
at hidden tips. In fact none of the record vectors at positive
offset uses a hidden tip. A child can expose only its own tip among
tips, and then only at offset zero.

A selection of records with $o,*$ is successful if the resulting
principal submatrix is regular. If there are $j$ records then comparison
of level sums in a nonzero matching gives
$j(D+1)+p+D-f=(j+1)D$, hence $j=f-p$. Equal entry rows permit at most
one record per child per step. The special entries force the preceding
steps, one per step from the first, and the last exit must be nonzero.
Expanding backwards along the forced entries deletes the preceding exits.
If the child at the start is advanced, its first entry removes $o$.
Thus the remaining calculation is precisely that of
Section~\ref{bl:messages}. To decode the records, use the selected
direct pairs and the realization of the last exit of each advancing
child. They give $j$ real pairs in total. For this fixed record
selection the tested Pfaffian is a nonzero scalar times
$z^\top w_H(Q)$, with the scalar independent of $z$. Conversely,
if $z$ does not annihilate $W_H(f)$, sequential replacement by basis
columns and arbitrary choices for the intermediate steps give a
successful record selection.

\paragraph{The two directions of the scan.}
Put $h=\lfloor D/2\rfloor$. Starting with $R_p=\{o\}$ compute
\[
 R_{b+1}=\{x:f_x=b+1,\ M_{u,\bar x}\ne0
                     \text{ for some }u\in R_b\},\qquad p\le b<h .
\]
Save one predecessor for each reached position. For $p<f\le h$ the
candidate columns are $v_u$ for $u\in R_f$.

At each level $h+1\le f\le D-p$ use a graph $G_f$ on its positions.
For $D=2h+1$ start $G_{h+1}$ with one edge per record having both
positions there. For $D=2h$ put in $xy$ exactly when
$M_{\bar x,\bar y}\ne0$ at level $h$. For $f<D-p$ build $G_{f+1}$
using $B_{ix}=M_{\bar i,x}$, with $i$ at $f+1$ and $x$ at $f$.
The rule is
\begin{equation}\label{bl:next}
 ij\in G_{f+1}\quad\Longleftrightarrow\quad
 \exists\,xy\in G_f\quad
 B_{ix}B_{jy}-B_{iy}B_{jx}\ne0 .
\end{equation}
Keep one such edge as a witness. The candidates at level $f>h$ are
\begin{equation}\label{bl:candidates}
 M_{ux}v_y-M_{uy}v_x,\qquad u\in R_{D-f},\quad xy\in G_f .
\end{equation}
These descriptions specify sets mathematically. We will generate only
sufficient subsets.

\begin{lemma}\label{bl:span}
The candidates span $W_H(f)$. Every nonzero candidate is realized, up
to nonzero scalar, by tracing the saved predecessors and edge witnesses.
\end{lemma}
\begin{proof}
In a successful selection let $c_b$ count positions at level $b$,
including $o,*$, and put $c_{-1}=0$. Distinct complementary levels
$b,D-b$ must have the same count and the square contact matrix
between them must be regular. This follows by grouping positions into
complementary levels, since the two diagonal blocks are zero. For
$D=2h$ the alternating principal block at $h$ must itself be regular.

Pair the positions other than $o,*$ at $b$ with those at $D+1-b$.
Using complementarity at $b-1$ gives
\[
 c_b-c_{b-1}
   = [b=p]+[b=D-f]-[b=f+1],\qquad 0\le b\le h ,
\]
where brackets denote indicator values.

When $f\le h$ the selection proceeds one position at a time from $p$
to $f$, ending in the test. At $D=2h$, $f=h$ the test is the second
position of the middle block. In all cases the requirements are the
nonzero entries of the predecessor path and $z^\top v_u\ne0$ at its
end.

When $f>h$, the count is one from $p$ up to but excluding $D-f$, then
two through $h$. At $D-f$ the test joins the one reached position
$u$, possibly $o$. For odd $D$, the two positions at $h+1$ must be a
single middle record. For even $D$, the two positions at $h$ must
touch, so their partners at $h+1$ form an initial edge. Moving from
this edge out to $f$, each two-by-two regularity requirement is
\eqref{bl:next}. The last determinant, between $u,*$ and $x,y$,
is up to sign the test on \eqref{bl:candidates}.

Conversely these conditions assemble a selection without repeating
a record. In the high case the smaller levels of the records on the
path are $p+1,\ldots,D-f$, each once. The chain of edges uses each
smaller level $D-f+1,\ldots,h$ twice, with one additional middle
record for odd $D$. In the low case the path alone uses the smaller
levels $p+1,\ldots,f$ once. The complementary blocks show that the
tested Pfaffian is a fixed nonzero multiple of the tested candidate.
If the candidate is nonzero, some test succeeds, and the record
decoding therefore applies to this selection. Its linear form for
all tests shows proportionality. Since the failing tests are exactly
the annihilator of $W_H(f)$, the span assertion follows.
\end{proof}

\subsection{Processing all proper shells in near-quadratic time}
\label{bl:proper}

We give the sparse implementation of the scan. A dense calculation
per node could pay repeatedly for the same large subtree.

\paragraph{Pruning the graphs.}
At level $f>h$ let
$a_x=(M_{ux})_{u\in R_{D-f}}$, and call $x$ active if $a_x\ne0$.
Keep a spanning forest on the active induced graph, and for each
inactive vertex with an active neighbor keep one edge to such a
neighbor. For $z_x=z^\top v_x$ the annihilator equations of
\eqref{bl:candidates} are
\begin{equation}\label{bl:equations}
                       a_x z_y=a_y z_x\quad(xy\in G_f).
\end{equation}
Along an active path either the $z_x$ all vanish or all are nonzero
and $a_x/z_x$ is constant. An inactive vertex with an active
neighbor must have $z_x=0$. Thus the retained edges give the same
equations in aggregate.

This pruning also suffices for propagation in \eqref{bl:next}.
An active row $i$ at the next level is precisely one with
$\bar i\in R_{D-f}$. Here $D-f>p$, so these partners index all of
$R_{D-f}$. Consequently $B$ restricted to active rows has columns $a_x$
up to the indexing. Within a connected component of active columns,
rank one gives no new edge between active rows. In higher rank some
tree edge has independent columns. For each such edge all rows in
the union of the two column supports on active rows are connected by
nonzero minors. In fact two independent rows connect to each other
and every nonzero row connects to at least one of them. Proportional
adjacent columns have identical supports, and independent edges with
a column in common have intersecting supports. Traversing the tree
therefore connects the entire support of the component. This recovers
exactly the required active components of the next graph. For an
inactive row $i$ to have no new active neighbor is exactly
\eqref{bl:equations} for $z_x=B_{ix}$. Hence pruning preserves this
information as well. By induction, every retained edge has a genuine
witness and no omitted edge is needed for the span.

\paragraph{Producing the next forest.}
Use lists $L_x$ of nonzero active rows of column $x$ in $B$ and
lists of nonzero columns in each inactive row. An indexed entry of
$B$ is also available, with absent entries read as zero. Root each
active tree and attach inactive vertices as leaves.
\begin{enumerate}
\item On an edge from an active child $x$ to its parent $y$, compare
the first row of $L_x$ on these two columns with all rows of $L_x$
and up to $|L_x|+1$ rows of $L_y$, stopping on independence. This
decides rank two. Indeed, if more rows of $L_y$ remain, the part
read already contains a row outside $L_x$. If the rank is two, emit
an edge between the independent rows and, for each of the two columns
which participates for the first time in such an edge, traverse its
support, joining each row to an independent one of the two rows.
Thereafter that support is connected and one of the two witness rows
of every later independent edge incident to the column belongs to
it. This constructs the required active connectivity with a single
full traversal per participating column, in addition to the searches
charged to children.
\item On every forest edge save at most two active rows spanning
the two-column row space on active rows. These are the independent
rows just found, a first nonzero row when rank one, or a first row
of the active parent for an inactive leaf. At each endpoint $x$ list
a reference to the edge if its opposite endpoint $y$ is active.
For an inactive row $i$ of $B$, visit the references of columns $x$
with $B_{ix}\ne0$. Test the saved rows for independence with row $i$
on the edge. On the first success emit the edge to that active row
and stop this row search. This finds an edge whenever one is needed,
since any nonzero determinant has a nonzero product in one orientation
and the saved rows span. If a reference fails, $B_{iy}\ne0$ as well,
since $y$ has a nonzero active entry. Failed references per row are
thus bounded by twice the number of forest edges induced on its
support.
\item Take a forest and one active neighbor per eligible inactive
vertex from the emitted edges by graph traversal, keeping the
two-column witnesses.
\end{enumerate}
The work is linear in the numbers of positions, retained edges
and nonzero entries, apart from the cost per indexed lookup.
In particular the inactive-row search visits at most two failed
references per support entry and at most one successful reference
per row. The emitted edges can be kept with multiplicity until
the final graph traversal.

\paragraph{Addresses for repeated positions.}
To implement this cost, coalesce just the entries of the same child
at the same step into one address. The physical positions and their
partners are retained. Different exits have different addresses. All
copies at an address have the same entries of $M$ and carry the same
column. The following rules avoid enumerating the product of two
multiplicities.
\begin{itemize}
\item For a reachability step use one reached representative per
address. Mark all addresses it contacts at the required level and
save one such representative per marked address. Reach the partners
of all positions at every marked address, using the saved predecessor.
This also lets us restrict $a_x$ to one reached representative per
address.
\item Project column vertices of $G_f$ to addresses before pruning.
A loop contributes zero to both \eqref{bl:next} and
\eqref{bl:candidates}. For other edges retain a physical witness pair.
This is legitimate even if edges of a projected path use different
copies of a vertex. The equations are identical in all copies, and
minors on two columns only require the two columns of a single edge.
\item Group the rows $i$ in \eqref{bl:next} by the address of
$\bar i$ and the active bit of $i$. Compute with one row per group.
Two rows of one group have zero mutual minors and identical minors
with any third row. Before projecting to column addresses at the
next level, lift the retained edges on representatives to physical
positions. If a representative has an active neighbor, join each
additional copy to one such neighbor with the same column witness.
Otherwise each additional copy has no active neighbor either. An
inactive neighbor needs only its one edge to an active representative.
Thus the lift preserves active connectivity, including isolated
vertices, and the required inactive adjacencies.
\item For the even initialization use the same row groups
$(\text{address of }\bar x,\text{ active bit of }x)$.
The value $M_{\bar x,\bar y}$ depends only on the two groups and is
zero within one group. Scan the nonzero address entries on
level $h$, trying at most two active bits at each endpoint
and skipping nonexistent groups. Compute the initial forest
on these representatives and lift as above. In the odd
initialization one edge per middle record already suffices.
\end{itemize}
After initialization every emitted edge is witnessed at its
actual two row positions by an actual edge of the preceding graph. At a lift the same displayed
minor works for the new copy. Inductively one can trace a chain of
physical edges, without having to trace any connecting paths in a
forest. Duplicate entry rows cannot occur in a successful selection
since they would make it singular.

\paragraph{Extracting bases.}
At one level, the nonzero $v_x$ at different addresses are independent.
Direct axes and buds are distinct, outside the supports of the child
bases, and different children have disjoint supports. Consequently
the $z_x$ at the nonzero columns are independent coordinates on the
space of tests. In the low scan keep the nonzero reached columns once
per address. In the high scan take scalar equations from
\eqref{bl:equations}, saving the corresponding actual candidates, as
follows.
\begin{itemize}
\item For an inactive $x$ with $v_x\ne0$ and an active neighbor,
use a row nonzero on that neighbor to impose $z_x=0$.
\item In an active tree mark every vertex with $v_x=0$. If there are
no such vertices, search the edges for two independent $a$-columns,
using the child-to-parent test above on the $a$'s. If found, take the
two scalar equations on the witnessing rows and mark both endpoints.
In either case with marks, propagate them to unmarked neighbors,
one at a time, using an equation on a row nonzero at the marked
vertex. Each mark certifies a zero test coordinate.
\item If no vertex was marked, all columns in this tree are nonzero
and proportional. From the root outwards take one equation per edge,
on a row nonzero at its parent. This includes the possibility of an
isolated root with no equation.
\end{itemize}
The initial two equations on independent columns are independent.
Every other equation adds one new variable with nonzero coefficient.
In the last case the equations impose all edge ratios. In the other
cases they force every required zero. Hence the selected equations
are independent and imply all of \eqref{bl:equations}. This gives the
desired basis by Lemma~\ref{bl:span}, at the same sparse cost. Each
vector is formed from at most two earlier vectors with at most two
entries apiece. Combining equal indices and testing the resulting
entries for zero gives at most two by Lemma~\ref{bl:sparse}.

\paragraph{The sum over nodes.}
Write $m_H=|I(H)|$. There are $O(m_H)$ shells within $H$, by laminarity
and strict growth on real pairs. Indeed, adjoin all one-pair sets
to the family of real pair sets, after which every nonleaf has at
least two children. Each retained internal bud corresponds to a
different shell splitting its pair. A positive-offset output uses
only real axes and internal buds. These axes number $O(m_H)$ and each
occurs at only one level. Thus independence at each level and
$l_H\le m_H$ bound the number of records supplied to the parent,
including all gaps, by $O(m_H)$.

Partition the records at one node into a group per child and a group
per direct pair. A group representing $b$ real pairs has $O(b)$
positions. Enumerate all address pairs in distinct groups. Each
pair of distinct real pairs pays only at their least common ancestor,
so this enumeration costs $O(n^2)$ over the tree. Each contact needs
at most four terms. The smallest common node of two axes can be
obtained from the direct groups, or from a table made by listing
cross products of direct child groups of axes at every node, also
in $O(n^2)$. Within a child group, two exits give zero under $A_H$,
and the first bud has level sum greater than $D$ with every positive
exit. The other ordinary entries there vanish. A direct pair also
has level sum greater than $D$. It remains to generate contacts with
the start and the special entries, at most one next entry address
per exit. This costs $O(1+m_H)$ at $H$.

Sort the resulting nonzero address entries by level and index, keeping
both row and column lists. Binary search gives indexed reads in
$O(\log(2+n))$ time. Each oriented entry is used in lists for a
bounded number of levels of the two scans, with at most two row groups
per partner address. Only these lists and the forests are needed.
Even allowing $O(1+m_H)$ additional array work at each level of $H$
is sufficient. To recover one realizing support follow $f-p$ records,
group by child, and copy the support of the final exit of each child
only. These copied lengths plus the number of direct pairs equal
$f-p$. Sorting the record identifiers if needed costs
$\widetilde O(1+d)$ per realization. As the depth is at most $d$,
\[
 \sum_{H\ne R}m_H\le |I|d,\qquad
 \sum_{H\ne R}(1+d)(1+m_H)=O(n^2)
\]
when $d^2\le n$. The shell tree itself can be stored by recording
membership of each search block at creation, then passing from each
node to its smallest strict superset. For example, in order of
increasing size update a current container per axis, assigning the
parent of each previous container seen in the node. This takes
$O(n^2)$ with a fixed scan of all axes per node. The total through
the construction of the root records is $\widetilde O(n^2)$.

\subsection{Extending a shortest choice at the root}\label{bl:root}

At $R$ take $D=d$, use the selected singletons instead of $o,*$,
and include one record for each remaining direct pair and the same
records per child as before. Every child now uses a bud. Since the
root has $O(n)$ positions we can give all copies their own addresses.
Start with the empty selection. An extension adds two unused
singletons and $d$ unused records, keeping the selected principal
submatrix regular.

After $u$ extensions the decoded choice is regular with $ud$ real
pairs and $2u$ singletons, by the forced entries of
Section~\ref{bl:records} and \eqref{bl:slack}. Conversely, if an
augmentation of length $d$ remains after decoding, then
\eqref{bl:length} yields a regular choice extending the decoded one
by $d$ real pairs and two singletons. Its Pfaffian is given by the
root contraction. In each child with unchanged real choice retain its
last exit. For each child whose choice has grown, replace the new
column by a basis column of its new level, preserving nonvanishing,
one child at a time. Append records up to that level, using the new
basis column at the end and keeping every previous record. Intermediate
exits are removed by the forced entries. The number appended, including
the new direct pairs, is exactly $d$. This proves the existence of an
extension. In particular it suffices to prevent further extensions in
the record table, even though decoding after an extension can replace
the real choices of children.

Every retained record has both levels between $1$ and $d$.
For a direct discovered pair the discovery round $2i+1$ was
strictly below $d$. It retains an entrance, so the levels are
$i+1,d-i$. An unseen pair retained after the exclusion of
half-integral levels requires odd $d$ and has both levels
$(d+1)/2$. The child records already satisfy the stated bounds.
In particular there is no such record at $d=0$.

Put $h=\lfloor d/2\rfloor$. Use the following lists in fixed orders.
Let $B_0$ consist of the singletons. For $1\le i\le h$, let $B_i$
index the records with levels $i,d+1-i$. Each such index serves as
a column on its high side and a row on its low side. For odd $d$,
$B_{h+1}$ lists the two positions of each middle record, paired in
the list. For every two consecutive lists let $A_i$ be the matrix from
rows at level $i$ to columns at level $d-i$ of $B_{i+1}$. Thus the
data are
\[
\begin{array}{ccl}
 d=2h+1 & A_0,\ldots,A_h &\text{and fixed pairs in }B_{h+1},\\
 d=2h   & A_0,\ldots,A_{h-1}
        &\text{and an alternating matrix }Q\text{ at level }h .
\end{array}
\]
For $d=0$ only $Q$ on $B_0$ occurs.

Keep the Schur complement on unused positions. A regular selection
uses equally many positions at complementary levels. Each selected
rectangular subblock between two distinct such levels is therefore
square and regular, and the inverse of the corresponding alternating
block still has only off-diagonal blocks. Elimination preserves the
level-sum rule. In an extension the number at level $i$ equals that
at $d-i$, which equals that at $i+1$ for $0\le i<d$ by pairing
records. Since exactly two singletons are used, the count at each
level is two. We must therefore find two distinct indices $J_i$
per list satisfying
\begin{equation}\label{bl:route}
 D_i=A_i[J_i,J_{i+1}],\qquad \det D_i\ne0
 \quad\text{for each rectangular block}.
\end{equation}
The last two indices must be a fixed pair for odd $d$, or a contact
of $Q$ for even $d$. These conditions suffice by the same block
decomposition. On success set
\begin{equation}\label{bl:strip}
 A_i\gets A_i-A_i[:,J_{i+1}]D_i^{-1}A_i[J_i,:] .
\end{equation}
In the even case perform the corresponding update of $Q$ with
$J_h$ on both sides. These are exactly the Schur updates, retaining
zero rows and columns at the eliminated indices. Mark $J_0$ consumed.

\subsection{A single sweep through the last list}\label{bl:sweep}

For the proof attach formal vectors $v_u$ to the list indices. Start
with different coordinate unit vectors at the unused singletons,
zero at consumed ones. For a column $c$ of $A_i$ attach to its
index in $B_{i+1}$ the vector
\[
 V(c)=\sum_{u\in B_i}X_{iu}c_u v_u .
\]
Use a fresh set of independent variables at each step, shared by
all columns of that step. Reinterpret the vectors by this formula
on the current matrices after each extension. A nonzero vector will
be called live. By coefficients of $X_{iu}$ and $X_{iu}X_{iv}$,
\begin{equation}\label{bl:formal}
\begin{aligned}
 V(c)\ne0
 &\iff \exists\,u\quad c_u\ne0,\ v_u\ne0,\\
 V(c)\wedge V(c')\ne0
 &\iff \exists\,u,v\quad c_u c'_v-c_v c'_u\ne0,\
                            v_u\wedge v_v\ne0 .
\end{aligned}
\end{equation}
In the second line unordered pairs have distinct monomials even in
characteristic two. Independence at the last list is therefore
equivalent to the existence of the preceding choices in
\eqref{bl:route}. No formal vector is computed.

\paragraph{Comparing two indices.}
Give distinct colors to the indices in each list initially.
Maintain the implication that live indices of one color have
proportional formal vectors. On a pair with a dead member or equal
colors return failure. Two live singletons of different colors
succeed. In every other case inspect the rows of the two columns
on the preceding list, ignoring dead rows. Use $w_j$ for the two
entries at row $j$.
\begin{enumerate}
\item Find the first nonzero row $\alpha$, the first nonzero row
$\beta$ of color different from $\alpha$, and the first row
$\eta$ with $w_\eta$ independent of $w_\alpha$. If any is absent,
fail and unite the colors of the two indices being compared.
\item If $w_\alpha,w_\beta$ are independent, propose $\alpha,\beta$.
Otherwise propose $\alpha,\eta$ if their colors differ, and
$\beta,\eta$ if they do not.
\item Compare the proposed pair recursively on the preceding list.
On success append the two current indices to the returned choices.
On failure the proposed colors have merged. Retry from the first
step.
\end{enumerate}
The proposed rows have different colors and a nonzero minor,
since in the last case $w_\beta$ is a nonzero multiple of
$w_\alpha$. Failure in the first step means that the live rows
have numerical rank at most one or that all nonzero ones have one
color. By \eqref{bl:formal} the two columns are dependent. Merging
is valid by transitivity of proportionality for nonzero vectors.
Induction on the list and the decreasing number of colors proves
termination and correctness.

\paragraph{Persistence under an extension.}
At each list we claim that live indices can only be lost, independent
pairs can only be lost, and an index still live was previously
independent of \emph{each} of the two indices just chosen there.
These facts hold on $B_0$ by deletion. At the next step write $e,f$
for the two chosen rows, $p,q$ for the chosen columns. Each column
is updated by
\[
 c'_u=c_u-\lambda_u c_e-\mu_u c_f,\qquad
 (\lambda_u,\mu_u)=(p_u,q_u)
                \begin{pmatrix}p_e&q_e\\p_f&q_f\end{pmatrix}^{-1}.
\]
If $c$ was dead, all three entries on the right vanish for every
surviving row $u$. If rows $u,v$ are independent afterwards, then
before the update $u,v,e,f$ were pairwise independent as formal
vectors, by induction and the successful comparison. Any two
formerly dependent columns had numerical rank at most one on these
four rows by \eqref{bl:formal}. Thus their new minor on $u,v$
vanishes. Finally, if $c$ was dependent with $p$, it was numerically
proportional to $p$ on $u,e,f$ for every surviving $u$, since $p$
was nonzero on the pivot rows. The update kills $p$, hence also
$c$ on all such $u$. The same argument with $q$ proves the third
claim. In particular the colors remain valid.

For a surviving row $u$ the update uses only rows at or before $u$
in list order. Indeed express $w_u$ in the chosen pair of rows.
The surviving row had neither of their colors. The last successful
recursive call changed colors only in earlier lists, so the colors
at the proposal suffice.
\begin{itemize}
\item With $\alpha,\beta$ chosen, every surviving row before $\beta$
had $w_u=0$, by the definition of $\beta$.
\item With $\alpha,\eta$ chosen, rows before $\alpha$ were zero and
those before $\eta$ were multiples of $w_\alpha$.
\item With $\beta,\eta$ chosen, $\eta$ had the color of $\alpha$.
Survivors before $\beta$ were zero, and the rows before $\eta$ were
multiples of $w_\beta$.
\end{itemize}

Hence a prefix zero on live rows stays zero on survivors. Maintain
for each column a pointer to its first live nonzero row, or beyond
the list. Recompute liveness in forward list order after each success.
Resume at the pointer itself, skipping dead rows and zeros. No
earlier row needs to be inspected. Existence of the pointer within
the list is exactly the first test of \eqref{bl:formal}.

\paragraph{The stopping test.}
For odd $d$ visit each fixed pair of the last list once. Compare it,
update on success, and continue. A failure persists, and positions
of a successful pair are dead.

For even $d$ visit the rows $x$ of $Q$ once in order. Skip dead rows.
For live $x$ scan all columns $y$ and compare whenever $y$ is live,
$Q_{xy}\ne0$ and the colors differ. On success update and advance
to the next row, since $x$ dies. At completion of a row without
success, $Q_{xy}=0$ for every $y$ independent of $x$. If $x$ stays
live at a later elimination on $e,f$, it was independent of each
of them immediately before that elimination. Thus, assuming the row
condition still holds, $Q_{xe}=Q_{xf}=0$. The whole row stays
unchanged by the Schur correction and its set of independent indices
can only shrink. This proves persistence of the row condition by
induction, even though entries in unfinished rows may become nonzero.
At the end no extension remains. This includes the case $d=0$.

\paragraph{Online costs.}
The number of list indices summed over lists is $O(n)$. A failed
comparison called on two live indices of different colors merges
two colors, and each retry is charged to a merge on the preceding
list. Every successful comparison belongs to a successful extension
and consumes two indices of its list. Thus there are $O(n)$ such
comparisons and retries. Rescanning a full list and rewriting the
color array on every merge costs $O(n^2)$ in all, counting a
matrix entry request for now as one unit. This also covers the final
pair or row scan, including skipped tests, and all pointer movements.
The latter pass each entry at most once and stop at most once per
column per success. Reading the pivot rows and columns to prepare
\eqref{bl:strip} and the central update takes $O(n)$ requests per
success.

For each matrix keep its last materialized entries and two pending
outer products per success since then. Preparing the products uses
the row and column reads just counted and constant work per factor
entry, using the explicit inverse of a two-by-two matrix. Group
consecutive successes in groups of sizes $1,2,3,\ldots$. At the end
of group $b$ apply the pending products by one multiplication per
matrix. A requested entry before materialization is read by adding
its pending products in order. For $u$ successes the read overhead
is $O(\sqrt{1+u})$ per request and there are $O(\sqrt u)$ completed
groups. In a matrix with larger side $w$ every success consumes two
positions on that side. Thus $b(b+1)/2\le u\le w/2$ for a completed
group, and its inner dimension $2b$ costs $\preceq w^2$ by
Lemma~\ref{alg:mm}. The sum of these squares is $O(n^2)$ since each
list participates in at most two matrices.

At the requested limit one can stop immediately after the success.
No final materialization is needed. Reading the selected records,
decoding their final exits and writing the answer take $O(n)$ time
using the saved supports. Since an initial shortest augmentation
exists, the empty selection can be extended. Exhaustion therefore
occurs only after a positive gain, and the argument of
Section~\ref{bl:root} proves blocking on exhaustion. This proves
Lemma~\ref{bl:phase}.

\subsection{The cost of repeated phases}\label{bl:total}
\begin{proof}[Proof of Theorem~\ref{bl:maximum}]
Use short phases for $d^2\le n$ with the remaining allowance as the
limit. For $d^2>n$ take just the one shortest augmentation. At each
phase end pivot once, omit the new singletons and combine the pair
sets by symmetric difference. Checking the allowance before each
search includes the case $G=0$. Correctness follows from the phase
invariant and the improvement test at the start of the section.

Index the successful phases by $i$. Let $d_i$ be the distance,
$u_i$ the gain of the phase and $r_i=\sum_{j\ge i}u_j$. Relative
to the start of phase $i$ the final answer adds $2r_i$ new
singletons and flips at most $|I|$ pairs. Refinement gives
$d_i r_i\le |I|$, so
\begin{equation}\label{bl:harmonic}
 \sum_i d_i u_i\le |I|\sum_i\frac{u_i}{r_i}
 \le |I|\sum_{j=1}^g\frac1j=O(n\log(2+n)).
\end{equation}
The second inequality uses the disjoint intervals of integers
$(r_i-u_i,r_i]$. Short distances are distinct by blocking and
\eqref{bl:length}. At the first long distance the remaining gain is at
most $\sqrt n$. There are thus $O(\sqrt n)$ phases. Moreover,
\[
 \sum_{i\text{ short}}\sqrt{u_i}
 \le \left(\sum_i(1+d_i)u_i\right)^{1/2}
      \left(\sum_{i\text{ short}}\frac1{1+d_i}\right)^{1/2}
 =O(\sqrt n\log(2+n)).
\]
This bounds the searches by $\preceq n^{5/2}$, including the last
possible failure. The pivot widths $b_i=2(1+d_i)u_i$ sum to
$O(n\log(2+n))$. By Lemma~\ref{alg:mm}, using a width-$b$ pivot
implementation of cost
\[
              \preceq n^2+\min\{n^{3/2}b,\ n^{7/4}\sqrt b\},
\]
the first bound on pivot costs also gives $\preceq n^{5/2}$ in all.
All masks may be scanned in full when composing the answer of a phase.

For the other estimate on the very same run use
$\sum_i\sqrt{u_i}\le g$ and at most $g$ positive phases. The searches
cost $\preceq n^2(1+g)$. In the second pivot estimate,
$\sum_i\sqrt{b_i}\le\sqrt{g\sum_i b_i}$, giving the additional term
$\preceq n^{9/4}\sqrt g$. Empty sums when $g=0$ leave only the initial
test. Neither estimate requires predicting $g$.
\end{proof}

\begin{corollary}[A support threshold]\label{bl:stop}
One may also stop when the current pair set relative to the original
input has size at least $B$, where $1\le B\le n$, testing after each
phase. If the final pair set has size $k$, the cost to this stop, to
the gain cap or to exhaustion is
$\preceq n^2(\sqrt{B+k}+\sqrt g)$.
\end{corollary}
\begin{proof}
At the start of each phase the current pair set has size less than
$B$, so $d_i r_i\le B+k$ by comparison with the actual final answer.
This replaces $|I|$ in \eqref{bl:harmonic}. Put $\tau=\sqrt{B+k}$.
There are at most $1+\tau$ short phases of distance at most $\tau$,
and from the first distance greater than $\tau$ the remaining gain
is at most $\tau$. The long phases number at most
$(B+k)/\sqrt n=O(\tau)$ even if $\tau>\sqrt n$. The same
Cauchy--Schwarz calculation with weights $d_i$ on the positive short
distances gives $O(\tau\log(2+n))$. The possible zero-distance phase
costs $\preceq n^2\sqrt{1+g}$. The pivots cost at most
$\preceq n^2\tau+n^{3/2}(B+k+g)$ by the first width bound, as
required since $g\le n$ and $B+k\le 2n$.

One can also interrupt a positive short phase at the first success
for which $d_i u_i\ge 2B$. Its decoded choice flips at least $2B$
pairs at that phase, so after cancellations the total still reaches
$B$. This phase is then the last one. No strict increase of distance
is used after an interrupted phase.
\end{proof}

\begin{corollary}[Only singletons]\label{bl:singleton}
On a materialized alternating matrix of order at most $n$, one can
select a regular principal submatrix of size $2u$, where
$2u=\min(2a,\rank K)$ for any nonnegative integer cap $a$, in time
$\preceq n^2\sqrt{1+u}$. After selection below the cap the residual
Schur complement is zero.
\end{corollary}
\begin{proof}
Use the even sweep with $d=0$ and stop on attaining $a$ successes.
It tests ordinary entries for zero and uses rank-two Schur corrections.
If it finishes earlier, all remaining entries are zero by the row
invariant. Each success removes two from the rank and uses a regular
two-axis pivot, proving the formula.

Alternatively for cost $\preceq n^{9/4}$, use
Lemma~\ref{alg:mm} to find the rank. In the fixed index order,
principal prefix ranks start at zero and increase by zero or two,
by alternation and addition of one row and column. Binary search
finds a prefix of rank $2u$. Take indices of a column basis there.
The corresponding rows span all rows by skew symmetry, so the
restriction to these rows still has rank $2u$ on the basis columns.
This also gives the required principal submatrix.
\end{proof}

Using the second method and the corresponding pivot at distance
zero in Corollary~\ref{bl:stop} permits replacing $\sqrt g$ in that
bound by $n^{1/4}$. Indeed all positive phases use a total pivot
width at most $4\sum_i d_i u_i$.

\section{The response to one source and the motion of prices}
\label{sec:motion}

We now construct the price operations used in
Section~\ref{sc:scale}. The first step is static. It will also
be used to organize the unweighted searches inside a branch.
There is no requirement of a neutral-free instance in this section.

\subsection{A decomposition into hyperplanes}

A part $i$ has a hub $h_i$ and at least one other coordinate,
called an arm. A choice uses no axis or the two axes $h_i,u$
for one of its arms $u$. A two-axis part is an ordinary pair.
Let $A$ be an alternating contact matrix on the $a$ axes, with
zero blocks within parts. A source has a row $c^{\mathsf T}$
into these axes. For a choice $S$ list its chosen pairs and
prepend the source. The odd cofactor column of Lemma~\ref{alg:pf}
has source component $a_S=\Pf A[V(S)]$ and internal component
$w_S=L_S c$, extended by zeros. In particular the empty choice
gives $(1,0)$. Put $W=\Span_S w_S$. One can drop a contact
within a two-axis part here. Its terms just add multiples of
responses omitting that part, leaving the span unchanged.

\begin{lemma}[One source]\label{alg:move}
The parts can be partitioned into unreached parts, parts reached
only at the hub, and disjoint groups $G$ with nonzero forms $f_G$,
such that, with each summand supported on its own axes,
\begin{equation}\label{eq:groups}
 W=\bigoplus_{\text{hub only }i}\langle h_i\rangle
               \ \oplus\ \bigoplus_G\ker f_G^{\mathsf T}.
\end{equation}
Different summands are orthogonal for $A$ and each is orthogonal
to all unreached axes. The source vanishes on the summands and
on unreached axes. Inside $G$ alone the responses to $f_G$
span its whole hyperplane. We call such a group saturated.
A hub-only ordinary pair also counts as a saturated group.
If all contacts have price sum zero, including those to the
source, the defining form of each group is supported at one price.

The decomposition and forms take $O(a^2+1)$ field operations
and $\widetilde O(1+a^2)$ operations in all. For a distinguished
part with $a-b$ axes the latter bound improves to
$\widetilde O((1+a)(1+b))$ when its zero block is implicit.
Appending $s$ ordinary pairs $(a_j,t_j)$ with $a_j$ touching
only the source, $t_j$ only the old axes, and the source touching
all $a_j$ with entry $1$ and no other axis, costs
$\widetilde O((1+a)(1+a+s))$ in total.
\end{lemma}

\begin{proof}
We first prove a containment test, then existence of the
decomposition, and finally give the deterministic scan finding it.
The intervening indeterminates occur only in the proof.

\paragraph{Containment.}
Suppose a direct sum $V$ satisfies the stated orthogonalities,
and in every choice the selected subspace of each reached
part or group meets its proposed summand in codimension
at most one within that selected subspace. This applies both
to a hyperplane and to a single hub. Then $W\subseteq V$.
Indeed, for each of the $k$ codimension-one intersections,
its dimension is odd, so the restricted alternating form has
a nonzero radical vector. These vectors and the source axis
span a space of dimension $k+1$ orthogonal to all intersections
and to all selected unreached axes. The remaining $k$ directions
can impose at most $k$ more equations, leaving a nonzero kernel
vector. If the odd cofactor is nonzero the kernel is a line,
so its internal component belongs to $V$ as required.

\paragraph{A generating identity.}
For each potential pair $\alpha=(h_i,u)$ put
$J_\alpha=u h_i^{\mathsf T}-h_i u^{\mathsf T}$ in unit-vector
notation. Over the rational function field of independent
$x_\alpha$ put
\[
 L=\sum_\alpha x_\alpha J_\alpha,\quad B=-A,\quad
 M=(I-LB)^{-1},\quad P=BM,\quad w=MLc,\quad y=c+Bw .
\]
The inverse exists at the origin. We have
$M=I+LP$, $y=M^{\mathsf T}c$ and $w=Ly$.
The matrix $P$ is alternating, since for $v=(I-LB)r$,
$v^{\mathsf T}Pv=(r-LBr)^{\mathsf T}Br=0$.
Also $ML=L+LPL$ is alternating. Set
$\Psi=\sum_S a_S x^S$ and $\mathcal W=\sum_S w_S x^S$,
where $x^S$ is the product for the chosen pairs. Then
\begin{equation}\label{eq:gen}
        \mathcal W=L(\Psi c+B\mathcal W)=\Psi w .
\end{equation}
In fact appending an axis $j$ to the odd list for $S$ gives
Pfaffian $(a_Sc+Bw_S)_j$. For an allowed new pair, applying
$J_\alpha$ to this vector places the two signed cofactors at
its ends. This proves the coefficient identity for allowed
monomials. Repeating an axis in an appended list gives zero.
For two different arms of the same hub the only remaining
terms both lie at that hub and cancel by switching the two
arms in the list. All other disallowed coefficients are zero.
Since $\Psi$ has constant term one, the second equality follows.
A constant row annihilates $w$ exactly when it annihilates $W$.

\paragraph{Identifying the reached spaces.}
Here subscripts on vectors may denote restriction to a part.
Call a part unreached if $y_i=0$, and hub only if $y_i\ne0$
but $y(h_i)=0$. On the remaining parts make an undirected
graph, joining distinct parts if they have pairs $\alpha,\beta$
with
\begin{equation}\label{eq:link}
                  y^{\mathsf T}J_\alpha P J_\beta y\ne0 .
\end{equation}
The criterion is symmetric up to sign. Use the connected
components as groups. Define $Z$ as the direct sum of the
hub-only lines and $\ker y_G^{\mathsf T}$ on the groups.
The following first and mixed derivatives are formal derivatives
in independent variables, valid in every characteristic,
\begin{align*}
 \partial_\alpha w&=M J_\alpha y,&
 \partial_\alpha y&=P J_\alpha y,&
 \partial_\alpha P&=P J_\alpha P,\\
 \partial_\alpha\partial_\beta w&=M C_{\alpha\beta},&
 \partial_\alpha\partial_\beta y&=P C_{\alpha\beta},&
 C_{\alpha\beta}&=(J_\alpha P J_\beta+J_\beta P J_\alpha)y .
\end{align*}
The columns $J_\alpha y$ span the hub-only line or the
individual hyperplane $\ker y_i^{\mathsf T}$ in each reached
part. Modulo the individual hyperplanes, evaluate a mixed
column along an edge by the two forms $y_i,y_j$. It gives
a nonzero multiple of the difference of two unit columns.
Such differences along a spanning tree generate the space
of vectors of sum zero. Thus the first columns and these
mixed columns span $Z$. By~\eqref{eq:gen} their images under
$M$ belong to the scalar extension of $W$, since any constant
annihilator also annihilates all the derivatives.

For $\beta$ outside $G$, the restriction
$(P J_\beta y)_G$ is proportional to $y_G$. To see this, first
fix one part $i$ in $G$. If $\beta$ belongs to another group,
use the absence of an edge in~\eqref{eq:link}. For a hub-only
part the derivative of its identically zero hub coordinate
against every $\alpha$ in $i$ vanishes, and $J_\beta y$ is
on that hub. For an unreached part $J_\beta y=0$. Thus
$(P J_\beta y)_i=d_i y_i$.
If $i,k$ share an edge, take $\alpha$ on its $k$ side witnessing
the edge. Differentiate the last equality with respect to
$x_\alpha$ and reduce modulo $\langle y_i\rangle$. This gives
\[
 d_i(PJ_\alpha y)_i
   \equiv d_k(PJ_\alpha y)_i+(P J_\beta P J_\alpha y)_i .
\]
The last term is proportional to $y_i$. For another group apply
the partwise proportionality in reverse to $(P J_\alpha y)$ on
the part of $\beta$. For a hub-only part $J_\beta\partial_\alpha y$
is on its hub, and if $J_\beta y$ vanishes identically its
derivative is zero. The edge says that $(P J_\alpha y)_i$ is
not proportional to $y_i$. Hence $d_i=d_k$, proving the assertion.

Differentiate the resulting proportionality once more in
variables outside $G$. Since the first derivatives there are
also proportional, the mixed columns give
\[
 P_{G,\overline G}Z_{\overline G}\subseteq\langle y_G\rangle .
\]
The identically zero unreached coordinates and hub-only hub
coordinates of $y$ likewise have zero first and mixed derivatives,
so $PZ$ vanishes there. As $M_{GG}$ is the identity at the
origin, put $v_G=M_{GG}^{-\mathsf T}y_G$. Then
$M_{GG}Z_G=\ker v_G^{\mathsf T}$ and $L_G y_G$ belongs to this
kernel, since
\[
 v_G^{\mathsf T}L_G y_G
     =v_G^{\mathsf T}(L_G+L_G P_{GG} L_G)v_G=0 .
\]
Here $L_G$ denotes the diagonal block of $L$. Using $M=I+LP$
and the cross inclusion just proved shows that $MZ$ is contained
in the direct sum of these new kernels and the hub-only lines.
Dimensions agree, so equality holds. Also $w=Ly$ belongs to
this sum.

For $u=Mx$ supported on just one summand, $x\in Z$, we have
$Bu=Px$. This vanishes on unreached axes and on hub-only hubs.
For a different group $G$, $u_G=0$ implies
$x_G=-L_G(Bu)_G$, hence
\[
         M_{GG}^{\mathsf T}(Bu)_G
                    =P_{G,\overline G}x_{\overline G}
                    \in\langle y_G\rangle .
\]
Thus $Bu$ annihilates that group's new hyperplane. The source
annihilates $MZ$ by $c^{\mathsf T}M=y^{\mathsf T}$ and vanishes on
unreached axes by $c=y-Bw$. The containment test now shows that
the scalar extension of $W$ equals $MZ$.

Ranks of all coordinate projections of the original span are
unchanged by field extension. Since the sum of the projection
dimensions equals the dimension, the direct sum descends to
$\mathbb F$. Choose defining forms $f_G$ there. Restrict
$w=L(c+Bw)$ to $G$. The input from the source and the other
summands is a multiple of $f_G$ by the proved orthogonalities,
and the multiple is nonzero since $w_G$ is not identically zero.
Consequently $w_G$ is a nonzero rational multiple of the vector
obtained by the same construction inside $G$ with source $f_G$.
The constant annihilators coincide, giving internal saturation.
Finally, with zero-sum contacts each nonzero entry of an individual
odd response has the price equal to the total price of all chosen
axes including the source, since the rest are matched. Thus $W$
is graded by price and a missing dimension of a hyperplane occurs
at just one price.

\paragraph{The scan over the input field.}
We need not determine the preceding rational functions. Keep a
list of confirmed directions starting with the source axis.
The pairing in this scan uses the augmented matrix with that
axis first. Maintain temporary groups of two kinds.
A full group keeps a single passive original axis $b$, with a
confirmed direction or a candidate at every other position.
A group of the second kind consists of just one part. It has
a direction only at its hub. All its arms are passive and one
of them is designated $b$.
Each group has a parent, the earliest outside confirmed direction
touching its $b$. It precedes all confirmations in that group.
Parent paths lead to the source. Candidates start as unit columns.

Whenever a direction is confirmed, including the initial source,
activate every as yet unreached part it touches. If it touches the
hub, start a full group with that hub passive. Otherwise start
the second kind with any first touched arm as $b$. Take a
candidate $y$, and look for its earliest outside confirmed
contact $x$. If there is none, confirm it. Otherwise follow the
parent paths from the source to the two groups and let $C$ be
their last common group, possibly the source. At $C$ the two
directions used are the parents of the next groups, or the end
directions themselves if the paths end there.
\begin{enumerate}[label=(\arabic*)]
\item If the two directions differ, combine $C$ and both
suffixes into a full group, retaining $C$'s passive axis and
parent.
\item If the directions agree, combine the suffixes excluding
$C$, keeping the designated passive $b$ of one first group
and the common parent. If a suffix is empty, its end is $x$.
In exactly this case, even for just one group below it, replace
the candidate by
\begin{equation}\label{eq:scan}
                      y\ \longleftarrow\
                    y-\frac{A[x,y]}{A[x,b]}\,b .
\end{equation}
Here $A$ includes the source for the purposes of pairing.
\end{enumerate}
In the resulting full group put every formerly passive axis
except the one retained on the candidate list, including the
other arms of a group of the second kind. Continue with the
same $y$. Confirmed
directions never change.

\paragraph{Why the scan works.}
Fix an existing decomposition from the first part of the proof,
calling its summands the true components. Inductively the
confirmed list lies in the sum of the source and the true
response space, confirmations in different temporary groups
are orthogonal, and each activated group is contained in one
true component. No unreached part of the true decomposition
can be activated. A true hub-only part is started in the
second way and its hub cannot collide with an outside direction,
by orthogonality. Such a part cannot be absorbed into a group
through a branching point either, since it supplies just one
direction.

Whenever a parent path enters a true hyperplane component $G$
from outside, the entering direction pairs on $G$ by a
nonzero multiple of $f_G$. Two such directions touch each
other's designated passive axes. Earliest contact forces them
to be the same direction $p_G$. A parent path uses increasing
confirmation times, so it cannot leave $G$ and reenter it.
All confirmations inside $G$ occur after $p_G$.

Suppose $y$ is in $G$. If $f_G^{\mathsf T}y\ne0$, then $p_G$
is its first collision. Rule (2) with the empty suffix at $p_G$
performs~\eqref{eq:scan}, making $f_G^{\mathsf T}y=0$.
If $f_G^{\mathsf T}y=0$, collisions occur only within $G$.
Even if the common group lies outside $G$, its direction
on both paths is $p_G$, so the merge stays inside $G$.
In this case, when~\eqref{eq:scan} is applied at an internal
$x$, its $b$ was untouched by the earlier $p_G$, hence is in
$\ker f_G^{\mathsf T}$ as well. This proves the induction for
the candidate. The merging rules preserve earliest parents
on retained axes. Such a parent precedes every confirmation
in the merged group, by the parent paths. New confirmations
are orthogonal to all earlier ones outside their group by the
test itself.

During~\eqref{eq:scan} no earlier direction than $x$ touches
$b$, so a scan cursor can continue forward. The parent of the
group of $y$ after this replacement is $x$. Later mergers can
only keep that parent or move it earlier. Another replacement
would require a collision with the parent itself, which has
already been passed. Hence each final direction has at most
two entries. Its primary position is its starting axis. The
subtracted axis, if any, is still passive or confirmed later.
Placing remaining passive axes last gives a unit triangular
basis. In a final full group, give its last passive axis
value one and read the relations $f(y)=\rho f(b)$ in reverse
confirmation order for directions $e_y-\rho b$, using zero
for unchanged directions. This recovers the defining row.
On termination the containment test applied to the output of
the scan gives the reverse inclusion of $W$ in the confirmed
span. Internal saturation follows by the restriction argument
following~\eqref{eq:gen}, which used just the orthogonalities
and surjection onto each summand.

\paragraph{Running time.}
There are $O(a)$ confirmations, replacements and group reductions.
A pairing uses at most four entries and constant additional work.
One scan of the confirmed list per candidate and one scan for new
parts per confirmation suffice. Tracing the two parent paths,
forming a merge and changing all group labels can each be done
in $O(a)$ operations. This proves the dense estimate.

For the distinguished part keep two confirmation lists, one for
all directions and a second omitting those with primary position
in that part. Its own candidates need only scan the second list,
since all its primary positions remain in the same group.
Its confirmations need only test outside axes for activation.
There are $O(b+1)$ groups, so even explicit tracing of paths
costs $O(1+b)$ per collision. One can change memberships only
on the smaller lists when joining groups, each label then moving
at most $O(\log(2+a))$ times. The designated passive index is
independent of the name of the retained list. This gives the
claimed bound without inspecting the large zero block.

For the appended pairs first activate all of them and confirm
all $t_j$ before processing old candidates. There is no need
to compare two $t$ positions. Scan the old axes on each such
confirmation. If an $a_j$ later becomes a candidate its group
has parent the source and a retained passive $a_k$. The first
collision replaces it by $a_j-a_k$, which has no other contact
and can be confirmed immediately. Indeed groups with an appended
pair have the source as earliest entering parent and the
distinguished passive at that entrance is an $a$ position.
This follows from the two merge rules, since distinct directions
at the source are impossible. Each of the $O(a)$ old candidates
scans at most $O(a+s)$ directions. For group management trace
both paths upwards alternately, marking each visited group
with the side and stopping at the first common one. If one side
reaches the root, continue on the other. The number of visits
is at most twice the sum of the distances to the common group
plus a constant. Indeed any steps above that group on one
side occur while the other is still below it. Recover the
two suffixes from the traces. Except for a bounded number of
visits per collision the steps are paid by the decrease in
the number of groups. Clear marks only on the traced lists.
Together with small-to-large relabeling this proves the stated
time. If the original axes are the only ones of interest,
projection of this response space gives
$\Span_{j,S}\{L_S c_j\}$, where $c_j$ is the transpose of the
row from $t_j$. In fact a test on old axes requires exactly one
appended pair since its $a_j$ can only match the source.
\end{proof}

\subsection{Changing a source price}

Use the price forest of Definition~\ref{sc:forest}, for now with
a single external source $o$ and no other singleton. Its physical
row is fixed and is expressed in the current top basis. It has
a price compatible with every nonzero entry. All axes in one
top part have prices of the same parity.

\begin{lemma}[One-source motion]\label{alg:flow}
The source price can be decreased through any prescribed
nonnegative integral duration $b$, leaving a valid forest,
unchanged physical pair fees and the same physical contact
problem. For each nonzero contribution from an old to a new
coordinate in either direction the price at the receiving end
is at most the old price in that direction plus $b$.
In particular the minimum price seen by a fixed test row changes
by at most $b$. Only branches present at the start can open.
The number of activations, openings, mergers counted by children
absorbed, and switches from shortening to lengthening is $O(a)$
for $a$ axes.
\end{lemma}

\begin{proof}
Use the one-source scan on the zero-sum contacts at the root.
The source itself will be called active. Leave unreached parts
fixed and perform the following operations.
\begin{itemize}
\item For a saturated group of several parts, normalize its
form at a nonzero position, take that position as hub and
perform the fan~\eqref{sc:fan}. Its other positions now span
the hyperplane. Start a new branch, raising the hub price and
lowering the others at unit speed.
\item If the saturated group consists of one positive branch,
retain its hub and continue that branch with the indicated
fan correction. Indeed the defining form cannot vanish on
the old hub, since the one-part responses would then be
confined to its line, too small for a hyperplane of this part.
For an ordinary pair use either nonzero position of the form
as hub, making just a leaf basis and price change.
\item Shorten a positive branch reached only at the hub.
Its hub price falls and all others rise. For a hub-only
ordinary pair use the other axis as the rising hub.
\end{itemize}
Call falling directions active and rising ones opposite. All
fan changes use only axes of equal current price. A new branch
has full span by the internal saturation in Lemma~\ref{alg:move}
and Lemma~\ref{sc:response}. Changes on an old branch preserve
fullness by the observations following Lemma~\ref{sc:neutral}.
An internal contact of a leaf remains legal since its price sum
does not change.

Zero-sum contacts follow the parity of the source through every
activation. Between different resulting parts there is no
zero-sum contact of two active directions or of an active and
an unreached direction, by~\eqref{eq:groups}. The same holds
for contacts with the source in these roles. A nonzero contact
of the first kind has slack at least two and of the second
kind at least one. Travel to the first of the prescribed end,
the vanishing of a shortened length, half a slack of the first
kind, or a slack of the second kind. Use full contact entries
for this last calculation. This advances by a positive integer.
At the end open all zero-length branches, undoing their fans,
before doing any next scan. This rule preserves the price
inequalities everywhere. On a constant-basis interval each
individual price changes by at most the duration, while at
changes of basis both maps preserve the filtration. Composition
gives the two price inequalities in the statement. For a test
row apply them in both directions to an axis of minimum
nonzero price.

\paragraph{Persistence.}
After the fan operations at the left endpoint of a positive
interval, draw an arrow from each active axis to any other
part where it touches an opposite axis at price sum zero.
From the source, allow continuation along any active axis of
a reached part. Every moving part is reached this way. Otherwise
retain the active spaces of the reachable parts alone, declaring
the rest unreached. They satisfy the containment test in the
proof of Lemma~\ref{alg:move} for the choices just \emph{before}
the fans. Indeed a hyperplane cuts every choice in codimension
at most one, and the line of a shortening hub also does so since
an input pair there contains the hub. The required zero
contacts to the remaining parts follow from active orthogonality
and absence of outgoing arrows. The containment would contradict
the actual span. All the arrows persist through the open interval.

The responses in that open interval project onto all the active
coordinates. For an active target choose a shortest directed
route to its part. At each intervening part take the arrival
opposite axis and the departure active one. At the target take
the arrival and the specified active axis. Each is an allowed
pair, since one member is the hub. Leave the target unmatched.
There are now equally many active and opposite axes counting
the source. The matrix from the former to the latter is triangular
in route order, with nonzero diagonal. A farther forward entry
would shorten the route. In the open interval there is no
zero-sum active--active or opposite--opposite contact between
parts. Hence the corresponding cofactor is nonzero, and the
only other active entries in its column belong to parts of
smaller distance. This proves surjectivity by triangularity.

The following endpoint version matters when several branches
open at once. Take a nonzero test on the old active coordinates
at one price, give the test axis the opposite price, and keep
its physical row fixed. In the open interval the test detects
an actual tight input by surjectivity and graded substitution.
As the active price falls, increase the test price by the
same amount. Its sum with the source price stays constant.
The same physical input therefore remains regular and tight
at the right endpoint. Undoing the fans on opening preserves
admissibility of the test. On a surviving part the test reads
the same coordinates. On an opening branch the old active
coordinate was the hub, so at equality its read is now the
equal-price part of the fan row at the base. The strictly
higher entries cannot enter a zero-sum test. The response
space is graded, hence these combined reads are still onto
at the endpoint. This proof uses no putative star at a
branch of zero length.

In particular an extended positive branch cannot subsequently
become unreached or shorten during this motion. Its projection
on all its nonhub positions is onto. If it stays alone we may
continue with its old hub, and after a merger the same reasoning
applies to the new branch. An active ordinary pair remaining
alone can keep the same opposite axis, by the projection onto
its other axis. A shortening part must continue shortening,
open, start extending or merge. Thus only old branches open.
The sum of their child counts is linear. This bounds all
newly exposed parts, first activations and switches, and hence
also all mergers, since each merger of $k\ge2$ parts reduces
their number by $k-1$.
\end{proof}

\begin{lemma}[Long intervals with fixed parts]\label{alg:jump}
With the full contact matrix including internal entries in the
current coordinates, one-source motion through integral time $b$
on $a$ axes costs
$\widetilde O((1+a)^2(1+\min\{a,b\}))$.
One may carry $O(a)$ additional test rows, including rows of an
identity matrix, throughout the computation.
\end{lemma}

\begin{proof}
A maximal interval with no activation, opening, merger or
change of direction can contain many price equalities.
We predict all fan changes for that interval in one scan.
After the initial decomposition take the current time as zero.
Limit the tentative interval by the remaining time and each
shortening length. For each lengthening part $C$, including
ordinary pairs, choose an incoming zero-sum entry from $x_C$
to its hub $h_C$ along a shortest route from the source, as in
Lemma~\ref{alg:flow}. For an active axis $y$ there can be a
further addition from $h_C$ only at
\[
                  \tau_y=(q_y(0)-q_{h_C}(0))/2>0 .
\]
There is no such addition on a shortening hub or an unreached
part. Process these times up to the tentative limit, in increasing
order, breaking ties by increasing distance from the source in
the chosen route tree. With $K$ the full table at time zero
predict the new column at that time by
\begin{equation}\label{eq:predict}
  y\ \longleftarrow\ y-
     \frac{K[x_C(\tau_y),y]}{K[x_C(0),h_C]}\,h_C .
\end{equation}
The numerator uses any simultaneous change at the predecessor
first. The denominator stays nonzero. An earlier change at
$x_C$ could only add a rising axis, which has strictly positive
price sum with $h_C$ at any positive time. At the instant of
the addition this sum would have to be zero for it to alter
the specified contact. Thus~\eqref{eq:predict} is forced if
the structure stays fixed, since the two active positions
must be orthogonal at equality.

Scan each pair of different parts for active--active and
active--unreached contacts, including the source. Each price
sum declines at rate two or one. At its unique positive zero
time in range evaluate the entry \emph{after} any predicted
additions for that time. Each of the two columns is the sum
of at most two original columns, so this takes constant time.
Stop at the earliest time with nonzero resulting contact,
or the tentative limit. Apply in bulk only additions strictly
before the stop, advance to the stop, open vanishing branches
and, if necessary, scan anew.

To verify this procedure, between the listed times every
decreasing constraint stays nonnegative until its zero.
The predicted changes are equal-price basis changes, so preserve
all the inequalities. A contact whose sum has already passed
zero cannot be created. If the tested entries vanish, the
required orthogonality and the chosen incoming edges persist.
This suffices to continue by the containment and directed-route
arguments of Lemma~\ref{alg:flow}. At a nonterminal stop other
than an opening the fixed structure would force the very
changes~\eqref{eq:predict} that failed the test. Thus a structural
event occurs.

The scans, the route tree, the sorted predictions and the actual
congruence take $\widetilde O((1+a)^2)$ per interval. At each
simultaneous change use one hub per disjoint part, first adding
its row to the indicated rows with the computed coefficients,
then doing the corresponding column additions. The same loops
apply to any extra rows. There are $O(1+\min\{a,b\})$ intervals
by integrality and Lemma~\ref{alg:flow}. This proves the bound
without iteration proportional to a large numerical length.
\end{proof}

\subsection{Reading all minimum test prices at once}

\begin{lemma}[Source and tests]\label{alg:gauge}
Give the source initial price $-t_0$, move it to $-t$,
$t\ge t_0$, and consider a fixed external test row $\ell$,
possibly with a direct entry to the source. For each regular
selection with source and test, charge the sum of the
\emph{physical pair fees}, that is, sums of the two leaf
prices for each chosen pair. Let $\rho_\ell$ be the minimum,
with empty minimum $+\infty$. Express the test on the current
top axes and the source and put
\[
      g_\ell(t)=\min_{j:\ell_j(t)\ne0}\bigl(t+q_j(t)\bigr).
\]
The source contributes zero if the direct entry is nonzero.
Then
\begin{equation}\label{eq:testminimum}
   \min\{\rho_\ell,g_\ell(t_0)+t-t_0\}
                  \ \le\ g_\ell(t)\ \le\ \rho_\ell .
\end{equation}
Thus a sufficiently long single motion yields the minimum
for every test, including the distinction of an impossible test.
\end{lemma}
\begin{proof}
A zero row needs no test. Otherwise give the test price
$t-g_\ell(t)$. All its entries are admissible, so the bound on
regularity from Lemma~\ref{sc:star} gives the upper inequality
in~\eqref{eq:testminimum}. Between basis changes the minimum is
the lower envelope of lines of slopes zero, one and two. The
value is continuous at changes of basis by the two filtration
inequalities. In an interval $[u,v]$ of fixed basis where
$g_\ell(v)<g_\ell(u)+v-u$, only slope-zero positions can realize
the minimum just before $v$. They are the source itself or
active axes. In the former case the empty selection attains
the bound. In the latter case the endpoint-surjectivity argument
of Lemma~\ref{alg:flow}, applied in the open interval, makes
the test nonzero on some tight choice. In either case the value
equals $\rho_\ell$ and persists to $v$. Once attained it stays
attained by monotonicity. Concatenating intervals proves
\eqref{eq:testminimum}.

Let $B$ bound the sum of absolute physical pair fees and
$Q$ the maximum absolute initial top price on the internal axes.
If $t-t_0>B+Q+|t_0|+1$, a value above $B$ means impossibility
and any smaller or equal value is exact. The upper bounds are
computed by scans, with no guessed stopping digit. For several
test rows carry them as passive measurements and attach cost
$t+q_j(t)$ to the column of readings at $j$. Discard costs
above $B$. At every threshold the span of the columns up to that
threshold is the span of the actual odd columns evaluated by
the tests up to that threshold. Indeed their annihilators agree
by the assertion for every linear combination of the tests.
Sorting and prefix elimination give independent columns in
order by Lemma~\ref{alg:mm}. This last step is optional.
\end{proof}

\subsection{Singletons and individual widths}

We explain precisely how to use one source for several
singletons. All occurrences of $\lambda$ and $\mu$ use the
numerical units of Section~\ref{sc:scale}. The physical prices
of singletons are $-2\lambda_i$.

\begin{lemma}[Moving singletons and finding widths]\label{alg:width}
Given increased numerical prices $\lambda'_i\ge\lambda_i$ satisfying
$\mu_{ij}\ge\lambda'_i+\lambda'_j$ for every pair of singletons,
the physical forest can be moved to those prices. Its top basis
satisfies the shift bounds of Lemma~\ref{alg:flow} for
$b=2\max_i(\lambda'_i-\lambda_i)$. At selected vertices in Rule~3
the individual widths of~\eqref{sc:delta} can all be found by
one trial with passive test rows followed by one actual motion.
The same statement holds on a single site with one or two
singletons and a finite truncation distance. On $a$ axes the
trial and actual movement together cost $\preceq(1+a)^3$, including
$O(a)$ extra rows. The dense implementation of
Theorem~\ref{alg:fastmove} reduces this to $\preceq(1+a)^{5/2}$.
An admissible movement of one numerical unit costs
$\widetilde O((1+a)^2)$.
\end{lemma}

\begin{proof}
Call a singleton axis $x_i$. Temporarily make it an ordinary
pair with a new $s_i$ and give $x_i$ price $b-2\lambda'_i$,
an increase or no change. Give $s_i$ price zero and make it
touch only a common new source $o$, with entry one from $o$
of initial price zero. This is admissible. Lower the price
of $o$ by $b$. As long as each temporary pair is a separate
group, keep $s_i$ as its hub. The source forces this choice,
with no fan change. At elapsed time $u$ the three prices are
\[
              -u,\qquad u,\qquad b-2\lambda'_i-u
             \quad\text{on }o,s_i,x_i .
\]

We claim that no mixed group containing a temporary pair can
be required at $u<b$. At a first such grouping the form of its
hyperplane is proportional to the restriction of the source
by Lemma~\ref{alg:move}, so reads the sum of its $s_i$ positions.
If the group contains just one temporary pair and other parts,
use this form as internal source. A nonzero internal response
must use that pair. Its kernel equation at $x_i$ then says
that the contact row from $x_i$ to the other parts annihilates
all the responses. The row must vanish by saturation. But with
this row zero all responses lie on the $x_i$ line, contradicting
saturation. If at least two temporary pairs are present, a
difference of two $s$ unit vectors belongs to the response
span. Thus some response is nonzero on an $s_i$. On omitting
$s_i$ in its cofactor, the source must match some $s_k$,
$k\ne i$, and no further temporary pair is possible. Removing
that edge gives a regular equality test with the two singletons
$i,k$. By graded substitution in Lemma~\ref{sc:response} an
actual selection passes and
\[
                 2\mu_{ik}+2(b-u)-2\lambda'_i-2\lambda'_k\le0 ,
\]
a contradiction. This proves the claim. At time $b$, after any
openings but before any further grouping, drop the source and
all $s_i$. This gives the stated prices and preserves every
physical condition. Since the actual singletons kept their
own coordinates, the shift bound holds for them too.

For the trial put $b_v=0$ off the selected set, use the specified
finite incident bounds at selected vertices, and put
$z_i=\lambda_i+b_{v(i)}$, $T=2\max_v b_v$. Start the same
temporary construction with $T,z$ for $b,\lambda'$. For each
$i$ attach a test copying the row of $x_i$ on the other singletons
and on real axes, zero on $x_i$, the source and the $s$ positions.
The test rows undergo exactly the changes of coordinates of the
real calculation. Allow all mergers in this \emph{trial} and run
Lemma~\ref{alg:gauge} to its long endpoint. A passing test must
use exactly one temporary pair $s_j,x_j$. For $i=j$ it would
have identical rows. For $i\ne j$ expanding at $s_j$ gives
precisely the two-singleton test. The true minimum test fee
therefore satisfies
\[
 \rho_i=\min_{j\ne i}(2\mu_{ij}+T-2z_j),\qquad
 (\rho_i-T)/2-z_i=\min_{j\ne i}(\mu_{ij}-z_i-z_j).
\]
A negative gap can arise only from two singletons at the
same selected vertex. Indeed, on any path with distinct ends
the incident lengths charged at the ends use disjoint edges
by nonadjacency, and their sum is at most the distance.
For a selected vertex take $b_v$ plus half the minimum of
zero and the computed gaps there. This is exactly
\eqref{sc:delta}, also for one singleton or an infinite
two-singleton minimum. In a site trial use the local physical
problem and the stated truncation distance. Return to the
original table and perform the admissible move just proved.
Lemma~\ref{sc:individual} justifies the truncated use in
successive sites.

The trial has only $O(a)$ tests. Scan the final columns for
each test, without a basis selection. Lemma~\ref{alg:jump}
gives the cubic bound and the unit bound. Both the trial and
the actual movement make a constant number of calls with
$O(a)$ axes and extra rows, which also gives the claimed
dense cost using Theorem~\ref{alg:fastmove}.
\end{proof}

At an upper-band unit move, each selected site can operate on
its own table by the locality argument. If it has $a$ axes, its
bounded number of scans change disjoint groups at a time by at
most one hub per group or a two-axis leaf operation. Applying
these changes to all external rows and to the transpose costs
$\widetilde O(na)$ by explicit loops. The sum over sites is
$\widetilde O(n^2)$. A bound on duration alone gives no such
conclusion for an unrestricted sequence of individual widths,
which is why we used the separate regional calculation
\eqref{sc:regions}.

\section{Fast motion through many equality times}\label{wm:main}

A scan of all pairs of axes at every change in
Lemma~\ref{alg:flow} can cost cubic time. We give a way to reuse
the \emph{order} of the scan. For the next scan we need a
surjection on each old prefix, even when several large parts have
just disappeared. This will let us distinguish the comparisons
that must be made from those already certified by a prefix. We
also give the matrix implementation. In particular, the proof
counts the preparation for openings, the supply of the actual
contact entries during adaptive scans, and the cost of skipping
long stretches of time.

\subsection{Specification}

Use the source and the forest of Lemma~\ref{alg:flow}. Prices,
lengths and time refer to the physical units of
Definition~\ref{sc:forest}. For a positive branch of length $l$
and hub $h$ we may require its fan to be \emph{clipped}, meaning
that in base coordinates
\begin{equation}\label{wm:range}
        f_i\ne0\quad\Longrightarrow\quad q_h\le q_i\le q_h+2l .
\end{equation}
The lower inequality holds for every fan. Require clipping on all
ordinary branches of size less than a supplied threshold, allowing
both the empty and the unrestricted size ranges. Only entry and
exit need satisfy this extra requirement.

We allow a protected part of the forest. Stop the representation at
certain positive branches, called \emph{sealed} in
Lemma~\ref{tl:seal}. Here are exactly the properties needed.
Such a branch has the usual top coordinates, prices and full star,
a known hub and length, and allows changes of this length while it
stays positive. At its current top it allows equal-price additions
of the hub column to arm columns. These changes can be recorded by a
length and an accumulated row of coefficients at the same hub.
Its interior is neither read nor reoriented. No clipping of that row
is required. Depth to the base means the sum of lengths down from
the root, including the indicated branch. In the presence of seals
assume a lower bound $\theta$ such that all their depths to the base
are strictly greater than $\theta$. With no seals take $\theta=+\infty$.

The input gives the top parts and their contact table, with zero
blocks on individual parts. At each available ordinary join we have
the same information on its children, the prices at the join, fan
and length. Leaf data include the two-dimensional basis or the
means of updating it by a two-dimensional column operation. The row
of the source is given in top coordinates. The number of axes,
including the source, is bounded by $n\ge2$.

\begin{theorem}[Fast one-source motion]\label{alg:fastmove}
Let $0\le U\le\theta$ be a finite integer. The motion of
Lemma~\ref{alg:flow} through time $U$ can be performed
deterministically in
\begin{equation}\label{wm:time}
            \preceq n^2\sqrt{1+\min\{n,U\}}
\end{equation}
operations. One can mark the family of temporary pairs and stop just
before the first nontrivial grouping of any one of them, as in Lemma~\ref{alg:width}, returning
the time and the forest there. The time limit takes precedence
over a grouping at that same time. In this version $U$ on the
right of~\eqref{wm:time} can be replaced by the actual elapsed
time $u$.

The output is again in the input representation, with clearance
$\theta-u$. Let $A$ take old top $z$ coordinates to new ones,
including the identity on the source. It is invertible, and with
old prices $q$ and new prices $q'$,
\begin{equation}\label{wm:cost}
 \begin{split}
  A_{ij}\ne0&\ \Longrightarrow\ q'_i\le q_j+u,\\
  (A^{-1})_{ij}\ne0&\ \Longrightarrow\ q_i\le q'_j+u .
 \end{split}
\end{equation}
The algorithm supplies its action $E\mapsto EA^{-1}$ on any
additional table of $O(n)$ test rows within the same bound per
application. It can also transform a separately given full table
by inverse congruence in this bound. Parts of an independent direct
summand with no source contact can be left unchanged, including
their internal records.
\end{theorem}

Here a marked temporary pair has one end touched by the source
and otherwise isolated, as in the construction of
Lemma~\ref{alg:width}. The stopping test will use the final
groups of an equality scan. The theorem makes no charge
proportional to the bit length of $U$. For dimensions $a\le n$
the same construction works at scale $a$. For $r$ additional rows
use $\lceil r/a\rceil$ applications on successive blocks, padding
the last by zeros. All estimates include scalar work on indices,
price sorting, and the actual reads and writes of matrix entries.
We prove the theorem through Section~\ref{wm:finish}, then give its
applications to the several kinds of width and to local repair.

\subsection{A table with delayed outer products}\label{wm:matrix}

Fix
\[
        H=1+\min\{n,U\},\qquad b=\lceil\sqrt H\rceil .
\]
Compute $b$ by testing successive integer squares. We organize
time into $O(H)$ steps. At first one may think of a step as one
integer unit or one level of the initial forest. We will give a
different partition for $U>n$.

\begin{lemma}[Maintaining contacts]\label{wm:batch}
Suppose a table of dimensions $O(n)$ undergoes $O(n)$ changes,
each described by an index $h$, a set $C$ containing $h$, and
a row $r^\top$ supported in $C$, with $r_h=0$. Put
$F=I+e_hr^\top$. The changes on a table $D$ are
\[
                 D\longleftarrow F^{-\top}DF^{-1}
       \qquad\text{or}\qquad
                 D\longleftarrow DF^{-1},
\]
using the first rule throughout on an alternating table and the
second throughout on a table of rows. Entries may also be
increased individually by specified amounts, keeping an alternating
table alternating at the times of the changes. The sets of the
changes split into a constant number of laminar families. At any
one step each axis belongs to only $O(1)$ of the sets used then,
counting multiplicity.

The changes may be chosen adaptively. With $\widetilde O(n^2)$
individual entry queries and increases in all, and with the sets
given by lists when used, the operations cost $\preceq n^2 b$.
The final table is explicit. We may keep the sequence of
transformations and apply it later to a different table in the
same time bound.
\end{lemma}

\begin{proof}
Since $F^{-1}=I-e_hr^\top$, put $w=De_h$ just before a change.
On the table of rows add $-wr^\top$. On the alternating table
add
\[
                        rw^\top-wr^\top .
\]
There is no quadratic term since $D_{hh}=0$. A constant number
of these outer products per change suffices even when the row
is dense on $C$.

Use blocks of $b$ steps. At the beginning of each block store an
explicit table. During the block keep a list of pending outer
products with their actual two factors. In each product one side
is confined to its given set $C$. For each index keep the list of
products in which the index occurs on this side, distinguishing
row from column confinement. A query reads the explicit entry
and evaluates just the summands on its two lists. Their combined
length is $O(b)$. An individual increase changes the explicit entry,
since pending factors keep the values they had when computed.
Obtaining each new $w$ takes $O(nb)$ time. Storing both factors
and registering all memberships costs $O(n)$ per change.
This accounts for all operations so far within the asserted bound.

At a block boundary collect the products according to family and
side, transposing the calculation if needed so that the confined
factor is the column on the left. For the $k$ products of one
collection make the sets intervals. To do so, process them in
nonincreasing size starting with the whole universe as a parent.
Each index has a pointer to the smallest set containing it so far.
The pointer of one member gives the parent of the next set by
laminarity, and a scan of the set updates these pointers. Repeated
equal sets may be chained. Attach each index below its last set
and read the leaves in depth-first order. The work for this
permutation is $\widetilde O(n+nk)$.

Divide the permuted rows into intervals $I$ of at most $b^2$,
all but the last of size $b^2$. Let $k_I$ count products meeting
$I$ on the confined side. A set $C$ meets at most
$2+|C|/b^2$ intervals. Thus
\[
                   \sum_I k_I\le 2k+O(n/b),
\]
since the total size of these sets in the block is $O(nb)$.
The lists in this sum can be filled by appending a product to
all intervals from its first to its last, using the permutation
and its inverse. For each $I$ take the other dimension in pieces
of size $b^2$, and sum the products in batches of $b$. Multiply
matrices of shape $(b^2,b,b^2)$, filling smaller pieces with
zeros. Each such multiplication including copying entries in and
adding entries back costs $\preceq b^4$ by Lemma~\ref{alg:mm}.
The cost for $I$ is therefore $\preceq nb^2(1+k_I/b)$, since
$b^2=O(n)$. The cost for the block is
$\preceq n^2+nbk$ summed over a constant number of collections.
There are $O(1+H/b)=O(b)$ blocks and the sum of their product
counts is $O(n)$. This proves the lemma. For replay, store each
change once with its step, set and row. Recompute $w$ on the
receiving table in the same order.
\end{proof}

\subsection{Preparing the branches that may open}\label{wm:prepare}

Fix the original forest for the duration of this call. At an
ordinary join designate a largest child, using the number of axes.
Order the leaves by a depth-first traversal, putting the designated
child last at each join. Use the two axes of a leaf consecutively.
On cutting the tree we may order the axes of a cut part arbitrarily
within its interval. Each part is an interval, with its largest
child a suffix. Write $a_X$ for the size of a branch $X$ and
$s_X$ for the number of axes outside its largest child. Then
\begin{equation}\label{wm:light}
            \sum_X s_X=O(n\log(2+n)),\qquad
            \sum_X a_Xs_X=O(n^2\log(2+n)).
\end{equation}
Each inclusion of an axis in a child other than the designated
one at least doubles the size going up.

At the beginning, select the first $H$ levels of ordinary positive
branches counted by number of edges, stopping at a seal or a leaf.
Independent summands left unchanged are omitted from this
preparation. This includes every branch that can open. Indeed each
old branch must spend its positive integral length shortening after
its ancestors are gone. Lemma~\ref{alg:flow} shows that no new
branch can open, and a seal cannot reach zero by the clearance
condition. We will require the following priority just on the
selected branches. Among positions where the row of the fan is
nonzero and the base price smallest possible, the hub must be the
\emph{last} in the indicated order.

\begin{lemma}[Choosing the hubs]\label{wm:orient}
The priority can be arranged with no time advance, preserving
the filtration at the exit of each subtree and its fullness.
We can also clip the fans of all selected branches below the
specified size bound. These operations cost $\preceq n^2b$,
including preparation of one table for later openings and a
record of all the basis changes.
\end{lemma}

\begin{proof}
First consider the algebra at one join $X$ with fan $F$, hub $h$
and length $l$. After changing its child bases, express the
old row $f^\top$ in the new child coordinates. Thus if $D$ maps
old child coordinate values to new ones, the row is
$f^\top D^{-1}$. Inductively $D$ and $D^{-1}$ are filtered. The
minimum base price seen by the row is unchanged, say $\alpha$,
since it is the least level at which the functional does not
vanish. Choose the last nonzero position at this price, divide
the row by its nonzero entry there and make it the new fan row.

For a vector $z$ in child coordinates let $P_0(z)$ denote its
base level. After using the old fan and ascending, its level is
\begin{equation}\label{wm:level}
       \max\{P_0(z)-l,\ \alpha+l\ \text{if }f^\top z\ne0\},
\end{equation}
omitting the second argument if the row vanishes. This follows
by first using that $F$ preserves base levels. The same formula
holds for $Dz$ with the new fan, so the displayed change at the
top is filtered in both directions. To clip, drop positions at
base price strictly above $\alpha+2l$. The term $P_0(z)-l$
already dominates $\alpha+l$ whenever a dropped position can
affect the evaluation. Thus~\eqref{wm:level} still gives the same
level. This clipping also leaves the priority unchanged.

The exterior contacts at the join transform by inverse
congruence on the child coordinates. They still have nonnegative
sums, by the entry criterion for a filtered map. Clearing them
before or after the changes gives the same displayed graph in
the respective bases. The total change of $z$ coordinates at
the top is $F'DF^{-1}$, with $F'$ the resulting fan. The change
of $p$ coordinates is its inverse transpose. On equality terms of
responses the effect is exterior substitution by the price-preserving
part of $F'DF^{-1}$. Indeed clearing all internal contacts gives
the display~\eqref{sc:display}, so only this change of basis
remains, and no term of lower price can attain equality. The
price-preserving part is invertible, with inverse the corresponding
part of the inverse change. The new equality responses thus span a
space of the old dimension. They lie in the new star by
Lemma~\ref{sc:star}, which gives fullness. This argument also
applies with the unchanged outputs of the cut parts as inputs.
It proves the induction.

We next implement this choice of rows, including their conversion
from one basis to another. Use two tables as in Lemma~\ref{wm:batch}.
The alternating one, $D_0$, starts with the given top contacts,
including the source and with each self block zero. The other,
$X_0$, starts with $n$ zero rows. Reserve one fresh row for each
selected join, possible since each has at least two children.
Record branch labels and order the selected joins by level, using
a traversal. The following two passes use one step per level in
each direction.

\begin{enumerate}[label=(\roman*)]
\item Descend, undoing old fans. Just before undoing a fan, add
one in its reserved row of $X_0$ at the old hub. The row is
still zero up to this assignment. Multiply on the right by $F$
in both tables and on the left by $F^\top$ in the alternating
one. Thus the row just used is now $f^\top$. In the alternating
table restore the join's stored contacts between children by
individual additions. Indeed its entire self block before this
operation was zero. Each child still has a zero self block.
Successive descents act on all old reserved rows, so at the
bottom each functional has exactly its coordinates in the cut
basis.
\item Ascend. For each join read its reserved row in the current
table. Only changes on descendants affect this read, since all
other joins processed in this pass are disjoint. This gives
precisely the old row expressed in the new child bases, as
required. Read the cross blocks between children from $D_0$ and
store them with the new join record. Compute the new fan and
update prices. Apply this fan by multiplying both tables on the
right by $(F')^{-1}$ and the alternating one on the left by
$(F')^{-\top}$. This time leave the self block in the alternating
table, transformed together with the rest.
\end{enumerate}

Consequently at exit the visible part of $D_0$ is the new root
table, obtained by masking entries within a single top part.
The whole table retains the internal blocks down to the chosen
cut. Undoing a selected fan again gives exactly the cross
blocks between its children before that fan. In particular an
opening will not require making a dense copy of each child's
internal table. At an unprocessed seal or cut part this convention
retains zero below its top. The sequence of right factors in
the two passes applies to arbitrary tests. On a separate full
alternating table apply just the congruences, without any of
the individual restorations.

A join record can use a list of its axes with the child of
each axis, and a table storing just contacts between children.
To read or write all of those entries scan the axes outside
the largest child against all axes of the join, treating a
pair with both ends outside that child only once. For example
use direct arrays for those rows, access the reverse entries
by alternation and test child labels before consulting the
arrays. Also store the reverse index into the list of those
rows for every axis of the join. Thus copying or visiting all
records takes $O(n+\sum_X a_X(1+s_X))$ scalar operations and
table queries. Even an $O(n)$ scan per join for ordering,
selecting a largest child or normalizing the row fits.
By~\eqref{wm:light} the number of queries is
$\widetilde O(n^2)$. Each pass uses a laminar family, disjoint
at a level. Lemma~\ref{wm:batch} proves the bound.
\end{proof}

\subsection{The order to be passed from one scan to the next}
\label{wm:order}

First consider all successive integer times, using a scan only
if a further step is wanted. On reaching an integer time, open
all branches whose length has become zero. If this is the time
limit, stop before any new scan. In every open time interval
between scans the directions with slope $-1$ will be called
active, those with slope $+1$ passive. Unreached parts have
slope zero. A reached part is now of one of two kinds.
\begin{itemize}
\item In a growing part the hub is passive and all arms are active.
We count a reached two-axis part as growing, giving the name hub
to its passive axis. Such a pair has no positive length to store.
\item In a shortening part the hub is active and all arms passive.
Only a positive branch can be of this kind.
\end{itemize}
All references to directions of an old interval use the actual
basis \emph{after} the preceding scan's fan operations. The
source is always active. In a scan we use the terms \emph{full}
and \emph{hub only} for the two temporary types of
Lemma~\ref{alg:move}, before converting their confirmed directions
to physical coordinates.

At the end of a successful scan we require a list
\[
                 a_0=o,\ a_1,\ldots,a_m
\]
of all active coordinate axes in the resulting bases, together
with one designated passive axis of each reached part $X$. This
is necessarily the hub for a growing part. Among active axes
outside $X$ there must be a first one touching this designated
axis at price sum zero. Call it the parent. Its position must
precede \emph{all} active positions of $X$. No restriction on
the first contact at its other passive positions is imposed.
We also keep a prefix and two indices for each shortening part,
specified in Section~\ref{wm:cuts}. These data refer to the
open interval following the scan. Between scans the sums for
an active and a passive coordinate are constant.

\paragraph{A scan with restricted permissions.}
Here is a version of the equality scan of Lemma~\ref{alg:move}.
The input parts are those \emph{after} the openings. Write $K$
for the alternating table of zero-sum entries between them,
including the source. During a scan $K$ does not change, even
when groups are combined. In each part we may allow any subset
of its pairs, gradually adding permissions. A position is
permitted when it occurs in an allowed pair, so the hub is
always permitted with any arm. A part that is not yet activated
is called dormant. Activate only from a contact of a confirmed
direction, including the source, at a permitted position.
The parent at activation must be the earliest such direction
touching the particular designated position. We can delay
activation and choose the position as follows.
\begin{itemize}
\item A hit at the hub starts a full group, with that hub passive.
\item Otherwise a hit at a permitted arm starts a hub-only group,
with that arm designated passive. Use this choice only if the hub
has no hit so far.
\end{itemize}
A full group supplies candidates at all its permitted positions
except its one passive position and positions already confirmed.
A hub-only group supplies only its hub. When a collision converts
a group to full, include every position required by this rule,
retaining no additional passives. Process each candidate to
confirmation without interposing any activation or other
confirmation, using the collision and correction rules of
Lemma~\ref{alg:move}. Continue at fixed permissions until
dormant permitted positions have no hits and every candidate
has been confirmed. We call this closing the current permissions.

\begin{lemma}[Partial scan]\label{wm:partial}
At every stage the confirmed internal directions lie in the true
response space $W$ for all the input pairs. At a closure their
span contains all responses formed with the permitted pairs.
In particular at the last closure with all pairs allowed the
scan gives the full decomposition of Lemma~\ref{alg:move}.
\end{lemma}

\begin{proof}
For the first assertion use the true components for the
unrestricted table as in that lemma. The proof there uses only
that each activation designates a position hit by its earliest
parent. Indeed two external entrances into one true hyperplane
would each pair on the whole component by a nonzero multiple
of its defining form, so would touch each other's designated
positions. They must be the same direction, even if the second
entrance was delayed. The proof concerning collisions and
corrections therefore still applies. The corrected direction
uses only permitted positions. A correction at $x$ in
\eqref{eq:scan} replaces the group parent by $x$ and eliminates
that contact, without creating an earlier contact. A second
correction is impossible by the same earliest-parent argument.
Thus each confirmed position has a unit leading entry, with
at most one further term on a passive position possibly
confirmed later. In particular these directions are independent
and are each supported at one price.

For the reverse inclusion at a closure, restrict the axes to
the permitted ones. In a full group the triangular confirmed
directions have codimension one there. In a hub-only group the
confirmed hub belongs to every nonempty allowed choice on
that part. Thus in either case each allowed selection meets
the proposed summand in codimension at most one within that
selection. The confirmed directions in different groups are
orthogonal by the collision tests. They and the source are
orthogonal to every dormant permitted position, and the source
is orthogonal to all internal confirmations. Apply the
containment test of Lemma~\ref{alg:move}. This proves the
inclusion. At full permissions we have equality and internal
saturation by the restriction argument in that lemma.
\end{proof}

\paragraph{How an old order enters a scan.}
For the first scan there is no old order, so use full
permissions directly. At later scans give permissions in phases
indexed by the old ranks $1,\ldots,m$, closing them after
each phase. Use phase zero for the source only. If $a_i$ is in
a surviving reached part, permit its pair with the designated
passive. This is an input pair even in a shortening part.
When $a_i$ was the hub of a branch that has just opened,
use a different set of permissions inside that branch, given
next. Give no other permissions in these phases. In particular
a full group formed during a phase does not yet receive all its
arms. After the last old rank, allow all pairs and close again.

\subsection{Openings and prefix surjectivity}\label{wm:opening}

Let $K_-$ denote the equality table between parts in the
preceding open interval. For a just opened part $X$, let $h_X$
be its old hub and let $f_X$ now denote the \emph{equal-price}
part of the row at its base, normalized to have value one at
$h_X$. On the space of the new scan define a projection $\pi$
to the old active coordinates, including the source, by the
following rules.
\begin{itemize}
\item Keep the source and the active positions of surviving parts.
Ignore their other positions and the old unreached parts.
\item On the children of $X$ read $f_X^\top$ and put this at
the old active position $h_X$.
\end{itemize}
Write $\pi_i$ for the row reading rank $i$. For an old passive
axis $y$ of $X$ write
\[
            y^-=e_y-f_X(y)e_{h_X}
\]
on opening. Put $y^-=e_y$ for a passive of a surviving part.
These vectors are killed by $\pi$.

For $v$ supported entirely outside the old part of $y$,
\begin{equation}\label{wm:passive}
                  K[v,y^-]=K_-[\pi v,e_y] .
\end{equation}
On the right, old active coordinates are placed back in the
old table. To prove the identity it suffices to use one new
coordinate for $v$. On opening a branch, the undoing of the
fan expresses a new unit coordinate in the old basis by the
same position and possibly the old hub. A contribution from
a strictly cheaper hub cannot occur at equality, since its
previous price sum at the endpoint would have been negative.
Thus on both sides of a cross entry only equal-price terms
of these substitutions matter. They express $y^-$ by the
old passive $e_y$. At the endpoint an old passive cannot
have a nonzero equality contact with another passive or an
old unreached axis, since the sum had been strictly increasing.
All equalities from active to passive are unchanged from the
open interval. This proves~\eqref{wm:passive}, including
simultaneous openings.

\paragraph{Permissions at an opening.}
For each opening $X$ take its old parent $x$. Read the old
equality entries on all passive positions of $X$ from $x$ and
put them in a row $g^\top$, giving the row entry zero at $h_X$.
Do this before processing any opening at the same time.
The row has a nonzero entry at the old designated passive.

Consider the child pairs of $X$ and the equality contacts
between its children. For an allowed choice $S$ of such
pairs put $v_S=L_S f_X$ in their coordinates. By
Lemma~\ref{sc:response} and the fullness of $X$, these
vectors span $\ker f_X^\top$. The row $g^\top$ does not
annihilate this kernel, since it is nonzero and vanishes
at $h_X$. Hence for some $S$
\begin{equation}\label{wm:good}
                       g^\top v_S\ne0 .
\end{equation}
Leave all pairs of every child except the largest permitted.
Bisect the list of arms of the largest child. Test whether
some $S$ still satisfies~\eqref{wm:good} when just the first
half of these arms is allowed there. To test, use
Lemma~\ref{alg:move} with source $f_X$, and test $g^\top$
against the resulting summands. A hyperplane is annihilated
exactly by multiples of its defining row, which can be tested
linearly by reading one nonzero coordinate and checking
the resulting ratio. A hub-only line needs one entry. If
the first half fails, keep the other half. Every choice
uses at most one arm of that child, so at least one half
works. Continue to one arm. Its pair and all the pairs of
the other children are the permissions at this old rank.
This finds a set containing a witness. We will not need to
compute the witness itself.

The distinguished-part bound of Lemma~\ref{alg:move} makes
the cost $\widetilde O(a_X(1+s_X))$ operations and table
queries for this opening, including the bisections. We
can read the zero block of the largest child by label tests.
Over all openings the cost is $\widetilde O(n^2)$ by
\eqref{wm:light} and the linear number of branches. The
total number of positions permitted this way over all
openings is $O(n\log(2+n))$.

\begin{lemma}[Transport of prefixes]\label{wm:prefix}
Let $T_i$ be the list of directions confirmed in old phase $i$,
with $T_0$ consisting of the source. Then for every $k$,
\[
         \pi\Span(T_0,\ldots,T_k)=\Span(a_0,\ldots,a_k).
\]
In particular $T_i$ has a first position $p_i$ with
$\pi_i(p_i)\ne0$, where the argument denotes the direction at
that position. If a surviving old reached part had its
designated passive first hit at old rank $i$, the earliest hit
there in the new scan is $p_i$. The part can be activated at
its first old rank with this information, also testing the
hub in case of an old shortening part.
\end{lemma}

\begin{proof}
Only permitted positions occur, so the image is contained in
the indicated prefix. To prove the reverse inclusion we show
that each phase adds its last coordinate. The source gives
the first one.

For each old reached part $X$ define a vector $b_X$. For
a surviving part use its designated passive. For an opening
use $v_S$ for one witness in~\eqref{wm:good}. This lies in
$\ker f_X^\top$ and is the combination
$\sum_{y\ne h_X}v_S(y)y^-$. Let $b_X^-$ denote the same
combination on the old passive axes, or the designated passive
itself in the surviving case. Define $r(X)$ to be the earliest
old rank outside $X$ touching $b_X^-$ in $K_-$. By the old
parent condition and~\eqref{wm:good}, this rank precedes the
first active position of $X$.

Fix $k>0$. From $a_k$ go back to $a_{r(X)}$ where $X$ is
its old part, and repeat to reach the source. The first ranks
strictly decrease, so this uses distinct parts. In forward
order write them $X_1,\ldots,X_d$, and put
\[
        u_0=o,\qquad u_j=a_{r(X_{j+1})}\ (1\le j<d),
                   \qquad u_d=a_k .
\]
Each $u_j$ with $j>0$ is the active position used on $X_j$.
For a surviving $X_j$ select the pair of $u_j$ and $b_{X_j}$.
For an opening select its witness $S$. All these pairs have
been allowed by phase $k$. Add the source and test the odd
response by $\pi_k$.

First clear the contacts inside each opened part in this test,
as in Lemma~\ref{sc:response}, but keep all degrees. In the
basis of $e_{h_X}$ and the passive vectors $y^-$, the result
has the form
\[
               d_X+e_{h_X}\wedge b_X+T_X^* .
\]
Indeed the coefficient vector of the term with $e_{h_X}$ in
degree two is given by contraction with $f_X$, hence is $v_S$.
Every term of $T_X^*$ has more passive than active positions,
since degree two without the hub uses two passives and in any
higher degree there is at most one active. For a surviving
part we have, up to sign, $u_j\wedge b_{X_j}$.

Passives in different old parts are mutually orthogonal
by~\eqref{wm:passive}. Counting the source as one active
position, the test uses up one active position and vanishes
on every passive. Thus no term of $T_X^*$ can contribute and
all remaining pairings must be active to passive. The test
requires the active term at $X_d$. Its passive vector
$b_{X_d}$ can pair only with $u_{d-1}$ among the positions
left. Indeed~\eqref{wm:passive} and the earliest rank defining
the route exclude all earlier positions. This requires the
active term at the preceding part, and continuing backwards
forces all the chosen parts to use their two-vectors and
forces every pairing. The test value is, up to sign,
\[
                 \prod_{j=1}^d K_-[u_{j-1},b_{X_j}^-]\ne0 .
\]
There can be no cancellation of this product. By
Lemma~\ref{wm:partial} the confirmed directions therefore
project nontrivially onto coordinate $k$. Induction proves
surjectivity on all prefixes.

For the last assertion let the old parent have rank $i$.
Through $T_i$ there is no permitted position in the surviving
part. By~\eqref{wm:passive} everything before $p_i$ annihilates
the designated passive, and $p_i$ gives a nonzero multiple
of the old hit. This proves the assertion. It also shows
that one may inductively use this activation rule while
carrying out the phases. At a first rank one needs only the
prefix already proved onto.
\end{proof}

\subsection{Remembering contacts with dormant parts}\label{wm:cuts}

During an open interval, keep a cut in the active list for
each shortening part $X$. This specifies a prefix ending
strictly before the first position of $X$, possibly empty.
Record the largest axis $z$ of $X$ hit by this prefix in the
equality table, in the order of Section~\ref{wm:prepare}.
If it exists, record also the first position touching it.
Otherwise record absence. These data are separate from the
designated passive and its parent. The hub of $X$ is active,
so is not hit in the open interval. For an unreached part that
has passed a positive time use an empty prefix.

\paragraph{Transporting a cut.}
In a new scan, a cut after old rank $k$ becomes a cut after
the whole of $T_k$, including every earlier phase. An empty
prefix stays empty. We need the record both for a part still
dormant after the old phases and for a part that may stay
hub only. If a growing part has just been processed it is
already full, so it will need no such record.

On a surviving shortening part, if it is still hub only at
the end of the scan, keep its old $z$ and replace a recorded
first position $i$ by $p_i$. Indeed the transported prefix is
external and its image by $\pi$ spans precisely the old prefix.
Apply~\eqref{wm:passive} to every passive position. The hub
has been confirmed unchanged and is orthogonal to the prefix.
A group that has become full no longer needs a record.

At an opening $X$, give all children except the designated
largest child $C$ an empty prefix. Give $C$ the transported
cut of $X$. It precedes any granted position of this child.
To update its record put $h=h_X$ and set
\[
 c_y(i)=
 \begin{cases}
    K_-[a_i,e_y] & (y\ne h),\\
    0 & (y=h).
 \end{cases}
\]
For each direction $v$ of the new prefix,
\begin{equation}\label{wm:adjust}
         K[v,e_y]=\sum_i\pi_i(v)c_y(i)+f_X(y)K[v,e_h]
                  \qquad(y\in C),
\end{equation}
by~\eqref{wm:passive}.

There are just two candidates for the new record.
\begin{enumerate}[label=(\roman*)]
\item Use the old $z$ if in $C$, with its first rank $i$
replaced by $p_i$.
\item If $h\in C$, test all positions of the transported prefix
against $h$, using $h$ with its earliest hit when there is one.
\end{enumerate}
Choose the larger available position, using absence if neither
is available. For the first summand of~\eqref{wm:adjust} alone
the rule in (i) is exact by prefix surjectivity and because $C$
is the last interval. For the second summand, if $h$ is outside
$C$ then the row $f_X$ is zero on $C$. If $h$ is inside $C$,
the row is zero on all larger indices there. These assertions
follow from the last-position priority. A branch that can open
has never been extended in this call, so its base and its row
still have this priority. As $c_h=0$, whenever a correction
could cancel or alter the first candidate, the second is
present and strictly larger. This proves the update, including
first hits. The direct check in (ii) costs $O(n)$ queries per
opening.

\paragraph{Closing all permissions.}
After all old phases give full permissions. While keeping the
list fixed, examine every still dormant part $Y$. Its transported prefix and
record have just been obtained. For every $y\in Y$ test
against \emph{all} directions after the cut with price
$-q_y$, even after finding a hit. Together with the prefix
record this gives the largest hit and the first position
touching that axis. Save this result with a cut after the
entire current list. If there is a hit, activate at that
axis, with the following proviso. Test the hub separately
against the whole list and prefer it if hit, using its first
hit. This extra examination is needed only on a success.
Determine all these activations before processing any further
candidate.

Now finish the scan. Each new confirmation
can test all the remaining dormant positions directly. A hit on
such a part is its first hit since the examination and can
activate it immediately, giving the hub preference. The cut
saved at the examination may be kept, even in case of an earlier
miss. A part that stays dormant to the end will have the empty
prefix for the next positive interval. A part already hub only
at the end of the old phases does not need the dormant
examination. Its hub is confirmed, and if a collision makes it
full we process the additional candidates in the ordinary way.

\subsection{Converting confirmations into physical axes}
\label{wm:normal}

Consider a final full group $G$ in that scan, with passive
$b_*$ and provisional directions
\[
              d_i=e_i-\beta_i e_{b_i}.
\]
Set $\beta_i=0$ and $b_i=b_*$ when no correction occurred. Recover the
row $f_G$ by setting $f_G(b_*)=1$ and reading
$f_G(i)=\beta_i f_G(b_i)$ in reverse order, with zero if
uncorrected. The group parent pairs on $G$ by a nonzero
multiple of $f_G$. Indeed it is external, is orthogonal to
every $d_i$ there, and touches $b_*$. All preceding directions
annihilate $G$. Moreover this parent precedes \emph{every}
provisional position of $G$ by the scan invariant.

For a merger use $c=b_*$. For a single two-axis part also use
$c=b_*$. For a single growing positive branch use its old hub
$c$. In this case $f_G(c)\ne0$, since otherwise the responses
on the single part to $f_G$ would lie in the hub line, while
the full hyperplane has dimension at least three. This also
applies when a shortening branch switches to growing without
a merger. The physical active directions are
\begin{equation}\label{wm:physical}
        r_i=e_i-\frac{f_G(i)}{f_G(c)}e_c\quad(i\ne c),
       \qquad r_c=0,\qquad d_i=r_i-\beta_i r_{b_i}.
\end{equation}
A final hub-only positive part shortens, with its confirmed
hub unchanged and with the passive specified at activation.
For a hub-only ordinary pair the same unchanged confirmation is
the falling axis. We count it henceforth as a growing pair,
with the other axis its hub. These conventions perform exactly
the fan operations of Lemma~\ref{alg:flow}.

Here is the new order. For each full group put
\[
               B_G=\bigl(\{b_*\}\cup
                     \{b_i:\beta_i\ne0\}\bigr)\setminus\{c\}.
\]
Include a correction position even when its value under $f_G$
is zero. Insert the $r_j$ for $j\in B_G$ just before this
group's first provisional position, in fixed order. Replace
$d_i$ by $r_i$, leaving its position blank if $i=c$ or
$i\in B_G$. Keep the source and hub-only confirmations.
Transport cuts by including the insertions before a position
together with that position.

For every prefix ending at a provisional position the new
span is exactly the old provisional span plus the span of
the insertions there and earlier. This follows in both
directions from~\eqref{wm:physical}, since every $r_{b_i}$
needed is zero or already inserted. Hence for a test on a
prefix the first detection is the earlier of the first
provisional hit and the first inserted hit. If a provisionally
detecting position disappears or changes to zero under the
test, there must have been a detecting insertion before it.

Use this rule to compute all parents. The test is against
$c$ for a full group and against the designated passive
otherwise. Its old first hit is the provisional parent by
the preceding argument. We need the test only up to the
first provisional position of the group, excluding that
position and its own insertions. All directions used there
are outside the group. Thus the new first hit precedes all
the group's new active positions. For each shortening part,
also update the largest hit and its first position before its
cut, by testing all insertions in its prefix against all its
positions. The old recorded maximum and the newly found
maximum suffice by the same prefix identity. Finally remove
blanks, updating ranks and cuts by a prefix count. All the
stated contacts here use the equality table before the new
fans. Across groups they give exactly the entries against the
unchanged physical passive axes after the fans, because those
fans mix only equal prices. These entries persist during the
open interval. This proves all the order and cut requirements
for the next scan.

\subsection{Counting the scans}\label{wm:count}

For now count a single contact entry as one query. We will pay
for those queries in the actual changing table in
Section~\ref{wm:finish}. Use the scan at every integer if
$U\le n$. For longer movements we will have $O(n)$ scans with
possible intervals skipped between them. During a skip the
active and passive labels, ordering, parents, and cut records
are constant in the sense just proved. Their actual coordinate
vectors may change by equal-price additions. We justify these
properties in Section~\ref{wm:long}.

\begin{lemma}[Number of queries]\label{wm:queries}
For $O(n)$ scans the sum of the scalar work and entry queries
outside the dense table operations is $\widetilde O(n^2)$.
This includes the opening tests, permission schedule, construction
of the lists, and the conversion to physical axes.
\end{lemma}

\begin{proof}
We first count changes of activity at the level of individual
indices. A surviving growing part is activated at its old
designated passive, namely its hub. Its first old active index
is then a candidate, as is each later old active index at
its own phase. It cannot be used as a designated passive or
correction position. Indeed when first allowed, each such
index belongs to a full group, whose retained passive is an
already designated position. In a merger only designated
passives or an initial passive of an entering group can be
retained. A candidate or confirmation never becomes such a
passive. Thus each old active index of a growing part is
confirmed with that same leading index in its own phase.
It is neither inserted nor suppressed in~\eqref{wm:physical}.
The physical hub chosen there is a retained passive or the
old hub of a single positive part. In particular these active
indices are permanently active, including through all later
mergers.

For a surviving shortening part the old hub is its only
old active index. It too is confirmed in its own phase,
unless it has a hit at activation and becomes passive in
a full group. In either case if the part does not continue
shortening it grows or merges. Each such switch happens
at most once per original branch. Old hubs of openings
may lose activity and even if immediately active again we
count them anew. Thus over all indices the total number of
active periods is $O(n)$ by Lemma~\ref{alg:flow}. The source
has one period.

Call a provisional leading index new at a scan if it was not
active during the preceding interval. Count an opened hub as
new as well. Each new index becomes active or is the old
hub of a single positive branch starting to grow, which can
be suppressed when $c\ne b_*$. The latter happens at most
once per branch. Hence there are $O(n)$ new leading indices
in all. Each insertion in Section~\ref{wm:normal} is a
permanently active member of the resulting growing part and
was not permanently active before, so there are $O(n)$
insertions as well. The initial scan and a final stopping
scan with no positive advance can each charge all $n$ indices
once. It follows that the $O(n)$ scalar tests and entries
allowed for each insertion, including updating all the
applicable cuts, cost $O(n^2)$ altogether.

\paragraph{Comparisons for collisions.}
At the start of a scan sort the prices of the axes and their
negatives. Give each position the index of its own and its
opposite class. Maintain the confirmed list and its restrictions
to price classes in order by appending. For a candidate use
only positions of opposite price, advancing a cursor through
that list. The candidate and a direction in that list have at
most two entries each, so one comparison takes a bounded
number of queries and scalar operations. After a collision
the cursor can continue forward. A correction from~\eqref{eq:scan}
keeps the price, kills the present collision and cannot affect
any earlier comparison, since the subtracted axis had that
very direction as its earliest parent. A merger without
correction leaves the direction unchanged and makes the
collision internal.

Charge all $O(n)$ possible partners on either side for a
new leading index. For a pair of old active indices count by
their activity periods. Their sum of prices decreases strictly
while the two periods overlap, so the required equality can
occur at most once. Neither the order of the provisional list
nor the values of the corrections enter this count. This
gives $O(n^2)$ comparisons. The test of a surviving shortening
hub against earlier confirmations when it first receives
permission also has this bound. Use the opposite-price list
and apply the same count to its old active period.

If at least two temporary groups are joined, even tracing both
full parent paths, changing all labels, and restarting a job
list on all permitted positions costs only $O(n)$ extra per
such collision. The number of these collisions is $O(n)$
over all the scans. At a scan they decrease the number of
parts by no more in total than the decrease at the physical
mergers, because temporary groups never split in the scan.
A collision not combining two different groups has the
confirmed direction at the candidate group's immediate
parent with just that group on the other suffix. Recognize
this by comparing the parent pointer. The operation is a
single correction with no path traversal. If this converts
a hub-only group to full, put its newly required candidates
on the job list by visiting that part. Such a conversion
costs at most one visit per position of the part in this scan.

\paragraph{Managing permissions and hits.}
A full traversal of the axes once per scan, and the price
sorting, are within budget. During the old phases the only
permitted positions that may have to wait in dormant parts
are among the grants at openings. Indeed surviving reached
parts are activated at their first phase by
Lemma~\ref{wm:prefix}. For an opening grant determine the
first hit at each granted position by checking the confirmed
list so far. Test each new confirmation against the already
granted positions of openings, storing the first hit wherever
needed. This costs $O(n)$ queries per granted position over
its scan, hence $\widetilde O(n^2)$ by~\eqref{wm:light}.
An activation can be queued on its first hit, using the hub
if already touched. For a surviving part there is just the
direct parent transfer and, when shortening, the extra hub
test counted above. After a phase read the new portion $T_i$
of the list to locate $p_i$. By the two-term representation
and the stored rows $f_X$, each evaluation of $\pi_i$ costs
a constant. Record the two ends of $T_i$ and $p_i$ to give
all cut and parent transfers by array indexing.

For clarity, maintain a queue of part activations and a queue
of candidate positions. On a grant to an active full group
enqueue the granted candidate if required. On activation
visit that part, including the list of its currently permitted
positions, and enqueue the required candidates. A stale entry
can be skipped by inspecting the current group, permission,
and confirmation labels. On a group combination the scan of
all permitted positions just charged can regenerate the
candidate queue, keeping the current candidate first. A
confirmation is processed to completion before drawing another
job. No new hit requires testing anything except at the later
of the grant and the confirmation, or at the final examination
of a dormant part. Lists of a part for activation and conversion
cost a linear amount in the number of axes over one scan.
New entries of the queues are accounted for by just these
visits, grants, combinations, and hit tests. Thus the overhead
of stale entries also fits the estimates.

After the old phases only new leading indices can still be
confirmed, counting also any leading index of a disappearing
hub. Indeed each old active of a surviving part has already
been confirmed or, on a switch in a shortening part, has
been made passive. If this last position is subsequently
released and confirmed, count it exceptionally too. There
are only $O(n)$ switches and openings overall. Thus a direct
test of all dormant axes at each of these later confirmations
is affordable. On a success in the dormant examination,
testing the hub against the entire list also costs $O(n)$.
Each such part has just become reached for the first time
in this call, since all surviving old reached parts are
activated in the old phases. There are only $O(n)$ initial
and newly exposed parts.

\paragraph{Comparisons after a cut.}
The remaining problem is the first examination of the dormant
parts after the old phases. The prefix record itself is paid
for, including $O(n)$ extra checks at the old hub per opening.
For each dormant axis $y$ find the first position strictly
after the cut on its opposite-price list, by binary search on
confirmation ranks. Examine the rest of that list. We show
that the total length examined is $\widetilde O(n^2)$ over
the movement.

For a comparison let $x$ be the leading index of the direction
read, with the source also permitted. With $\tau$ denoting
elapsed time, set
\[
            R_x=\tau+q_x(\tau),\qquad
            V_y(\tau)=\tau-q_y(\tau).
\]
On an active period of $x$, $R_x$ is constant. Throughout
the motion $V_y$ is continuous and nondecreasing, constant
on positive intervals only when $y$ is passive. In these
statements we use the prices after the initial choice of
hubs. The physical fan operations keep the index prices at
their instant of application, and at an opening the base
prices have just been reached. The comparison requires
$R_x=V_y(\tau)$.

Allow one new set of all partners for $x$ each time its
activity period starts, it has a new provisional occurrence,
its old part opens at $x$, its shortening part switches
to growing, or its position is reinserted.
Also allow one set for each $y$ each time it lies outside the
largest child of an opening. The total allowance is
$\widetilde O(n^2)$ by the activity counts and~\eqref{wm:light}.
A provisional occurrence that does not begin or continue
an active period can itself use all partners. Consider two
examinations of the same $x,y$ without a renewal between them,
with $x$ continuously active. Equality at both times forces
$y$ to have been passive throughout. It cannot have become
a member of a growing part, which never again becomes dormant,
and it cannot have stayed unreached for positive time. Its
part must therefore have shortened, possibly with passages
to the largest child at openings.

At the first examination the cut was moved to the end of the
entire list even if there was a hit. In particular the position
of $x$ fell in the saved prefix. If the part subsequently
shortened, the prefix is preserved. At each intervening scan
the old position of $x$ has its own leading occurrence inside
its phase, since $x$ is still active without an opening,
switch loss or reinsertion. Thus the transported prefix still
includes it. The largest child inherits that prefix even
when its old maximum hit was in a different child. The
conversion to physical order preserves the inclusion by
Section~\ref{wm:normal}. At the purported second examination
$x$ therefore lies before the cut and cannot be visited.
This proves the claimed count and the lemma.
\end{proof}

\subsection{Handling arbitrarily long durations}\label{wm:long}

Suppose $U>n$. We give the detailed skipping rule. It uses
the forced fan coefficients of Lemma~\ref{alg:jump}, with a
different way of finding which decreasing price sums reach
zero. In particular the rule does not repeat a quadratic
search of pairs at every structural change.

Start an iteration by performing one actual scan and a unit
of movement, unless the stopping test ends the calculation.
If there are openings at the end of that unit process them
and return to the ordinary scan rule. If time remains and
there was no opening, consider skipping before the next scan.
Call the present instant time zero locally. The current modes
and the new active list have just been valid for $-1<t<0$.
Let $q_i$ be the prices now, $v_i\in\{-1,0,1\}$ their slopes
in the preceding unit, and $D$ the current contact table
before restricting to equality. For the proposed skip take
\[
       L=\min\bigl\{\text{time remaining},\
               \min_{X\text{ shortening}}(l_X-1)\bigr\},
\]
where $l_X$ is the current length. Thus no proposed skip
opens a branch. Delay zero must be included when looking
for the next change.

\paragraph{Predicted shear.}
For every growing part $C$ use its current parent $p_C$
in the active order and its passive hub $h_C$. For an active
$i$ there let
\[
                       d_i=(q_i-q_{h_C})/2.
\]
This is an integer. It is the only delay at which the hub
may be added to $i$. For $d_i<0$ or $d_i\ge L$ there is
no such addition to make in the proposed skip. There is
none for a shortening hub, a passive or unreached position,
or the source. At all other active positions of growing
parts compute $\rho_i$ in increasing order of active rank.
With $p=p_C$ use
\begin{equation}\label{wm:predict}
         \rho_i=\frac{D[\widehat e_p(d_i),e_i]}{D[e_p,e_{h_C}]},
         \qquad
         \widehat e_i(t)=e_i-[0\le d_i\le t]\rho_i e_{h_C},
\end{equation}
for $0\le t<L$, reading an unchanged position as its unit
column. Only predecessors are used in the numerator.

The denominator is nonzero. No correction to any active
axis $p$ can affect a zero-sum entry from it to a passive
axis of another part. At the instant of the correction the
two passive positions would themselves have sum zero, yet
their sum was strictly increasing during the preceding
open interval. Their contact is zero. This proves the claim
for the denominator even at delay zero. It proves as well
that all active-to-passive equality contacts persist, so
the order, earliest parents, and prefix records of shortening
parts can be kept throughout a skip. Orthogonality to the
parent forces~\eqref{wm:predict} whenever the parts, slopes
and hubs stay fixed.

For axes $i,j$ in different parts, $v_i=-1$ and $v_j\le0$,
test whether the predicted entry vanishes at their
nonnegative crossing strictly before $L$, when present.
The crossing and test are given by
\begin{equation}\label{wm:event}
          t_{ij}=\frac{q_i+q_j}{1-v_j},\qquad
          D[\widehat e_i(t_{ij}),\widehat e_j(t_{ij})]
                     \ \stackrel{?}=0 .
\end{equation}
The source is its own part. A crossing of two active axes
is integral since their prices have the same parity, obtained
by equality propagation from the source. Let $k$ be the
first failing delay, or $L$ if none. Advance by $k$ and
apply only the shears with $0\le d_i<k$. Thus at a failure
we have made \emph{none} of the trial changes for the
failing delay, even in the case of many ties. If time remains,
return to an ordinary scan.

This is valid by the continuation argument of
Lemma~\ref{alg:jump}. More explicitly, just before a crossing,
all previously decreasing sums that have passed zero have
zero contacts. Equal-price changes cannot introduce an
entry of negative sum. At the crossing use the predictions
including those at this delay. If all the tests there pass,
the active directions are again orthogonal across parts and
to unreached axes at equality. The old passive contacts from
the parents persist. For growing parts the new active space
is a hyperplane, and for a shortening part it is its hub.
The containment test for the input to this step gives the
upper inclusion. For the reverse inclusion one may also
apply the endpoint-surjectivity argument of
Lemma~\ref{alg:flow} from the preceding open interval, since
there are no openings. It gives projection onto every old
active coordinate, hence at least the dimension of this proposed
space. Internal saturation follows as in Lemma~\ref{alg:move}.
This verifies continuation up to the next integer time.
Induction justifies the whole skip. A failed test precludes
continuation with unchanged structure by the forced ratios
in~\eqref{wm:predict}.

Call an activation of a previously unreached part, opening,
merger of different parts or switch from shortening to growing
a structural change. If an ordinary iteration does not reach
the end or itself have a structural change, the skip either
finishes the call or forces such a change in the next
ordinary iteration. For a failed test this follows from
uniqueness of the correction on an unchanged structure.
Indeed an old growing part keeps its hub by our old-rank
activation and choice of $c$, including for an ordinary pair.
When the bound $l_X-1$ is used, a shortening part is one
unit from opening and must open in the next unit or change
its mode. Hence there are $O(n)$ iterations by
Lemma~\ref{alg:flow}. Testing for a grouping before its
execution can only truncate this sequence.

\paragraph{Generating only the necessary crossings.}
After computing~\eqref{wm:predict} with $O(n)$ queries, sort
active indices $i$ by increasing $q_i$ and all indices $j$
with $v_j\le0$ by increasing $-q_j$. Associate to each $j$
a cursor into the active list, starting at the first $i$
with $q_i+q_j\ge0$. All starting positions are obtained by
a single forward pass through the two sorted lists. The
positions for each fixed $j$ are now ordered by
$t_{ij}$. We may include entries in the same part, skipping
their contact tests.

Use a balanced binary tree of the cursors, storing at each
internal node the smaller current delay of its two children
and a pointer to the attaining leaf. An exhausted cursor
has a separate infinity flag. Splitting the row list in
halves builds the tree in $O(n\log(2+n))$ operations or
less. While the minimum delay is below $L$, inspect this
pair by~\eqref{wm:event}, stopping on the first failure.
A success or skipped same-part entry advances its one cursor
and recomputes the comparisons on the path to the root.
Ties may use the row and list orders. Each inspection takes
a bounded number of table queries and $O(\log(2+n))$
other operations. Each predicted column has at most two
terms. Once $k$ is determined a single pass over the indices
gives the accumulated shear at each hub, new lengths and new
prices for the skip. Both in this pass and in the predictions
one can access the current table before any of the trial
changes.

The lists share their entries and the number of inspected
pairs is $O(n^2)$ \emph{over all iterations}. To see this,
at the boundary before each ordinary scan count
\[
       \#\{(i,j): i\text{ active on arrival},\
                                q_i+q_j>0\},
\]
with the boundary prices and the old active set, counting
also the source. Begin with credit at most $n^2$. When an
index becomes active give it up to $n$ new credits. A sum
with $i$ continuing active can only decrease or stay
constant, since the other price speed is at most one.
If an opening interrupts the iteration, grant fresh activity
credits on any restart of its hub as before.

In an iteration with a skip, each inspected pair had
\emph{strictly} positive sum at the beginning of the ordinary
unit, since $v_i=-1$, $v_j\le0$ throughout that unit and its
sum just afterwards is nonnegative. At the end of the skip
its sum is nonpositive, even when its delay is exactly $k$.
This spends its credit. A newly active index can use its
fresh credits for these inspections and for the remaining
positive sums, which are disjoint. A continuing active
index uses only its old credits. This accounts even for
a failure at delay zero and arbitrarily many ties. By
the activity count the total funding is $O(n^2)$, proving
the estimate. There is no queue of size proportional to a
price or length.

\subsection{The changing table and the returned data}\label{wm:finish}

We now complete the proof of Theorem~\ref{alg:fastmove}.

\begin{proof}
Use the table prepared by Lemma~\ref{wm:orient}. We first
explain how to maintain all equality queries, arbitrary
entries, and the persistent child records with the budget of
Lemma~\ref{wm:batch}. In this explanation a part that grows
while keeping the same set of axes and the same hub can have
a succession of fan operations. Their off-hub rows simply
add, since every such row vanishes at that hub. Keep one
pending row for the part. Do this too for a two-axis part
which is already growing. All parts with pending rows are
disjoint. The total number of their entries at any time is
$O(n)$ and a scan suffices to update their coefficients.
Actual index prices and lengths are updated even while
an operation is pending.

At a query, the inverse basis factor at either endpoint of
an entry is the corresponding unit column minus a multiple
of its current hub. Thus an entry of the table including
all pending changes is computed from at most four entries
of the maintained table and constant scalar work. Test
membership of the two endpoints in the same part and mask
the entry if needed. The diagonal blocks hidden by this mask
are retained for use at openings. All equality-table queries
also test the individual prices. In particular a comparison
of two provisional directions, or of two predicted columns
for a skip, costs just a constant number of these queries.

When $k\ge2$ parts are to be combined, apply their pending
changes to the maintained table and clear those pending
rows. Save the cross blocks between these children just
before the new fan, and the child records at that time.
The new positive branch starts its own pending row. At a
part extending alone keep accumulating the pending row.
The current fan or leaf basis in the record is updated as
well. The pending row describes only the changes since the
last application to the maintained table. Thus there is no
need to apply a whole old fan at each extension. A shortening
part has no pending operation, since it has never been
extended in this movement. On opening apply its inverse
fan in full, including terms between unequal prices.

For simultaneous openings save the pre-opening information
for~\eqref{wm:good} first. After undoing the fans, expose the
children and change the mask. The table then has their exact
cross blocks by Lemma~\ref{wm:orient}. Changes outside the
old part commute with this operation, since they are on
disjoint coordinates. A block introduced by a new merger need
never be exposed again in this call. Its stored child table
is sufficient for later calls. After all scans flush the
remaining pending rows and read the root table with its
final mask. The same ordered sequence of applied operations
acts on tests and on a separately supplied full table.
Postponement is valid for these actions as well, since all
changes interposed before a pending row is applied either
have disjoint support or add at its same hub.

The sets supporting the inverse fans are the opening parts
of the old forest, hence laminar. Those supporting applications
of pending changes are also laminar. Indeed a growing part
can only remain as it is or be absorbed in a larger one,
and there are no new openings inside it. There is one
application per opening and at most one per child absorbed
and one per final part for the growing operations. Thus there
are $O(n)$ applications. At one scan and the following advance
including a possible skip, sets on either list are disjoint
within that step, separating off the final flush as one more
step if needed. A skip itself need only accumulate its shear.
There are $O(H)$ steps by the short-duration rule and
Section~\ref{wm:long}.

At mergers use the same child-table format as in the
preparation, now with a largest child of each new join.
The bound~\eqref{wm:light} applies to the new joins too, since
they form part of the final forest. In particular all new
records together need $\widetilde O(n^2)$ queries and writes.
Whole child lists and row arrays can be copied then, using
pointers to the already stored descendants. For a top branch
whose length or fan changes, or at a changing leaf, only the current
record changes. Even copying its whole row each step costs
$O(n)$ per step over all the top branches. A seal is treated
this way with its interior untouched. The query bound of
Lemma~\ref{wm:queries} and that of the skipping rule now give
the hypotheses of Lemma~\ref{wm:batch}. Including the two
initial passes, the cost so far is $\preceq n^2b$.

Only an ordinary branch whose row, child bases or length
has changed can require clipping again. The initial
preparation left all the required branches clipped.
Thereafter a changed or newly created branch is at the top
when changed. Each later step can add at most one ancestor
to it. Consequently all branches needing attention are in
the first $1+U$ levels, and also in the first $n$ levels.
One final use of the two passes of Lemma~\ref{wm:orient} to
depth $H$ therefore suffices, now starting with the final
masked table. If a separate record of this last change is
wanted, it is again the sequence of inverse and forward fan
operations. No hidden component needs to be reconstructed.
Each seal loses at most $u$ in depth, since any loss requires
shortening a top branch containing it. Its depth is still
strictly greater than $\theta-u$.

Every zero-duration basis change used here is filtered in
both directions. This was proved for the preliminary and
final passes. At a positive-time step we use only equal-price
fan operations, and an opening undoes a fan at its base.
Between such operations a coordinate price changes at speed
of absolute value at most one. Following a nonzero term of
the matrix product in each direction
proves~\eqref{wm:cost}. The whole change on the cleared split
display is the basis change on $z$ and its inverse transpose
on $p$, as in~\eqref{sc:display}. It has the same level bound
in both directions. The source basis is unchanged. One can
omit all work inside independent summands without source
contacts. For instance, given the summands by labels, inspect
the source row, mark those to be used and restrict to them.
The remaining root blocks are unchanged. The labels
themselves, if needed, can be obtained by connected components
of the parts with edges at nonzero cross entries in quadratic
time.

For the stopping version mark the family of temporary pairs
$(s_i,x_i)$, with $o$ touching exactly the $s_i$, each by
entry one, and each $s_i$ touching no other axis. The initial
price at $s_i$ is opposite that at $o$. The $x_i$ and $s_i$
of a pair have the same parity. Before the first nontrivial
grouping, each such pair grows alone with passive $s_i$ and
without a basis change. In fact $x_i$ belongs to the response
space by the one-pair choice and, when alone, spans its
summand. Designate $s_i$ as hub. Test the completed groups
before actually processing their fans. The work is linear
per scan. A skip cannot bypass the first such grouping by
the continuation proof above.

To see that the stopping time is independent of the
preparation and tie choices, recall the argument in
Lemma~\ref{alg:width}. A mixed group involving just one
temporary pair is impossible by saturation, and one with at
least two of them gives a response nonzero at some $s_i$.
Conversely a response nonzero there forces a nontrivial
grouping since a lone pair has only $x_i$ in its summand.
Expanding that cofactor at the source, such a response exists
exactly when some two $x_i,x_j$ pass a regular equality test
with real pairs. Indeed a nonzero cofactor omitting $s_i$
uses precisely one further temporary pair, and conversely one
can prepend both temporary pairs to such a test and omit
$s_i$. By Lemma~\ref{sc:response} this criterion is equivalent
to existence of a physical two-singleton change of zero total
price. Up to this first grouping the two prices are their
initial prices less the elapsed time, with the real pair fees
fixed. The criterion is intrinsic, and is unaffected by the
basis choices. For seals the same argument uses their full
graded responses in Lemma~\ref{tl:seal}.

To obtain the elapsed-time bound, make independent trials
from the entrance with caps $1,2,4,\ldots$ truncated at $U$.
Once the trial cap would reach $n$, use $U$ directly.
Stop on an earlier grouping or at the prescribed cap.
If a trial ends exactly at a grouping time with a smaller
cap than $U$, the next trial detects it. A zero prescribed
duration can be returned at once. Only $O(\log(2+n))$ trials
are needed and in each,
$\min(n,\text{trial cap})\le 2(1+\min(n,u))$. Copying the
entrance tables each time takes $\widetilde O(n^2)$
operations. The estimate~\eqref{wm:time}, with $u$ in place
of $U$, follows. This finishes the proof.
\end{proof}

\subsection{Prescribed movement in a local repair}

We state the following version with prices in physical units.
It allows singleton coordinates that do not move. It also
applies to an internal table with specified test positions
treated as singletons. In that usage tightness refers to its
equality table, using the full stars as in
Lemma~\ref{sc:response}.

\begin{corollary}[Prescribed motion]\label{wm:weak}
Suppose a subset $T$ of the singletons have prices of one
parity. Decrease just their prices by $u$, with
$0\le u\le\theta$ integral. Assume that at each earlier integer
time, with those prices decreased by that time, there is no
regular equality choice with two singletons at least one of
which belongs to $T$. It suffices to assume this for every
admissible intermediate table reachable with the prescribed
price changes and the basis and shift conditions below.
Admissibility here requires the price forest conditions but
does not require clipping at intermediate times.
Then the motion can be performed in time~\eqref{wm:time}
with $U=u$, with clipping, clearance and test action as in
Theorem~\ref{alg:fastmove}.

The resulting map $A$ satisfies~\eqref{wm:cost} and is the
identity in both rows and columns of \emph{all} singleton
positions. If a partition into independent blocks is given,
with every top part in one block and contacts between blocks
zero, $A$ and $A^{-1}$ both respect this partition. Blocks
disjoint from $T$ retain all their prices, parts, records
and contacts.
\end{corollary}

\begin{proof}
Work separately on each block meeting $T$. Take $o$ at the
price of any one selected singleton, make temporary pairs
only for $i\in T$ in this block, and price $s_i$ at the
negative of the source price. Keep $x_i$ at its actual
initial price. Suppress the unselected singletons from
the scan and keep their contact rows as external tests.
The specified parity makes this a valid one-source problem.
Run Theorem~\ref{alg:fastmove}. The stopping argument excludes
a mixed temporary group at any time $r<u$ when the current
table is admissible. Hence the selected positions do move
as specified, each keeping its basis.

To verify admissibility, argue by induction on integer time,
synchronizing the blocks in this proof and using the proved
unit interpretation within skips. A zero-duration filtered
change preserves every contact inequality to any unselected
singleton $z$. Give the test for $z$ its contact row restricted
to the equalities at the start of a unit, zero on the source
and the added $s_i$. If after the scan any active input to
this test has a nonzero equality contact, the test is
nonzero on the response space of the scan. Indeed the active
physical directions just chosen span this space and use
only equal-price entries. By Lemma~\ref{alg:move} the test
is nonzero on some odd cofactor. Pairing that cofactor with
the test gives a regular choice including $o,z$. Exactly
one temporary pair is used, since the $s_i$ touch only $o$,
and $o$ has no other contacts. Expanding at $s_i$ gives a
regular equality choice including $x_i,z$, contrary to the
assumption. Thus every contact from $z$ to a falling axis has
slack at least one. Contacts from $z$ to all other axes do
not lose slack on the unit. Contacts between unselected
singletons are fixed. This proves the induction, including
the applicability of the safety assumption. The accumulated
map at any intermediate time satisfies~\eqref{wm:cost} for
that time by the same product argument as in the theorem.

Delete the added positions. The singleton coordinates have
kept the identity maps, and the other changes are confined
to the active blocks. To update arbitrary rows over a block
of size $a$, use $O(1+n/a)$ calls to the action on $O(a)$
rows. Summing costs uses
$\sum_a(a^2+na)=O(n^2)$, where the sum runs over the blocks
with multiplicity, and $\min(a,u)\le\min(n,u)$.
Copying the block arrays and returning updated contacts
also fits this bound. If $T$ is empty leave the entire table
unchanged.
\end{proof}

\subsection{Widths and the lower-band movements}

\begin{corollary}[Common width]\label{wm:common}
In Rules~1, 2 and 4 of Section~\ref{sc:rules} at a stopped
state, find and perform the common movement of
Lemma~\ref{sc:width}, including a supplied positive integral
cap if present. When seals are present assume a cap $L$ and
clearance $\theta\ge 2L$. For the actual numerical width
$\delta$ the total cost is
\[
                 \preceq n^2\sqrt{1+\min\{n,\delta\}} .
\]
The basis shift~\eqref{wm:cost} holds with $u=2\delta$, clipping
is maintained, and the remaining clearance is $\theta-2\delta$.
\end{corollary}

\begin{proof}
Take $T$ to be the singletons at the selected vertices.
Compute $R$ as the minimum of the cap and the lengths of
all edges incident to selected vertices, ignoring absent
bounds. If both are absent the tree has one vertex. In
this case use instead
\[
                      R=1+\sum_i|\lambda_i|+\sum_j|\sigma_j|.
\]
An available two-singleton change exists by completion and
refinement, so this is strictly larger than the minimum
half-gap. The sums can use upper bounds for absolute fees
when their signs are represented implicitly. All finite
limits are obtained by scalar scans, and $\delta\le R$.

Use the temporary pairs of Corollary~\ref{wm:weak} for
$T$ alone, with source price zero and $x_i$ of price
$-2\lambda_i$. On the table omitting the other singletons,
run the stopping version of Theorem~\ref{alg:fastmove} with
$U=2R$. Up to the first grouping, for distinct $i,j\in T$
the least physical gap in doubled units for these two
singleton positions at time $r$ is
\[
                  2(\mu_{ij}-\lambda_i-\lambda_j)-2r .
\]
Here $\mu_{ij}$ refers to the physical witnessing origin.
Only the attainment of zero is tested. With seals,
Lemma~\ref{tl:seal} makes this test exact at every admissible
time, irrespective of the costs of strictly slack virtual
choices. When their vertices are distinct, the initial numerical
gap is at least the distance between them, and that
distance is at least $2R$. Indeed the two end edges of
their path are distinct by nonadjacency. When their vertex
is common the finite gap is even by~\eqref{sc:parity} and
the parity of the fees.

Thus no temporary grouping can occur at $r<2\delta$.
If $\delta<R$, there is a regular choice reaching zero
at $r=2\delta$ and the test detects it before the next
advance. Equivalently, advancing further with all the
temporary pairs separate would give a negative total
price on a regular choice. Hence in all cases the returned
time is $2\delta$. This includes equality with the cap or
with an incident length, when no grouping test at the endpoint
is needed.

For the actual move use Corollary~\ref{wm:weak} from the
entrance with $u=2\delta$. A pair with just one selected
singleton starts with physical gap at least $2R$, by its
path's selected end edge. Its gap drops by only $r$.
This proves the earlier-time conditions in addition to the
ones already checked for two selected singletons. The actual
call therefore admits every unselected singleton at its
original price. Reduce the numerical tree after the move as
in Lemma~\ref{sc:width}. Both runs satisfy the asserted
bound, using the elapsed-time estimate for the first.
In an upper epoch the numerical cap is one, so $\delta=1$
at a stopped state. There we use the unit scans on the
individual sites from Lemma~\ref{alg:width} to keep the
localization~\eqref{sc:local}. This also leaves the interiors
of all unexposed branches unchanged.
\end{proof}

\begin{corollary}[Dense individual widths]\label{wm:dense}
After a full release, at a lower-band Rule~3 step, all
individual widths and the corresponding physical movement
can be computed in time $\preceq n^{5/2}$. One may impose
clipping on all small ordinary branches at exit.
\end{corollary}

\begin{proof}
Use the trial of Lemma~\ref{alg:width} on the whole root.
If necessary prepare the join entries from the released
forest by Lemma~\ref{alg:fans} in time $\preceq n^{9/4}$.
In the trial copy all singleton rows before adding the
temporary contacts. Keep these as the test rows, with
zeros on the added positions. The one-source move in
Lemma~\ref{alg:gauge} has $O(n)$ axes and $O(n)$ tests, and
may use all the temporary pairs in mergers. The required
duration is obtained by summing absolute fees, including
those of the temporary pairs, and scanning the initial top
prices. Rounding up with an extra two units if necessary
gives the strict bound of that lemma with scalar arithmetic.
Use Theorem~\ref{alg:fastmove} without a grouping stop.
Read the minima by scanning the columns of each transformed
test. This costs $O(n^2)$ further operations and yields
exactly the truncated individual widths by
Lemma~\ref{alg:width}.

Return to the entrance and use the actual temporary pairs
of Lemma~\ref{alg:width}, with their offsets for unequal
widths. The prices of both ends of each such pair are even.
The numerical targets are admissible by Lemma~\ref{sc:width},
so the temporary pairs stay separate to the specified end.
Drop the auxiliary positions and retain the real basis
changes and contact tables. By~\eqref{wm:time} each of the
two motions costs $\preceq n^{5/2}$ independently of its
duration. No separate movement at every intervening interior
site is needed here. In fact the lower band requires
\eqref{sc:bound}--\eqref{sc:parity} and a valid forest, all
preserved by this procedure. The additional physical
localization~\eqref{sc:local} is used in the upper band,
to which the digit cannot return after entering the lower
band because the number of live singletons never increases.
Finally, clipping on the requested ordinary branches can be
carried throughout by the theorem or imposed once on the
whole released forest by Lemma~\ref{tl:clip}.
\end{proof}

\section{Implementing a change of origin or of fees}\label{sec:repair}

There are two different uses of the price forest after an exchange.
A change of origin turns the old physical chart into its pivot,
with a reversal of certain prices. Observation then increases some
of the fees in the new chart. We give separate algorithms. The
first uses the entire old hub forms. The second uses the actual
cost of an attainable test in the old chart to bound the amount
of work after a fee increase.

\subsection{Nested bordered kernels}

\begin{lemma}\label{alg:kernels}
Suppose $r$ requests ask for nonzero solutions of
\eqref{sc:border} on nested index sets of maximum size $d$ in
one alternating matrix. The border may be different in each
request. Given nullity one in every request, the cost is
\[
           \preceq (1+d)^{9/4}+r(1+d)^{5/4}.
\]
In particular, given the hub forms, all these solutions in a
forest on $n$ axes for one pivot of width $b$ cost
$\preceq n(1+b)^{5/4}$, before multiplying by the physical
matrix outside the requested sets.
\end{lemma}

\begin{proof}
Order the indices to make all sets prefixes. The unbordered
matrix of any requested prefix has nullity at most two. Indeed
one border can increase rank by at most two. Omit empty families
and use direct elimination for $d\le 8$. Split the requests at
$\lfloor d/2\rfloor$ according to prefix length. The short
requests are a recursive problem on the short prefix. For the
others let $J_0$ be the shortest requested long prefix. Take a
maximum regular principal submatrix on $J_0$ by
Lemma~\ref{alg:mm}. To see that an ordered column basis gives
one, write the other columns as linear combinations of this
basis. The same coefficients express the other rows in terms
of the corresponding rows, by alternation. Thus the restriction
to the chosen rows and columns still has the full rank.

Eliminate this regular submatrix. The long requests are now
prefixes starting with at most two residual indices of $J_0$.
Their maximum length is at most $d/2+2$. The new common matrix
is the Schur complement on the remaining axes. Transform all the
border columns together. If $B$ is the block eliminated and
$C$ its rows on the residual positions, a border with blocks
$u,v$ becomes $v+C^\top B^{-1}u$. Its last diagonal entry stays
zero since $B^{-1}$ is alternating. Elimination preserves the
nullity. After recursion recover the eliminated coordinates as
$-B^{-1}(Cz+u\alpha)$, padding the residual solution $z$ by
zeros. In both directions work with strips of at most $d$
columns and use Lemma~\ref{alg:mm}. Padding, scaling the individual
columns by their own $\alpha$, copying, and restricting the
prefixes fit the claimed bound at this node.

At any recursion depth the total of the dimensions is at most
$d$ plus two per preceding split, and the number of nodes before
depth $j$ is less than $2^j$. The maximum dimension after $j$
steps is at most $d/2^j+4$, so the added total is $O(1+d)$.
Each request occurs just once at a depth. Summing gives the
first assertion.

In the forest, follow a largest child at each join to partition
the branches into chains. From a parent to any other child the
size at least halves. Every pivoted axis thus occurs in the
largest requested set of at most $1+\log_2 n$ chains. The sum
of the maxima is $O(b\log(2+n))$, the total number of requests
is $O(n)$, and $d\le b$. The order within each chain is obtained
by appending indices of newly joined children from the bottom
up. Lists of the pivoted indices of all the components cost
$O(n(1+b))$ by merging in this order or concatenating the child
lists. This proves the second assertion.
\end{proof}

\subsection{Batched fans and the contact table}

Call the contacts between child components just before clearing
them the \emph{join entries}. Each unordered pair of underlying
indices has a unique join, counting a leaf pair as a join. The
entries read there need not agree with the corresponding entries
after all the basis changes.

\begin{lemma}\label{alg:fans}
All the new bases and prices of Proposition~\ref{sc:repair},
their join entries and the final physical matrix can be computed
in $\preceq n^{9/4}$ time. From existing bases, extracting all
join entries costs the same. For a forest of branch count at most
$H$ per path, the old hub forms and the new fan choices alone,
apart from the bordered solves and physical products, also admit
a bound $O(n(1+H)^2)$.
\end{lemma}

\begin{proof}
Here and below a basis may be stored by its leaf changes and fan
rows. First consider applying $k$ consecutive fans to rows of
external coordinates. Write the elementary factors on the right
as $I+e_{i_j}u_j^\top$, where $u_j(i_j)=0$, allowing repeated
hubs. For an initial row $v$ its successive hub entries are
\[
       b_j=v(i_j)+\sum_{i<j} b_i u_i(i_j),\qquad
       v_{\rm out}=v+\sum_j b_j u_j^\top .
\]
Thus transformations of $O(n)$ rows of length $O(n)$ cost
$\preceq n k^{5/4}$ for the triangular solve and
$\preceq n^{9/4}$ for the final product when $k\le n$.
If there are only $O(k)$ rows, both terms are
$\preceq n k^{5/4}$ by strips of width $k$. The same formulas
with reversed order and opposite signs undo the changes.
Leaf changes take linear time per row.

To read an old hub $j$ of a branch $C$, start with $e_j^\top$.
Apply the inverse of the factor of $C$ itself, then the inverse
factors of its descendants in reverse order, ending with the
inverse leaf changes. This gives $e_j^\top P_C^{-1}$.
Equivalently start with the fan row of $C$ just after undoing
its factor. Thus one may start a row at its own time in the
reverse list and ignore all earlier changes. To do this, bisect the list, solve
the first half, apply those changes to the rows that need them
across the split, and solve the second half. Equivalently propagate
a row born in the first half through its remaining suffix of that
half, and apply the complete second half to all such rows before
returning. The latter order applies when computing all final
readouts. This computes the old forms $f_C$ in physical coordinates.
Use Lemma~\ref{alg:kernels} and calculate the other coordinates
$p=K[C]z+\alpha f_C$ in \eqref{sc:border} by one product with
the columns $z$ extended by zero, retaining only rows in $C$.
All $z$ have support within the pivot. Interchange on the pivot
to get $p'$ as in Proposition~\ref{sc:repair}.

For the new fans start with each $(p')^\top$ multiplied on
the right by the direct sum of the new leaf bases. In particular,
use the inverse transpose of the old basis at a selected pair.
These initial leaf operations take one scan per form over the
axes of its component. Process the branches in children-first
order. At each branch
choose the least-price eligible hub and normalize the row.
In a bisection solve the first half, then apply its now known
factors to the forms waiting in the second half, then solve that
half. Disjoint components have no effect on each other. The
row at decision time is therefore exactly $(p')^\top P_*$ in
the notation of Proposition~\ref{sc:repair}. Keep ordinary price
arrays in this scan. At a split of length $k$ the batch involves
at most $k$ forms, so the preceding strip bound applies. Summing
over the bisections gives $\preceq n^{9/4}$. For the direct depth
bound let each fan act only on the rows at its ancestors and
only on its own coordinates. There are at most $H$ relevant
ancestors, and the sum of support sizes is at most $nH$.
The price work fits this bound with $H$ replaced by $1+H$.

It remains to extract all join entries. Incorporate the leaf
changes into $K$ first, saving leaf entries. In the resulting
alternating form denote the initial columns by $e_x^0$ and the
successive changes by
\[
      e_x\gets e_x-\rho_r(x)b_r,\qquad
      \supp \rho_r\subseteq C_r .
\]
Here $b_r$ is the current hub and $\rho_r$ vanishes there. The
same triangular solve gives all $b_r$ in initial coordinates,
by applying the factors to the rows of the identity. The hub
row immediately before change $r$ is
\[
 u_r(y)= K(b_r,e_y^0)-\sum_{j<r} K(b_r,b_j)\rho_j(y).
\]
Compute the full matrix of the middle pairings, zero its diagonal
and upper triangle, and multiply. The join entry at $x,y$ is
\begin{equation}\label{eq:join}
 K(e_x^0,e_y^0)
 -\sum_{r:y\notin C_r}\rho_r(x)u_r(y)
 +\sum_{r:x\notin C_r}\rho_r(y)u_r(x).
\end{equation}
In a single change the quadratic term vanishes by alternation.
The changes involving just one of $x,y$ are precisely those
affecting the entry before the first common join. This proves
the formula. Mask each $u_r$ on $C_r$ and use two products.
Writing the masks takes $O(n^2)$ operations, even with the
membership lists stored separately at every branch. The physical
pivot itself has the required bound by Lemma~\ref{alg:mm}.
\end{proof}

In the product forming $Kz$ one may also pay
$\preceq R_y(n,b)$ by cutting the pivot width into strips of
length $\lceil n^y\rceil$ as in Lemma~\ref{alg:time}. The same
estimate applies to the physical pivot by forming its inverse
on the pivot and using strips for the outer dimensions or the
inner dimension, as appropriate. These refinements will be used
when the number of changes of origin is large.

\subsection{Raising fees}

In this subsection $d_i$ is an increase of the \emph{physical}
fee $2\sigma_i$. It is even, between zero and eight, and nonzero
on $k$ pairs. The physical matrix is unchanged. Use the same
underlying vector space on the axes of a subtree before and after
the change. For a nonzero linear form $r$ let $\nu(r)$ be the
least price of a basis vector on which it is nonzero, and put
$\nu(0)=+\infty$. A forest change is increasing at its exit if
$\nu_{\rm new}(r)\ge\nu_{\rm old}(r)$ for every form. Equivalently,
in the expansion of a new vector in the old basis, every contributing
old price is at most its new price. Apply the inequality to each
old coordinate readout for one direction, and use linearity for
the other. Thus increasing changes on disjoint groups preserve
admissibility of the contacts between the groups.

\begin{lemma}[Repricing]\label{alg:reprice}
Fee increases as above admit an increasing change at every old
subtree when it is processed, allowing the output of a subtree
to be a forest. On an old branch $C$ of length $l$ put
$D_C=\sum_{i\text{ in }C}d_i$. The change there can be made
by a one-source motion of duration $l$, scanning at most
\begin{equation}\label{eq:cutoff}
                         \min\{l,D_C+1\}
\end{equation}
unit intervals and making at most one further fan. The sum of
lengths of branches of size greater than any fixed threshold
on a path cannot increase. On a subtree of size $a$ with
$k>0$ changes the work, including the basis transformation but
excluding its application on outside rows, is
$\widetilde O(a^3 k)$.
\end{lemma}

\begin{proof}
Skip unchanged subtrees. At a changed leaf raise one of the
two prices by $d_i$. At an old branch take the already processed
child forests together. The old hub form $f$ in physical
coordinates, normalized on the old hub vector $h$, has least
old base price $\alpha$, the hub price. Give a new source with
this row price $-\alpha$. The induction hypothesis makes its
contacts admissible. Move the source by $l$ and remove it.
Every old nonhub readout at the base, still the corresponding
readout at the old top, loses at most $l$ in minimum by
Lemma~\ref{alg:flow}. The readout $f$ has final minimum at least
$\alpha+l$ by the source constraint. These are exactly the
required inequalities for the old top. The parity condition is local to a
positive branch. Each new join has common parity by the
zero-sum contacts in the one-source scan. Different parts of
the returned forest can have different parities.

For the depth assertion follow one leaf. In unit time at most
one branch on its path grows, and a new branch uses only
indices inside the current old component. Replacing the old
branch therefore contributes at most its discarded length if
its size exceeds the threshold and zero otherwise. This same
argument bounds the increase in large depth in a singleton
motion of duration $b$ by $b$.

To prove the cutoff, consider \emph{all} nonzero rows $r$
vanishing on $h$, with zero direct entry to the source. Write
$\beta$ for the least old base price seen by $r$. Before the
increase there is a regular choice with source and test costing
exactly $\alpha+\beta$ in physical pair fees. For the lower
bound give them prices $-\alpha,-\beta$. For attainment restrict
$f,r$ to their least layers. The restricted $r$ is nonzero and
vanishes on $h$, while the restricted $f$ takes value one there.
Consequently $r$ on this layer does not annihilate the kernel
of the restricted $f$. By fullness of the old branch and
Lemma~\ref{sc:response}, the two-axis test is nonzero on an
actual selection. This argument uses the old child table before
the fan, with both tests attached at that join.

The same choice is still regular. Its fee went up by at most
$D_C$. At the start of the motion the test minimum
$g_r(\alpha)$ of Lemma~\ref{alg:gauge} is at least
$\alpha+\beta$ by induction. Thus throughout the motion after
elapsed time $D_C$, the minimum is constant and equal to the
new optimum for every such $r$. On an open interval of fixed
basis each nonzero $r$ in this space must read an active axis,
since all other slopes of its minimum are strictly positive.
Thus restriction to the active span is injective on the whole
space of rows annihilating $h$. This space has dimension
$|C|-1$, so the active span in $C$ has at least that dimension. Every part has
at least one inactive direction. Since a positive old branch
has at least four axes, the only possibility is one lengthening
part filling $C$. Its hub can persist. With just this part the
source directly meets the hub, and each other axis needs at most
one further addition of it, at the crossing in
\eqref{eq:predict}. All additions use the same hub and can be
combined, including their effect on the stored fan. If the
first unit in this configuration has already been processed,
use its endpoint as time zero and include the crossing at delay
zero. This accounts for exactly the remaining corrections.
Scanning one more interval to establish the configuration gives
\eqref{eq:cutoff}. The algorithm need never list the tests $r$.

Use the explicit table of the subtree and carry as tests its
old hub readouts and an identity matrix. Undo the old basis
changes in reverse order. A unit interval takes
$\widetilde O(a^2)$ by the scan and the disjoint fan changes of
Lemma~\ref{alg:flow}, including the inverse fans on opening.
The last combined fan also fits this bound. There are $O(a)$
old branches and $D_C\le8k$. Computing the old readouts directly
or by Lemma~\ref{alg:fans} fits the asserted cost.
\end{proof}

\begin{corollary}\label{alg:observe}
A full observation at the entrance to an upper epoch costs
$\preceq n^{5/2}$, including its action on all outside rows.
It leaves no nonempty neutral selection.
\end{corollary}

\begin{proof}
Prepare all old physical readouts and the physical matrix, using
Lemma~\ref{alg:fans}. For each maximal subtree of size $a\le M$
use Lemma~\ref{alg:reprice} internally for
$\widetilde O(a^4)$ and apply its dense change on outside rows
and columns by ordinary multiplication in $O(na^2)$. These costs
sum to $\widetilde O(nM^3+n^2M)$. Treat larger old components
literally, in children-first order. Carry the old readouts among
the $O(n)$ outside rows. At a component $C$ the unit scan and
all its updates take $\widetilde O(n|C|)$, since fan supports
in one step are disjoint and opening also involves disjoint
supports. Charge this times $l_C$ even when a shorter computation
is possible. We have
\[
            \sum_{|C|>M}|C|l_C\le n H_>.
\]
Lemma~\ref{sc:depth} now gives the bound. Every nonempty real
exchange had nonnegative fee, and every pair was observed with
a fresh record. Such exchanges all have strictly positive fee
afterwards.
\end{proof}

\section{Recovering real choices from a dense table}\label{sec:dense}

We now give the unrestricted search used after individual
movements. The input has an explicit price forest. We must
select actual leaves even if several different selections of
zero fee are possible. For the faster procedures to follow,
an additional property of this selection will be useful.

\begin{lemma}[Realization]\label{alg:realize}
For each arm $u$ of a top part $i$, place a separate pair
$(h_i,u)$ in the table of zero-sum contacts at the root, copying
the hub contacts and keeping the whole within-part block zero.
Keep the live singletons. For any fixed singleton set $U$,
regular choices in this table exist exactly when some tight
$(U,D)$ exists. Given such a regular choice, one can find a
real $D$ in $\preceq n^{9/4}$ time. At every component containing
any of these pairs the chosen input has a nonzero arm response.
The same recovery works for a subtree with a nonvanishing
linear test on its star, including a test by two additional axes.
\end{lemma}

\begin{proof}
Choosing two copies in one part gives two identical hub rows
in the chosen principal submatrix. Thus the regular choices
use at most one. The assertion about existence follows by the
two substitutions of Lemma~\ref{sc:response} and the root test
of Lemma~\ref{sc:star}. Multilinearity gives an existence
test even when no single real input equals the chosen pure arm.

\paragraph{Passing down a test.}
In a regular choice hold all inputs but one child fixed. Represent
a child by two columns with mutual entry $d$, having external
contacts evaluated on $h,v$. This realizes $d+h\wedge v$
including the empty response $(1,0)$. The Pfaffian with one
child variable is a nonzero linear functional of $(d,v)$.
Try the empty child first. If that succeeds, use no leaves in
the child. Otherwise the scalar coefficient vanishes and the
test on the arms is nonzero. Hence this child, if used, will
have a nonzero arm. At a leaf the real pair passes, since its
response together with the empty one spans the star.

For a test supplied on a single subtree, first evaluate the
functional at $(1,0)$ in the same way. A nonzero result returns
the empty realization immediately. Otherwise only the arm
functional remains, as in the child calculation.

At an internal child write the arm test as $g^\top v$,
extending $g$ by zero on the hub $j$. Use the equality part
$f^0$ of its old fan at the base. The two axes $F_0,R_0$ of
Lemma~\ref{sc:response} with rows $(f^0)^\top,-g^\top$ and
mutual entry zero test exactly this functional. Copy hubs
among its children and use Proposition~\ref{alg:short} with
just these two singletons. It must succeed by fullness.
This gives a regular starting choice for the next substitutions.
One can retain just the price layer of the passing arm in $g$
when the test is homogeneous. More generally the responses of
individual inputs are homogeneous for total price, since only
equality terms survive. Thus passing a test restricted to one
nonzero arm layer also passes the original arm test. The
empty-first rule is used before restricting the test.

Resolve the children successively, always preserving regularity.
A resolved child must return both $d$ and $v$, up to a common
nonzero factor. In particular a scalar that was immaterial to
its test may matter to the next child. Let $B$ be the regular
test matrix \emph{after} substituting the resolved children,
including their mutual entries. Order the two test axes first
and vary just the
row and column of $R_0$. The coefficient of a variation $u$
in the column at $R_0$, divided by $\Pf B$, is
\[
                       e_{R_0}^{\top}B^{-1}u .
\]
Indeed expansion at this column gives the signed cofactors,
and Lemma~\ref{alg:pf}(ii) gives their common normalization.
Varying the mutual entry and each coordinate of the test row
in \eqref{eq:pf-test} returns the normalized scalar and arm
entries. This takes one inverse row and a multiplication by
the chosen child columns. The responses are therefore computed
by field operations, without access to any Pfaffian oracle.
Resolving a previously empty child costs only its empty test.

\paragraph{Cost of passing tests among siblings.}
A convenient fixed ambient space has a column for each child
hub, its possible arms and one extra coordinate touching only
that hub, with entry one from the hub. The child's second
column is the arm combination plus $d$ times this extra
coordinate. Include fixed test axes or singletons. Denote by
$s$ the sum of dimensions of the still variable column spaces.
At the beginning there are also the fixed columns. When one
choice per space gives a regular matrix, the restriction to the
fixed columns has nullity at most the number of spaces, since
its kernel must inject into their chosen columns' dual space.
Schur-eliminate a largest regular principal block on the fixed
columns, retaining the entire variable spaces. All choices
preserve regularity in both directions by the Schur identity.
If one variable remains the fixed restriction has odd order
and nullity precisely one, so a linear test is its contact
with a kernel vector.

Split the spaces by dimension, fixing one side at the current
choice, eliminating on the fixed columns, and recursing on the
other side. Then use those returned choices in the table before
the split, fix them and recurse on the remaining side. The
matrix of all fixed choices can be formed by congruence. All
work at such a split costs $\preceq s^{9/4}$ after the first
fixed-column elimination. A space larger than $s/3$ can be
separated alone, with remainder at most $2s/3$. Otherwise add
spaces until the first side reaches $s/3$, so both fit $2s/3$.
Every nonsingleton subproblem thus shrinks geometrically and
the dimension sums at a level do not increase. At the root
this pays $\preceq n^{9/4}$ including the initial elimination.
Here the costs of solving the tests within the children are
still separate.

\paragraph{A long chain.}
At an internal join on $a$ axes let $B_*$ be a largest child
and let $b$ be the total size of the others. To avoid paying
a square cost in $a$ at every such join, first restrict $B_*$
to one arm. More explicitly, divide its candidate arms in
half and test if any choice in the first half or with $B_*$
empty passes. This is the assertion that $g$ does not
annihilate the span of the responses to $f^0$, computed by
Lemma~\ref{alg:move} with the within-$B_*$ zero block implicit.
The test on a hyperplane takes a scan for proportionality.
If it fails the second half must work, since one passing
choice uses at most one arm. Continue until one arm is left.
The cost is $\widetilde O(ab)$ since $b\ge2$. The two-singleton
search now has only $O(b)$ axes. Leave this child's current
choice fixed until all other children have returned. Their
tests cost $\preceq b^{9/4}$ by the preceding division.

For the last test restore the full candidate space of $B_*$.
The current choice still passes. Obtain the kernel vector on
the fixed side of order $O(b)$, then multiply into the full
space in $O(ab)$ time. All contacts between $B_*$ and the
other children can be read or evaluated in that time. In
particular their fixed second columns are supported on disjoint
children. The final recovery of the response by the inverse
row also uses order $O(b)$ and $O(ab)$ scalar work. No
within-$B_*$ table is built at this join. The total here is
$\preceq ab+b^{9/4}$. An axis counted in $b$ is in a child
of at most half the parent size, so $\sum b=O(n\log(2+n))$
over all joins. Each join receives a real test at most once.
This proves the cost bound and, by the empty-first rule, the
assertion on nonzero responses throughout the chosen subtrees.
\end{proof}

\begin{corollary}\label{alg:dense}
The initialization of a digit, an individual movement followed
by maximum tight consumption and repair, and the extraction of
data for a carry each cost $\preceq n^{5/2}$ with an explicit
forest. A dense search for just two singletons followed by
realization and repair costs $\preceq n^{9/4}$.
\end{corollary}

\begin{proof}
Initialization uses the leaf bases and the given tree. For the
upper individual movements use \eqref{sc:regions}, and in the
lower band use Lemma~\ref{alg:width} with
Theorem~\ref{alg:fastmove}. Make the copied table once at the
end of the movement. Use Theorem~\ref{bl:maximum} at full cap,
or Proposition~\ref{alg:short} for just two singletons. The
intermediate pivots of the search take place solely on the
copied table. Use Lemma~\ref{alg:realize} once with the final
choice translated back to the original copied table, pivot
the resulting real support, then apply Proposition~\ref{sc:repair}
and Lemma~\ref{alg:fans}. Dropping consumed axes is a restriction.
For the carry obtain the join entries by Lemma~\ref{alg:fans}
and use Proposition~\ref{sc:carry}. All procedures work in the
presence of neutral inputs.
\end{proof}

\section{Local repair with explicit external contacts}\label{tl:local}

A change to one pair can affect the bases at many successive
branches. We shall need the effect of their product even on test
rows outside the part being repaired. A dense multiplication for
each touched subtree would be too expensive. We give a bound for
a subtree on $a\le 2\sqrt n$ axes, with $O(n)$ external rows. It uses
the actual response of the pairs chosen in the preceding pivot.
In particular the bound for raising fees below does not apply to
an arbitrary list of pairs named independently of the pivot.

\subsection{Normalization of the fans}

For a branch of length $l$ with hub $j$ use its base prices $q_i$.
We call the fan \emph{clipped} if
\begin{equation}\label{tl:range}
           f_i\ne0\quad\Longrightarrow\quad
                     q_j\le q_i\le q_j+2l .
\end{equation}
Either equality is allowed. The lower bound already holds in
\eqref{sc:fan}. We shall require the upper bound on specified small
branches.

\begin{lemma}[Clipping]\label{tl:clip}
A price forest can be clipped on any specified branches without
changing the hub indices, lengths, prices or equality responses.
The basis change at the exit of each subtree adds to each column
only combinations of columns of strictly lower exit price. All the
fans and the contact blocks in the resulting forest, together
with its action on $O(n)$ external rows, can be computed in
$\preceq n^{9/4}$ time. If the only changes are clippings at a
disjoint collection of current top branches, the cost there,
including the external action, is $O(n^2)$.
\end{lemma}

\begin{proof}
At a single branch drop the entries with $q_i>q_j+2l$. They
involve strictly different prices at the base. At the exit the
hub column added back to column $i$ has price
$q_j+l<q_i-l$. In particular this adjustment preserves leading
terms at both ends. The equality case of the upper bound must
be retained in this argument.

For the induction, let $b_i$ be the old child basis at a join,
and write the new one as
\[
                  b'_i=b_i+\sum_{q_k<q_i}u_{ki} b_k .
\]
Contacts still have nonnegative sums, and those of sum zero
are unchanged. Indeed a changed term at sum at most zero would
have come from an old term of negative sum. Keep the physical
linear form $g$ with $g(b_i)=f_i$ until the current branch itself
is clipped. Its new entries $g(b'_i)$ below $q_j$ vanish, and
those at $q_j$ are unchanged. In particular $g(b'_j)=1$. Compare
the old and new columns after using this form in the two fans.
For $i\ne j$ their difference is
\[
 \sum_{\substack{q_k<q_i\\ k\ne j}}
           u_{ki}(b_k-f_k b_j)
                   -g(b'_i)(b'_j-b_j).
\]
The columns occurring in $b'_j-b_j$ are arms of base price
strictly below $q_j$. Thus for the hub as well as for every arm
all the differences use columns of strictly lower exit price.
Now clip the current fan if required. This proves the induction,
including preservation of equality by Lemma~\ref{sc:star}.
An exterior join uses the same contact argument.

Here are implementation details for dense normalization. Order
the leaves by a traversal of the tree, so that each branch is
an interval. First put all the old rows $f^\top$ on the common
index set, each extended by zeros and tagged by its branch.
In order from parents to children, multiply the rows of strict
ancestors of the current branch on the right by its coordinate
matrix $F$. This adds an outer product of the current hub column
masked to those rows and the off-hub part of $f^\top$. At the end,
multiplication by the inverse leaf bases gives all the physical
rows $g$. Indeed a row has been multiplied by exactly the
descendant coordinate changes in order from its own join down
to the leaves. Starting from these rows in the leaf bases,
visit the branches in reverse order. At a branch read its current
row on its interval, clip as prescribed, and apply the new fan
$F^{-1}$ on the right. Operations previously made on disjoint
intervals cannot affect this read. Each operation needs a row
and a hub column, with the coefficients found by a linear scan.
The row positions and hub indices are fixed. Both schedules cost
$\preceq n^{9/4}$ by Lemma~\ref{alg:time} with $H=O(n)$.

The same fan schedule on other rows applies the resulting basis.
For a congruence start with the physical table in leaf bases
and apply each new fan on both sides. Read the cross blocks
at each join before applying its fan. It suffices to read the
rows of all children except a largest child, using alternation
to recover the opposite blocks. An axis belongs to such a child
only $O(\log(2+n))$ times since its containing size at least
doubles each time. This gives $O(n\log(2+n))$ scheduled row
reads, including the leaf and root data. If starting in an
old exit basis, first undo the old fans in reverse order of
formation. These costs fit the same bound. For changes at
disjoint top branches alone there are $O(n)$ coefficients in
total and each acts on $O(n)$ entries.
\end{proof}

\subsection{How much the depths can change}

The depth of a branch is the sum of the positive lengths from
the root down to its base, including its own length. For distinct
leaves $x,y$ their \emph{common depth} $d(x,y)$ is the sum of the
lengths of the branches containing both. A singleton counts as
one leaf here. For a union $Y$ of whole leaves let $d(Y)$ be the
largest depth of a branch meeting both $Y$ and its complement,
or zero if none exists.

We will read these depths from the price filtration alone.
Write $\Pi_Y$ for the physical projection onto \emph{both} the
$z$ and the $p$ coordinates of $Y$. For a nonzero operator $A$
on a split space with priced coordinates, define its degree
to be the greatest output price minus input price over nonzero
entries. It is the greatest increase of level of a vector.
The degree of zero is $-\infty$. For any upper bound $b$ on
the degree let $[A]_b$ consist of the entries with difference
$b$, using zero elsewhere.

\begin{lemma}[Depth from the filtration]\label{tl:depth}
Let $R$ be the root display of a price forest, with all contacts
cleared. For every nonempty union $Y$ of leaves,
\begin{equation}\label{tl:split}
                  \deg(R\Pi_Y R^{-1})=2d(Y).
\end{equation}
Consequently, if two displays with the same physical axes and
leaf partition assign levels differing by at most $D$ to each
nonzero physical vector, the two values of each common depth
differ by at most $D$.
\end{lemma}

\begin{proof}
For operators of degrees at most $b,c$, respectively, one has
$[AB]_{b+c}=[A]_b[B]_c$, by inspecting intermediate prices.
Thus conjugation by an isomorphism of filtrations preserves
degree and acts on the top part by conjugation with its
price-preserving part. Since prices on paired coordinates
$z_i,p_i$ are opposite, each part of a self-adjoint operator
for the polar pairing is self-adjoint. The operator in
\eqref{tl:split} and its analogues below are self-adjoint by
the isometry property of a display.

We record how the projected operator acts on equality responses.
At the exit of a component $C$ write $A=R_C\Pi_{Y\cap C}R_C^{-1}$.
For any $b\ge\deg A$ the map $[A]_b$ leaves invariant the space
\[
               P(u)=\{x:c(x)u=0\}
\]
for every nonzero equality response $u$ to a real input on $C$.
Moreover $P(u)$ is totally singular and has dimension $|C|$.
For the proof, the unrestricted exterior vector for an input
$J=V(D)$ is killed by $R_C M_J$ by \eqref{sc:spin}. This space
is invariant under $A$ because $\Pi_{Y\cap C}$ preserves $M_J$.
Take the parts of highest price of all its vectors and take
their span. The dimension is still $|C|$, as one sees by
extending bases through the increasing price levels and keeping
the new top components at each extension. This span is invariant
under $[A]_b$. Indeed, on a top component its image is zero or
is the component of the image vector at the input level plus
$b$. It lies in $P(u)$ since the term of highest possible price
in $c(x)$ applied to the unrestricted exterior vector uses the
top part of $x$ and exactly $u$. Here exterior monomials are
priced by their price sum, so contraction by $p_i$ has change
$-q_i$. Finally $P(u)$ is totally singular by $c(x)^2=z^\top p\,\id$
and $u\ne0$, hence has dimension at most $|C|$. This proves
the assertion.

At a positive branch with hub $j$ denote the two coordinate
halves by
\[
 X=(p_j,z_{i\ne j}),\qquad Y_*=(z_j,p_{i\ne j}).
\]
We also denote their coordinate subspaces by these letters.
Prices of $X$ decrease, and those of $Y_*$ increase, by the
branch length. For the current join let $R_0$ be the part of
degree zero of the contact clearing and the fan at the base.
It is an isometry, given by the contacts of sum zero and the
equal-price fan entries. Set $L=R_0^{-1}X$ in child coordinates.
The space $L$ is its own orthogonal complement for the polar
pairing.

We need two facts about this join. Choose a nonzero real
equality response $u_i$ in each child $i$ and set
$P=\bigoplus_i P(u_i)$. Then
\begin{enumerate}[label=(\alph*)]
\item $P\cap L$ contains a nonzero vector, for any such choices.
\item Among these choices, the intersections that are lines span
$L$. In particular for each $v\notin L$ some such line has
nonzero pairing with $v$.
\end{enumerate}
To see this, form the exterior product of the $u_i$, apply
$U_{R_0}$ and interchange $z_j,p_j$. The result is a nonzero
odd exterior vector, and its annihilator is the transformed
$P$. This follows from \eqref{sc:spin} and the dimension of
the component annihilators. After the interchange the image of
$L$ is the pure $z$ space. If projection of the annihilator onto
$p$ were invertible, contraction by every $p$ would kill the
lowest nonzero homogeneous part, of positive degree, which is
impossible. This proves (a). When the degree-one term is
nonzero, every pure $z$ in the annihilator wedges to zero with
that term. Hence the intersection is exactly its line. The
degree-one terms are obtained from the empty coordinate and
the two-axis coordinates containing $j$ before interchange, up
to fixed signs. These are precisely the components retained on
the branch by Lemma~\ref{sc:star}. Fullness at the branch proves
(b). The argument uses only real inputs, also over finite fields.

We now induct on the tree. When $Y$ is constant on a subtree
its projection there is zero or identity. When it splits a
subtree, we claim that the degree at the exit is twice the
greatest split depth measured from that exit, and that its top
part maps $X$ to $Y_*$ and kills $Y_*$. In particular the square
of the top part is zero. At a split join let $2t$ be the largest
degree in the children. If no child is split then $t=0$. Write
$N$ for the direct sum of the parts of degree $2t$ from the
children. It suffices to show
\begin{equation}\label{tl:escape}
                              N L\not\subseteq L .
\end{equation}
Indeed the base operation gives $R_0 N R_0^{-1}$ at degree
$2t$. Ascent of length $l$ adds at most $2l$ to the degree and
adds exactly that to the block from $X$ to $Y_*$. This block
is nonzero by \eqref{tl:escape}.

First take $t=0$. The children are partitioned into two
nonempty groups and $N$ is projection onto the first group.
If $NL\subseteq L$, the intersection of $L$ with any of the
direct sums $P$ above is invariant under this projection.
Whenever it is a line, the line must therefore be supported
in a single group. By (b) there is a choice giving a line
in the first group and another giving a line in the second.
Indeed $L$ cannot be wholly in one group since a totally
singular space there would have dimension strictly less than
$\dim L$. Take the child inputs of the second choice on the
first group and those of the first choice on the second.
Each of the two group projections of a vector in the new
intersection is in $L$ and the corresponding original
intersection, whose line is in the opposite group. Thus both
are zero, contradicting (a).

For $t>0$, the induction gives $N^2=0$. It preserves every
$P$ considered above by the invariance of equality annihilators.
If it preserved $L$ it would kill each of the lines in (b),
so $NL=0$ and, by self-adjointness, $\im N\subseteq L$. Choose
a child $i$ whose block $N_i$ is nonzero and another child
$j'$ distinct from $i$. There is a vector outside $L$ supported
on $j'$, for instance a vector of nonzero quadratic form there.
By (b) choose $P$ with $P\cap L$ a line detected by that vector.
But $\im N_i$ meets $P(u_i)$ nontrivially. This follows from
invariance if $N_i P(u_i)\ne0$, and otherwise from
$\im N_i\subseteq P(u_i)^\perp=P(u_i)$. The resulting nonzero
vector in $P\cap L$ is supported entirely on $i$, a contradiction.
This proves \eqref{tl:escape} and completes the induction.

At the root the last clearing is an isomorphism of filtrations
and preserves the degree of the direct sum, proving
\eqref{tl:split}. A change of levels by at most $D$ on the
physical space changes the maximum level increase of any fixed
operator by at most $2D$. Finally $d(x,y)$ is the minimum of
$d(Y)$ over cuts separating $x,y$. Each such cut splits every
common branch. Taking the leaves of the child on the $x$ side
at the first separation splits no deeper branch. This proves
the common-depth assertion.
\end{proof}

\begin{corollary}[Loss of common depth]\label{tl:debit}
Use the bottom-up repricing of Lemma~\ref{alg:reprice} within
a part consisting of ordinary pairs. Let $D$ be the sum of the
increases in the physical fees $2\sigma_i$. If $P,P'$ are the
old and new levels on physical $z$ vectors at the exit, then
\begin{equation}\label{tl:bounds}
                       P\le P'\le P+D .
\end{equation}
For any two distinct leaves $x,y$ the common depth decreases
by between zero and $D$. More precisely, in the repair of each
old branch $C$ containing them, during each unit of its
one-source motion set $s_C(x,y)$ to $1$ if both are in the same
lengthening part, to $-1$ if both are in the same shortening
part, and to zero otherwise. An unchanged old branch is counted
as lengthening its single part for its old length. Then
\begin{equation}\label{tl:units}
  \sum_{C\supseteq\{x,y\}}\;\sum_{\text{units at }C}
             (1-s_C(x,y))
                    =d_{\rm old}(x,y)-d_{\rm new}(x,y)\le D .
\end{equation}
A long final motion implemented by a single fan is expanded
into units only for this count.
\end{corollary}

\begin{proof}
For a linear form $r$ use the minimum price of a basis vector on
which it is nonzero, taking $+\infty$ for the zero form. This
is the least level at which the form is detected. Bounds
\eqref{tl:bounds} are equivalent to the same inequalities on
these minima. For example to deduce the upper bound on levels
apply the upper bound for minima to the forms reading the new
coordinates. The corresponding old coordinate forms give the
lower bound.

The lower bound is the monotonicity of repricing. For the upper
bound, induction suffices on leaves and on direct sums, since a
leaf has only nonnegative price increases with sum at most $D$.
At an old positive branch of length $l$, write $j$ for its hub,
$\alpha$ for its base hub price and $f$ for the old hub form on
the physical space. Write $r=cf+r_0$ with $r_0$ zero on the old
base column $j$. Let $\beta$ be the old base minimum for $r_0$.
The old exit minimum for $r$ is
\[
        m=\min\{\alpha+l\ \text{if }c\ne0,\ \beta-l\}.
\]
In proving the upper bound take $r\ne0$. If the first term
attains the minimum then the old base minimum for $r$ is
$\alpha$. The new base minimum is at most $\alpha+D$ by
induction, and the one-source motion increases it by at most
$l$. This follows directly by following a detected vector
through the motion, since the change of a level per unit is
at most one.

In the other case $\beta$ is finite. Put two extra test axes
with rows $f,-r$ on the physical table, with mutual entry zero.
For tests using both, one can replace $r$ by $r_0$ by a
congruence of determinant one. There exists a real support $J$
making these tests regular at old physical fee
$2\sigma(J)=\alpha+\beta$. Indeed choose a base column of price
$\beta$ detecting $r_0$. By fullness at the old exit its arm
coordinate can be obtained as a linear combination of responses
at this fee. The functional of Lemma~\ref{sc:response} with
$r_0$ restricted to price $\beta$ is nonzero on that coordinate.
At this fee no test term using a higher price of either row
can occur since $f$ starts at $\alpha$. The contact contraction
for a nonzero test therefore gives the asserted physical
regularity. At the new exit the first test, which was the source
of the motion, can be priced at $-\alpha-l$. If $m'$ is the
new minimum for $r$, the second test can be priced at $-m'$.
Their contacts then all have nonnegative sums. Regularity of
the same physical choice and the price bound of
Lemma~\ref{sc:star} give
\[
           \alpha+l+m'\le 2\sigma'(J)
                              \le\alpha+\beta+D .
\]
This gives $m'\le\beta-l+D$ and finishes the induction.

On the split space the fixed complementary subspaces $H_K$ and
$M_\varnothing$ are sent to the two coordinate halves by either
display. The second half carries the dual prices, so its levels
change by at most $D$ as well. More explicitly, the level of
$(0,r)$ there is the negative of the minimum for the linear
form $r$. The level on the sum is the maximum. Thus
Lemma~\ref{tl:depth} bounds the absolute change of each common
depth by $D$.

To obtain the sign, begin at the lowest old join containing both
leaves. They come from distinct children, so their common depth
in the repaired child forest there is zero. Moving from the exit
of a repair to the base of the next old join does not change
the common depth already accumulated. During one motion only
one moving branch per path can change length at a time, and
the slope of the common depth is exactly $s_C(x,y)$. Opening
at zero or creating a new branch at zero causes no jump.
The old depth counts one for every one of the indicated units.
Subtracting gives \eqref{tl:units}, whose terms are nonnegative.
\end{proof}

\subsection{Two exposed axes control the work on a chain}

Count a fan entry as \emph{eligible} if it satisfies
\eqref{tl:range}, whether or not the coefficient is zero. A
chain will be read upwards. Fix a nonempty set $J$ of real
pairs as input and take all other leaves empty. Consider the
successive positive branches containing all of $J$, within an
ordinary forest on at most $a$ axes. At the top we allow a last
clearing of contacts between different exiting parts.

\begin{lemma}[Counting eligible entries]\label{tl:chain}
Suppose all fans on this chain are clipped. Assume that the
unrestricted exterior output has a nonzero two-axis coefficient
of price sum at least $2\sigma(J)-b$, where $b\ge0$. Then,
apart from $O(1+b)$ branches, the total number of eligible
entries on the chain is $O(a)$.
\end{lemma}

\begin{proof}
Take one contributing term with nonzero product in the exterior
calculation of that coefficient. The price losses in all
contractions, fans and ascents are nonnegative and their sum
is at most $b$. Exclude the lowest branch of the chain. At
subsequent joins the side children are empty, so the exposed
degree cannot increase. It is always even and cannot fall below
two on the way to the chosen output. By \eqref{sc:loss}, in
every ascent carrying more than two axes or carrying two without
the hub, the loss is at least $2l$. Omit these $O(b)$ ascents
from the count. In particular, once two axes remain, they
survive as two all the way up.

Add the length $t$ already traversed on the chain to all current
prices. In these shifted prices an ascent changes only the hub,
which traverses the closed interval
\[
                       [q_j+t,\ q_j+t+2l].
\]
After the degree has reached two, follow the two contributing
indices individually. At a fan an index stays or goes to the
hub. The sums of all downward jumps in the shifted prices of
the two trajectories are at most $b$. During a retained ascent
one trajectory traverses the indicated interval and the other
is stationary.

In each trajectory discard an interval if its left endpoint is
strictly below the previous maximum attained on that trajectory.
To bound these discards, track the difference between the running
maximum and the current value. Downward jumps increase this
difference in total by at most $b$, and a discarded traversal
decreases it by at least one by integrality. Thus there are
$O(b)$ further discards. What remains consists of two lists of
intervals, each with disjoint interiors.

Follow any fixed coordinate label from its first appearance
on the chain, cutting its history whenever the label itself
is hub, including at omitted branches. On each intervening
piece its shifted price is constant. There are $O(a)$ pieces
in total since the chain has $O(a)$ branches. For an off-hub
entry to be eligible its shifted price must lie in the
corresponding interval. In each list a fixed price belongs to
at most two intervals. This bounds all off-hub entries, and
there is only one hub entry per branch. The contributing term
is used solely to prove the count.
\end{proof}

Call an input $J$ \emph{active} in an ordinary forest if at
every positive branch $A$ containing at least one pair of $J$
the equality response to $J\cap A$ has $v_A\ne0$ in
\eqref{sc:form}. Here and below intersection of a pair set with
a part means the pairs contained in it. This condition says that
the response and that of the empty input are independent.

\begin{lemma}[Activity at a pivot]\label{tl:active}
On $a$ axes with clipped fans, the number of eligible entries
in all branches meeting an active set of $k>0$ pairs is $O(ak)$.
If the set is the restriction of a tight pivot set to these
axes, it is active again in the repaired subtree with the old
and new origins interchanged, before any fee increase. Both
claims apply locally, even if the return to the old origin
would require singleton axes already consumed outside the part.
\end{lemma}

\begin{proof}
Group branches by their nonempty intersection with the chosen
pair set. Each class is a chain. There are at most $2k-1$
classes since the distinct intersections form a laminar family.
Adjoining missing singletons and the full set gives a tree
whose internal vertices have at least two children. At the
highest member of a class, activity gives a two-axis coefficient
at the exact input fee using just this class's intersection.
Apply Lemma~\ref{tl:chain} there with $b=0$, counting even the
bounded number of exceptions at cost $O(a)$ each.

At each such branch the score-preserving part of the exterior
change in \eqref{sc:comparison} is invertible on equality
responses, as proved in Proposition~\ref{sc:repair}. It takes
the chosen and empty responses to the new empty and return
responses, each up to a nonzero factor. This preserves their
independence. Clipping does not affect it. A later change in
self contacts at nonnegative price sums adds only a functional
of $v$ to the scalar, as shown after Lemma~\ref{sc:neutral}.
Thus the same local argument applies if the return support is
being recorded while other parts of a repair are processed.
\end{proof}

Activity is available in two important cases. If no nonempty
input confined to the part is neutral, the proof of
Lemma~\ref{sc:neutral} forces the scalar to vanish for every
nonempty local input, and a zero response cannot contribute to
a tight pivot. With possible neutrals, at each substitution in
Lemma~\ref{sc:response} one may first try the empty input for
the child using the current nonzero test. If the empty input
fails, any successful choice there has nonzero arm. This
includes a test formed with two specified outside axes. In a
witness with the fewest chosen real pairs the condition also
follows by deletion. A nonempty local response proportional
to the empty one could be replaced by the empty one without
destroying the nonzero coefficient. Lemma~\ref{alg:realize}
implements the needed choices. We will use this requirement
only on the parts for which an external update is charged by
the next proposition.

\subsection{The external action of repricing}

\begin{proposition}[Repair of a small component]\label{tl:small}
Suppose a current top component on $a\le 2\sqrt n$ axes contains
only pairs and has clipped fans. A specified set $J$ of $k>0$
pairs is active. Raise the physical fees of these pairs by
nonnegative even integers of total $D=O(k)$, preserving the
parity conditions. An increase may be zero. Given the table in exit
coordinates, including the internal block, one can compute a
repaired clipped forest and its change of basis on $O(n)$
arbitrary external rows in
\begin{equation}\label{tl:patch}
              \preceq (na+a^3)k\preceq n^{3/2}k
\end{equation}
operations. This includes retaining the full new internal block.
For a collection of disjoint components one may apply both sides
of the corresponding congruence at the sum of these costs.
\end{proposition}

\begin{proof}
Tag the $k$ pairs. These tags refer to the present calculation,
independently of the observation marks in the digit algorithm.
Use the repair from Lemma~\ref{alg:reprice} from children to
parents. An old branch with no tag below it requires no repair.
Use the old physical hub forms, recorded before the repair.
Clip the changed fans when formed and on shortening. During a
lengthening of a single positive branch retain its hub, adding
to the fan when required. On an opening at zero restore the
child bases. The validity of this convention follows from
Lemma~\ref{tl:clip} and the positive-height additions described
after Lemma~\ref{sc:neutral}. All the internal work, including
the old and new basis matrices, costs $\preceq a^3 k$. The
cutoff argument in that lemma uses the bound eight per increase
only for $D_C=O(k)$, which follows from the assumed total here. For
example a list of the $O(a)$ fans gives a basis or inverse by
direct updates costing $O(a^2)$ each. A full internal congruence
and its inverse each cost $O(a^3)$ by ordinary multiplication.
The issue is the application to external rows.

\smallskip
\noindent\emph{Branches containing tags.}
The old fans at these branches have $O(ak)$ eligible entries
by Lemma~\ref{tl:active}. We show that the final fans at
branches containing tags have $O(ak)$ eligible entries except
on $O(k^3)$ branches.

Fix a nonempty tag set $J_0$ of an old branch and take the
highest old branch $A$ with exactly this set. Examine the
instant just after finishing the repair at $A$. At the old
exit there was a nonzero two-axis coefficient of price sum
$2\sigma(J_0)$ on input $J_0$. On the physical $z$ space the
two-vector obtained after clearing all the contacts of $K[A]$
is unchanged. In fact it is the degree-two part of
\eqref{sc:contraction} with $K[A]$ applied to
$\mathbf e_{V(J_0)}$, before writing it in the exit basis.
If the new forest on $A$ has several parts, include the clearing
between them to make this comparison. By \eqref{tl:bounds} each
new exit column is a combination of old columns of price at
most its own. Expanding two-vectors shows that their greatest
nonzero price sum cannot have decreased. Since the physical fee
of $J_0$ went up by at most $D$, Lemma~\ref{tl:chain} applies
with $b=D$ to the new branches containing all of $J_0$.
This accounts for $O(a)$ entries outside $O(1+D)$ exceptions
at this instant.

It remains to account for changes while repairing higher old
branches. For each unit of each old repair, consider the
lengthening and shortening parts with a nonempty proper subset
of the tags of the old branch being repaired. Assign each such
part an ordered pair of tags, the first inside it and the second
elsewhere in the old branch. The parts are disjoint during
a unit, so an ordered pair is never used twice in the same
unit. Its $s_C$ there is zero. Summing \eqref{tl:units} over
ordered pairs bounds these occurrences by $k(k-1)D$.

For each surviving positive branch with tags, look at its last
creation or change of fan or length. A recreation after opening
counts as a new creation. We count length changes even with
the same fan, since they can change eligibility. The change
was at a top lengthening or shortening part, including a
clipping. If it involved only a
proper subset of the current old branch's tags, charge the
branch as one exception to the occurrence just counted. Otherwise
it involved the full tag set $J_0$ of that old branch. This old
branch is $A$ or lies below $A$ in the old class for $J_0$.
The surviving fan was therefore present at the instant analyzed
at $A$, with the same length, child coordinates and base prices.
To see the last point, a positive branch protects its children
from further local changes until it opens. Thus the bound at
that instant pays for this fan. A branch that is simply kept
can be viewed as made by extending with the old fan. Summing
over the at most $2k-1$ old classes gives the claimed
$O(ak)$ count with $O(k(1+D)+k^2D)=O(k^3)$ exceptions.

\smallskip
\noindent\emph{Avoiding deep branches without tags.}
For an untagged leaf $x$ take a tag $m$ in the first old
ancestor containing one. The old repairs in which $x$ can
participate are exactly at old branches containing both $x,m$.
In the current forest, list from the top towards $x$ all
positive branches on this path that contain no tag. Record
their supports, hubs and fan rows. Whenever $s_C(x,m)=1$ this
list is unchanged because only the common top part moves.
In each other unit one may delete and prepend a bounded number
of records at the beginning. More explicitly a lengthening can
create a new top branch or modify its fan, a shortening can
remove a top branch at zero, and normalization can clip the
exposed top fan. No changes further down are needed. Trial
groupings in a search make no changes to retained bases.
One can use the bound three on the lengths of the two replaced
prefixes per unit. By \eqref{tl:units} the old and new lists
therefore agree except for a prefix of at most $3D$ in each.
This follows also by concatenating the prefix changes, since
each can shorten the already shared suffix by at most the
length deleted.

Omit from the two basis computations all branches whose support
is contained in more than $3D$ old positive branches without
tags, counting equality of supports as containment. This is
a downward closed rule. Every omitted old branch survives,
with its data, by the common suffix argument applied to each
of its leaves. Conversely, an omitted new support lies inside
one of these surviving old branches, namely the $(3D+1)$-st
untagged branch on the old path to any of its leaves. No
internal operation below that surviving branch has taken
place. Equivalently, the lists agree there down to every
leaf. Thus the omitted subtrees agree. On an old path at
most $3D$ untagged branches remain to be applied. On a new
path at most $6D$ remain, counting the new prefix and the
non-omitted part of the shared suffix. Their combined sizes
are $O(aD)$ by summing over axes.

For clarity, if a path has only $3D$ or fewer old untagged
branches, there is no omitted branch on that path. In the
argument a surviving branch below this cutoff cannot even
have been exposed to a change of its children. Such exposure
would have required deleting its whole old prefix including
itself. This uses the uncombined unit motions only in the
proof. The algorithm can find the omitted supports just by
counting containments in the two lists of branches, using
$O(a^3)$ elementary tests.

\smallskip
\noindent\emph{Applying the two lists.}
Undo the non-omitted old fans from top to bottom. Change the
remaining exposed leaf bases by their pairwise changes. Apply
the non-omitted new fans from bottom to top. This suffices
since the omitted subtrees are identical and every ancestor of
an applied fan is also applied. Leaf basis changes on a pair
take constant work per external row.

If $k^4>a$, multiply by the entire change of basis on blocks
of $a$ external rows. This costs
$\preceq (1+n/a)a^{9/4}\preceq nak$.
Otherwise use the threshold $b=\lfloor a/k^2\rfloor+1$.
Skip temporarily every fan at a tagged branch with at least
$b$ eligible entries. There are $O(k^3)$ skips. Indeed those
outside the exceptional set number at most $O(ak/b)$.
The tagged fans still applied have $O(ak)$ eligible entries
since the exceptions still applied contribute at most
$O(k^3 b)=O(ak)$. The untagged fans still applied have total
size $O(aD)$. Counting the eligible entries directly takes
$O(a^2)$, and applying the resulting sparse lists costs
$O(nak)$.

Replacing a fan or its inverse by identity changes the whole
product by rank at most one, since the difference is a single
outer product with the preceding and following factors on its
sides. Thus the difference between the full transformation
and the one just applied has rank $O(k^3)$. Compute this
difference on the internal coordinates and find a rank
factorization by ordinary elimination in $O(a^3)$ operations.
Apply the correction to the original external rows and add it
to the sparse result. Splitting the rank into strips of width
at most $k^2\le\sqrt a$ takes $O(k)$ strips. On each strip and
each block of at most $a$ external rows, the two products cost
$\preceq a^2$ by Lemma~\ref{alg:mm}(i). This completes
\eqref{tl:patch}. The procedure uses the actual sparse lists
and an actual computed correction. It never has to find the
terms used in Lemma~\ref{tl:chain}. Applied on both sides,
first to columns and then to rows, the same calculation allows
arbitrary cross contacts between disjoint repaired components.
\end{proof}

\begin{corollary}[Use on both sides of a pivot]\label{tl:both}
In a forest on at most $n$ axes let a disjoint collection of
ordinary small components be exposed, with all external contacts
available in their exit bases. Suppose a tight pivot changes
$k_A>0$ real pairs in each such component $A$ of size
$a_A\le2\sqrt n$, with activity there. Undoing and restoring
the small-component bases around a single physical pivot and
then repricing as in Proposition~\ref{tl:small} cost, apart from
the pivot itself,
\[
                      \preceq\sum_A (na_A+a_A^3) k_A .
\]
The pivot on $b$ axes, including other changes made in the
same pivot, has the separate cost \eqref{eq:pivotcost} in
the exposed table. Parts left in their own exit bases must
be disjoint from these pivot axes.
\end{corollary}

\begin{proof}
Within each $A$, undo just the fans whose supports meet the
changed pairs, and put these pairs in their physical bases.
The maximal untouched subtrees can stay in their bases. A
basis change on their axes commutes with interchange on the
selected axes. Perform the principal pivot and use the new
pair bases and fans on the changed paths. In a subtree with
no changes the old basis can be kept by Proposition~\ref{sc:repair}.
Its internal matrix may have changed, so the whole transformed
table including its self blocks must be retained.

The old and new lists on these paths each have $O(a_A k_A)$
eligible entries by Lemma~\ref{tl:active}. This pays for their
external action. Internally one can form all bases and hub
forms in cubic time per touched part. For the kernel
\eqref{sc:border}, each matrix has order at most $2k_A+1$.
Across the $O(a_A)$ branches, ordinary elimination uses
$O(a_A k_A^3)=O(a_A^3 k_A)$ operations. Applying each new form
to the accumulated columns and updating both bases after the
fan takes $O(a_A^2)$ per branch. Clip each before using it at
its parent. By Lemma~\ref{tl:active} the return input satisfies
the hypothesis for Proposition~\ref{tl:small}, even if only
some of the changed pairs receive a fee increase. The latter
proposition finishes the calculation.
\end{proof}

The bounds here allow an arbitrary depth inside a small part.
When large branches occur above such parts, we will arrange
access to their external rows separately. In particular the
corollary does not charge for undoing a large ancestor on
every visit.

\section{Fast inclusion-maximal consumption at the root}
\label{rt:main}

The root computation in this section uses the absence of a neutral
choice. It has a stronger stopping requirement on the pairs than a
test for the existence of an augmentation. In particular, after taking
just two singletons it may be necessary to exclude every extension
of the selected pair set with those same two singletons.

\begin{theorem}[Terminal search]\label{rt:terminal}
Let $K$ be an alternating matrix on singletons and ordinary pairs,
with at most $n$ axes, $n\ge2$. Suppose every nonempty union of pairs
alone has singular principal submatrix. Given an integer $1\le G\le n$, a
deterministic algorithm returns singletons $T$ and pairs $D$ with
$K[T\cup V(D)]$ regular, $g=|T|/2\le G$, and the following guarantees.
\begin{enumerate}
\item No regular choice with singleton set $T$ strictly contains $D$
on the pairs.
\item If $g<G$, no regular choice strictly contains $(T,D)$ in
the product inclusion order.
\end{enumerate}
For $k=|D|$, the cost is
\begin{equation}\label{rt:ttbound}
                      \preceq n^2\sqrt{1+g}+n^{3/2}k .
\end{equation}
\end{theorem}

In particular $G=1$ finds a pair-maximal augmentation if there is
one. For stars at the root we will convert the problem to ordinary
pairs. Many ordinary pairs may then be used on behalf of a single
real pair. Theorem~\ref{rt:consume} below includes the extra work
needed to keep the last term of the time bound in terms of the
\emph{real} output.

We start with the comparisons used both here and in building ordered
flags. We then show how to expose one terminal pair at a time, pivot,
and reuse unselected parts of the table. The rest of the section
implements these comparisons in batches. Two costs have to be kept
separate. The comparison procedure asks for some complete columns
and makes many more inquiries inside short diagonal blocks. The
physical update procedure supplies both kinds of entries. After
Theorem~\ref{rt:terminal} is proved we keep the comparisons and
change how entries are supplied, to allow very long chains of
ordinary pairs representing a star. All choices among tied
indices use fixed input or construction orders.

\subsection{Two columns in an acyclic table}\label{rt:comparison}

Take an ordered list of source positions $S$ followed by transit
positions $V$. For each $i\in V$ let $u_i$ be a column on
$R=S\sqcup V$ with entries only at rows strictly before $i$. Write
$A$ for the table of these columns, and use $u_s=e_s$ for a source
when needed. The edges $j\to i$ for $(u_i)_j\ne0$ are thus forward.
A position is \emph{live} if reachable from a source, including the
sources themselves. For terminal columns $a,b$ on $R$, a success is
a set $P\subseteq R$ of rows with $|P\cap S|=2$ and
\begin{equation}\label{rt:test}
             \det[\,A[:,P\cap V]\ \ a\ \ b\,][P,:]\ne0 .
\end{equation}
Here and throughout, an ordinary column used as a terminal is a
separate copy. We prefer the success with lexicographically largest
indicator read from the \emph{last} row to the first. Every nonzero
permutation term consists of two paths to the terminals. Indeed each
chosen transit position has one predecessor and one successor,
each chosen source has just a successor, and no directed cycle is
possible. Hence dead positions may be suppressed.

\begin{lemma}[Path determinant]\label{rt:dag}
Using independent variables $X_i$ for $i\in V$, let
\[
 y(c)=\sum_{s\in S} c_s e_s + \sum_{i\in V} X_i c_i\,y(u_i).
\]
This is a well-defined polynomial vector for every numerical column
$c$. It is nonzero exactly when $c$ touches a live row. A success
for $a,b$ exists exactly when $y(a)\wedge y(b)\ne0$.
\end{lemma}
\begin{proof}
The recursion defining $y(u_i)$ uses only earlier positions. In
$y(c)$ take the last live transit row touching $c$. Its variable
has nonzero coefficient by induction, since later dead terms
vanish and earlier terms do not involve that variable. If there
is no such row the criterion follows from the source entries.

For $X=\diag(X_i)$ we have
$y(c)=c_S+A[S,V](1-XA[V,V])^{-1}Xc_V$.
The coefficient on any two sources $s,t$ in the exterior product
is the determinant
\[
 \det\begin{pmatrix}
   1-XA[V,V]&-X a_V&-X b_V\\
   A[\{s,t\},V]&a_{\{s,t\}}&b_{\{s,t\}}
 \end{pmatrix},
\]
since the upper left block is unit triangular. To extract the
coefficient of $\prod_{i\in U}X_i$ use unit rows for $V\setminus U$.
The remaining determinant is, up to sign, that of \eqref{rt:test}
for $P=U\sqcup\{s,t\}$. Distinct sets give distinct monomials.
\end{proof}

We work on the live rows. Allow any finite list of named numerical
columns, including ordinary columns $u_i$, source unit columns and
temporary terminals. Call the names live when their columns are
nonzero. A \emph{color} is a nonempty set $C$ of live names satisfying
\begin{equation}\label{rt:cut}
 D=C\cap V,\qquad
             \rank [\,c_j:j\in C\,][R\setminus D,:]=1 .
\end{equation}
In this notation $C\cap V$ counts the actual transit positions in
$C$. A separate temporary copy of a column has no associated row.
Source rows are never removed in \eqref{rt:cut}. A partition into
colors can start with singletons. Different colors need not certify
independence.

\begin{lemma}[Color compression]\label{rt:colour}
Over the rational function field the responses within one color
are proportional. Intersecting colors may be united. Suppose one
of two terminal columns belongs to a color $C$. One may replace
it by any column of $C$ and change the other terminal arbitrarily
on rows of $D$. The existence of success is unchanged. Its preferred
row set can be recovered by replacing the internal part of the
preferred solution of the modified test by a single backwards path.
\end{lemma}
\begin{proof}
The rank in \eqref{rt:cut} is always positive for a nonempty set of
live names. If $D$ is nonempty its earliest column has a nonzero
entry and no entry on $D$. Otherwise the assertion is immediate.
The rank is submodular in $C$, since it is the rank after adjoining
the separate unit columns indexed by $D$, minus $|D|$. This proves
the union assertion. Outside $D$ all columns of a color are
multiples of one column, which can be taken to be the earliest
transit column if there is one. Induction on $D$ and then the
formula for $y$ show that all responses are proportional, with
nonzero multipliers by Lemma~\ref{rt:dag}. A change of the other
terminal on $D$ contributes a multiple of the same response.
For recovery, factor the exterior rows in \eqref{rt:cut} as
$h\theta^\top$. Let $c\in C$ be the terminal to be recovered,
$b$ the other terminal, and $U=P\cap D$. On the $|U|+1$ columns
$A[:,U],c$ the exterior rows supply at most the direction
$\theta^\top$. Regularity requires the square matrix
\begin{equation}\label{rt:inside}
 \begin{pmatrix}
   \theta^\top|_{U,c}\\[1pt]
   A[U,U]\ \ c_U
 \end{pmatrix}
\end{equation}
to be regular. When $c$ is itself an ordinary name we use its
component in $\theta$ again for its terminal copy. Multiplying these
columns by the inverse in \eqref{rt:inside} leaves on $U$ the block
$[0\ \id]$, on exterior rows $[h\ 0]$. Expansion along the unit
columns gives exactly the exterior test on $P\setminus D$, with
terminal columns $h,b_{R\setminus D}$ and with $D$ omitted. This is
an equivalence. All successful sets are unions of an independently
chosen internal and exterior successful set. Thus one takes the
preferred set on each side, even when the orders interlace.

For \eqref{rt:inside} take the last row in $D$ touching $c$, if
there is one, and continue from its transit column, always taking
the last internal row touching the current column. Indices decrease
strictly. When none exists, the external coefficient at the current
column is nonzero by liveness. The reversed path gives a triangular
matrix in \eqref{rt:inside} with nonzero diagonal. No later internal
row could have been chosen at any step, since the last chosen row
must touch the current terminal, and expansion there reduces to
the preceding step. This proves the preference rule. In particular,
we continue backwards even when the current column has a nonzero
exterior coefficient.
\end{proof}

\begin{lemma}[Last-row comparison]\label{rt:restore}
Two live terminal columns can be compared using scalar arithmetic
and zero tests alone. Success gives the preferred row set. Failure
certifies a color containing both columns. If names with existing
colors are compared, the certificate may be united with those colors.
\end{lemma}
\begin{proof}
Process the last transit row $i$ touching either terminal. With no
such row, choose a basis of two rows on the two source columns by
scanning sources backwards and accepting each row increasing the
rank. Failure here means proportional columns, giving a color with
no internal row. For a transit row $i$, interchange the terminals to
make $a_i\ne0$. Put
\[
                d=b-(b_i/a_i)a .
\]
If $d=0$ the original nonzero columns are proportional. Otherwise
compare the transit column $u_i$ and $d$ on the earlier rows. A
success appends row $i$. Indeed no later row is possible and expansion
at $i$ in the columns $a,d$ shows that this comparison accounts for
exactly the successes using $i$.

If it fails, include $i$ in the resulting color with $d$. This
is allowed since the comparison used a copy of $u_i$, and both
columns vanish from $i$ onward. An exterior rank cannot rise by
removing row $i$ from that exterior. Compare $u_i$ and $a$ next,
clearing row $i$ in $a$. These columns are again supported on the
earlier rows. On success use Lemma~\ref{rt:colour} to restore $d$ in
place of $u_i$ and restore the cleared row. Undoing the elementary
column operation preserves every tested determinant up to sign.
This gives the preferred answer, since use of $i$ was already
excluded. On failure unite the two certificates at $i$. If the
cleared column was zero this second test requires no comparison.
In either case the original $a$ can be included, since row $i$ is
internal. As $a,d$ then have exterior rank at most one, $b$ can
also be included. A certificate on a prefix lifts to the full table
here because all its transit columns and its two test columns vanish
farther down. This proves the recursion.
\end{proof}

We will charge the actual schedule of these comparisons below. Two
conventions are useful. A known color permits taking its earliest
ordinary column as representative and erasing entries of the opposite
terminal on any known internal rows. Here ordinary columns include
source units and are ordered before temporary terminals. The earliest
representative has zero internal entries. Also, if two nonzero columns
are found proportional outside known internal rows to the same color
direction, they may be added as terminals. If one is a copy of a
transit column, its position may then be added, even though the
original comparison concerned a terminal copy. Removing its row from
the exterior cannot increase the rank. Each merge used in this way
has a certificate of the form \eqref{rt:cut}.

\subsection{What the preferred pivot preserves}\label{rt:duals}

Fix a preferred success $P$ for $a,b$. Let $J$ be the corresponding
list of transit columns and the two terminals, and write
$H=[J][P,:]$, where $[J]$ denotes the matrix of that column list.
The Schur operation on an unused row $i$ sends the entry of an
arbitrary column $c$ to
\begin{equation}\label{rt:schur}
  r_i c=c_i-L_i c[P],\qquad
           L_i=[J][i,:]H^{-1}.
\end{equation}
A survivor is a row reachable from unused sources using the new
entries on unused transit positions. This definition does not assume
that the new entries go forward.

\begin{lemma}[Survival]\label{rt:survive}
For every survivor $i$, only rows strictly after $i$ have nonzero
coefficients in $L_i$. All new edges from survivors go forward.
A suffix of a column zero on the live rows stays zero on the
survivors. A color restricted to its surviving ordinary positions,
if nonempty, still satisfies \eqref{rt:cut}.
\end{lemma}
\begin{proof}
We give an exchange argument using just the preferred support.
Use a square basis matrix $F$ on $R$, with columns indexed by the
positions. For $j\notin P$ place $e_j$ at $j$, for $j\in P\cap V$
place $u_j$, and put $a,b$ in the two selected source slots in a fixed
order. Regularity is exactly \eqref{rt:test}. Put $D=F^{-1}$.
For $i\notin P$, row $D_i$ is $r_i$. For $i\in P\cap V$ the row
$D_i$ is supported on $P$ and satisfies $D_i u_i=1$. Hence
$D_{ij}\ne0$ for some $j\in P$ strictly before $i$. Iteration ends
at a selected source.
Choose an unused source $s$ and a selected source $q$. Consider
replacement columns for the slots of $F$. These are $e_j$ for
$j\in P$, $u_j$ for $j\in V\setminus P$, the old column of slot
$q$ for $s$, and zero for all other unused sources. Multiply their
matrix by $D$ on the left, then erase every entry in the selected
source rows except $(q,s)$, which is $1$. Call the resulting matrix
$E$. Direct its edges from row to column.

There is no positive length closed walk from an unused $i$ to itself
through positions all at most $i$ in this graph. Indeed, a shortest
such walk is a simple cycle through $i$. On its vertex set $C$ the
matrix $E[C]$ is regular. Any nonzero permutation term would have
to use the entire cycle length on the cycle of $i$, by minimality.
At the first departure from the original cycle order starting at
$i$, it would have to jump forward over some vertex, giving a shorter
return. Thus the term is unique. The cycle uses either neither or
both of $q,s$, and no other source. This follows from the selected
source rows and the unused source columns. The same principal
determinant before erasure is nonzero, as expansion in column $s$
if present fixes row $q$. Consequently replacing the columns of $F$
in $C$ by their replacement columns gives a basis. It is the basis
of the success $P\triangle C$, possibly with a terminal moved to a
new source slot. The largest changed position $i$ was unused, a
contradiction.

Now follow a path in the residual graph from an unused source $s$.
Inductively, on reaching $i$, all positions of the path so far are at
most $i$. If $D_{ij}\ne0$ for a selected $j\le i$, follow the strictly
decreasing chain above from $j$ to a selected source $q$. The residual
path gives edges of $E$ from $s$ to $i$ because for unused transit
targets its entries on unused rows are exactly the residual entries.
The edge $i\to j$, the chain, and $q\to s$ close a forbidden walk.
Hence only later selected rows occur in \eqref{rt:schur}. Every
outgoing residual edge goes forward by triangularity, proving the
induction and the zero-suffix assertion.
For colors let $B$ be their internal transit set. More generally,
if exterior rows on columns $A[:,B]$ and some additional columns have
rank at most one, and $e$ of the two terminals are among the additional
columns, adjoin all missing pivot rows and columns. This adds at most
\[
 |P\cap B|+|(P\cap V)\setminus B|+2-e=|P|-e
\]
rows and columns in total. Schur elimination lowers rank by $|P|$.
Thus the remaining exterior rank is at most $1-e$. A surviving
source unit column stays the same since it was zero on $P$.
Restricting to survivors and dropping temporary columns proves the
color assertion. In the case $e=1$ no remaining position of $B$ is
reachable. Previously dead positions also cannot revive, since the
old live rows, including the pivot rows, had zero entries into them.
\end{proof}

\paragraph{Equal rows and higher columns.}
Suppose several consecutive transit positions form a group with
identical rows on all transit and current terminal columns, zero
entries within the group, and possibly different incoming columns.
Rank permits selecting at most one of them. If $i$ is selected,
then any other live copy $j$ has $r_j=e_j^\top-e_i^\top$ and
therefore a zero updated row. If $j>i$ this row cannot survive, by
Lemma~\ref{rt:survive}. Thus for every survivor $h$,
\begin{equation}\label{rt:higher}
                r_h u_j=0\qquad
   (j>i\text{ in the same group as a selected }i).
\end{equation}
This holds also for a copy dead before the comparison.

Replace, simultaneously for selected groups, each chosen column by
\begin{equation}\label{rt:raised}
          \widehat u_i=\lambda_i u_i+
             \sum_{j>i\text{ in its group}}\lambda_{ij}u_j,
          \qquad \lambda_i\ne0 .
\end{equation}
Expanding the pivot determinant, every use of a higher column gives
the determinant of a strictly preferred support up to sign, since
the corresponding row may be replaced by the identical row. Such
terms vanish. Only the original determinant multiplied by
$\prod_i\lambda_i$ remains. The same expansion on any strictly
preferred set still gives zero. By \eqref{rt:higher} the row $r_h$
of every survivor annihilates the new pivot columns as well. By
uniqueness of \eqref{rt:schur} its coefficients do not change.
The surviving paths and the zeros from survivors to nonsurvivors
are consequently unchanged. We may discard all copies of a selected
group, as the other copies have zero outgoing rows. This is a
statement about the transit table. Contacts between the remaining
physical axes will be calculated from the actual pivot.

\subsection{Opening a terminal pair}\label{rt:terminalsearch}

We prove correctness of Theorem~\ref{rt:terminal}. We maintain an
alternating table on the unconsumed singletons and on whole pairs
still available, without a neutral choice. Write $K(v,w)=v^\top K w$.
A part $C$ of the pairs has a nonzero functional $f_C^\top$ on its
axes, a scaled coordinate vector $p_C$ with $f_C^\top p_C=1$, and
\begin{equation}\label{rt:saturated}
 W_C=\ker f_C^\top
     =\Span\{L_Y f_C:\varnothing\ne Y\subseteq C\}.
\end{equation}
Here $L_Y$ is the alternating cofactor of the internal matrix,
extended by zeros, as in Lemma~\ref{alg:pf}. Such a part is
saturated. Maintain a stack of disjoint saturated parts with
\begin{equation}\label{rt:ordered}
        K(W_C,\text{all axes of later parts})=0 .
\end{equation}
This includes orthogonality to the two axes of any pair exposed
as a terminal at the end of the stack. In particular distinct
$W_C$ are orthogonal and $K(p_C,W_B)$ can be nonzero only for
$C$ before $B$, when $C\ne B$.

Begin with the whole table of pairs. To put a set at the end, a
single pair can stand by itself with any nonzero functional. Its
internal alternating form is zero, so it is saturated. For a larger
set apply Lemma~\ref{ar:split} and put its ordered saturated parts
on the stack. Each has at most half as many pairs. To expose a
terminal, remove the last part. If it has more than one pair,
split it as just described and continue at the new end. A last
part with one pair becomes the terminal $i$. All splits are internal
and preserve \eqref{rt:ordered} with earlier parts. After a success, several
disjoint remainders may have to be split in this way. We will prove
that these remainders are mutually orthogonal and orthogonal to all
earlier $W_C$.
For a part $C$ use the flag from Proposition~\ref{ar:flag}. Its
columns $z$ span $W_C$. Order the positions for these columns
with higher priority \emph{later}. Each has a nonempty realization
$Y_z\subseteq C$ with
\begin{equation}\label{rt:flag}
 \begin{aligned}
 L_{Y_z}f_C&\in \lambda_z z+\Span\{z':z'\text{ later in } C\},
                   &&\lambda_z\ne0,\\
 L_{Y'}f_C&\in \Span\{z':z'\text{ later in } C\},
                   &&Y_z\subsetneq Y'\subseteq C.
 \end{aligned}
\end{equation}

Make the singletons sources, and give each flag position of $C$
row $p_C$ and column $z$. The transit entries are the contacts
between these rows and columns, with the whole diagonal group
set to zero. The two terminal columns are the contacts of all rows
with the two axes of $i$. This is an acyclic table by
\eqref{rt:ordered}. Its rows are identical within a group.

\begin{lemma}\label{rt:exact}
A regular choice using $i$ and two given singletons exists exactly
when \eqref{rt:test} can succeed on those two sources. A preferred
success over all sources can be realized by \eqref{rt:flag} in every
selected part simultaneously. After Schur elimination on the actual
support of that success the remaining alternating table again has
no neutral choice.
\end{lemma}
\begin{proof}
Fix nonempty local selections $Y_C$ in the used parts. To see the
necessary form of a regular choice, let $F_C$ be their selected
coordinate spaces and $U_C=F_C\cap W_C$. Write $Z_C^0$ for the
radical of $K$ on $U_C$. If $U_C$ has codimension one in $F_C$,
then $U_C$ is odd dimensional and $\dim Z_C^0\ge1$. If $U_C=F_C$,
the absence of a neutral gives $\dim Z_C^0\ge2$. The direct sum
of these radicals and the two terminal axes is isotropic and
orthogonal to all $U_C$. Indeed the terminal pair itself has zero
internal entry.
Its pairing with the two source axes and at most one complementary
axis per used part must be injective. Thus each $U_C$ has codimension
one and each $Z_C^0$ has dimension one. The internal form on $F_C$
is singular and has rank at least $\dim F_C-2$, so its radical
has dimension two. Its intersection with $U_C$ is $Z_C^0$.
Consequently one can take radical vectors
\[
        p_C^*,\quad w_C=L_{Y_C}f_C,\qquad
        f_C^\top p_C^*=1,\quad 0\ne w_C\in W_C .
\]
Indeed a regular complement of $Z_C^0$ in $U_C$ leaves two radical
axes, and the two-test Pfaffian on them reads, up to nonzero scalar,
the other test on the radical line in $U_C$. This also proves the
converse local fact that $L_{Y_C}f_C\ne0$ suffices for such a
decomposition. Two tests making the internal form regular require
corank at most two and a nonzero restriction of $f_C$ to its radical.

Choose the regular complements $Z_C\subset U_C$ just described.
Eliminate all $Z_C$ by congruence. Distinct complements are orthogonal
and each is orthogonal to the following entire list $J$,
\[
 \begin{aligned}
 I&=(\text{two selected sources},\ p_C^*\text{ for used parts}),\\
 J&=(w_C\text{ for used parts},\ \text{two terminal axes}).
 \end{aligned}
\]
Thus the remaining pivot matrix has the form
\begin{equation}\label{rt:block}
                \begin{pmatrix}D_0&H\\-H^\top&0\end{pmatrix},
                \qquad H=K[I,J].
\end{equation}
Here $H$ is unchanged by the complement eliminations. We may read
$p_C^*$ as $p_C$ against columns of $J$ outside its part, since their
difference lies in $W_C$, orthogonal to those columns. Against its own $w_C$ the correct
value is zero, which explains the diagonal convention. Regularity of
\eqref{rt:block} is equivalent to regularity of $H$. The argument
also works in reverse for any local choices with nonzero responses.
Thus the test uses one response column per selected part and is
multilinear in them.
Expand the responses in the flag columns. Nonvanishing implies
success on flag positions. Conversely, taking the preferred
successful positions for the fixed sources allows the substitutions
\eqref{rt:flag} by \eqref{rt:raised}. The same applies to the preferred
success over all source pairs.

If a nonempty neutral remained after that actual success, the Schur
identity would give a regular choice on the same sources and terminal,
enlarged on the pairs. An enlarged local choice uses only higher
columns by \eqref{rt:flag}. An unchanged one uses its selected or
higher columns. A newly used part contributes a new position.
Every term of the expansion would thus be strictly preferred, which
is impossible.
\end{proof}

If a comparison fails, discard $i$. Any regular choice using it
would have a separately regular piece containing it by
Lemma~\ref{sc:refine}. This piece would have to use two singletons
as there is no neutral. On success remove the consumed singletons
and pairs by the physical Schur elimination in Lemma~\ref{rt:exact}.
If this reaches the cap, we can stop immediately. Otherwise we must
specify which parts may be kept unchanged, which pairs can be
discarded, and where to put remaining pairs of a used part.

\subsection{Reusing the stack after a success}\label{rt:reuse}

Write $K'$ for the actual residual alternating table. We first give
two elementary observations.

\paragraph{One exterior product.}
For an alternating matrix $B$ on one part and columns $f,q$,
write $f\wedge q=fq^\top-qf^\top$. For every choice of pairs $Y$,
\begin{equation}\label{rt:offset}
 \begin{aligned}
 L_Y^{B+f\wedge q} f&=L_Y^B f,\\
 \Pf (B+f\wedge q)[V(Y)]-\Pf B[V(Y)]&=q^\top L_Y^B f .
 \end{aligned}
\end{equation}
For the first equality, in the two-test Pfaffian with first test
$f$, add multiples of its axis to the internal axes, changing $B$
by the indicated exterior product. This does not alter either test
column since the tests have zero mutual entry. For the second equality
append two axes with contacts $f,-q$ and mutual entry $1$.
Their elimination gives exactly the correction $f\wedge q$.
Compare with \eqref{eq:pf-test}.
If both tables have no neutral and the first is saturated for $f$,
then $q$ annihilates $\ker f^\top$. It is a multiple of $f$, so the
two tables coincide.

\paragraph{A deletion criterion.}
In a table with no neutral take disjoint sets of pairs $B$ with
a hyperplane $U_B$ in each of their coordinate spaces. Assume the
$U_B$ are mutually orthogonal and each is orthogonal to everything
outside the union of the sets, including singletons. No regular
choice can use any of these sets. In fact intersect each $U_B$ with
the selected coordinate space in its set. For a used set the radical
of the intersection has dimension at least one, by odd size or by
absence of a neutral. The sum of these radicals must pair injectively
with at most one complementary axis per used set. Equality and a
regular pairing are necessary. Eliminate regular complements to the
radicals in the intersections. The pairing is unchanged, and together
the radicals and complementary axes have a regular matrix of the form
\eqref{rt:block}, even with everything outside the union omitted.
This gives a neutral, a contradiction.

\paragraph{Unused parts.}
We describe a Schur correction in two steps, first eliminating
the $Z_C$ and then \eqref{rt:block}. Vectors in the unused $W_B$
are orthogonal to all $Z_C$ and to $J$. The $I,I$ block of the
inverse in \eqref{rt:block} is zero. It follows that the correction
vanishes between vectors in unused hyperplanes, including two vectors
of the same hyperplane. The internal change on an unused part $B$
is therefore $f_B\wedge q$ for some $q$, as is seen in a basis of
$W_B$ with one additional vector. By \eqref{rt:offset} and the new
absence of a neutral, the internal table of $B$ is unchanged.

For a remaining singleton or the row $p_B$ of an unused part,
make the row orthogonal to the $Z_C$ by adding vectors there.
Do the same for the rows of $I$. Now subtract the combination of
these rows of $I$ with coefficients in \eqref{rt:schur}, using the
actual $H$, to obtain a vector $x$ orthogonal to $J$. Adding selected
axes to an outside axis does not change its final Schur image.
Between any two rows already orthogonal to $J$ after the first step,
the second step does not change the pairing.
Thus on unused groups the transit table updates exactly by
\eqref{rt:schur}. Its within-group entries are again set to zero,
consistently since the internal change is zero. At a surviving
row the coefficients can be taken from the candidate pivot, by
\eqref{rt:higher}--\eqref{rt:raised}. Determine the survivors by
forward reachability and call an unused part dead if none of its
columns survives. If at least one survives, use that copy for its
common row. Dead copies can be suppressed since they have zero
incoming entries on surviving rows. On the surviving parts
\eqref{rt:ordered} holds by Lemma~\ref{rt:survive} and the spanning
property in \eqref{rt:flag}. The hyperplanes of dead parts are
orthogonal to the surviving parts and singletons. This conclusion
includes positions already dead before the pivot. Their entries
were zero on every pivot row and every previously live row.

\paragraph{The remainder of a used part.}
For a used part $C$ write $Y=Y_C$, $w=w_C$, $p=p_C^*$ and
$R_C=V(C\setminus Y)$. Form
\[
                         d_C=K[R_C,w]
\]
in the old table. Apply Lemma~\ref{alg:move} with this source to
the \emph{new} internal table $K'[R_C]$. Denote its reached parts by
$B$, their hyperplanes by $U_B$, and all its unreached pairs together
by $E_C$. We use that
\begin{equation}\label{rt:reached}
 \Span_{X\subseteq C\setminus Y} L_X^{K'}d_C=\bigoplus_B U_B ,
 \qquad d_C^\top U_B=0,\qquad d_C|_{V(E_C)}=0 ,
\end{equation}
with orthogonality between different $U_B$ in this part and between
$U_B$ and $E_C$.
Lift each axis $v$ of $R_C$ to $\widehat v$ by subtracting
$(f_C^\top v)p$, then adding a vector of $Z_C$ to make it orthogonal
to $Z_C$. This lies in $W_C$ and pairs with $J$ only at $w$, with
value $K(v,w)$. It is orthogonal to all other $Z$'s. With
$C_0=K[\widehat R_C]$ in this lifted basis,
\begin{equation}\label{rt:restart}
                       K'[R_C]=C_0+d_C\wedge q_C
\end{equation}
for some $q_C$. Indeed the changes vanish on $\ker d_C^\top$ in
both arguments, by the zero block of the inverse of
\eqref{rt:block}. For $d_C=0$ there is no change at all.
In particular the $U_B$ and $V(E_C)$ from different used parts
are mutually orthogonal, and all are orthogonal to the hyperplanes
of unused parts. These facts follow first for their lifts from
\eqref{rt:ordered} and persist since these lifts are orthogonal to
$J$.

It remains to prove orthogonality of $U_B$ to every remaining
singleton and to each $p$-row of a surviving unused part. Form
$x$ from such a row as above and let $e$ be the functional $K(x,-)$
on the old coordinates of $C$. We claim
\begin{equation}\label{rt:vanish}
      e(w)=0,\qquad e L_{Y\cup X}^{K}f_C=0
         \quad(\varnothing\ne X\subseteq C\setminus Y).
\end{equation}
The first equality holds by construction. The response in the second
is a linear combination of higher columns by \eqref{rt:flag}, so
its residual entry on the row in question is zero by
\eqref{rt:higher}. To see that this entry really evaluates $e$ on
the response, the corrections in other parts, including replacing
their chosen $p$-rows by $p^*$, are in their hyperplanes, hence
orthogonal to $W_C$. Within $C$ the corrections use only axes of
$Y$. The response is in the radical on $Y\cup X$, by singularity
and the cofactor identity, so they contribute zero as required by
the diagonal convention.
Replace $e$ by $e-e(p)f_C^\top$ in the two-test Pfaffian for the
second equality of \eqref{rt:vanish}. The new test vanishes on $Y$
since it kills $p,w,Z_C$. Use the lifted axes for $X$.
The first test $f_C$ pairs only with $p$ and can be removed with
it. Remove also the regular $Z_C$. What remains is the two-test
Pfaffian on $X$ in $C_0$, with $w$ supplying the first test $d_C$
up to sign, and $K(x,\widehat R_C)$ the other. Their mutual contact
is zero. Thus
\[
       0=K(x,\widehat R_C)L_X^{C_0}d_C
        =K(x,\widehat R_C)L_X^{K'}d_C
\]
by \eqref{rt:offset} and \eqref{rt:restart}. We did not need absence
of a neutral in $C_0$. Now \eqref{rt:reached} gives the required
orthogonality in $K'$, since $x$ and the lifts of $U_B$ are
orthogonal to $J$.

\paragraph{Delete and resume.}
Use the deletion criterion once on the dead parts and all the reached
parts of used remainders, with their respective hyperplanes. The
preceding orthogonality statements check every requirement of the
criterion, including the new exterior sets $E_C$. Keep the surviving
unused parts in their old order and put the $E_C$ at the end using
the splitting rule. These sets may contain pairs that will be needed
later. No test discards an entire used remainder merely because part
of it was selected.

Continue until the cap is reached or the stack is empty. In the
latter case apply Corollary~\ref{bl:singleton} with the remaining
allowance to the residual table of singletons. A regular extension
of the final answer using any discarded pair would have existed as
a residual regular choice at the first discard of one of its pairs,
by undoing the subsequent selections in the description of the
support and using the Schur identity. This contradicts the failed
test or the deletion criterion. An extension using no discarded pair
is excluded, at the cap with the singletons fixed by absence of a
neutral after the last pair elimination, or at exhaustion by the
zero singleton residual. This proves both stopping guarantees,
including a stop in the final singleton calculation.

\begin{example}
Over $\mathbb F_2$ take pairs $(a_j,b_j)$ for $j=0,1,2$, a terminal
pair $(c,d)$ and singletons $s_0,\ldots,s_3$. Put contacts between
each two distinct $a_j$, from each $b_j$ to $c$, and on
$s_0a_0,s_1b_0,s_2b_1,s_3d$, with no other contacts. There is no
neutral. Without $d$ the selected $b$'s have no partner, and with
$d$ that axis has no partner. The three indexed pairs form a
saturated part for $f$ supported on the $b$'s, all three entries
one. Individual pairs give the $a$-directions and two-pair choices
give the sums of two $b$-directions. Order the latter so that
$b_1+b_2$ comes first in priority. A selection using $s_2,s_3$, the
terminal and pairs $1,2$ is regular, and no pair can be added at
these fixed singletons. Its remainder source $d_C$ on pair $0$
vanishes. Keeping pair $0$ allows $s_0,s_1$ to be added, since their
only partners are $a_0,b_0$. Discarding the remainder would miss this
extension.
\end{example}

\subsection{A fixed table up to the next success}\label{rt:calendar}

We now implement terminal search. We give the details of the
comparison algorithm in a form that will also work with very long
chains of pairs. Two different tables are involved. The
\emph{physical table} is the alternating matrix on the original
axes with the accepted choices eliminated. The \emph{transit table}
is the strictly triangular table for \eqref{rt:test}, including its
zero entries within a group. A numerical entry of the latter can be
obtained from the former using a scaled coordinate row and a flag
column. Entries suppressed by the order, by lack of simultaneous
presence, or by liveness are given by masks specified below.

Count a part when it first enters the stack. A pair moving to another
part at a split goes into a part of at most half the size. After its
part was used, a remaining pair that goes back on the stack passes
through a split of a smaller set, unless the set is a single pair.
That exceptional insertion can happen only once in its history.
Consequently, writing $a$ for the number of axes of a part, we have
\begin{equation}\label{rt:vol}
               \sum a=\widetilde O(n),\qquad
               \sum a^2=\widetilde O(n^2).
\end{equation}
Store the internal matrix of each part. It remains correct until
that part is opened, used or discarded. The split, the flag and
one retrieval in each used part cost $\widetilde O(n^2)$ altogether
by Lemma~\ref{ar:split} and Proposition~\ref{ar:flag}. The linear
circuits for forming all flag columns on a given test row have total
size $\widetilde O(n)$. There is no requirement to retrieve every
realization.

Choose $m=\widetilde O(n)$, at least $n$, sufficiently large to
number all positions, tests and openings in this estimate with
constant spare capacity. For instance, count a constant times
$n(3+\lceil\log_2 n\rceil)$ for positions and events using the
bound of one position per dimension in a flag. Number positions in
order of insertion after the sources, each group occupying
consecutive positions. Retired numbers can be left vacant. The parameters below refer to a part of the run
with a known bound $G$ on the number of successes. For now take
$G$ equal to the prescribed cap.

\paragraph{Forecasts.}
Set $F=\lceil m/G\rceil$. With the current physical table fixed,
forecast openings in order as if all tests would fail. Open the
first part even if it has more than $F$ axes. Thereafter continue
while the total size opened is less than $F$ and the next part
has at most $F$ axes. Of course stop at an empty stack.
Test the resulting sequence up to and including its first success,
if any. Call this a period. Retain only the actual prefix, which
includes every opening through the successful test, or everything
if there is no success. The record of the stack at each step can
use linked lists with a saved head, copying only new entries.
A success causes the update and restart already described. A period
with no success just continues with the resulting stack.

There are $O(G)$ periods. A completed forecast either finishes,
spends at least $F$ on openings, or is followed by an opening
larger than $F$. The latter two costs can be counted at most twice,
and successful interruptions occur at most $G$ times. An uncommitted
suffix has size at most $2F$, since an oversized first opening
is always committed. The sum of sizes including abandoned work is
therefore $O(m)$, with a constant enlargement of $m$ if necessary.
This includes new flag positions and both columns of every terminal.
Squares of these sizes sum to $O(m^2)$. Abandoned numbers may be
reused. In particular the projections of all forecast columns on
the physical rows may be prepared once, even for openings that
will be abandoned. The bound on the total size of circuits holds
with this convention as well.

\paragraph{Simultaneous presence.}
Take all old groups and append the newly forecast ones in insertion
order. Place a contact in a new transit column only from a source
or from an earlier group still present at the insertion. Place
contacts in a terminal column only from the sources and the groups
present at its test. Use the old numerical values throughout this
period. For each position these rules require only a group number,
insertion and retirement times and a live bit. They can be applied
in constant work per cell. In a test, every transit predecessor
of a present position is present too. Its group, lying below
that of the position on the stack, could not have been removed
first. Thus reachability and all successful sets agree with those
in the actual stack at the test, by the two paths in each nonzero
permutation term. This even permits continuing the forecast through
openings of groups that are dead.

At a success, rows absent at the test have zero entries on the
pivot columns and on all columns still present. The Schur operation
and the survival test restrict correctly to the present stack.
Deleting rows and names together cannot increase the exterior rank
in \eqref{rt:cut}. New rows appended later have zero entries in the
old transit columns by \eqref{rt:ordered}. We may therefore keep
the colors of the remaining positions. A previously dead position
cannot be used in place of a live position when its group is next
considered, but opening that group creates new positions that have
their own liveness tests.

At insertion one full column suffices to decide liveness and to
find the last live row with nonzero entry, scanning in increasing
order of columns. The columns themselves may all be obtained in
batches first. After a success we shall update these pointers for
the old columns. We work henceforth in the live part of this fixed
table, and give every new live position a singleton color. An
initial terminal with no nonzero entry on live rows rules out its
test immediately.

\subsection{Dividing the last-row comparison into intervals}
\label{rt:stages}

Let $L\ge1$ with $GL^2\le m$, up to constant factors. Divide the
transit positions into $O(L)$ consecutive intervals of width at
most $w=\lceil m/L\rceil$. Give the sources a final, separate
procedure. Process the intervals from last to first. At the
procedure for interval $H$ write $P$ for the prefix before it.
A request consists of two named, nonzero columns supported on
$P\cup H$. A request to the next procedure has columns supported
on $P$, always regarded as extended by zeros. A name identifies
one numerical column at that procedure. Reuse by construction is
allowed. No search for equal numerical vectors is required.

Here an \emph{ordinary name} designates an actual transit column
at a position of $P\cup H$ or a source unit in $P$. We use only
the earliest position of each color at the start of the period
for numerical reads of ordinary representatives. If position $i$
is met, use the earliest one of its color in place of $u_i$,
with a record for restoration. A representative for a position
in this prefix is in the prefix. Temporary numerical columns,
and in particular projections of ordinary columns whose positions
have been passed, are called general names. As before, $u_i$ stands
for the original transit column to distinguish it from the entry
$a_i$ of a current request column $a$ in the following description.

\paragraph{The two recursive rules.}
For the moment assume all the necessary entries available. The
rules below apply to the two columns $a,b$ remaining after any
permitted color substitutions.
\begin{enumerate}
\item
If $[a,b]_H$ has rank two, take its last nonzero row $i$, orient
so that $a_i\ne0$, and form $d=b-(b_i/a_i)a$. First compare
$(u_i,d)$. On success append $i$. On failure compare $(u_i,a)$,
with $i$ cleared in $a$. On success here restore $d$ for $u_i$
and the erased entry. These are precisely the two children in
Lemma~\ref{rt:restore}. Both requests still belong to this
interval, with last nonzero row strictly before $i$.
\item
If the rank is zero, send the comparison on $P$. At rank one,
take $a_H\ne0$ and form $d=b-\lambda a$ zero on $H$. Check
$d=0$ first. If so, the comparison fails. Otherwise keep $d$
as a fixed nonzero column supported on $P$. Visit the rows
$i$ touching $a$ in $H$, from last to first. For each compare
$u_i$ with $d$, using this same rule recursively. Thus the
visits are in depth-first order. A success appends $i$.
A failure puts $i$ in the color of $d$, and allows erasing
that entry of $a$ for the rest of the visits. After all such
failures send $(a|_P,d)$ if $a|_P$ is nonzero. If it is zero,
$a$ is supported on internal rows of the color of $d$ and
the comparison fails.
\end{enumerate}
In the second rule, on returning a success, restore the entries
previously erased in the other column using the color of $d$.
The failure and restoration assertions follow at each visit from
the last-row expansion and Lemma~\ref{rt:colour}. For example, the
first successful visit finds the latest possible row of a success
after excluding all later ones. Erasures at later rows are undone
by the color lemma even if the resulting internal path changes.
On failure, undoing a linear combination adds the original columns
to the color since the exterior span still has dimension one.
At the source procedure apply the rank test on the two columns
and the backwards greedy rule of Lemma~\ref{rt:restore}.

\paragraph{Information on failure.}
A useful fact about a rank-two split holds independently of how its
failure is proved. Every color containing both $a$ and $b$ contains
the splitting position $i$ or can be enlarged to include it.
Indeed, if $i$ is exterior, $d=b-(b_i/a_i)a$ is zero on the
exterior. There is a nonzero entry of $d$ in $H$ before $i$, hence
an internal position before $i$. The earliest internal transit
column has a nonzero exterior entry before $i$ and is zero at $i$.
Together with $a$ this gives exterior rank two, a contradiction.
Consequently both $u_i$ and $d$ can be included, and the same
holds for the other child with its erased entry. This proves
the assertion also for successive splits, after uniting any
known intersecting colors used in intermediate substitutions.

\paragraph{Order of the computations.}
We specify two procedures A and B at each interval. They run on
streams, provisionally assuming failure of every request they
send. A procedure receives numerical handles to the incoming
columns, including the prefix values. For a newly encountered
ordinary column in $H$, it has immediate access only to the square
block of rows and columns of $H$. This block is called the diagonal
block. Prefix entries of many ordinary columns are fetched together.

\smallskip
\noindent
\emph{Procedure A.}
Expand rank-two splits in depth-first order, stopping each branch
at rank at most one. Use only $H$-entries. At the entrance of each
input request take its two names as formal terminals, even if the
columns are ordinary. Within its tree recognize the $u_i$ introduced
by a split as ordinary. Keep a partition of ordinary positions
starting with the period colors, using only the following additional
unions inferred by A. At the end of a failed ordinary--ordinary
comparison unite its two colors. At the end of any failed split
unite its ordinary targets, if present, with the splitting position.
The unions are justified by the failure information just proved.
A uses no further information from the later procedures.

At a node with ordinary targets replace them by their current
earliest representatives, ending the comparison if they already
have the same color. For an ordinary target erase the known
internal rows of its color in $H$ from the opposite column. With
two ordinary targets designate the earlier representative and erase
its color's rows in the other column. The earlier column already
vanishes on the later color's internal rows. If the other column
becomes zero this is a failure by the color certificate. A leaves
the zero test requiring $P$-entries to B, ending its own expansion
on this branch since the rank on $H$ is at most one. If the remaining
rank on $H$ is two, use the following orientation. Whenever the
designated ordinary column touches the splitting row, take it as
$a$. Otherwise choose a column touching that row as $a$. Use a fixed
tie rule in the absence of an ordinary target. The designated ordinary column
passed unchanged to a child retains its status. Treat the other
column passed on after masking or combining as a temporary terminal,
even if the mask happened to change no entry.
The clearing in the second child is part of its color operation on
entry, using the color of $i$. If both targets there are ordinary
and $i$ was opposite the earlier one, that earlier column is already
zero at $i$.

Send B the tree in order of entry, children and exit, with the
representative choices, erasures and multipliers. Ask for each
representative column at its first numerical use, supplying the
prefix entries to B with the records. We defer the precise times
of the reads. There is no need to read a numerical column for the
mere name of a position, or for a comparison closed by an already
known equality of colors.

\smallskip
\noindent
\emph{Procedure B.}
Keep the colors of the failures processed so far, including the
input and temporary names. Attach to a color, when possible, a
\emph{prefix representative}, a named nonzero column supported on
$P$ in that color. An ordinary position with initial minimum in
$P$ has one immediately. A color acquiring one retains one on
each subsequent union. A new prefix representative below will be
given by a name participating in a comparison on $P$ or by a prefix
of an ordinary column. Numerical versions of columns, for example
before and after masking, are distinguished. The relation of the
original to the masked column for a failed comparison is registered
only on proving failure. During provisional processing this means
at the corresponding return.

Use the tree sent by A in order. If either target has a prefix
representative, substitute it \emph{before} the prescribed masking
at this node. One may still use the prescribed earliest ordinary
representative for the other target. The rank on $H$ is now at
most one, so omit A's whole subtree and use the second recursive
rule. If neither has a prefix representative, carry out A's
instructions. After any masking, check for a zero column
before applying the rules for nonzero pairs. Join its unmasked
original to the masking color if it vanished. Only nonzero
names are registered in colors. Thus B never creates a new
rank-two split. End a
comparison of two targets known to have the same color at once.
When an omitted subtree would have made unions in A, its failure
certifies them by the rank-two observation above. To implement
this, after making the replacement comparison, process the omitted
tree's records, joining its ordinary split positions and targets
to the failed color. This order, with the replacement first, is
essential if that comparison succeeds.

At rank one B knows enough to check $d=0$ before any visits.
With a standing $d\ne0$, on visiting $i$ take the earliest ordinary
column in its period color. If the color has a prefix representative,
compare that representative with $d$ or skip if already of the same
color. Otherwise scan the diagonal part of the earliest column,
descending again before dealing with its prefix. On exit from a
visit to such a column $u_j$, queue the request $(u_j|_P,d)$.
The needed prefix is read at or before sending, and the request
dropped if the prefix is zero. In both cases the provisional failure
makes $d$ a prefix representative for this color. Thus the decision
to omit a zero exit does not affect the visits that follow. In
particular B does not need the numerical prefix of a newly visited
column to decide whether to start a depth-first search.

Just before sending a nonzero comparison on $P$, omit it if its
names are connected by earlier nonzero comparisons sent on $P$
in this period. Their provisional failures justify this by the
color union rule. Maintain this connection test separately from
all other colors in B. The edges actually sent are a forest on
the output names. The initial terminal requests can have distinct
names for the two columns of each test, so this forest property
holds at every entrance. All these substitutions and omissions
preserve the preferred solution, provided we restore as in
Lemma~\ref{rt:colour}. All the failure deductions on a prefix
are valid on the whole table by extension by zero.

\subsection{Counting comparisons and full columns}\label{rt:charges}

We first count the \emph{actual prefix}. This means the computation
in which every recursion finishes before its next sibling starts,
up to the first success or exhaustion. In particular, at an omitted
subtree whose replacement succeeds, the work internal to the omitted
subtree belongs to the speculative suffix. At an omitted subtree
whose replacement fails, include its ordinary reads and accounting
of A's unions. The synchronous order specifies just these
prefixes. We will arrange
numerical reads in batches.

\begin{lemma}\label{rt:ordinary}
Over all periods the following two counts in the actual prefixes
are $O(m)$.
\begin{enumerate}
\item Count each period-initial ordinary minimum consulted once
in that period, even if several intervals request it. Include
ordinary names at input and those introduced as targets of a
split or a depth-first visit, even when a known color saves the
numerical read. Also count a source unit used as an ordinary
column. Merely testing whether a row belongs to a mask does not
consult its column.
\item Count the rank-two splits in A other than the first split
of each input request to an interval.
\end{enumerate}
\end{lemma}
\begin{proof}
For a failed comparison all the ordinary positions consulted can
be put in the color containing the two targets. This follows up
the tree of comparisons. In a split the two children have the
common position $i$, and an omitted tree is covered by the same
failure information. A depth-first visit that fails joins its
position to $d$, including when the prefix at exit is zero.
A zero $d$ at the entrance of the rank-one rule needs no visits.
Substitutions link to the colors already known. A failure proved
on a shorter prefix joins the same names after extending by zeros.
In particular no ordinary read inside a failure has to be charged
as an independent new terminal.

At the end of the period unite all the certified intersecting
colors, then discard the temporary names. Each failed terminal
test joins all its consulted ordinary positions, so the number of
distinct initial minima consulted for failed tests is at most the
number of such tests plus the decrease in the number of ordinary
colors by these unions. In passing to the next period, deletions
and pivots preserve the restricted colors by
Lemma~\ref{rt:survive}. The initial positions and all insertions
number $O(m)$, giving the bound for failed tests.

For a successful test follow its one path of successful comparisons.
At a split, position $i$ is used for a first-child success, and
for a second-child success the first failed subtree is joined to
$i,d$. The second success uses that color as a terminal. All
its remaining transit positions die, by the exterior-rank argument
with $e=1$ in Lemma~\ref{rt:survive}. A source unit in a terminal
color must be selected. Indeed its unchanged exterior unit column
would otherwise contradict the same zero-rank conclusion. A
successful depth-first visit uses its row. All the previously failed
visits belong to the color of the standing terminal $d$ and are
used or die. The same argument applies if success is obtained only
at the exit on $P$.

Here are details ensuring that these charges remain valid in a
larger comparison. In adjoining row $i$ by expansion, the child
pivot columns are supported strictly before $i$. The row $i$ is
zero on all of them and also on all transit columns up through
$i$. On the prefix strictly before $i$ the coefficients on the
child rows in \eqref{rt:schur} are therefore unchanged, and no
new input to that prefix from later rows is created. The columns
consulted for the child use only positions in the prefix, with
$i$ itself allowed for its terminal. In particular a substitution
from a color extending beyond the prefix need be charged only
at its earliest position. When a comparison descends to $P$ with
columns zero on $H$, rows of $H$ cannot send an edge back into $P$
after this pivot either. Finally, on restoring a color, all the
positions internal to it are used or die. Outside the color the
row operations on exterior columns are independent of the restored
path and of entries erased on internal rows. In fact the unit
columns in the proof of \eqref{rt:inside} force zero coefficients
on the internal pivot rows in every exterior row operation. The
remaining system is the exterior one with terminal $h$. This proves
the persistence of the charges on returning through substitutions,
erasures and expansions. An invertible operation on the two test
columns changes no row operation.

A visit ending by known equality also links its position to the
standing terminal. Thus every consultation originates either in
such a failed subtree, at a substitution for a terminal of a
successful comparison, or at a position $i$ so used or killed.
In the last case the minimum consulted on behalf of $i$ is
charged to $i$ itself. We need no assertion
that picking $i$ as a transit pivot kills every other member of its
color. A position charged in this way disappears, including if its
group is absent at the final test. As there are $O(m)$ positions
even with forecasts, this proves the first assertion.

For the second assertion, every split other than the first of an
input has a designated ordinary representative $r$. It belongs to
$H$, since its column is nonzero there. The splitting row $i$ is
outside its color by the masking rule. One child compares two
ordinary positions in distinct colors. If $u_r$ does not touch
$i$, this is the first child, with unmodified $u_r$.
If it touches $i$, then $i<r$, $a=u_r$, and this is the second
child. The intervening first child cannot change the color of
$r$ in A, since all its ordinary positions have minima at most $i$.
On entering that ordinary--ordinary child the later of its two
minima belongs to $H$. All strictly nested splits use positions
earlier than that later minimum, so the minimum is lost for the
first time at the union on return from this comparison. We may
implement the union at that return before the enclosing split
makes its own unions. Thus completed failures charge distinct
losses of minima in $H$. Each such minimum is a period-initial
minimum whose numerical column was consulted. Its own interval
is unique. If the comparison is interrupted by success, charge
the splitting row $i$ instead, used or killed as above. These rows
decrease strictly along the branch that is followed. Splits inside
a subtree omitted on failure can use the same counting of A's
unions. This proves the second assertion.
\end{proof}

A second count is needed for the narrower intervals later in the
proof. A \emph{full combination} is the formation of the prefix
part of $b-\lambda a$ for nonzero $\lambda$ in B. We count it
even if the result turns out to be zero. Copying a reference to
a prefix, erasing entries in $H$ or using a zero multiplier does
not require such an operation. Store a new array for each full
combination and compute its last nonzero index while writing it.
This index also tests whether any shorter prefix is zero, by
storing the last nonzero index up to each array position.

\begin{lemma}\label{rt:full}
In the actual prefixes, each interval receives $O(m)$ input requests
over all periods. The total number of full combinations over
\emph{all} intervals and periods is $O(m)$.
\end{lemma}
\begin{proof}
Fix a period and an interval $H$. Count distinct general input
names by $m_H$. Count input edges whose two endpoints are both
general and appearing for the first time as endpoints by $b_H$.
Use $m_P,b_P$ for these counts on the stream sent to the next
procedure. The ordinary names of $P$ remain ordinary. Let $D_H$
count distinct period-initial minima in $H$ used as ordinary names,
whether at input, in a split, or in a visit. Let $s_H$ count the
splits after the first in each input as in
Lemma~\ref{rt:ordinary}. We have, summing also over periods,
\begin{equation}\label{rt:charge}
                       \sum_H(D_H+s_H)=O(m).
\end{equation}
A name counted by $D_H$ has its position in just one interval.
Even when encountered at input it is among the consultations
counted in Lemma~\ref{rt:ordinary}.

We describe the naming convention more precisely. Give one
allowance for a new general prefix name to each general input
name and to each ordinary minimum of $H$ that is used. No allowance
is needed for an ordinary name in $P$, which is a prefix
representative from the start. Use the same name for an unchanged
prefix every time. In particular erasing some $H$-entries does
not rename the prefix, though the two columns in the current
interval are distinguished. Every combination with nonzero
multiplier that needs a name is given a new one. We claim each
allowance is used for at most one distinct general name passed to
$P$. The allowance is a way of counting, so no search for a
numerically equivalent name is performed. A reference to the
original numerical array, its prefix length and the identifier of
its creation operation suffice for the prefix names.

\begin{enumerate}
\item At rank zero send the two prefixes, reusing known representatives.
At rank one a zero $d$ uses no allowance. A nonzero $d$ uses the
allowance of $b$ if it needs a new name. With a prefix representative
already substituted, orient so that $b$ is that representative and
$d=b$. The projection $a|_P$ can use the allowance of $a$.
A new ordinary minimum $j$ traversed in the depth-first search
can use its own allowance once on exit. On failure every name
whose allowance was so used is given a prefix representative.
\item At rank two $d=b-\lambda a$ borrows $b$'s allowance for the
first child, with no new prefix for $\lambda=0$. The second child
uses $a$. The ordinary column for $i$ is shared by both children.
Use a prefix representative in the second if one was obtained
in the first. If either child uses an allowance to send a new name,
then on failure the color of $i$ gets a prefix representative.
On failure of both children this also gives one to the original
$a,b$. All representatives so obtained are available before
the next input.
\item There is no independent use of a borrowed allowance while
it is assigned to a different prefix. A general input name cannot
reappear as an independent input during processing of this edge.
For an ordinary name $j$ with $b_i\ne0$ one has $i<j$, and
neither child can visit $j$ or a position with minimum $j$.
The same reasoning protects the name of $a$ while it waits for
the second child. More explicitly, whenever a combination first
alters the prefix of an ordinary column, all remaining descents
in that branch are already restricted to positions earlier than
the owner of the column. A further alteration is still within
that restriction. In a rank-one combination with $\lambda\ne0$
the rows of $H$ touching $a$ also touch $b$, so again they are
earlier than $j$ if $b$ came from $j$. A proper erasure from an
ordinary column $u_j$ by a representative $r$ requires $r<j$.
Both remaining columns then touch only rows earlier than $j$.
The case of no change of prefix uses the same name if an ordinary
column reappears. These arguments also apply to input names which
are ordinary but were treated as formal terminals by A. They
show inductively that one cannot enter a second branch with a
newly modified prefix from the same allowance. If a mask was
used, the representative obtained upon failure extends to the
original column by the color rule.
\end{enumerate}
For a visit whose prefix is still to be read, reserve its one
projection and associate the standing representative $d$ with
the color on exit. This works whether the projection is zero or
nonzero. In the case of zero $H$-part and an unchanged ordinary
prefix, one may immediately recognize that very column as a
prefix representative. These conventions also work up to the
first unfinished comparison.

There is a saving for input edges that fail with neither endpoint
represented on the prefix, even after the failure. Write $d_H$
for their number. They form a forest, as they are a subset of the
input forest. No endpoint had a representative earlier.
In each connected component, at most one allowance from its
\emph{general} vertices can ever be used to send a new name.
Indeed all those vertices are joined by failures. The first use
that sends a name gives their color a representative upon return.
A vertex in an earlier component that has acquired a representative
cannot occur in a later edge counted by $d_H$. Also the two
endpoints of a new edge cannot be in the same previous component,
and no other general vertex is used independently during that
edge. This argument applies as well to the last, unfinished input
of the interval. A tree on $v$ vertices of which $t$ are ordinary
therefore saves at least $v-t-1$ allowances. Those ordinary vertices
are in $H$ since $P$ already has representatives. Allow also $D_H$
possible general names from the ordinary vertices themselves.
We have proved
\begin{equation}\label{rt:save}
                       m_P+d_H\le m_H+2D_H .
\end{equation}
In particular $\sum_H d_H=O(m)$ by telescoping from the terminal
names. Every one interval sees $O(m)$ general names over the
periods. Its ordinary input names are among the period minima
already counted by Lemma~\ref{rt:ordinary}. The forest condition
now proves the input request bound.

Let $u_H$ be the number of full combinations in this interval.
We next prove
\begin{equation}\label{rt:twofresh}
       b_P+u_H\le b_H+O(D_H+d_H+s_H+1).
\end{equation}
A rank-one search sends a star of comparisons all having $d$
as one endpoint, so it contributes at most one edge to $b_P$.
Each leaf of A's tree makes at most one full combination. Each
split also makes at most one. For any input with $s\ge1$ splits
\emph{after} the first, the entire contribution to $b_P+u_H$
is $O(s)$, since there are at most $s+2$ leaves. Subtrees
omitted by B can only reduce this bound. Allow also $O(1)$
for the possible last unfinished input with at most one split.
Consider the other inputs, each having at most one split.

When merging colors, prefer a prefix representative whose name
has occurred in a nonzero proposed edge or is an ordinary name in
$P$. A pending projection is never needed for this decision.
At a deferred exit keep the standing nonzero name $d$. A new
general standing name can be counted as seen upon return from
its first descent, by the argument below. The only remaining
kind needed is an unused prefix of an ordinary minimum in $H$.
For clarity,
whenever an output pair of distinct nonzero names is proposed,
send its edge unless already connected by earlier output edges.
Thus both names are then seen. If a new $d$ is formed at rank
one, it cannot become an isolated new general representative
without any comparison. In fact, from a nonzero $H$-entry the
visits reach an existing prefix representative or a nonzero
prefix of an ordinary column. To see this, follow the first
such recursive descent. The ordinary indices decrease strictly,
and a live ordinary column with no $H$-entry has a nonzero prefix.
If a position is already joined to $d$, use the earlier visit
which joined it. Before the first such visit, a new name for
$d$ cannot be joined in this way. At rank zero a comparison of
two new distinct names is sent directly. If the same name is
used at both ends without an earlier outgoing edge, either a
known representative was reused or an ordinary column reappeared
with the same prefix. Different general inputs have separate
names, and a full combination always has a fresh name. This
explains the convention on representatives, also inside either
child of a split. An unused prefix of an ordinary minimum in $H$
can cause an edge counted by $b_P$ only once, at its first
appearance. Charge that edge to $D_H$.

If at least one incoming endpoint already has a prefix
representative, there is no full combination and all output
comparisons have that representative in common. They contribute
nothing more. Suppose therefore that both endpoints lack one.
An edge with an endpoint seen before either counts in $d_H$ or
gives a first representative to the component of some earlier
edge counted in $d_H$. The latter occurs at most once per such
earlier edge. An edge with both endpoints new, one ordinary, can
be charged to $D_H$. These cases cost a constant per edge.

The remaining edges have two new general endpoints and contribute
to $b_H$. Rank zero costs at most one in \eqref{rt:twofresh}.
Rank one without a combination costs at most one as well. With
a combination, either $d=0$, or the first nonzero exit reached
from $H$ on the descent gives a comparison with an ordinary
name in $P$, a previously seen name, or a new prefix from an
ordinary minimum of $H$. In the first two cases $d$ is now seen
without contributing to $b_P$, and in the last case the edge was
allowed for in $D_H$. Hence the full combination itself costs
only the one unit for the input.

Finally suppose there is one rank-two split, at row $i$. The
two children both use $u_i$. If it already has a prefix
representative, both children can start with the same one, so the
only full combination is possibly at the split and no further
edge contributes to $b_P$ beyond the allowance above. Otherwise
the period minimum for $i$ is in $H$. If either child obtains
a prefix representative for that color, charge this input to
the first such acquisition by that minimum, at most $D_H$ times.
If neither obtains one, the completed failure has no prefix
output and leaves both incoming names without representatives,
or their union with a previously represented color provides
one to $i$ as well. In the former case charge $d_H$, in the
latter $D_H$. This proves \eqref{rt:twofresh}. Summing over the
intervals and periods gives $\sum_H u_H=O(m)$, since the initial
number of tests is $O(m)$ and $GL=O(m)$.
\end{proof}

\subsection{An online schedule}\label{rt:schedule}

We specify the work away from the numerical matrix products. Write
\[
       B=\left\lceil\frac{m}{GL}\right\rceil,\qquad
       J=\left\lceil\frac{m}{GL^2}\right\rceil .
\]
Here $B$ is a packet length and $J$ a number of full columns.
Using the forecasts, the supply of terminal tests can itself be
prepared in groups of $J$. The same applies to the new transit
columns, using their chronological masks. Across the periods
these supplies take $O(m/J+G)=O(m/J)$ groups.

\begin{lemma}[Online comparison bound]\label{rt:packets}
The actual prefix of each period and its failure colors can be
found deterministically, stopping at the first success. Besides
the diagonal blocks, the numerical input required for the
comparisons consists of $O(m/J)$ batches of at most $J$ full
columns, over all periods. The work outside the evaluation of
these batches is $\widetilde O(m^2)$ scalar operations and
individual diagonal entry reads. The preferred solution can be
recovered within the latter bound with at most $O(L)$ further
individual full-column evaluations per success.
\end{lemma}
\begin{proof}
\emph{Local work.}
A record can hold a fixed number of indices and references to
stored data. Use lists of tree entries and exits, with a stack of
open entries and explicit links to the parent. Store a numerical
column by a reference to an array for its prefix, a possible local
array or mask for $H$, and the convention of zeros on the suffix.
The prefix reference always points directly to the unmasked
array, as all earlier masks were confined to intervals now passed.
A full combination writes a new array, costing $O(m)$, including
a running last-nonzero index. For a prefix restriction from a
stored array one lookup gives its zero status. Use a reference to
an ordinary name for an as yet unread prefix. An ordinary name
in $P$ is already known to be nonzero, and the deferred exit
$u_j|_P$ in a depth-first search needs its zero test only at
sending. Subsequent visits can use the standing representative,
independently of the outcome of this zero test.

Color and connectivity tables can use rooted forests with unions
by size, the earliest position and any prefix representative at
the root. Each search takes logarithmically many links, as each
increase of depth at least doubles the size of the containing
tree. Alternatively store a list for each color and update
the smaller list. Use distinct identifiers for newly generated
names and array indices or ordered dictionaries for previously
used identifiers. In each procedure initialize the period colors
in $O(m)$ operations. The masks need only look at membership on
the $w$ rows of the current interval. A scan of the two columns on
$H$ tests rank, takes the last nonzero row and determines the
multiplier by scalar operations. A visit list can use a descending
cursor on the current array, saving its value at descent. Known
same-color rows are passed during this scan. No list of all
members of a color is copied for a test.

Count as one local step a tree operation, a request, or a scan
of an interval and the associated color tests, of cost at most
$\widetilde O(w)$, with the extra $O(m)$ of a full combination
counted separately. Subdivide so that each step creates a bounded
number of records. A scan interrupted for a child resumes at the
saved cursor, so all tests in a scan can be counted together,
plus one step per nontrivial descent or request. There are
$O(m)$ local steps per procedure in the actual prefixes. For A
this follows from Lemmas~\ref{rt:ordinary} and~\ref{rt:full} and
the binary tree size, including records for omitted subtrees.
For B a first scan of a new ordinary minimum in a depth-first
search either leads to success or ends by giving it a prefix
representative. No scan of it recurs while that scan is open,
by strict decrease. Later comparisons with a representative
are skipped within the current scan if already of the same
color as the standing terminal. Otherwise each such comparison
unites two distinct colors upon failure. The number of these
unions is linear in the number of input names, tree records and
distinct ordinary names accessed at this interval. A deferred
exit to an unknown prefix occurs only once per new scan. This
proves the step count. At the sources each request costs $O(m)$
and the number is $O(m)$ by the same input bound.

\emph{Sending in order.}
Place a supplier, A and B for successive intervals, and the source
procedure in a line. Each sends its output as soon as $B$ records
are ready, suspending while the next procedure processes them.
At the end of input flush partial packets from first procedure
to last. Before sending, read the requested ordinary columns
together in batches of at most $J$, using a common cache for the
period. In a packet combine equal outstanding requests by name,
and omit already filled entries. Allocate a position in the stream
for the first read even when the vector might subsequently be
unused. Within-packet duplicate checking and cache updates take
logarithmic time per lookup. In B the zero and connection tests
at sending use the order within the packet. An unneeded exit
occupies its place in the outgoing buffer until the test, so
a packet can be sent with fewer than $B$ surviving requests.

For accounting and to bound the work in progress, give the
following events one marker each.
\begin{enumerate}
\item Supply of a terminal request, a first actual read of an
ordinary column in the period, each full combination and each
split of A other than the first of its input.
\item Completion of another $L$ local steps of a given procedure.
Forwarding an incoming marker does not count as a local step.
\end{enumerate}
In the second rule one may count a scan when it starts and charge
its interruptions as above. Markers are records of constant size.
They travel to the end in order, even if their requests produce
no further work. Do not copy or combine markers. Use the place of
a first actual read in the packet containing it. Include markers
in the packet length, allowing a constant factor for the bounded
number placed with a single event. The second rule in particular
prevents an arbitrarily long run of omitted requests from being
processed without sending anything.

Send each entry's markers before the requests it generates.
Process those requests before the following sibling's markers.
For an omitted subtree in A's output, B issues all substitute
requests at its entrance, \emph{before} passing on markers of
the omitted descendants. Sending the entrance itself first is
harmless. The possible entrance work at the cut through a
successful omitted subtree is $O(1)$ steps and markers per
interval per period. B may suspend on a full packet at any point
in a descent. Reading an input packet requires no look ahead
to the end of an incomplete tree. Only the entry data are needed
to start that tree, and pending calls are stored on the stack.

The source procedure examines records in order and stops immediately
on the first success. A success recognized higher up, if any, is
sent as a success record in that same order. The procedures need
never act on the supposition that a provisional failure was
certified except as specified in their local rules. For a malformed
speculative request, such as a required nonzero pivot that is zero,
send a stop record in its ordered place and end the stream there,
flushing pending packets. Array ranges, decreasing descents and
nonzero divisors can be checked locally. There is no test of
a global color assertion. Indeed, before the first real success
every submitted subtree already completed in sequential order has
failed, so each provisional inference needed for that prefix is
valid. Inducting on the ordered expansion of the requests shows
that the first departure from failure, if any, propagates to a
success in the same place in the resulting stream. Every later
sibling or internal record of an omitted subtree follows it.
Thus a stop for a malformed request cannot reach the end first.
The local traversals are finite even under provisional unions,
since in each traversal the possible new splitting or visiting
rows decrease strictly on descent. The sending order also makes
it possible to drain a stream consisting only of failures.

\emph{Amount read ahead.}
The true prefixes have $O(m)$ markers by the two counting lemmas
and $O(mL)$ local steps. At interruption all markers beyond these
prefixes are still present in a packet being filled or processed.
A procedure holds at most a constant number of packets, since
sending suspends it. Thus \emph{summed over the procedures}, there
are $O(LB)$ such markers per period. The location of a physical
read in a different procedure from a later cache hit causes no
problem. A read in a prefix is counted among its required names,
and a read beyond a prefix has an outstanding marker even if
a different procedure benefited from it earlier. In total the
number of markers is
\begin{equation}\label{rt:mark}
                       O(m+GLB)=O(m).
\end{equation}
The second rule leaves fewer than $L$ steps per procedure
per period beyond its last marker. The local steps, including
speculation, therefore total $O(mL+GL^2)=O(mL)$. Forwarding the
markers takes $O(mL)$ more record operations. This argument does
not require the numerical conclusions of a counting lemma for any
false speculative branch.

The procedures send $O(mL/B+GL)$ packets, including partial ones. With
the actual first reads bounded by \eqref{rt:mark}, the number
of numerical batches over \emph{all} procedures is
\begin{equation}\label{rt:batch}
             O(mL/B+GL+m/J)=O(m/J).
\end{equation}
The extra scalar work and diagonal reads are bounded by
$\widetilde O(mwL+m^2+mGL)=\widetilde O(m^2)$, including
initialization. The source procedure does no work on requests
following the first success.

\emph{Returning the answer.}
The output records can refer to the precise place in the input
that produced them. Follow those references back from the first
success to locate the prefixes. One can discard provisional
tables and replay just the actual prefixes, using the numerical
reads now in the cache. A comparison can now return its answer
to the caller immediately. At an omitted subtree which failed,
replay A's union records after the replacement, as prescribed.
The work of a replay is included by doubling the preceding
local bounds. In particular, prefix connection tests that
suppressed edges are based only on failures by this point.
An ordinary terminal copy is attached to its actual position
when its color is invoked. Keep a masked or projected column
distinct from its original until a union is certified. Give each
projection a single identifier, also used for its zero extension
in other procedures. For a deferred exit with zero prefix the proof of
failure at that exit links the original ordinary position to the
standing terminal without putting any zero column into a color.
Unite all certified colors from these prefixes in a common table,
including temporary names. Giving each failure its union operations
on its immediate arguments suffices, since the child certificates
are united by their shared names. This was proved for a split
and for a visit in Section~\ref{rt:stages}. No explicit list of
a child's whole certificate has to be passed up the stack.

On the winning branch record the restorations in reverse of the
order of descent. Use the common, fully united colors. This is
permitted by Lemma~\ref{rt:colour} even for a change originally
made on fewer internal rows. Maintain the selected positions for
each color. A row expansion inserts one position. A color
restoration erases that color's internal selections and leaves
one instruction to recover the internal path to a specified
column. Discard any preceding instruction for that color without
executing it. An insertion after an instruction can be kept in
a list alongside it. The unknown path cannot already contain the
newly inserted position. In fact literal execution of the earlier
restorations gives the preferred support for a test with columns
zero from that position on. The expansion is therefore disjoint.
Different colors have disjoint internal rows. This proves by
induction that only the final instructions need execution. Use
list heads, so replacing even a long list takes constant time.

List the internal rows of each final color in descending order
by one scan of the positions. Execute each final instruction by
the backwards path rule of \eqref{rt:inside}. After taking a row
the next column is supported strictly earlier, so a single
descending scan in this color suffices. If an ordinary column
$u_j$ required on the path is not in the cache, first try the
internal rows in its own interval, using the diagonal block. If
none touches it and no earlier interval has an internal row in
the color, stop. Only in the remaining case obtain the full
column directly. The first target of an instruction is either
available from the numerical computation, or an ordinary column
used as a terminal copy in a visit or split. In the latter case
the row of the copy is appended at the enclosing success, or the
instruction is replaced in the same color, as when restoring
$d$ in the second child. Every other unread ordinary column on
the path belongs to a position taken by the path. Thus when an
instruction survives, the unread ordinary columns requiring
direct evaluation are columns of the final success. In particular
a row inserted with a still pending instruction in its color
cannot later be erased without replacing that instruction too.

For each such evaluation all entries from live rows of $j$'s
own interval into $u_j$ are zero. This was tested on internal
rows. On exterior rows it follows from the proportionality to
the earliest transit column in the color, since there is an
internal row in an earlier interval. In any nonzero permutation
term of the final success, $j$ must therefore be entered from an
earlier interval. Two forward paths make at most $2$ such entries
into any one interval. This proves the $O(L)$ bound without
requiring that the recovered internal paths occur intact in that
term. The lists, ordinary diagonal scans and evaluations of
entries in stored temporary columns fit the claimed scalar bound.
\end{proof}

\subsection{The numerical operations for ordinary pairs}
\label{rt:numbers}

We give details of the numerical interface, as the same calls
will be made with a different implementation for stars. Suppose
the physical table, including all candidate columns, is stored
as a materialized array plus two factors of inner dimension $q$.
Only entries on still valid rows and columns are required. The
row for a transit position is a scaled physical row. A full
batch in Lemma~\ref{rt:packets} requires one product of shape
\[
                            (m,q,J)
\]
up to constant factors, followed by pointwise additions, scaling
and masking. Repeated or missing row indices can be copied or
zeroed in forming the factors or the answer. The extra direct
columns for recovery cost $O(m(1+q))$ each.

\subsubsection{Testing survival without sequential full reads}
\label{rt:live}

Maintain for each live transit column the last live row with a
nonzero entry. After a success that index can only decrease,
by Lemma~\ref{rt:survive}. Process intervals in increasing order,
with the unused sources live from the beginning. Ignore vacancies
and selected groups. Within the current interval $H$, a predecessor
in $H$ is called local and one in the earlier intervals, including
the sources, is called external. We know the live external rows.
The diagonal block need be correct only on rows that actually
survive. Missing this qualification could require more expensive
updates of the block.

There is a dependence within an interval. A column whose last
local predecessor has disappeared needs an external search, but
whether that predecessor disappeared may itself require an
external search. Nor can one maintain the last external entry
separately with a decreasing pointer while local entries remain.
A correction from a later local row could introduce a new external
entry. We give the batching algorithm for this transition.

\begin{lemma}[Batched reachability]\label{rt:activation}
Over all successes the pointers can be maintained using
$\widetilde O(m^2)$ scalar operations and individual diagonal reads
together with $\widetilde O(G^2L)$ products of shape $(F,q,B)$,
up to constant factors. Here $q$ denotes the current width of the
physical factors in the particular product.
\end{lemma}
\begin{proof}
An external query for a column returns the last nonzero entry from
a live external row or reports none. A column whose old pointer
was already external needs just such a query starting at the old
pointer. It is live precisely if the query succeeds, and the pointer
stays external if live. Batch these queries for the interval
at the start. Any additional queries below start at the end
of the external rows, and may be speculative. We will show that
only $\widetilde O(m)$ additional queries are needed.

Number the local positions $0,\ldots,|H|-1$. Let $R$ be the true
set of surviving local positions. We maintain a set $Z$ of possible
positions, a subset $U$ of unresolved ones and for $j\in U$ an
exclusive upper bound $p_j\le j$ for its local search. Initially $U$
consists of the positions whose old pointers were local, $p_j$ is
one plus that local index, and $Z$ is $U$ together with positions
already declared live. Write $A(j,i)$ for the Boolean test of a
nonzero diagonal-block entry from row $i$ into column $j$, and
$X_j$ for existence of an external witness. We have
\begin{equation}\label{rt:cert}
\begin{aligned}
 Z\setminus U&\subseteq R\subseteq Z,\\
 j\in R&\ \Longleftrightarrow\
 X_j\ \text{or}\ (\exists i\in R,\ i<p_j,\ A(j,i))
                       &&(j\in U).
\end{aligned}
\end{equation}
The bound excludes every higher local contact from a true survivor.
These statements follow from forward reachability and preservation
of zero suffixes. They do not constrain the entries read on
nonsurviving rows.

\paragraph{A tentative search.}
In a round with $u=|U|>0$ choose a set $D\subseteq U$ for a first
batch of external queries. We construct $D$ under the tentative
assumption that chosen positions are dead. Start with $D$ empty,
$b_j=p_j$ and credit $h_j=C=8Bw$ for every $j\in U$. Maintain
$b_j=0$ for $j\in D$, and for each $j\in U$,
\begin{equation}\label{rt:tent}
 i\in Z\setminus D,\quad i<p_j,\quad A(j,i)
                    \quad\Longrightarrow\quad i<b_j .
\end{equation}
Perform passes as follows, selecting at most one position in
each pass.

Take the vertices in decreasing index order. At $j$ the available
amount is $h_j$ plus transfers just received from later vertices.
For $j\in U\setminus D$, while $b_j>0$ and at least $u$ is
available, test $i=b_j-1$. If $i\in Z\setminus D$ and $A(j,i)$
holds, give $j$ the parent $i$ for this pass and stop scanning $j$.
Otherwise decrease $b_j$ and spend $u$. At $b_j=0$, if at least
$uw$ remains and no selection has yet been made this pass, select
$j$ into $D$ and spend $uw$. Pass all unspent credit to the
parent if one was found. Vertices already in $D$ make no scan
or transfer, and transfers to known live vertices can just be
retained there. A selection preserves \eqref{rt:tent}, since
the tentative set of possible witnesses only shrinks.

Write $e_j$ for expenditure in the pass and $f_j$ for all unspent
credit at $j$, transferred or retained. Thus
\[
          h_j+\sum_{k:\,\operatorname{parent}(k)=j} f_k
                 = e_j+f_j ,
\]
taking $h_j=0$ for known vertices. Stop the tentative search on a
pass with no selection. After a pass with a selection, refund unused
credit to its origins so that no individual $h_j$ increases. Here
is a linear implementation. Traverse in increasing order, maintaining
a remaining demand at each already processed parent. If $j$ has
parent $i$, set $x_j$ to the lesser of $f_j$ and the remaining
demand at $i$, decreasing that demand by $x_j$. Otherwise put
$x_j=0$. Pay as much of $e_j+x_j$ as possible from $h_j$ and
record the unpaid amount as the demand at $j$. Let $h'_j$ be the
unspent part of $h_j$. The demand is at most the sum of the
children's $f_k$ by the displayed equation. It is therefore
satisfied exactly by the end, giving
\begin{equation}\label{rt:refund}
 h_j-h'_j+\sum_{k:\,\operatorname{parent}(k)=j}x_k=e_j+x_j .
\end{equation}
Use $h'_j$ in the next pass. Total credit drops by the total
expenditure, hence by at least $uw$ per selecting pass. There
are at most $8B$ selections and at most $8Bw$ cursor decreases
including the final pass. Testing a row without a decrease happens
at most once per vertex per pass. The whole tentative search
takes $O(Bw)$ operations and diagonal reads.

\paragraph{Real search.}
Obtain external answers for $D$ in a batch. Starting again from
$Z,p$, process $j\in U$ in increasing order. Seek the last still
possible local predecessor below $p_j$ by scanning down. If one
is found, let $p'_j$ be one plus its index and declare $j$ live if
that predecessor is known live. Leave $j$ unresolved otherwise.
If none is found, put $p'_j=0$. For $j\in D$ use the external
answer in this case and remove $j$ from $Z$ if dead. For $j\notin D$
leave it unresolved. This correctly maintains \eqref{rt:cert} by
induction. Every member of $D$ has been resolved, since by
\eqref{rt:tent} every possible local predecessor it can encounter
was in $D$ and has already been resolved. A live member of $D$
with an actual local witness keeps that local pointer, ignoring
its speculative external answer.

Let $E$ be the newly dead positions, $U'$ the still unresolved
ones and $T=\{j\in U':p'_j=0\}$. Thus $E\subseteq D$.
Obtain external answers for $T$ in a second batch. Resolve
precisely these positions, removing the dead, and continue with
$U''=U'\setminus T$ and the updated bounds $p'$ on $U''$.
Every member of $T$ has now died or crossed permanently to
an external pointer. In total the two real passes take
$O(w+\Delta)$ scalar operations and diagonal reads, where
$\Delta=\sum_{j\in U}(p_j-p'_j)$, apart from the external queries.

\paragraph{Progress.}
The set $S_0=U'\cup E$ is closed under the parent links of
\emph{every} tentative pass. To see this, a positive $p'_j$ for
$j\in S_0$ points to a predecessor in $U'$, hence outside the
final $D$. By \eqref{rt:tent} it gives $b_j\ge p'_j$ throughout.
For $p'_j=0$ this inequality is automatic. Thus if a tentative
parent exists, its index is at least $p'_j-1$. If not in $E$
it remained possible in the real pass. By maximality it must
then be precisely the predecessor found there, in $U'$.
This proves the closure assertion.

Summing \eqref{rt:refund} over a closed set shows that the credit
lost there is at most the expenditure there. In the final pass
sum the equation with $f_j$ instead, retaining at the parentless
vertices of $S_0$ their remaining amounts. For $j\in E$ these
are at most $C$ each, as $E\subseteq D$ and no transfers go
into $D$ in this last pass. For an unresolved vertex with $b_j>0$
and no parent the amount is less than $u$. At $b_j=0$ it is less
than $uw$, and such an unresolved vertex belongs to $T$. Decreases
on $S_0$ total at most $\Delta$, as $b_j\ge p'_j$, and selections
there number $|E|$. It follows that
\[
  C(|U'|+|E|)
    \le u\Delta+uw|E|+C|E|+uw+uw|T|.
\]
Since $C=8Bw$, either $|U''|<u/2$ or
\begin{equation}\label{rt:shrink}
                  Bw\le \Delta+w(|E|+|T|).
\end{equation}
The halving rounds number $O(\log(2+w))$ per interval per
success. All other rounds use \eqref{rt:shrink}. The total
decrease of real local pointers is $O(mw)$, since each position
starts with bound at most $w$ and the bound never increases.
The sets $E,T$ charge at most $O(m)$ permanent changes. In
particular, the argument has not charged an arbitrary declaration
of liveness as a permanent change. This proves termination and a
total of
\[
                  \widetilde O(GL+m/B)=\widetilde O(GL)
\]
rounds, using $\widetilde O(mw)$ local work and
$\widetilde O(m)$ additional external queries.

\paragraph{External queries.}
For one batch, cut the earlier rows into consecutive blocks of
$F$ rows. Register each column in the block of its starting
pointer. Process row blocks from last to first. For all the
registered columns of that block, take groups of $B$ and use
products of shape $(F,q,B)$ with the physical factors. Inspect
entries only from live rows and within the prescribed bounds.
Record the last witness, or register the column in the next
earlier row block. Thus a partial group occurs at most once
per block per batch. For the searches starting from old external
pointers, the rows passed total $O(m^2)$, plus $O(mGF)$ cells
for the stopping and starting blocks over the successes.
For all additional queries even $m$ entries each give
$\widetilde O(m^2)$ cells. The number of products, including
partial groups, is bounded by
\begin{equation}\label{rt:external}
   \widetilde O\bigl(m^2/(FB)+GL\lceil m/F\rceil\bigr)
                    =\widetilde O(G^2L).
\end{equation}
Lists for registration take at most linear setup per batch in
$m$ and constant work per registration. As with the full-column batches, gathering the two rectangular
factor arrays is included in the cost of their product. We
inspect output entries individually. Even padded output cells
are covered by the scalar bound since $G^2LFB=O(m^2)$. This proves the
lemma.
\end{proof}

\subsubsection{A physical correction and its diagonal blocks}
\label{rt:diagonal}

At a success let $Q$ be the set of physical axes used, including
the two singletons. We will use a list $Q_0\subseteq Q$ of length
$b$ with $K[Q_0]$ regular such that on all remaining axes the
physical change is
\begin{equation}\label{rt:physical}
               - K[:,Q_0]K[Q_0]^{-1}K[Q_0,:] .
\end{equation}
For ordinary pairs take $Q_0=Q$. Later we will use much shorter
lists. This formula also gives the change on every candidate
column supported on remaining axes. Store the physical and
candidate columns together, always with physical rows. When new
candidates are needed, apply their circuits row by row to the
materialized physical columns and to the right factor of any
pending update. This takes $\widetilde O(m^2)$ in total by
\eqref{rt:vol}, also allowing the abandoned forecasts. The new
columns can then be read in batches, using the current factors.

After finding the support in each used part $C$, we also need
$w_C=L_{Y_C}f_C$ up to a common nonzero factor for that part, in
order to restart from $d_C$. We give a cost independent of
$|Q|$. On the binary dissection of Lemma~\ref{ar:split}, keep a
nonempty chosen subset's alternating cofactor as an exterior
product of two columns, allowing zero. On one pair use its two
unit vectors. At a node with one nonempty child extend its product
by zeros. With two nonempty children use \eqref{ar:factor} on
their cross matrix $c d^\top$. Each of the two products applied
to $c$ and $d$, respectively, takes two scalar products and a
linear combination. Even computing the cross factors by finding
an entry and copying a normalized row and column costs in total
$O(a^2)$, since a pair of axes is separated at only one node.
With zero cross matrix use zero. Thus the calculation takes
$\widetilde O(a^2)$ even on an unbalanced tree. Multiply by the
stored internal matrix to obtain $d_C$. For the new internal
matrix on the remainder use its old entries and the factors of
\eqref{rt:physical}. Splitting the inner dimension into chunks
of size $\lceil\sqrt a\rceil$ gives cost
\begin{equation}\label{rt:partcost}
                            \preceq a^2+a^{3/2}b
\end{equation}
by Lemma~\ref{alg:mm}. The one-source calculation of
\eqref{rt:reached} and the new splits add only
$\widetilde O(a^2)$. These costs use the \emph{actual} realizations
and their local responses.

\begin{lemma}[Distribution to diagonal blocks]\label{rt:profile}
Given the two factors of \eqref{rt:physical}, including those
for the candidate columns, a correction of inner dimension $b$
can be distributed to the individual diagonal blocks with inner
dimensions $b_H$ satisfying $\sum_H b_H\le b$. The factors for
all these updates cost $\preceq m b^{5/4}$ to construct. No
determination of the newly surviving rows is required.
\end{lemma}
\begin{proof}
Use the rows and columns of the unused groups present at the
success, restricted to the previously live positions. Extract the
scaled physical rows and candidate columns of the factors and
write the resulting correction $A_0B_0$, with $b$ columns in
$A_0$. This is the exact change of the transit entries. Within
a group it is zero by invariance of the internal matrix. For any
surviving row $i$ and every earlier column $j$, we have
\begin{equation}\label{rt:profilezero}
                         (A_0B_0)_{ij}=0 .
\end{equation}
In fact the old table was triangular on the live rows and the new
one is triangular from all surviving rows, even into columns that
die. The identity of the new entries for the actual physical
correction was proved in Section~\ref{rt:reuse}.

Take an ordered column basis of $B_0$ in increasing position
order and express its columns in this basis. Each expression
uses only basis positions at or before its own position. Write
$J_H$ for the basis indices in $H$ and $C_0$ for the coefficient
matrix, with basis indices on its rows. In the block of $H$ use
the product
\[
       (A_0B_0)[H,J_H]\, C_0[J_H,H] .
\]
Terms using basis positions in earlier intervals vanish on all
survivors by \eqref{rt:profilezero}. Terms from later intervals
have coefficient zero. This proves correctness with
$b_H=|J_H|$, including if the rows that die receive incorrect
values. Lemma~\ref{rt:activation} supplies exactly the needed
interface.

For the cost, insert columns in groups of $b$, retaining the
previous ordered basis and taking the ordered basis of its
concatenation with the new group. A column is accepted precisely
when it increases the span so far, so no discarded column is
needed at a later insertion. There are $O(1+m/b)$ calls of
side at most $2b$ to Lemma~\ref{alg:mm}. Use independent rows
of the final basis and the inverse there to compute the
coefficients, multiplying in groups of $b$. Compute the values
of $A_0B_0$ at \emph{all} basis columns in the same bound by
partitioning the rows into groups of $b$. This gives
$\preceq m b^{5/4}$ including gathering the factors, since
$b\le m$. Empty bases require no products.
\end{proof}

Whenever a group is appended, install its diagonal entries from
its full columns. Its rows into earlier columns are zero. Give
these new rows and columns zero coefficients in any earlier
pending diagonal updates, since the installed entries are already
current. Retired positions are ignored. This includes the reuse
of uncommitted numbers after a successful test. Only position
slots that were already assigned to a group still present can
carry a pending correction forward.

\subsubsection{Combining the bounds}\label{rt:ordinarycost}

Use the following parameters for ordinary pairs. Real exponents
here and below describe sizes only. Round the lengths to integers
within constant factors, with a minimum of one.
\begin{equation}\label{rt:ordinaryparams}
 G=m^\gamma,\qquad
 \ell=\min\{\gamma/2,(1-\gamma)/4\},\qquad
 L\asymp m^\ell,\qquad p=\lceil\sqrt G\rceil,\qquad
 \mu=1-\gamma-2\ell .
\end{equation}
Thus $GL^2=O(m)$, $w\asymp m^{1-\ell}$,
$J\asymp m^\mu$, $B\asymp m^{1-\gamma-\ell}$ and
$F\asymp m^{1-\gamma}$.
All these lengths can be found by integer comparisons involving
fixed powers. In particular the switch of $\ell$ is at $G^3=m$.

Keep the sum of pending physical updates in a pair of factors by
concatenation. Flush to the materialized table as soon as the
total inner dimension exceeds $\lceil\sqrt m\rceil$. Thus when
a new pivot list of size $b$ is received, reading its full rows
and columns costs $O(m^{3/2}b)$ by direct use of the old factors.
The inverse and the new factors in \eqref{rt:physical} cost
$\preceq m b^{5/4}$ by square blocking. A flush of width $r$
costs $\preceq m^2+m^{3/2}r$ by Lemma~\ref{alg:mm}. The first
term is paid by the second for every flush except possibly the
last. This accounts for arbitrarily large overshoots of the
threshold by a single pivot. If
\[
                          Z=\sum_{\text{successes}} b ,
\]
all these costs, the work of Lemma~\ref{rt:profile} and
\eqref{rt:partcost} together are
$\preceq m^2+m^{3/2}Z$. For \eqref{rt:partcost}, use
$\sum a^{3/2}\le m^{3/2}$ within one success and
\eqref{rt:vol} over all successes.

For $\gamma\le1/3$, apply all the diagonal updates immediately,
at total cost
\[
                  \preceq GLw^2+w^{3/2}Z
                     \preceq m^2\sqrt G+m^{3/2}Z .
\]
For $\gamma\ge1/3$, accumulate them separately in each diagonal
block until the width exceeds $p$, then apply the whole pending
product. These products cost in total
\[
         \preceq Lw^2+(w^2/p+w^{3/2})Z
               \preceq m^2+m^{3/2}Z ,
\]
using $2(1-\ell)-\gamma/2=3/2$. Store only the rectangular
factors actually appended. Reading a diagonal entry, even in a
tentative pass of Lemma~\ref{rt:activation}, takes $O(p)$
operations. All scalar work and these individual reads therefore
fit in $\widetilde O(m^2\sqrt G)$.

There remain two families of products. The exponents of their
dimensions and counts are given below. The last three columns
are upper bounds on the exponent for \emph{one} product at
$\gamma=0,1/3,1$ respectively.
\[
\begin{array}{lccccc}
 \toprule
  &\text{dimensions}&\text{count}&0&1/3&1\\
 \midrule
 \eqref{rt:batch}&(1,1/2,\mu)&1-\mu&2&3/2&3/2\\
 \eqref{rt:external}&(1-\gamma,1/2,1-\gamma-\ell)
                       &2\gamma+\ell&2&4/3&1/2\\
 \bottomrule
\end{array}
\]
Indeed $q\le\lceil\sqrt m\rceil$ and
$\mu=1,1/3,0$ at the three points. The bounds follow from
\eqref{eq:U}, using $U(1,1/2,1/3)=3/2$ and
$U(2/3,1/2,1/2)\le4/3$. Adding the count gives at most
$2+\gamma/2$ throughout by interpolation separately on the two
intervals, as permitted by Lemma~\ref{alg:mm}. The remaining direct
columns in Lemma~\ref{rt:packets} cost $O(m^{3/2}GL)$ in total,
also sufficient by $GL^2=O(m)$. Consequently the entire terminal
procedure, including its last flush, costs
\begin{equation}\label{rt:ordinarytotal}
                         \preceq m^2\sqrt G+m^{3/2}Z .
\end{equation}

\begin{proof}[Conclusion of Theorem~\ref{rt:terminal}]
For ordinary pairs $Z$ is twice the number of selected pairs plus
twice the number of successful terminal tests. To remove knowledge
of the number of successes, run successive portions with allowances
$1,2,4,\ldots$ for \emph{additional} successes, cutting off any
portion at the original cap. At each change flush the pending
products and rebuild the diagonal blocks, colors and liveness
pointers from the remaining table in $\widetilde O(m^2)$ extra
work after the flush. Even restarting the colors as singletons
is permissible. Keep the actual stack. The sum of the square
roots of the allowances used is $O(\sqrt{1+g})$, and the charges
to $Z$ sum with no duplication. After the stack is exhausted
the residual singleton matrix is available from the materialized
table. Corollary~\ref{bl:singleton} finishes within the first
term of \eqref{rt:ttbound}, also if there were no pairs initially.
Now $m=\widetilde O(n)$ and $n^{3/2}g\le n^2\sqrt{1+g}$.
This gives \eqref{rt:ttbound} with the stopping properties proved
in Section~\ref{rt:reuse}.
\end{proof}

\subsection{Star tables and long prefixes of tiers}\label{rt:stars}

We return to a root in the equality calculation of
Lemmas~\ref{sc:star}--\ref{sc:neutral}. The size of a child is
the number of real axes below it. Take $n\ge2$ bounding their
total size plus the singletons. Use the full flags of
Definition~\ref{ar:ordered}. The following theorem concerns the
equality table at the start of one request. Updating prices,
moving the root and obtaining new ordered flags between requests
are separate operations.

\begin{theorem}[Capped root search]\label{rt:consume}
Suppose there is no neutral and the stars have full span.
For an integer $1\le G\le n$, put $\gamma=\log_n G$. Choose
the threshold $h$ on child size as follows, rounding down.
\[
\begin{array}{ccc}
\toprule
 0\le\gamma\le7/40&7/40<\gamma\le1/2&1/2<\gamma\le1\\
 \midrule
 0 & \sqrt{nG} & n/\sqrt G\\
 \bottomrule
\end{array}
\]
For children larger than $h$ suppose ordered flags, the root
contacts in their coordinates and access to the designated
realizations are supplied. For the others suppose the input of
Corollary~\ref{sm:contact} is supplied. A deterministic procedure
finds a tight change $(T,D)$ of singletons and real pairs with
$g=|T|/2\le G$, $k=|D|$, with the following guarantees.
\begin{enumerate}
\item No tight change at $T$ strictly enlarges $D$.
\item If $g<G$, no tight change strictly enlarges $(T,D)$ in
product inclusion. In particular $g=0$ certifies that no positive
tight change exists.
\end{enumerate}
Including the construction of the smaller children's flags and
their contacts, the cost is
\begin{equation}\label{rt:capcost}
                   \preceq (1+c n^{-1/8})n^2\sqrt G+n^{3/2}k,
\end{equation}
where $c$ is the coefficient for calls on at most $h$ pairs in
Theorem~\ref{sm:small}, and can be taken zero if there are no
such calls. One retrieval per selected larger child is needed.
If these cost more than $\widetilde O(n^2)$ in total, charge their
cost separately.
\end{theorem}

Use Lemma~\ref{ar:chain}. For each smaller child take the
possibly tied flag of Theorem~\ref{sm:small}. Call the other
children ordered. The expanded ordinary table has $O(n)$ axes.
By Lemmas~\ref{sc:neutral} and~\ref{ar:chain} it has no neutral.
Execute the terminal algorithm on this table, with fixed bound
$G$, including its last singleton calculation. The output takes
one pair at each level of a prefix in each used child. The last
label gives the realization in that child. The equality and
maximality conclusions follow from Lemmas~\ref{sc:star},
\ref{sc:response} and~\ref{ar:chain}, including maximality at
fixed singletons when the algorithm stops immediately after
a success. In particular even the choices at earlier levels can
be kept when testing a putative strict extension using a higher
level. Thus a nonzero higher term would contradict exactly the
inclusion property obtained in Section~\ref{rt:reuse}. We must
bound time in terms of $k$, which may be much smaller than the
number of expanded pairs chosen.

\begin{lemma}[Shortening a principal set]\label{rt:shorten}
Consider any consecutive segment of the successful pivots on this
expanded table. Use the physical table at the start of the
segment. Let $Q$ consist of the axes chosen during the segment,
including the singletons. In each ordered child advanced in the
segment the new pairs are consecutive, say from level $r$ to
$t$. Retain only $b_r,u_t$ there. Keep all other members of $Q$,
in particular \emph{every} selected axis of the children with
possibly tied flags. The resulting set $Q_0$ satisfies
\eqref{rt:physical} for the correction over the entire segment.
\end{lemma}
\begin{proof}
All choices accepted so far form a regular support in the initial
table by the Schur identity. Thus they use prefixes, proving
consecutiveness. In the table at the start of the segment the
row of an ordered $b_{j+1}$, $r\le j<t$, still touches only
$u_j$, with value one. It had zero entries against every earlier
pivot and therefore received no change. Suppressed positions may
be kept in this identity on the initial table. The union $Q$ is
regular at the start of the segment. Eliminate each such internal
$b_{j+1}$ together with $u_j$ first. Each is a regular two-axis
pivot, and its Schur correction on the remaining axes is zero,
since one of the two pivot rows has no remaining contacts.
This leaves the unchanged principal matrix on $Q_0$, necessarily
regular. Eliminating it gives \eqref{rt:physical}. Keeping all
selected axes at tied heights avoids any claim about an
unselected label of that same height.
\end{proof}

Write $f$ for the number of selected singleton axes and selected
axes of the children with possibly tied flags in a segment, and
$r_0$ for the number of different ordered children it advances.
The width of the shortened principal set is
\begin{equation}\label{rt:fee}
                   b=f+2r_0,\qquad f_{\rm total}\le 2G+2k .
\end{equation}
The last inequality uses the bound on height by real size in
Theorem~\ref{sm:small}. Throughout this section a projection on
remaining axes in \eqref{rt:physical} can include any current
flag column on such axes. In particular we need no dense inverse
on all the levels of a long prefix. To make the shortened list,
keep the initial and final level selected in each advanced
ordered child, and a list of the other selections. Traversing
the selected labels in a segment suffices to make this record.
Grouping by child, making masks and listing the endpoints may
even cost $O(m)$ per success. Local responses needed for reopening
are already covered by Section~\ref{rt:diagonal}.

\paragraph{Intermediate caps.}
Suppose $n^{7/40}< G\le\sqrt n$. There are at most $n/h$ ordered
children, up to a constant for rounding. Use
Lemma~\ref{rt:shorten} separately at each success. Then
\[
                  Z\le 2G+2k+O(Gn/h)
                       =O(\sqrt{nG}+k).
\]
All numerical operations of \eqref{rt:ordinarytotal} apply with
this $Z$, since Lemma~\ref{rt:profile} distributes the correction
by its shortened width and the cofactor calculation has no cost
per selected level outside the local quadratic bounds. Thus the
search after the expansion costs
$\preceq n^2\sqrt G+n^{3/2}k$.

\subsection{Large caps and replacement of recent factors}
\label{rt:long}

Suppose $G>\sqrt n$. Keep the parameters of
\eqref{rt:ordinaryparams}, in particular $p=\lceil\sqrt G\rceil$.
The exponent in that display is taken to base $m$ and is at
least $1/3$ for sufficiently large $n$, since $m=\widetilde O(n)$.
Bounded sizes are absorbed by an absolute constant.
There are at most $c_0p$ ordered children for an absolute constant
$c_0$, since $h=\lfloor n/\sqrt G\rfloor$. A child could advance
in many different successes. To limit the width ever sent to
an expensive matrix update, keep two lists of corrections, one
for completed epochs and one for the current epoch. The current
epoch will sometimes be replaced by a single correction with
the same effect.

\paragraph{Short list.}
At the start of the epoch retain access to the physical table
$K_s$ there, including its pending factors of width at most
$\lceil\sqrt m\rceil$ from earlier epochs. Leave that representation
unchanged until this epoch closes. Count $f$ of \eqref{rt:fee}
over the current epoch. Outside a closing operation it will be
less than $p$. Choose a fixed integer $a_0>2+2c_0$. The current
short list consists of physical corrections of the form
\eqref{rt:physical}, with total inner dimension at most $2a_0p$
before a success. It operates in addition to the table $K_s$.
Its right factor is also evaluated on all current candidate
columns. It starts empty.

At success $j$ let $f_j$ be its contribution to $f$ and $b_j$
the width obtained by \eqref{rt:fee} for this success alone.
There are two cases.
\begin{enumerate}
\item If $f_j\ge p$, close the preceding epoch, even if it has
$f<p$. Process this success separately from the resulting
table and immediately commit its correction as a completed
epoch. Its width $b_j$ is $O(f_j)$.
\item If $f_j<p$, append its correction to the short list, so
the new width is at most $3a_0p$. Increase $f$ by $f_j$.
If $f\ge p$, close the epoch. Otherwise, whenever the short
width exceeds $2a_0p$, replace the list as follows. Apply
Lemma~\ref{rt:shorten} to the entire current epoch, using
$K_s$. Recompute both factors from $K_s$ with the shortened
principal list. Replace the entire short list by these factors,
of width at most $f+2c_0p\le a_0p$.
\end{enumerate}
Close any last partial epoch. The decision to close before a
large step needs only the selected support, already known when
the pivot is to be formed. A replacement does not change the
physical table on remaining axes or any active candidate.
Adding corrections from different dates is valid there since
the remaining axes were present throughout the epoch. Candidate
columns first installed during an epoch can be evaluated on
the original physical columns and on the right factors of both
lists by the same row circuits.

The sum of all $b_j$ is at most the total number of physical
axes selected in the expanded table, $O(m)$. After each
replacement another $a_0p$ of appendages is required to trigger
the next one. Thus the number of replacements is $O(m/p)$ and
the sum of their widths is $O(m)$. On the other hand, the widths
\emph{committed at closings}, including separate large steps,
have sum
\begin{equation}\label{rt:closed}
                     O(f_{\rm total}+p)=O(G+k).
\end{equation}
A regular closing has $f\ge p$ to pay $O(p)$, an early closing
has a separate step with $f_j\ge p$ to pay for it, and only the
last can require the additive $O(p)$.

\paragraph{Physical operations.}
Append the factors committed at closings to the pending physical
updates, flushing as in Section~\ref{rt:ordinarycost}. By
\eqref{rt:closed} this costs $\preceq m^2+m^{3/2}(G+k)$.
Between closings the physical corrections in both lists have
combined width $O(\sqrt m)$, so the batch and external queries
have the previous bounds. The extra prefix arrays for the short
list are included in the same dimensions. There is no copy of
a square array at an epoch boundary unless a flush takes place.

For each success or replacement one must read the rows and
columns at the requested width $b$, either from the current table
or from $K_s$. Use groups of $\lceil m^{1/4}\rceil$ of these rows
or columns at a time. Since $U(1,1/2,1/4)=3/2$, the products
with the pending factors cost
\begin{equation}\label{rt:quarter}
                     \preceq m^{3/2}+m^{5/4}b .
\end{equation}
Inverting and forming the new factors costs
$\preceq m b^{5/4}\le m^{5/4}b$. There are $O(G)$ such operations,
since at most one replacement occurs at a success. The widths sum
to $O(m)$, so the total is
\[
                     \preceq m^{3/2}G+m^{9/4}
                          \preceq n^2\sqrt G
\]
by $G>\sqrt n$. For the remainders \eqref{rt:partcost}, at steps
with $f_j<p$ we have $b_j=O(p)$ and may sum $a^{3/2}$ over the
entire run using \eqref{rt:vol}. For the separate steps sum
$b_j=O(f_j)$, using $\sum a^{3/2}\le m^{3/2}$ per step. These
bounds fit in $\preceq n^2\sqrt G+n^{3/2}k$.

\paragraph{Diagonal blocks and columns born during an epoch.}
At an epoch boundary the diagonal blocks have their own pending
updates from the closed epochs. Use the threshold $p$ separately
in each block, with the materialized values and pending updates
giving the entries at the beginning of the new epoch. During the
epoch add the current short correction directly at each requested
entry, reading a scaled physical row of its left factor and the
candidate column of its right factor. This takes $O(p)$ operations
per entry, even after a replacement.

At a closing handle first the positions present since the start
of the epoch and still needed, called old positions here. Use
Lemma~\ref{rt:profile} restricted to their rows and columns,
with the entire short correction, or the one correction of a
separate step. To check \eqref{rt:profilezero} for this whole
interval of time, take a surviving old row and an earlier old
column still under consideration. Its entries were zero at
the start and are zero at the end by triangularity from surviving
rows. An old group still present has never been selected in the
epoch and retains its internal matrix. These facts also cover
a closing made just before the survival test of its final step,
when only true survivors will need correct entries. For a closing
preceding a separate step the current live positions are already
known. Thus the sum of the widths sent to the diagonal blocks is
at most the committed width. Use \eqref{rt:closed} in the same
flush calculation as for ordinary pairs.

We explain the other entries, since applying the ordered profile
also to new columns would presume zeros at an earlier time that
need not hold. For each column born during the epoch, at installation
we already have its current values. On earlier rows of its block
that are present with it, subtract the current short correction
to store the corresponding entry of $K_s$. Give this new column
zero coefficients in the previous pending diagonal factors.
Subsequent reads add the current short correction, even if the
list has been replaced. At closing add the final short correction
on these columns explicitly, leaving them with the correct new
entries. Add zero coefficients for them in the closing profile
on old columns. If a pending block is flushed in the process,
the zero coefficients just specified keep the explicit columns
unchanged. The rows of new positions into old columns are never
needed, by the order. Entries within one group are masked to zero.
Every earlier row needed for a new column was present when it
was installed. This follows from the stack order, and from the
use of fresh later numbers for insertions after a success.
Columns already retired can be ignored. A separate large step
has no columns born between its start and its closing. Thus the
explicit treatment costs $O(wp)$ per new column at most twice,
or $O(mwp)$ over the run. This proves the diagonal bounds
without a dependence on the number of times an ordered child
advances.

Combining these estimates and the costs for comparisons and
singleton termination proves the search bound in
Theorem~\ref{rt:consume} for $G>\sqrt n$, apart from the initial
preparation of smaller stars.

\subsection{Small caps and all ordered stars}\label{rt:wide}

Suppose $1\le G\le n^{7/40}$. Here all flags can be ordered.
Use the same chronological algorithm but set
\begin{equation}\label{rt:wideparams}
 G=m^\tau,\qquad \ell=2\tau/3,\qquad
 L\asymp m^\ell,\quad w\asymp m^{1-\ell},\quad
 B\asymp m^{1-\tau-\ell},\quad J\asymp m^\mu,\quad
 \mu=1-7\tau/3 .
\end{equation}
In particular $0\le\tau\le7/40$ and $GL^2=O(m)$. The row-block
width for the external queries is still $F=\lceil m/G\rceil$.
With this choice $L$ can exceed $\sqrt G$. The count of full
combinations in Lemma~\ref{rt:full} allows this change without
$O(m)$ work at each of the $O(mL)$ local steps.

Let $r$ be the final number of different stars used, so $r\le k$.
Write $s=2r+2G$ for analysis only. At each success use two
shortened principal lists of Lemma~\ref{rt:shorten}.
\begin{enumerate}
\item From the initial physical table, compute a fresh pair of
factors for all selections so far, retaining just the initial hub
and current last arm of each used star, and the selected singletons.
The width is at most $s$. Throughout the following period these
are the only physical factors. Evaluate all new candidate columns
also on the initial physical table, so the entries at any
shortened list can be taken from the stored rows.
\item From the physical table just before this success, use the
shortened list of the present step. Its width is also at most
$s$. Use its factors for Lemma~\ref{rt:profile} and for the
remaining parts in \eqref{rt:partcost}. Apply each diagonal
product immediately, so a diagonal read takes constant time.
\end{enumerate}
The computations use the widths actually known at the step,
without knowledge of $r$. For the second list use the previous
pair of physical factors to read all needed rows and columns in
two rectangular products. Forming both lists of factors including
those reads, the inverses and ordered profiles costs
$\preceq m s^{5/4}$ per success by square blocking. This is at
most $\preceq m^{5/4}s$ since $s=O(m)$, and $G\le m^{7/40}$.
Hence in total it costs $\preceq m^{3/2}s$. By \eqref{rt:vol}
the remainders cost $\preceq m^2+m^{3/2}s$. The diagonal products
have total cost
\begin{equation}\label{rt:widedia}
       \preceq GL w^2+ G w^{3/2}s
             \preceq m^{2+\tau/3}+m^{3/2}s .
\end{equation}
Here the inner dimensions sum to at most $s$ per success by
Lemma~\ref{rt:profile}, and $L^{3/2}\asymp G$. The additional
direct columns for recovery cost $O(m(1+s)GL)$, bounded by
$O(m^{3/2}s)$ since $5\tau/3\le1/2$. A final materialization
for the singleton algorithm costs $\preceq m^2+m^{3/2}s$.

It remains to handle the products \eqref{rt:batch} and
\eqref{rt:external}. Split any inner dimension greater than
$\lceil\sqrt{mG}\rceil$ into chunks of that size, padding the
last. Write $\eta=(1+\tau)/2$. For one chunk per product the
two required exponent bounds are
\begin{equation}\label{rt:wideread}
\begin{aligned}
 1-\mu\quad &\text{plus the product bound for }(1,\eta,\mu),\\
 2\tau+\ell\quad &\text{plus the product bound for }
                (1-\tau,\eta,1-\tau-\ell).
\end{aligned}
\end{equation}
Each sum can be made at most $2+\tau/2$, up to the slack of
Lemma~\ref{alg:mm}. We verify this explicitly. The log dimensions
and the first term in each line are affine in $\tau$. At $\tau=0$
the product exponent is $2$ in both lines. At $\tau=7/40$,
sorting the dimensions in decreasing order gives the following
values in formula \eqref{eq:U}, with
$\Delta=(x+y)z-xy$.
\[
\begin{array}{lccccc}
 \toprule
       &x&y&z&\Delta&\Delta^2/(4xyz)\\
 \midrule
 \eqref{rt:batch}&1&71/120&47/80&1099/3200&3623403/42713600\\
 \eqref{rt:external}&33/40&17/24&47/80&1519/4800&2307361/31640400\\
 \bottomrule
\end{array}
\]
Both corrections are less than $7/80$. In each line adding the
count exponent to $x+y$ gives exactly two. Interpolating between
the endpoints in the indicated, unsorted orientations proves the
bound throughout. Thus, including all chunks and their additions,
the two families together cost
\[
       \preceq \left(1+\frac{s}{\sqrt{mG}}\right)m^2\sqrt G
            =m^2\sqrt G+m^{3/2}s .
\]
These computations cover width anywhere from zero to the full
order of the table. The initial pointer scan uses the initial
table, and the subsequent ones are accounted for by
Lemma~\ref{rt:activation}. Since $s\le2k+2G$, this gives the
desired bound in the small-cap range.

\subsection{Preparation and the returned real supports}\label{rt:finish}

\begin{proof}[Conclusion of Theorem~\ref{rt:consume}]
When $h>0$, put $\alpha=\log_n h$. The cost of
Corollary~\ref{sm:contact} is
\[
          \preceq n h^{13/8}+c n h^{3/2}+n^{2+\alpha^2/4}.
\]
On $7/40\le\gamma\le1/2$ use $\alpha\le (1+\gamma)/2$.
On $1/2\le\gamma\le1$ use $\alpha\le1-\gamma/2$.
For the first two terms the inequalities needed are
\[
      1+13\alpha/8\le 2+\gamma/2,\qquad
      1+3\alpha/2\le 2+\gamma/2-1/8.
\]
Both follow at the endpoints of the two affine bounds, with the
smallest margins at $1/2$. For the last term the margin is at
least $\gamma/2-(1+\gamma)^2/16$ in the middle range. It starts
at $31/25600$ and increases. In the last range the bound
$\gamma/2-(1-\gamma/2)^2/4$ is positive and increasing as
well. In particular the recursive coefficient has the stated
factor $n^{-1/8}$. In the first range no smaller stars are
prepared.

Once the flags and contacts are in place, write the expanded
table in quadratic time and apply the appropriate search above.
Mark the selected singletons and find the last label used at
each star in one traversal of the expanded output. Retrieve
only its one designated support. The smaller stars already store
those supports. With disjoint children the real sets are
assembled by indexed writes, or by scans of membership arrays
in at most quadratic time. The proof of Lemma~\ref{ar:chain}
applies to the full original equality table, so these are the
supports promised at the beginning of the request. In particular
there is no repeated charge to $k$ for a later level of an
ordered star superseding an earlier level within this request.

All decisions concerning the cap and lengths, including the cuts
at $G^{40}=n^7$ and $G^2=n$, can use integer comparisons and
roundings by fixed powers. The rectangular products use the finite
choice of formulas of Lemma~\ref{alg:mm}. No logarithm defining
a displayed exponent needs to be evaluated by the search. This
completes \eqref{rt:capcost}.
\end{proof}

\section{Ordered arms and the local flag algorithm}\label{ar:main}

At a positive branch the empty input has coefficient one.
If there is no neutral, a nonempty input has empty coefficient
zero, and its remaining contribution has the form $h\wedge v_Y$,
where $h$ is the hub and $Y$ is the set of real pairs used.
We use the tight response and fullness assertions of
Lemma~\ref{sc:response} and the propagation of the no-neutral
condition in Lemma~\ref{sc:neutral}. A basis of the vectors $v_Y$
suffices for detecting a nonzero test. Here the basis must allow
a further operation. After choosing a basis vector we have to
exhibit a support on which no strict extension passes the
same test. In particular, finding a support for an arbitrary
linear combination of basis vectors would be an inappropriate
requirement.

We first give the interface for a flag, including its behavior
under substitution. Then we construct ordered flags. Two
quantitative features will matter later. We can evaluate the
\emph{whole} flag against a row in nearly linear time. Moreover,
when one child is very large, the change of basis on most of its
arms consists of adding multiples of a small set of columns.
We identify the columns and the comparisons that determine
their coefficients.

\subsection{Flags and their substitution}

Work in a coordinate space over $\mathbb F$. A test is a linear
functional. The value of a response vector under a test will be
used only up to a nonzero factor. In a pair problem the vector
for a nonempty support $Y$ and source $f$ is $L_Y f$,
extended by zero outside $V(Y)$ as in Lemma~\ref{alg:pf}.
We allow a fixed linear map on the responses, for instance a
deletion of some coordinates. We also use supports that choose
one label at each of some children. In an extension, each used
child keeps its label or replaces it by a strictly higher label.
Each unused child stays unused or takes any one label. Any number
of these changes may occur together. Strictness requires at least
one change. In the stronger order at the root one may also enlarge
the set of singletons, with at least one strict change among all
positions. Different labels of equal priority are incomparable.

\begin{definition}[Flag]\label{ar:ordered}
For a family of responses $v_Y$ to nonempty supports, a flag
is a basis $(z_i)_i$ of their span, with positive integer heights
$d_i$ and designated nonempty supports $Y_i$. The heights have
no gaps from one up to their maximum. Higher means preferred.
Writing $Z_{>d}=\Span\{z_j:d_j>d\}$, we require
\begin{equation}\label{ar:tri}
 v_{Y_i}\in\lambda_i z_i+Z_{>d_i},\quad \lambda_i\ne0,\qquad
 v_{Y'}\in Z_{>d_i}\quad\text{for each strict extension $Y'$ of $Y_i$}.
\end{equation}
The empty basis is permitted. An \emph{ordered flag} has
distinct heights. We list it in order of decreasing height, so a
smaller subscript means higher priority. The earlier span is
$Z_{<i}^{\rm ord}=\Span\{z_j:j<i\}$. The empty input to a star
will always have height zero and will be represented separately.
\end{definition}

Here is a useful criterion for constructing such a flag. Print a
fixed sequence of linear forms in a test $g$, in order of priority.
With each position associate one support independently of $g$.
Suppose that the first nonzero form gives a passing support
with no passing strict extension, and that silence of all forms
implies failure of all supports. Retain the forms independent of
their predecessors and identify each form in $g$ with its
coefficient vector. These vectors give an ordered flag.
Indeed, on the common kernel of the preceding forms the
nonvanishing of a retained form implies nonvanishing of the
designated response. Inclusion of the kernels in the reverse
direction shows that the two restricted forms are nonzero
multiples. Each strict extension vanishes everywhere that
the retained form is nonzero and therefore on the entire
common kernel. To see the latter implication, fix one point
where the form is nonzero and add an arbitrary point of its
kernel. This works even over $\mathbb F_2$. Thus
\eqref{ar:tri} holds. Triangularity puts the retained forms in
the response span, and silence proves the reverse inclusion.
In particular the retained forms may be replaced by nonzero
multiples of themselves plus combinations of earlier ones.

\begin{lemma}[The tier construction]\label{ar:chain}
Suppose each child star has a flag spanning its arm space,
and all its nonempty inputs have zero scalar response.
Each empty input has scalar one and zero arm.
In an alternating table of contacts between children and
singletons, with zero contacts within each child, replace every
star by the following ordinary pairs. In increasing order of
height $j$, place one pair $(b_{j,z},u_{j,z})$ for every
label $z$ of height $j$. The linear map $P$ sends $u_{j,z}$ to
$z$, sends $b_{1,z}$ to the hub of its child, and sends all
other $b$'s to zero. It fixes singletons. For the old table $K$
use the new table
\begin{equation}\label{ar:tiers}
 \widehat K=P^\top K P+D,\qquad
 D[b_{j+1,z'},u_{j,z}]=1
\end{equation}
for every two consecutive heights in the same child. Fill
in the alternating transposes and set all other entries of
$D$ to zero. Pull back any external rows by $P$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item A regular support uses a prefix of heights in each child,
with exactly one pair at every used height. Its effect is to
use the hub and the last arm of the prefix. Conversely any such
regular choice can be extended backwards through the prefix
by arbitrary choices at the smaller heights.
\item If the real table has no neutral, neither does the new one.
An inclusion-maximal regular set of pairs with given singletons
yields, by substitution of the designated supports of the last
arms, a regular real support maximal at the same singletons.
If maximality also excludes simultaneous extensions in the
singletons and pairs, this stronger conclusion transfers too.
\item At a branch with source $f$, put $\widehat f=P^\top f$.
The span of $P L_{\widehat Y}\widehat f$ for nonempty ordinary
supports equals the span of the real responses before the
parent readout. A flag for the projected responses gives a flag
for the real ones by the same substitution, with the same
vectors and priorities.
\end{enumerate}
For a further fixed linear map $A$, the spans still agree after
applying $A$ to both families. In the flag assertion take as
input a flag for the vectors $A P L_{\widehat Y}\widehat f$.
The result is then a flag for the real responses with $A$ applied.
Any subset of the children may be kept as stars when proving
this, using the label order in Definition~\ref{ar:ordered}
for those children.
\end{lemma}

\begin{proof}
Two selected pairs of the same height give identical $b$ rows.
A gap followed by a selected pair gives a zero $b$ row at
the first height after the gap. For a prefix of length $t$,
expansion at the last $b$ with $t>1$ removes it and the preceding
$u$. Repetition leaves just $b_1$ and $u_t$, with a fixed sign
in the Pfaffian. This proof still applies in the presence of
any pulled-back extra rows, in particular the source and a test.
Thus it also identifies the projected response up to sign.

With the children used by a choice fixed, its Pfaffian is
multilinear in the selected arms. Indeed every matching uses
each arm exactly once. The same applies to a tested response.
Thus one can expand real arms in the bases, or basis arms in
real responses, without changing which children are used.
This proves the assertion on neutrals and the two inclusions of
spans. It also shows that any passing test can be witnessed by
a choice of labels.

For substitution, replace each last arm by its designated real
response using \eqref{ar:tri}. The product of the leading
coefficients is nonzero. Every other term has advanced at
least one child to a higher height, leaving the others in place
or advancing them too. Such a term can be represented by a
strict superset of the original ordinary pairs, since all old
choices in a prefix can be kept. In the maximal case every
such term vanishes. For a flag at a branch every such response
belongs to the strictly higher span of that flag. This proves
regularity or the leading assertion, respectively.

If the real support is strictly enlarged in a used child,
\eqref{ar:tri} permits only strictly higher labels there. At
a newly used child expand in the whole basis. Keeping the old
support in a child uses the leading term and possibly higher
ones. Every term therefore gives a strict extension, including
the case where only singletons have been added and a simultaneous
extension is being tested. This proves both maximality assertions
and the strict assertion for a flag. The argument uses no
ordering within a height.
\end{proof}

In \eqref{ar:tiers} for an ordered flag each additional $b$
has exactly one neighbor. It is deleted by $P$. Its neighbor
is a distinct $u$ in a different pair, and $\widehat f$ vanishes
at that $b$. All the other columns of $P$ are independent.
We shall exploit exactly these properties. For a tied flag with
$d_i\le |Y_i|$, the number of ordinary pairs used in a prefix
is at most the number of real pairs used after substitution.
Construction of the lists, after changing to the supplied arm
coordinates, uses linear time in the number of labels and
children. Writing even the whole new table costs only the
square of this number plus the cost of the rows and columns
for singletons. For instance, store a height and a child
identifier at each position and test the two possible adjacency
conditions separately for each entry. No set tests on entire
supports are required.

\subsection{Orthogonal blocks and paths}

All tables in the local calculations below are neutral-free.
An allowed nonempty choice thus has zero Pfaffian before tests
are attached. The choices are ordinary pairs, with the possible
exception of one star from which one may take the hub and one
arm. A block is a union of whole pairs and whole stars. We use
the same letter for the block and its axes when writing a
submatrix. Orthogonality of subspaces in different blocks means
vanishing of the bilinear form with matrix $K$. A block $A$
is \emph{saturated for $c$} if $c\ne0$ on $A$ and
\[
  \Span\{L_Q c:\varnothing\ne Q\text{ allowed in } A\}
     =\ker c^\top\subseteq\mathbb F^A .
\]
Here and below forms such as $c$ may be written as columns,
with $c(v)=c^\top v$.

We record a consequence of Pfaffian expansion. If the cross
matrix from $A$ to $B$ is $c d^\top$, and $Q,R$ are nonempty
choices in $A,B$ respectively, then
\begin{equation}\label{ar:factor}
 L_{Q\cup R}=(L_Q c)\wedge (L_R d),\qquad
 x\wedge y=xy^\top-yx^\top .
\end{equation}
Indeed, leave two axes unpaired. Terms with at least two
crossings vanish after summation with the crossing endpoints
fixed, because their factor is a minor of the cross matrix.
With no crossing, either parity fails or one nonempty side
is matched internally and its Pfaffian vanishes. One crossing
requires one unpaired axis on either side and gives the two
bordered cofactors in \eqref{ar:factor}. To check the sign,
order $Q$ before $R$ and number each list locally. For a cross
entry with $i$ deleted in $Q$ and $j$ deleted in $R$, let the
crossing use $k$ and $\ell$, at residual positions
$k'=k-[k>i]$ and $\ell'=\ell-[\ell>j]$. Moving $k$ to the
end of the first odd list and $\ell$ to the front of the
second contributes $(-1)^{k'+\ell'}$. Including the cofactor
sign gives $(-1)^{i+j+k'+\ell'}$, the product of the two local
cofactor signs for entries $ik$ and $j\ell$ of
Lemma~\ref{alg:pf}. This proves the displayed sign.
Interchanging whole pairs has positive sign, so the formula
holds for every choice of axes of a star.

For a source $f$, use Lemma~\ref{alg:move} to obtain disjoint
saturated blocks $A_i$, their defining forms $f_i$, and an
unreached remainder $U$. A hub-only response on an ordinary
pair counts as a saturated block consisting of that pair.
When a larger star is present we will use this description
only when that star is in a saturated block. Write
\[
 W_i=\ker f_i^\top,\qquad p_i\text{ a scaled coordinate in } A_i,
 \qquad f_i(p_i)=1 .
\]
The response space of $f$ is the direct sum of the $W_i$.
The $W_i$ are mutually orthogonal and orthogonal to $U$.
The source annihilates them and $U$. Draw $i\to j$, $i\ne j$,
if $K[p_i,W_j]\ne0$, and $i\to *$ if $f(p_i)\ne0$,
where $K[x,y]=x^\top K y$.

\begin{lemma}[Path formula]\label{ar:path}
The directed graph is acyclic. In any topological order
ending at $*$ we have
\begin{equation}\label{ar:wall}
  K[W_i,A_j]=0\quad (i<j).
\end{equation}
Every block reaches $*$. A nonempty choice $Q$ with nonzero
response avoids $U$. If it uses exactly the blocks
$i_1<\cdots<i_s$, put $w_j=L_{Q\cap A_{i_j}} f_{i_j}$.
Then
\begin{equation}\label{ar:product}
 L_Q f=(-1)^{s-1}w_1
    \left(\prod_{j=1}^{s-1} K[p_{i_j},w_{j+1}]\right)
             f(p_{i_s}) .
\end{equation}
The formula, including the assertion of vanishing when the
product vanishes, holds for every such choice avoiding $U$.
\end{lemma}

\begin{proof}
In each used block change the selected basis to vectors in
$W_i$ and at most one complementary vector $p'_i$ with
$f_i(p'_i)=1$. The difference $p'_i-p_i$ lies in $W_i$.
In a Pfaffian without tests, all terms in which a used block
has no external incidence sum to zero. One can discard these
blocks of terms by inclusion-exclusion on the blocks with
no external incidence. Each remaining used block needs an
even number of external incidences, at least two, of which at
least one must come from $W_i$. For a choice only on the
listed blocks, each such incidence needs a complementary
vector in a different block. There is at most one such vector
per block. Hence each used block sends one complementary
vector and receives one contact in $W_i$. In particular the
inter-block edges form a permutation of the blocks, following
the arrows.

Suppose there is a shortest directed cycle. Among its vertices
there is no other arrow, since a chord would give a shorter
cycle. For each arrow $i\to j$ choose a nonempty local support
$Q_j$ with $K[p_i,L_{Q_j} f_j]\ne0$, using saturation.
On the union of these choices the permutation is forced.
Its contribution is, up to sign,
$\prod_{i\to j}K[p_i,L_{Q_j} f_j]$. To verify this last
factorization, use $p'_j$ first in the changed basis of block
$j$. On the remaining odd list the sum for the one incoming
contact is the dot product with its signed Pfaffian cofactor
vector. This is exactly the contraction $L_{Q_j} f_j$ in
that basis, up to the common change-of-basis determinant.
The outgoing contact to the next block is unchanged on its
$W$ space when $p'_j$ is replaced by $p_j$. Undoing the
basis changes cancels the determinants, one per block.
Thus the union is regular, a contradiction. This proves
acyclicity and hence \eqref{ar:wall}.

To obtain the response, put $U$ after all reached blocks.
If none of the reached blocks is used then the source vanishes
on the choice. Otherwise let $i$ be the first used block,
$Q_0$ the choice there and $R$ the remaining choice.
Put $w=L_{Q_0}f_i$. By \eqref{ar:wall} and orthogonality to
$U$, the cross matrix to the suffix has the form $f_i r^\top$
where $r^\top=K[p_i,\cdot]$ on that suffix. Since $w\in W_i$
we have $f^\top w=0$. If $R$ is nonempty, \eqref{ar:factor}
and alternation give
\[
       L_{Q_0\cup R} f=w f^\top L_R r
                       =-w K[p_i,L_R f].
\]
For empty $R$ the response is $w f(p_i)$, since the source
annihilates $W_i$. Induction gives \eqref{ar:product} and
zero for any choice meeting $U$. Finally, without a path from
a block to $*$, every response has zero component in that
block. Its $W_i$ has positive dimension, contradicting the
direct sum description.
\end{proof}

The graph and the order cost $\widetilde O(a^2)$ on $a$
axes. For a test row on $A_j$, vanishing on $W_j$ amounts
to equality with its value on $p_j$ times $f_j$. Test the
coordinates separately. This uses $O(|A_j|)$ operations per
row. Compute indegrees and repeatedly remove a vertex of
indegree zero, decreasing its successors' counters. For $a$
axes with a star having $m$ arms and only $b-1$ other axes,
there are at most $b$ blocks. Testing every block against
every $p$ thus costs $O(ab)$. Any $f_i$ is proportional to
$f$ restricted to $A_i$, if the latter is nonzero. Otherwise
take an outgoing edge to a later block. Its cross matrix has
the form $f_i K[p_i,A_j]$ by \eqref{ar:wall}, and is nonzero.
Thus $f_i$ is proportional to a row from outside $A_i$.
Such a row is found by scanning the indicated cross table.
Over disjoint block pairs this takes $O(a^2)$ operations,
or $O(ab)$ in the one-star case since no internal table of
the large star is required.

\begin{lemma}[Isolation]\label{ar:isolate}
Let a nonempty family of disjoint blocks have specified proper
subspaces $W_i$ such that on the axes of each nonempty local
choice the intersection with $W_i$ has codimension at most one.
Assume the $W_i$ are mutually orthogonal, orthogonal to all axes
outside the family and annihilated by the source. A saturated
problem admits no such family except possibly a single block
equal to the whole problem. If several sources are given and
their combined responses span the whole space, no such family
can be annihilated by all the sources.
\end{lemma}

\begin{proof}
For any support touching the family, test by a row annihilating
all $W_i$, with arbitrary entries elsewhere. In the changed
bases of the proof of Lemma~\ref{ar:path}, the contacts from
the selected $W_i$ need complementary vectors in the family,
since neither test can receive them. All complementary vectors
in the family are exhausted by this requirement. Hence no
term with a contact from the family to its exterior survives
summation. Terms with no such contact have the vanishing
Pfaffian of the family selection as a factor. The response
therefore lies in $\bigoplus W_i$. Responses avoiding the
family lie entirely outside it. In the several-source case
this contradicts fullness. In the saturated case codimension
one is possible only with a single hyperplane, and then
equality with the kernel of the source requires the source
to vanish outside the block. Now the responses avoiding it
are all zero. They cannot span any exterior axis.
\end{proof}

In particular this argument allows a block consisting of one
star with only the hub line specified, because every permitted
nonempty choice in it has just two axes.

\subsection{Finding the separators}

In this subsection there are only ordinary pairs. A \emph{side}
is a nonempty proper union of pairs whose contact matrix to its
complement has rank at most one. The next lemma gives both
the search procedure and the ordering property that we shall
need. The input is a list of axes with their partners and
random access to individual matrix entries.

\begin{lemma}[Ordered split]\label{ar:split}
On $a\ge4$ axes of a neutral-free ordinary table, one can
produce in deterministic $\widetilde O(a^2)$ time a list
$A_1,\ldots,A_s$ of disjoint blocks partitioning the axes,
with the following data.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $A_i$ has size at most $a/2$ and is saturated for
a specified $f_i$. Equation~\eqref{ar:wall} holds in list order.
Each $f_i$ may be taken proportional to an exterior coordinate
row restricted to $A_i$, except that on a single pair we
may also use an arbitrary nonzero form if its whole contact
to later blocks is zero.
\item For each block $A_i$ with more than one pair there is
a partition, recorded by references to the construction,
\[
  P\sqcup X\sqcup Y\sqcup T,\qquad
  K[X,Y]=c d^\top\ne0,\qquad K[X\cup Y,T]=0 .
\]
Here $P$ is an initial list segment, followed by $X$, then
$Y$, then $T$. Block $A_i$ is in $X$. The blocks in $X$
up to and including $A_i$ are reached blocks in the
decomposition of $X$ for $c$. In particular each of their
hyperplanes belongs to the response space for $c$ on $X$.
\end{enumerate}
One may also obtain a binary dissection into pairs with cross
rank at most one between siblings, in the same bound.
\end{lemma}

\begin{proof}
First a side always exists. Remove any pair $(p,q)$.
If the row of $p$ to the rest is zero, the pair itself works.
Otherwise use this row as a source on the rest. Its direct
sum in Lemma~\ref{ar:path} is nonempty, since a single pair
meeting the row gives a nonzero response. The row of $q$
annihilates this sum, since a passing two-test choice would
be regular with $(p,q)$ restored. The first reached block
in topological order has its hyperplane orthogonal to all
later blocks, to the unreached axes and to both $p$ and $q$.
It is a side.

Finding a side by this proof at every node could require
quadratic work at each of many unbalanced splits. We describe
a faster search. In a current problem of $m$ \emph{axes} try
$r=1,2,4,\ldots$ until a side is found. A trial costs
$\widetilde O(mr)$ with a shared preprocessing cost described
below. It will find some side if any side has size at most
$r$. With $b$ the smaller size in the returned split, this
gives $r<2b$ at the first successful trial. In particular
the work excluding preprocessing is bounded by
$\widetilde O(b(m-b))$.

\paragraph{Row operations under deletions.}
Follow the larger child of each split, starting with $M$
axes. A smaller child starts a fresh data structure if needed.
On this path, the surviving matrix changes only by deletions.
Store a balanced binary tree on its original $M$ columns.
At each node keep, for every row, the number and the first
position of nonzero live entries in this node. Build these
counts from the leaves up in $O(M^2)$ time. A deletion
updates one path for all original rows, in $O(M\log(2+M))$
time. The first $k$ nonzero live entries of a row are
available by descending only into nonempty subtrees, in
$O((k+1)\log(2+M))$ time, including a report of exhaustion
if there are fewer than $k$.

For two live rows $u,v$ and scalar $\lambda$ we must also
find up to $k$ live columns where
$K[u,j]\ne\lambda K[v,j]$, exhausting all if there are fewer.
At each node maintain a partition of the rows. Initially
every class is a singleton. The invariant is that any two
members of a class are nonzero multiples of one another
on the live columns of the node. This includes two zero rows.
Deletions preserve the invariant. A required equality on
the whole node can be checked immediately if $\lambda=0$,
if one row is zero, or if the rows are in the same class.
In the last case, with two nonzero rows, compare the two
entries at the first nonzero position of $v$ using the
specified $\lambda$. If equality cannot be certified, descend
left then right, stopping as soon as the quota is met. Test
a leaf directly. Merge two different classes whenever the
descent certifies equality on the whole node with
$\lambda\ne0$.

A visited node with a discrepancy is on a path to a reported
position. Every expanded node without a discrepancy accounts
for a merge, since all other successful checks stop without
descending. Unexplored nodes after reaching the quota are
never certified. There are $O(M^2)$ merges in the entire
tree. Represent each partition by parent pointers joining
the smaller class to the larger, so a path has length
$O(\log(2+M))$. The amortized bound on a query is thus
$\widetilde O(k+1)$ plus a total $\widetilde O(M^2)$ along the
path. A proportionality test is always implemented by scalar
arithmetic and zero tests.

\paragraph{Forcing whole components.}
We use two searches in each trial. For each search name a
family of \emph{candidates}, all of which are sides. The
search must return a side if a candidate exists. It need not
certify all properties defining a candidate. Here is the common
procedure.

Start with one component per axis. A component is either
excluded, or has a queue of required axes and at most one
representative row in the component. The invariants are
as follows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A candidate intersecting a component contains the whole
component and every required axis. It cannot meet an excluded
component.
\item For a nonexcluded component, on columns outside it and
its queue, all its rows are multiples of the representative
row, or zero when there is no representative. The partner
of every member belongs to the component or its queue.
\end{enumerate}
Every singleton requires its partner. The searches will
supply further initial requirements and a method for
combining two components known to belong together in
every candidate. Concatenate their queues, keeping the sole
representative if there is just one. When both have
representatives we will compare them, choose the new
representative and add requirements or exclude the union.

Follow a directed path of nonexcluded components. At its
end discard queue heads that are now internal. If no
requirement remains, this component is a side by (b), unless
it is the whole problem, in which case exclude it. If an
outstanding requirement reaches an excluded component,
exclude the entire path. If it reaches a new component,
continue from there. If it closes a cycle, merge all components
on that cycle by successive binary unions. The directed
implications prove the required equivalence of membership
for each merge. Discard the cycle edges, which are now
internal, and continue at the new union or propagate exclusion
back along the path. When the path is empty, start at another
nonexcluded component. A candidate, if present, is never
lost. Thus termination without an answer certifies absence
of candidates.

Store queues by linked lists with first and last pointers.
Find current components by parent pointers as above. A stack
and an index into it at each current component identify
cycles. A path edge need not be followed afresh after the
target has been merged. Keep the prefix on the stack and
place the new component after it. Every popped component
has been excluded or merged into another. At most $m-1$
binary unions are performed, each of the $m$ initial vertices
is entered at most once before merging or exclusion, and
each queue item is consumed at most once. A forward pointer
through the initial vertices suffices to select new starts,
as any already encountered current component is on the
stack until merged, reported or excluded. Thus the search
takes polylogarithmic time per vertex, queue item and union,
in addition to the comparisons that supply the queues.

\paragraph{A side with a dense row.}
Let the degree of an axis be the number of nonzero entries
of its current row. Read the first $3r+1$ nonzeros of each
row, or all if there are fewer. The candidates for this search
are sides $S$ of size at most $r$ containing an axis of degree
greater than $3r$. A row in $S$ is exposed if it meets the
exterior of $S$. All exposed rows have the same nonempty
exterior support, since the cut has rank one. The specified
row shows that this exterior support has more than $2r$
columns. Thus among members of any candidate the exposed
rows are exactly those of degree greater than $2r$.

Use such a row as its singleton representative. For all other
singletons keep no representative and require the entire
row support. The preceding observation proves (a), and (b)
holds immediately. To combine two representatives $u,v$,
take $2r+1$ distinct nonzero entries of $v$. A candidate
containing both representatives forces the ratio of the rows
outside it to be the strict majority among
$K[u,j]/K[v,j]$ on these columns. Keep one tentative value
and a counter, increasing the counter at equality and
decreasing it at inequality. With counter zero start again
at the next value. Each cancellation removes two different
values, so a strict majority, when present, survives. Verify
the count by a second pass. Exclude the union if there is
no strict majority. For the resulting ratio $\lambda$, ask
for $r+1$ discrepancies between $u$ and $\lambda v$. If
this quota is reached, exclude the union. Otherwise append
all discrepancies to the queue and keep $v$. A candidate
must contain every discrepancy, proving (a). Off these
columns the necessary proportionality proves (b). There
are $O(m)$ comparisons and $O(mr)$ queue items. This gives
the claimed cost for the dense search.

\paragraph{The sparse search.}
Root the undirected graph of nonzero contacts and partner
edges at all axes of degree greater than $3r$. If there are
none, take one arbitrary axis as root. The candidates are now
all sides avoiding the roots, with no size condition. If every
degree is at most $3r$, at least one of the two sides in a
split avoids the arbitrary root. Otherwise any side of size
at most $r$ missed by the dense search is a candidate here.

Compute distances to the root set by breadth-first search.
All nonroot adjacency lists are available in full from
the degree scan and the partner array. Initialize distance
one by scanning these lists for a root, thereby avoiding any
long root list. Store a predecessor one step closer to the
roots when discovering each nonroot. Any unreachable axes
form a side together, since they are closed under partner
edges and have no contact to their complement. Return them
if present.

For a candidate $S$ let $d$ be the minimum distance of its
members. Every member at distance $d$ has its predecessor
outside, which must be a matrix contact since $S$ is closed
under partners. Moreover these are exactly the exposed
members. Indeed the predecessor of one such member is an
exterior neighbor of every exposed row by proportionality,
so each exposed member has distance at most $d$.

Exclude all roots. A nonroot row whose predecessor is a
matrix contact is a representative. Otherwise it cannot be
exposed in any candidate containing it, so require its entire
row support and keep no representative. To compare
representatives at different distances retain the shallower
one, requiring the entire support of the deeper one. At
equal distances take the predecessor $j$ of the row $v$ to
be retained, and use the ratio $\lambda=K[u,j]/K[v,j]$.
If the common distance is minimal in a candidate containing
both, then $j$ is exterior and the ratio is forced there.
Otherwise both rows vanish on the exterior, so any ratio
works. Require every discrepancy, obtained by scanning the
union of the two sparse lists and testing the two entries
at each listed position. Thus (a) and (b) hold in both
cases. The sparse search uses $\widetilde O(mr)$ operations.
This finishes the trial.

\paragraph{From sides to the ordered partition.}
At a nontrivial split $X,Y$ take the smaller side as $X$
(break ties by the input order). A scan of the cross table
finds a factorization $c d^\top$, taking both factors zero
if there is no contact. Otherwise choose a nonzero entry,
use its column, and divide its row by that entry. Apply
Lemma~\ref{ar:path} on $X$ for source $c$. Output the reached
blocks in topological order. They have the required
orthogonality within $X$, and are orthogonal on their
hyperplanes to $Y$ because $c$ annihilates those hyperplanes.
Recursively append the partition of the unreached part of
$X$ and then that of $Y$. The unreached part has no contact
to $Y$. Stop on an empty part or on one pair. In the latter
case declare it a block with any nonzero coordinate form.
Its contact to every block still to be treated is zero.

More precisely, at each recursive call the whole current
part is orthogonal to the portion $T$ scheduled after that
call. Going to the larger side preserves this assertion.
On the unreached part of the smaller side we may add $Y$ to
$T$. The initial segment before the call is $P$ of (ii).
A nonsingleton output at that split has $c\ne0$ and all
preceding blocks in $X$ are reached. A defining form
proportional to $c$ restricted to a reached block is read
from one coordinate of $Y$. In the other case the exterior
row is found by the outgoing-edge argument after
Lemma~\ref{ar:path}. Every output block either lies in a
smaller side of some split or is a single pair. This proves
the size bound.

Maintain the row data structure on the larger side by
deleting $X$ and start afresh on an unreached subproblem.
All partitions can be made by marking and scanning lists of
the current axes, copying them in the old order. Each scan
of a cross table costs $O(b(m-b))$ at a split with smaller
size $b$. The single-source calculation costs
$\widetilde O(b^2)$, also covered there. Each unordered pair
of axes is separated at most once. The sum of the squares
of path starting sizes is $O(a^2\log(2+a))$, since on
entering a fresh smaller problem the size of the ambient
set at least halves. Thus the cost including deletion and
row comparisons is $\widetilde O(a^2)$. For a binary
dissection simply recurse on both sides at each split
without the source calculation, with the same bound.
\end{proof}

\subsection{A fixed row and a variable row}

The next algorithm is for a directed acyclic graph with two
inputs. It uses exact two-column determinants. An individual
comparison can involve many transit vertices. We need the
linear forms for \emph{all} comparisons, in their prescribed
order, in a circuit of linear size. We give the details since
both the size of this circuit and its behavior on restriction
to a subspace of tests matter for the large stars.

Number the positions $1,\ldots,l$ in increasing order.
Position $i$ has a column $M_i$ with two input entries
$F_i,G_i$ and transit entries $M_{ji}$, zero for $j\ge i$.
Call $F$ the fixed input and $G$ the variable input. An
extra terminal column can always be placed after the transit
vertices and given an identically zero transit \emph{row}.
A comparison names two positions with columns $x,y$. It
passes for a transit set $U$ if the square matrix with rows
$F,G,U$ and columns
\[
             (M_i:i\in U),\ x,\ y
\]
is regular, with the rows and columns for $U$ listed in
increasing order. Repetition of a terminal column makes this
test fail. All positions named by the outer list, including
extra terminals, are counted in $l$. Inside the recursion we
also compare with temporary columns derived from the current
columns, using the same determinant rule. Among passing sets
prefer the one containing
the largest position at which they differ. In particular
every strict superset is preferred. A position is ordinary
if reached from $F$ by a path of nonzero entries. We require
that every other position, called private, have only its
$G$ entry possibly nonzero. Its transit \emph{row} can
still have nonzero entries to later columns.

\begin{lemma}[Reading the tests]\label{ar:reader}
Suppose there is at least one ordinary position. Given an
ordered list of $h$ comparisons, one can print at most
$l-1$ linear forms in $G$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The first nonzero form determines the first passing
comparison and its preferred passing set. Both are fixed by
the index of the form. If all forms vanish, no comparison
passes.
\item There is a linear circuit for the forms, of size $O(l)$.
One can specify that any subset of the initial $G_i$ vanish,
the others being independently free. One can then select
exactly the printed forms independent of the earlier ones
on this space, keeping their order and the same circuit.
\item Preprocessing, including this selection, takes
$O(l(l+h))$ operations. The preferred sets associated with
all retained forms can be made explicit within this bound.
\end{enumerate}
A group of identical first columns with fixed input one,
variable input zero and all transit entries zero can start as
one class. More generally one may start with the classes
described in the proof if the representative values and the
private entries together consist of independently free values
and fixed zeros, and if the external proportionalities hold on
the initial space of tests. If $b$ is the number of
ordinary classes plus private positions initially, the bounds
are $b-1$ forms, $O(b)$ circuit size and $O(l(b+h))$ time,
provided the classes are supplied.
\end{lemma}

\begin{proof}
Construct the program on the assumption that every form as
it is printed vanishes. All statements about inputs at a
given point in this construction are for values satisfying
the vanishings already imposed. To interpret success at a form
use just the vanishings \emph{before} it. This convention
provides a single program for arbitrary later tests.

A live private position $j$ can be tested by printing $G_j$.
On failure delete it permanently, since its column has become
zero. Only live rows and columns are considered below. The
ordinary positions are partitioned into classes. In a class $S$
with earliest column $p$ every column is proportional to $p$
outside the rows of $S$, including the two input rows among
the external rows. Its multiplier may be zero. Column $p$
is zero on the rows of $S$ and has nonzero fixed input or a
nonzero entry on an external ordinary row. Thus the multipliers
are determined numerically, independently of $G$. They
can be read by locating this entry and dividing the respective
values there. Start with ordinary singletons, or with the
specified initial classes.

\paragraph{Separation at a class.}
Let the terminal column $x$ also have this proportionality
outside $S$, with $y$ the other terminal. Partition $U$ as
$W=U\cap S$ and $H=U\setminus S$. The determinant in the
comparison factors, up to sign, into
\begin{enumerate}[label=\textup{(\alph*)}]
\item the comparison on $H$ with terminals $p,y$,
\item a one-input determinant on rows $W$ with columns
$(M_i:i\in W),x$, using as its extra first row the
multipliers relative to $p$.
\end{enumerate}
Indeed in the expansion in the columns of (b) at least one
external row is needed. Two or more give zero because the
external columns have rank at most one. With exactly one
external row the selected rows are $W$ and that row. Its
common scalar factors out. The remaining sum over external
rows is precisely expansion at $p$ in (a). When $x=p$, the
second determinant requires $W=\varnothing$, since the last
row of a nonempty $W$ would vanish in it. Two terminals in
one class cannot pass, by the same rank argument with two
external rows required.

For a prescribed $W$, (b) is nonzero exactly for a nonzero
path through $W$ in increasing order. Expand repeatedly at
the last transit row. When $x$ is reachable from $F$ the
preferred such path can be recovered without any variable
input. At the current column take the latest nonzero row in
$S$, if it exists, and continue at its column. If there is
none, the multiplier is nonzero, since some entry at $F$
or at an external ordinary row is nonzero. This proves that
each greedy step can be completed, including termination at
the first column. In (a) and (b) the sets of available
positions are disjoint, so their preferred choices give the
preferred union. This follows by inspecting the last
difference in the union. The argument applies to a union
of classes with the same proportionality property, and to
a temporary reachable $x$.

At a comparison of different ordinary classes we can therefore
replace each terminal by its earliest column, recording the
two path restorations. Comparisons containing a deleted
position fail, as do comparisons of two private positions.
For a private position and an ordinary one print the private
entry of $G$. Success gives a preferred path from $F$ to
the ordinary column, using ordinary rows only. On failure
delete the private position. For this assertion expand at
the private column. The one-input path left after expansion
is found by the same greedy rule, now with the row of $F$
as the initial row.

\paragraph{Recursive comparison.}
Consider distinct disjoint classes $S,T$ with respective
earliest columns $x,y$, the index of $x$ being later.
During recursion each may be a union already proved to have
the class property. We also allow $x$ to be a reachable
temporary column with $S=\varnothing$. It has an upper
bound on its transit rows, meaning that all its contacts
are strictly earlier than the bound. That bound is at least
the index of $y$. The order of two ordinary arguments may
always be exchanged to meet these conventions.

On failure the procedure returns a nonempty union of whole
ordinary classes containing $S,T$ and having the class
property. Both terminals, even a temporary one, are
proportional to the new earliest column externally to the
returned union. This property is relative to all the
printed vanishings up to this return. With $x,y$ both
ordinary, the returned union replaces its constituent classes
in the partition after the comparison.

Replace $x$ by $x'$ obtained by setting its entries on the
rows of $T$ to zero. Column $y$ already vanishes on $S$.
No passing set uses a row of $T$ either before or after
this change, by separation for the representative $y$.
All other comparisons have unchanged determinants. Thus
no new passing sets arise. In particular, when $S$ is
nonempty, all passing sets also avoid $S$ by separation
for the original $x$.

Use the following rule whenever comparing a reachable $c$
with an unreachable $d$. Here reachability of a terminal
means a nonzero entry at $F$ or on an ordinary row. In
decreasing order of live private rows $j$ with $d_j\ne0$,
print $G_j$ and delete $j$ on failure. Finally print $d_G$,
the variable input of $d$. Success uses the private row
if this was a private test, together with a preferred ordinary
path from $F$ to $c$. In fact at most one private transit
column can be selected, since it needs row $G$. With one
selected, the private row must be used on $d$, leaving
exactly the path condition. With none selected, $d$ must
use the row $G$ directly, leaving the same condition.
The preferred ordinary path is independent of this choice,
so the rule gives the correct preference even when the
two kinds of rows alternate in the order. On failure $d$
is zero on all remaining rows.

If $x'$ is unreachable, apply this rule with $(c,d)=(y,x')$.
On failure return $S\cup T$. Otherwise, seek the last live
transit row $i$ with a nonzero entry in $x'$ or $y$. If none
exists print
\[
                    x'_F y_G-y_F x'_G.
\]
The empty transit set is the only possible success, by
expansion at a last transit row. On failure the input
columns are proportional since both fixed entries are
nonzero, so again return $S\cup T$. For these returns,
$S\cup T$ has the required property since $x,y$ become
proportional on its exterior. The earliest actual column
is reachable, hence nonzero there.

When $i$ exists, form
\begin{equation}\label{ar:last}
\begin{array}{c|cc}
  & c & d\\ \hline
 y_i\ne 0 & y & x'-(x'_i/y_i)y\\
 y_i=0 & x' & y .
\end{array}
\end{equation}
This is an invertible change of terminals. Now $c$ is
reachable, $c_i\ne0$, and $d$ vanishes at all transit rows
from $i$ onward. If $d$ is unreachable use the preceding
rule. Failure again gives the claimed proportionality and
return $S\cup T$.

Suppose $d$ is reachable. Passing sets use no row later
than $i$. Those containing $i$ come first, and expansion at
that row requires the comparison of $M_i,d$ on the remaining
set. If $i$ is private, print $G_i$. Success uses $i$ and a
preferred ordinary path to $d$. On failure delete $i$ and
resume the original comparison.

If $i$ is ordinary, its class $I$ is disjoint from $S,T$.
Perform the following two recursive comparisons in order,
proceeding to the second under the failure of the first.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Compare $M_i,d$, replacing $M_i$ by the earliest
column of $I$. Record restoration inside $I$ for $M_i$ and
addition of $i$ on success. For $y_i=0$ the other input is
$y$ with class $T$. For $y_i\ne0$ it is a temporary column
$d$ with bound $i$. On failure let $D$ be the returned class
and $p$ its earliest column. Thus $d$ is proportional to $p$
externally to $D$.
\item Compare $p$ and $c$, restoring the path from the
exterior of $D$ to $d$ on success. Here one uses $y$ with
$T$ if $y_i\ne0$. If $y_i=0$ use the original $x$ with $S$,
possibly temporary. Indeed $D$ then contains $T$, and
passing sets with terminal $p$ avoid $D$, so masking $x$
on $T$ has no effect. On failure let $D'$ be the returned
class.
\end{enumerate}

For clarity, both recursions are on valid disjoint inputs
and their last rows strictly decrease. In (1) the earliest
column of $I$ is at or before $i$. Both arguments have
contacts strictly before $i$. The class $S$ is either empty
or starts after $i$. In the temporary case of (1) the class
$T$ also starts after $i$. Thus none of the classes being
set aside can be entered. In (2) the returned class contains
$i$, with its earliest column at or before $i$. The other
argument has no later contacts except for those restored
inside $T\subseteq D$ in the case $y_i=0$. Masking on $D$
removes all such contacts and the contact at $i$. The
resulting two columns have contacts strictly before $i$.
These observations prove by induction the assertion used
here about classes set aside. More explicitly, if the
masked columns of a call have all contacts before $j$, all
newly entered classes in its subtree start before $j$.
Each is entered at a last row or through one of the two
strictly earlier recursions. The starting classes are
partition blocks or unions of whole partition blocks, so
a newly entered class cannot contain just a part of a
reserved one. This also proves termination.

The first recursive comparison accounts for exactly the
successes with $i$. To see the sufficiency of the second
one, apply separation at $D$ to $d,c$ under all vanishings
from (1). The internal path to $d$ uses only rows strictly
before $i$, and the external comparison uses no row of $D$.
This gives all possible successes without $i$, with the
correct preference. On failure return $D'$ if $y_i=0$,
and $D'\cup S$ otherwise. In the latter case both $d$ and
$y$ are externally proportional to the representative
of $D'$. The identity
$x'=d+(x'_i/y_i)y$ restores $x$ outside $D'\cup S$ since
$T\subseteq D'$. Its entire class can be included without
changing the earliest column, since $D'$ contains $i$.
In the former case $D'$ already includes $S,T$ and the
two original representatives satisfy the assertion. This
completes the induction for the comparison.

\paragraph{Number of operations.}
For a recursive comparison let $e$ be the number of ordinary
classes newly taken into its return besides its inputs,
counted in the partition at the start of the outermost
comparison. At most $e+1$ forms other than private prints
are produced. At a branch with two children, $I$ is new
and the newly taken classes of the children are disjoint
from each other and from $I$. Thus $e\ge e_1+e_2+1$.
A continuation with one child deletes a private position,
and a leaf prints at most one nonprivate form. At the outer
level each comparison of two different ordinary classes
reduces their number by $e+1$. All private prints together
account for at most the initial private positions. At least
one ordinary class remains, proving the bound $b-1$.
The same count bounds binary branches and leaves by $O(b)$.
The unary continuations are charged to deletions. Comparisons
of positions in the same class or of two private positions,
or involving deleted positions, require only a check at the
outer level.

Each comparison step costs $O(l)$ by scanning numerical
columns and using arrays for membership, block numbers,
representatives and masks. The variable row is handled by
references to linear circuit entries. Each difference
in \eqref{ar:last} and each two-input determinant needs
only a constant number of new scalar operations in that
row. The queue of private prints at a leaf is obtained
by a single decreasing scan. In particular no variable-row
computation is needed at the unsuccessful outer checks.
Store the recursive calls as a tree. Attach to an edge the
restorations common to all successes below it. Construct the
list for any one such path in $O(l)$ by a single decreasing
scan, since after choosing row $j$ the next column has
contact only earlier than $j$. At a leaf with private
prints, the ordinary path is common to all those prints.
In a traversal of the tree maintain the union of the
restored positions by adding on descent and undoing on
ascent, with counters at positions. Scanning the counters
at each retained print gives all the sets in the stated
time. The sets for actual first successes are disjoint
unions of the paths and individual additions, by separation
and the last-row expansion.

\paragraph{Selecting independent forms.}
Discard a print if it vanishes identically on the space
allowed by previous vanishings. Impose its vanishing in
either event. We explain how to make these decisions using
constant-dimensional linear algebra per recursive step.
Just before an outer comparison, the possible values of the
variable entries of the representatives are independently
zero or free. The same is true for each live private entry.
The latter is printed in isolation and is then deleted.
Private entries are never used in any other linear
combination.

In a recursive comparison keep the subspace $U\subseteq
\mathbb F^2$ of possible values of $(x_G,y_G)$. Each
additional class that the comparison can enter is
independent of this pair and of the other new classes.
The result to return is the subspace of possible triples
\begin{equation}\label{ar:relation}
                     (x_G,y_G,p_G)\in\mathbb F^3
\end{equation}
after the printed vanishings, with $p$ the new representative.
This relation preserves any correlation needed by the caller.
At a leaf the only possible nonprivate print is a linear
form on $U$. Test it on a basis, intersect with its kernel
and append the coordinate of the new representative. The
case of deletion and continuation leaves $U$ unchanged.

At the binary branch adjoin the independent value $v$ of
the earliest column of $I$ to $U$. Project this space onto
$(v,d_G)$ and pass the projection to (1), permuting the two
entries as necessary. Adjoin the returned value $r_1$ by
imposing the returned relation on $(v,d_G,r_1)$. Now pass
the projection onto $(r_1,c_G)$ to (2). Adjoin $r_2$ by
its returned relation and project onto $(x_G,y_G,r_2)$.
This is \eqref{ar:relation}. Indeed, entries reserved by
the caller can affect a child only through the two entries
passed to it. All other classes used there are fresh, by
the disjointness proved above. When a temporary column was
used in (1), the extra class put back at the end cannot
change the representative. Thus projection and intersection
give precisely the possible values at each print, including
for correlated inputs. On return at the outermost level
the new representative is free or zero and independent of
every class outside the union. Each calculation involves a
bounded number of scalar equations and coordinates. Pivots
are found by scalar zero tests, followed by divisions and
row subtractions, in constant time here. This proves all
claims.
\end{proof}

Two further consequences will be useful. At any boundary
between outer comparisons the status of each representative
and the ratio to it of any member of its class are available.
Given the values of all free representatives and live private
entries at such a boundary, there exists a test with these
values satisfying all previous vanishings. This follows from
the product of the possible one-dimensional spaces just
proved. In particular the ratio for a member is valid as a
relation between the corresponding linear forms modulo the
earlier printed forms. A direct way of recording ratios when
a class changes is to locate a nonzero numerical entry of the
new representative on an external ordinary row or the fixed
row, and read the old representatives there. Do this once
per changed class at each outer comparison. Even a scan of
all positions at each comparison is covered by the bound.

If each column has a price and the nonzero entries of each
numerical row occur only at columns of one price, each
printed form uses variable entries of at most one price.
In \eqref{ar:last} a nontrivial subtraction requires a
shared nonzero row, and at the two-input determinant both
fixed entries are nonzero. Thus the same assertion holds
inductively for all temporary entries. Whenever an ordinary
column has a nonzero ratio to its representative, the two
prices agree, by the external numerical entry used to find
the ratio.

\subsection{Constructing an ordered flag on ordinary pairs}

We allow a set $D$ of coordinates to be deleted from
responses. Each pair contains at most one of them. The row
of $d\in D$ is zero or has just one nonzero entry, at an
axis $m(d)$ in another pair, outside $D$. The defined
$m(d)$ are distinct. All input sources vanish on $D$.
Write $\pi$ for the projection deleting $D$.

\begin{proposition}[Ordinary flags]\label{ar:flag}
Let $K$ be neutral-free on $a$ axes in ordinary pairs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For any source $f$, including zero, one can construct
an ordered flag for $\pi L_Y f$ over nonempty pair sets $Y$
ordered by inclusion. Preprocessing and recovery of one
designated support each cost $\widetilde O(a^2)$, for
$a\ge 2$. The linear circuit to evaluate a test on the
whole flag has size $\widetilde O(a)$.
\item Suppose $s$ sources $c_j$, with a specified order,
satisfy
\begin{equation}\label{ar:many}
                 \Span_{Y,j} L_Y c_j=\mathbb F^a .
\end{equation}
One obtains an ordered flag for $\pi L_Y c_j$. A strict
extension of $(Y,j)$ may enlarge $Y$ by inclusion, improve
$j$ in the given order, or both. The circuit still has size
$\widetilde O(a)$. Preprocessing and recovery each take
$\widetilde O((1+a)(a+s))$ time.
\end{enumerate}
For the empty problem use an empty list. Suppose numerical
contacts join opposite prices and each source is supported
on one price, possibly different for different sources.
Then all the flag vectors have support on a single price
each, and their prices can be recorded in the same bounds.
\end{proposition}

\begin{proof}
We first treat a saturated call in (i). The method in (ii)
will be the same at the top with a different source input.
We describe a minor generalization of saturation to allow
recursive deletions. On a current block $B$ let
\[
 D_B=\{d\in D\cap B:m(d)\text{ is undefined or belongs to } B\}.
\]
Use $\pi_B$ to delete just $D_B$. The source $f_B$ is
nonzero, annihilates $D_B$ and is nonzero on at most one
member of $D\cap B$. The desired basis is for
$\pi_B\ker f_B^\top$. We also require that for
$d\in(D\cap B)\setminus D_B$ with $f_B(d)=0$ there be one
basis vector a pure nonzero multiple of $e_d$, with all
other basis vectors zero at $d$. Call this the coordinate
property. Choose $p_B$ a scaled coordinate with $f_B(p_B)=1$,
using the exceptional $d$ if $f_B(d)\ne0$ on a member of $D$.
For one pair the unique nonempty response projected by
$\pi_B$ gives the basis if nonzero, and the empty list
otherwise. This satisfies the coordinate property.

\paragraph{The table for a saturated call.}
Split $B$ by Lemma~\ref{ar:split}, writing $H$ for a block
of the ordered split, $f_H$ for its defining form, and
$W_H=\ker f_H^\top$. If the defining form may be chosen at
will on a single pair, use a coordinate outside $D$.
Otherwise it is a multiple of a single exterior row, hence
vanishes on $D_H$ and hits at most one member of $D\cap H$.
Thus each child is of the required type. Recurse once per
child to obtain its ordered vectors $z$, a basis of
$\pi_H W_H$, and use $p_H$ as just specified. Include in
the table one transit position per $z$, and one extra
terminal column per $p_H$. Order the transit positions by
the split order, placing the most preferred vectors of
each child \emph{last} within the child.

Use the two inputs $f=f_B$ and the variable test $g$ on
$B$, with $g$ zero on $D_B$. A column for $v=z$ or
$v=p_H$ in child $H$ has input entries $f(v),g(v)$. Its
transit entries at positions of a child $J$ are all
$K[p_J,v]$ for $J$ earlier than $H$, and zero otherwise.
Here and below a vector after deletion may be read with zero
entries on the deleted coordinates. Indeed all the rows
acting on $H$ in this rule vanish on $D_H$. Deletions made
\emph{at} $B$ for the first time affect only $g$. Transit
entries at the newly deleted axes must still be used.

To set up the linear forms of Lemma~\ref{ar:reader}, note
that the $z$ of a child together with $p_H$ give a basis
after deletion of $D_H$, since $f_H(p_H)=1$. Each
$d\in D_B\setminus\bigcup_H D_H$ is a pure coordinate
column of this basis up to a nonzero scalar. It is a $z$
by the coordinate property if $f_H(d)=0$ and it is $p_H$
otherwise. The condition on $g$ thus says precisely that
some input symbols are zero and all the others are
independently free.

Every child has at least one transit position reachable
from $f$. Otherwise take all children with no such position.
Their $W_H$ are annihilated by $f$ and orthogonal to all the
other children. Indeed from any reached child $J$ we can
use the $p_J$ row, and $W_J$ is already orthogonal to $W_H$.
A later child is orthogonal by \eqref{ar:wall}. Passing from
the projected basis to all of $W_H$ is valid since the rows
in use vanish on $D_H$. The resulting family contradicts
Lemma~\ref{ar:isolate}, as the split has at least two
children. Consequently each transit or extra terminal
position not reached has identically zero numerical entries,
since each row from a child occurs also at a reached transit
position. This gives the private-column condition.

\paragraph{Transfers through earlier blocks.}
For the proof only, take a different indeterminate $X_z$ for
each transit position. For an initial segment $P$ of blocks
and $v$ in later blocks, define
\begin{equation}\label{ar:transfer}
 A_P(v)=a_0(v)+\sum_{H\subseteq P}\ \sum_{z\text{ in }H}
          X_z A_{<H}(z)\,K[p_H,v].
\end{equation}
The subscript $<H$ denotes the segment strictly before $H$.
Write $F_P,G_P$ for the polynomials with $a_0=f,g$,
respectively. These are linear functionals in $v$.
We will use coefficient identities only, so there is no
specialization issue over a finite field.

Take any fixed nonempty selection $R$ after $P$. Each
monomial of
\begin{equation}\label{ar:coef}
                       F_P L_R G_P^\top
\end{equation}
uses at most one transit position of any block. Its
coefficient is multilinear in the indicated $z$'s and in
$L_R$. Replacing each indicated $z$ by the response of an
actual local support $Q$ in its block gives the two-test
value on the union with $R$, up to sign. Here the local
response is $L_Q f_H$ or $\pi_H L_Q f_H$. In particular
all such unions fail for a prescribed set of earlier blocks
if and only if all coefficients for exactly those blocks
vanish.

To prove these assertions, adjoin a last block $H$ to a
shorter prefix. The two incoming rows $A,C$ on the suffix
gain the multiples
\[
          \sum_z X_z A(z)\,r,\qquad
          \sum_z X_z C(z)\,r,\qquad r=K[p_H,\cdot].
\]
Taking both new multiples gives zero by alternation. The
coefficient for position $z$ in this block is
\[
                    A(z)\,r L_R C^\top+C(z)\,A L_R r^\top .
\]
For $z=L_Q f_H$, this is the value for $Q\cup R$ up to
sign by \eqref{ar:factor}, since the cross matrix is $f_H r$
by \eqref{ar:wall}. Earlier rows and both inputs vanish on
$D_H$. Thus the same calculation holds with $\pi_H z$.
Iterating towards the first block proves the claim, using
that the local projected responses and the local basis span
one another. Each iteration is on a nonempty suffix.

For a target $u\wedge v$ in place of $L_R$, the coefficient
for a specified transit set is the determinant of the
comparison of $u,v$ up to sign. Here their columns have
the contacts from the prefix specified by \eqref{ar:transfer}.
One direct proof expands the determinant at the last
transit row. With no transit it is
$f(u)g(v)-g(u)f(v)$. For a last position $z$ the expansion
has just the two possible contacts to the targets, and
the remaining targets are $z$ and the unused target.
This is precisely the two terms from taking a multiple of
$r$ in just one of $F,G$ in \eqref{ar:transfer}. Ordering
the remaining transit columns before $z$ fixes the same
overall sign in the two expansions. Equivalently the
two terms follow by the cofactor rule at the last row,
with opposite signs for its consecutive target columns.
Sets with two transits in one block have identical rows
and vanish.

\paragraph{Why only one extra column per block is needed.}
Consider possible last used blocks $H$ in reverse split
order. Fix $g$, and suppose all genuine selections with a
later last block have failed. Then, writing $A=F_{<H}$,
$C=G_{<H}$ and $w=L_Q f_H$ for any nonempty choice $Q$
in $H$, we claim
\begin{equation}\label{ar:lastblock}
              A L_Q C^\top = A(w)C(p_H)-C(w)A(p_H).
\end{equation}
For one pair the alternating matrix $L_Q$ is $w\wedge p_H$,
as is seen by applying both matrices to $f_H$. If $H$ has
more than one pair, use its partition $P,X,Y,T$ and factors
$c,d$ in Lemma~\ref{ar:split}(ii). Let
\[
       U=\Span_{\varnothing\ne Q\subseteq X} L_Q c,\qquad
       V=\Span_{\varnothing\ne R\subseteq Y} L_R d ,
\]
with the subsets here consisting of whole pairs. Any choice
on both $X,Y$ with any selections in $P$ has already failed.
By \eqref{ar:factor} and the coefficient interpretation of
\eqref{ar:coef}, bilinearity gives the polynomial identity
\begin{equation}\label{ar:cross}
             F_P(u)G_P(v)-G_P(u)F_P(v)=0
                    \quad (u\in U,\ v\in V).
\end{equation}
This identity concerns the true selections in $X,Y$, so the
spaces here are the full spaces before any deletions.

There is $v\in V$ for which $F_P(v)$ is not identically
zero. Otherwise the constant term gives $f(V)=0$. For
each block $J$ of $P$ take a nonzero path from $f$ to a
transit position in $J$. Its monomial in
\eqref{ar:transfer}, including that position, can arise
only in that order. Its coefficient on $v$ is a nonzero
factor times $K[p_J,v]$. Hence $K[p_J,V]=0$ for all $J$,
and \eqref{ar:wall} gives orthogonality to all of $P$.
The space $V$ is annihilated by $d$ and therefore orthogonal
to $X$, and is orthogonal to $T$ by the separator property.
Since $d\ne0$, a single pair gives $V\ne0$. Apply the
one-source decomposition on $Y$ for $d$. The reached
hyperplanes summing to $V$ are mutually orthogonal and
orthogonal to the unreached part of $Y$. We have found the
impossible proper family of Lemma~\ref{ar:isolate}.

It follows from \eqref{ar:cross} that $G_P=\lambda F_P$
on $U$ for one $\lambda$ in the fraction field. Every block
of $X$ up to and including $H$ has $W_J\subseteq U$ by the
separator property. Propagating through the ones before $H$
preserves the ratio on each remaining $W_J$, since in
\eqref{ar:transfer} the two added coefficients have that
ratio. We may evaluate the incoming forms on the original
vectors in $W_J$ in this argument, since the entries on
$D_J$ vanish. We obtain $C=\lambda A+\beta f_H^\top$ on
$H$ for a scalar $\beta$ over the fraction field. Now both
sides of \eqref{ar:lastblock} equal $\beta A(w)$. The two
sides are polynomials, giving the desired coefficientwise
identity. Neither $\lambda$ nor $\beta$ is computed.

\paragraph{Order and restoration.}
For each $H$ in the stated reverse order compare $z,p_H$
for its $z$ in order of decreasing priority. All comparisons
use the same table. A passing set uses only strictly earlier
blocks as transits, since otherwise the last transit row
would vanish. At a failure for the entire block, the
coefficient identity \eqref{ar:lastblock} and the basis
property of its $z$ show that all genuine choices with last
block $H$ fail. This justifies the failure assumption at
the next block. After a first success the preferred transit
set involves distinct earlier blocks. In each of these and
in $H$ take the designated support of its selected $z$.

To check simultaneous substitution, expand the projected
responses of the designated supports using \eqref{ar:tri}.
The all-leading term is nonzero by the successful determinant.
Changing the terminal label to an earlier one gives a
previous comparison. Otherwise, if at least one transit
label improves, the transit set becomes preferred to the
selected set, by the order within each block. All such
terms are zero. Equations~\eqref{ar:coef} and
\eqref{ar:lastblock} now prove success for the union.
Any strict superset using a later last block already failed.
With the same last block it has an improved label at a
strictly extended block or an extra transit block in every
term. Either change is preferred, and no old label becomes
worse. Thus every such term vanishes.

Select independent prints by Lemma~\ref{ar:reader}. The
criterion after Definition~\ref{ar:ordered} proves the
ordered flag assertion and saturation identifies its span.
For the coordinate property, let $d\in D\cap B$ have
$m(d)$ outside $B$ and $f_B(d)=0$. Its child source
vanishes at $d$, as that source comes from a row inside
$B$ or is a chosen coordinate outside $D$. Therefore a
single child vector is a pure multiple of $e_d$ and no
other child column uses $d$, including the complementary
column. This is a private position. Its symbol can occur
only as a separate print. Since the output spans
$\pi_B\ker f_B^\top$, which contains $e_d$, this print
must occur and be kept. This proves the property and gives
an index for it by recording the private prints.

\paragraph{Several sources.}
To obtain (ii), split once at the top and use the saturated
algorithm on each child. For $a=2$ make the sole pair the
single child with a chosen coordinate form outside $D$.
In the proof of the top step take a formal fixed row
$f=\sum_j t_j c_j$ with new indeterminates. Each assertion
about success or failure refers to the individual
coefficients of $t_j$. Reachability means reachability
from some $c_j$. The argument by isolation uses
\eqref{ar:many} instead of saturation and hence also works
with a single child. The nonvanishing of $F_P$ on $V$
uses the coefficients in $t_j$ of the constant and path
terms and the same full-space alternative of
Lemma~\ref{ar:isolate}. Thus \eqref{ar:lastblock} holds
coefficientwise whenever all later choices for all sources
have failed.

Implement this without the indeterminates. Put $s$ new
transit positions first, the preferred sources last among
them. Each column has fixed input one and all other entries
zero. Use $c_j$ for the row of the corresponding position
on the old columns. Remove the old direct fixed input to
all these columns. A passing determinant uses exactly one
new transit. With none the fixed row is zero and with two
the columns repeat. Expansion at the chosen column gives
the old determinant with its source. The preference of
the new transits therefore resolves the order between
sources after the other comparisons. In the substitution
argument a strict improvement solely of the source is now
also a preferred term. Place the new positions in one
initial class with variable entry zero, using
Lemma~\ref{ar:reader}. Storing their identical columns by
the single unit entry avoids an $s$ by $s$ array. Only
$O(a)$ old columns have $s$ such rows to fill.

\paragraph{One source without saturation.}
For (i) decompose the whole problem as in
Lemma~\ref{ar:path}. For zero source return the empty list.
In each reached block $A_i$ the source $f_i$ is proportional
to the original restriction, if nonzero there, or to an
exterior coordinate row as explained after the path lemma.
The conditions on deletion thus hold. Construct the
saturated flag of that block with deletion of $D_{A_i}$
only. In reverse topological order compute a longest path
to $*$ for each block, storing a next edge leading to
maximum length plus one, with length zero at $*$. On
an edge $i\to j$ use the first local label $z$ with
$K[p_i,z]\ne0$. This exists since the row vanishes on
$D_{A_j}$. Its designated response passes this test and
no strict extension of that support passes, by
\eqref{ar:tri}.

Concatenate the local lists in increasing block order.
For each designated support take also the supports on
the successive edges of the stored path from its block,
with no support for the final edge to $*$. By
\eqref{ar:product} this multiplies the first local response
by a nonzero scalar. In a strict extension, a new earlier
block places the resulting response in an earlier block
space. With the same first block, inserting an additional
block on or after the path would give a longer path if
the response is nonzero. A strict enlargement inside a
later path block with unchanged block list kills that
edge test. Thus only an enlargement in the first block
can remain, giving precisely the earlier local span.

Now delete the remaining coordinates in $D$. In each
block discard the pure coordinate vector for any such
axis on which $f_i$ vanishes. The remaining vectors are
zero there. There is at most one more axis to delete in
the block and the coefficient of $f_i$ there is nonzero.
The hyperplane equation determines that coordinate from
the others, even after the pure coordinate deletions.
So the remaining projected vectors are independent.
Different blocks occupy disjoint axes. The preceding
extension argument descends under projection with the
discarded columns mapping to zero. This establishes (i).
In this step it is essential to do the edge tests before
the final deletions.

\paragraph{Bounds and prices.}
At a saturated node on $a'$ axes the number of position
columns including the complementary ones is at most $a'$.
The number of comparisons is at most $a'$. For each test
row evaluate the child circuits once, read the complementary
positions and perform $O(a')$ new linear operations by
Lemma~\ref{ar:reader}. Each split has disjoint children of
size at most half. The total circuit size is therefore
$O(a\log(2+a))$. To fill the numerical table, evaluate
the child circuits on the source and on all complementary
rows and set the forbidden entries to zero, at cost
$\widetilde O((a')^2)$. The split and the comparison
preprocessing have the same bound. At the top of (ii)
use $s$ source rows and $O(1+a)$ initial classes and private
positions, giving $\widetilde O((1+a)(a+s))$.
The path decomposition in (i) and all edge tests cost
$\widetilde O(a^2)$ by Lemmas~\ref{alg:move} and
\ref{ar:path}, evaluating the local circuits on each
complementary row. For retrieval, follow the selected
positions and use at most one retrieval per child. The
same sums of squares bound the work.

For the price assertion every child defining form is
supported on a single price by its construction. The
response of one pair is homogeneous. If the two entries
of the form are both nonzero the two prices agree, and
otherwise just one entry of its response is nonzero.
Complementary columns are scaled coordinates. A transit
row touches only columns of the price opposite to its
coordinate, and an input row only columns of its own
price. The remarks after Lemma~\ref{ar:reader} propagate
homogeneity through the circuit. For multiple sources
the identical new input columns have fixed zero variable
entries and may be assigned one common auxiliary price.
Their outgoing rows each meet a single price. Tags for a
nonzero symbol or for a linear combination with nonzero
coefficients can be propagated along the circuit with
constant work per operation. A vanishing expression can
carry any consistent tag, and every retained expression
is nonzero on the allowed tests.
\end{proof}

\begin{lemma}[Listing all supports]\label{ar:all}
In the one-source algorithm of Proposition~\ref{ar:flag}
the designated supports of all outputs can be listed in
total time $\widetilde O(a^2)$. They are sets of the input
pairs. If child stars have been expanded into tiers, one
may list the final label in each used child in the same
bound, prior to substitution of its own supports.
\end{lemma}

\begin{proof}
At a saturated node list the winning transit sets by the
tree traversal of Lemma~\ref{ar:reader}. A retained form is
a possible first success, since it is independent of earlier
forms on the allowed tests. All child lists have already
been constructed. For each parent output, mark the selected
child positions by a scan of its transit set and its terminal.
Copy the indicated child supports, with zeros on all other
pairs, at most one list per child. This takes linear time
in the node size per output. At the top, walk the selected
paths, copying at most one list per reached block for
each output. If required, scan the tiers of each support
once to read its final labels. The sums of local squares
are covered by the preprocessing bound.
\end{proof}

\subsection{Keeping one large star}

The tier expansion may give a table much larger than the
number of rows that interact with its largest child. We
will now avoid expanding that child. We first identify the
part of an ordinary table that can see all the arms.

\begin{lemma}[Decomposition with several sources]\label{ar:sources}
Let $K_0$ be a neutral-free ordinary table on $d$ axes.
For $s$ rows $c_j$ on these axes write
\[
           V=\Span\{L_Y c_j:Y\ne\varnothing,\ 1\le j\le s\}.
\]
There is a partition into ordinary blocks
$G_1,\ldots,G_l,U,R$, with $U$ or $R$ possibly empty, such
that each $G_i$ is saturated for a form $g_i$, and
\begin{equation}\label{ar:comb}
      V=\bigoplus_{i=1}^l W_i\ \oplus\ \mathbb F^R,
             \qquad W_i=\ker g_i^\top\subseteq\mathbb F^{G_i}.
\end{equation}
Each $W_i$ is orthogonal to all later axes in this list
and annihilated by every $c_j$. The axes of $U$ are
orthogonal to those of $R$ and annihilated by every $c_j$.
Each $g_i$ is proportional to the restriction of a row from a
later $G$, from $R$, or from some $c_j$. The restricted
sources on $R$ already give all of $\mathbb F^R$ using only
choices in $R$. These data can be obtained in
$\widetilde O((1+d)(d+s))$ time.
\end{lemma}

\begin{proof}
Formally adjoin pairs $(a_j,t_j)$ with row $a_j$ zero
and row $t_j$ on the old axes equal to $c_j$. All contacts
among the new axes are zero. The augmented table is
neutral-free, by the zero row in each new pair. Use a
source equal to one on the $a_j$ and zero elsewhere. A
test supported on old axes requires exactly one new pair
since the source must be matched and each selected $a_j$
requires that source. Expansion at $a_j$ then leaves the
test with source $c_j$ on the old axes. A selection with
just the new pair has response in the direction $e_{t_j}$.
Thus the projection of the response space onto the old
axes equals $V$, and each $t_j$ is reached.

Use the one-source decomposition of Lemma~\ref{alg:move}
on this augmented table. In a reached block containing
new pairs, the defining form is proportional to the
restricted source, so its hyperplane contains all its old
axes and all its $t_j$ axes. Call the old axes in all
these blocks $R$. Call the other reached blocks $G_i$ in
the topological order of Lemma~\ref{ar:path} and the
unreached part $U$. Projection gives \eqref{ar:comb} and
orthogonality gives the stated zero contacts, including
those with the $t_j$. Each $G_i$ must have an outgoing
edge to another reached block, since the source is zero
on $G_i$. The nonzero cross matrix to that block factors
through $g_i$. If this is a block with new pairs, the
nonzero row can be taken at an old axis or a $t_j$ since
the $a$ rows vanish. This gives the promised forms.

For a test on $R$ and source $c_j$ the first selected
$G_i$, if any, cannot have a contact from $W_i$ to any
later block or either test. As in the incidence count of
Lemma~\ref{ar:path}, it needs an even positive number
of external contacts after discarding its internal
Pfaffian, but only one complementary vector is available.
Thus no $G_i$ can occur in a passing choice. Then $U$ has
zero contacts both to $R$ and to the source and test, so
a nonempty choice there also vanishes. This proves fullness
on $R$ using only choices in $R$.

The multiple-source bound of Lemma~\ref{alg:move} handles
the augmented decomposition without a quadratic scan in
$s$. After it, form the arrows just among the $G_i$ and
order them using $O(d^2)$ operations. The row for each
$g_i$ can be read by scanning the rows of the later old
blocks and the given sources, in all $O(d(d+s))$ operations.
\end{proof}

Give the large star $H$ a hub $h$ and arms
$u_1,\ldots,u_m$, the smaller subscript preferred.
We write $h,u_i$ also for the corresponding unit vectors.
Its internal contacts vanish. A nonempty choice in $H$
uses $h,u_i$ for one $i$. There are side children,
each with an ordered flag and with a zero internal
table of contacts. We work in their given flag bases.
A local choice uses a subset of the children and one arm
from each used child. The support order is the strict
extension order of Definition~\ref{ar:ordered}.
Let $b$ be one plus the number of side axes in these
coordinates, so $m+b$ is the original local dimension.
After the ordered expansion of the side children there
are still $O(b)$ side axes. The deleted coordinates $D$
of this expansion satisfy the conditions of
Proposition~\ref{ar:flag}, with every $m(d)$ a side axis.

\begin{theorem}[Flag with a large child]\label{ar:heavy}
Suppose the table of these stars is neutral-free, the
source $f$ is nonzero, and
\begin{equation}\label{ar:full}
       \Span_{\text{local choices }Y\ne\varnothing}
                           L_Y f=\ker f^\top .
\end{equation}
The $L_Y$ here use the two axes of each used child.
One can construct an ordered flag of this space and
give it the following representation.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Choose a coordinate $p$ with $f(p)\ne0$. The
output list is indexed by all the input slots except
a specified blank slot $k$. There is an exceptional set
$J$ of $O(b)$ slots containing $h,p,k$ and every side
slot. The column placed at $k$, when a square basis
change is needed, is $e_p/f(p)$.
\item Each $u_i$ outside $J$ retains its slot, and these
\emph{inherited} slots preserve their relative priority.
The corresponding output is
\begin{equation}\label{ar:update}
                         z_i=u_i+\lambda_i r_i ,
\end{equation}
where $r_i$ is supported on $J$. One linear circuit of
size $\widetilde O(b)$ using only inputs in $J$ gives the
values of a test on all exceptional outputs and on a list
of $O(b)$ possible $r_i$. Thus the whole row evaluation
has size $\widetilde O(m+b)$.
\item Preprocessing and recovery of a designated local choice
each take $\widetilde O((m+b)b)$ time. If all contacts
join opposite prices and $f$ is supported on price
$\alpha$, all columns are homogeneous in price and
their prices are available. In particular an inherited
output has the price of its old slot.
\end{enumerate}
The exceptional set can include any fixed $O(b)$ additional
slots. One can prescribe $p$ subject to its nonzero entry.
\end{theorem}

\begin{proof}
For $m=1$ use Proposition~\ref{ar:flag} after the side
expansion and include every slot in $J$. Suppose $m\ge2$.
Apply Lemma~\ref{ar:path} with the pulled-back source on the
expanded side pairs and $H$, leaving $H$ a single star.
To justify the use of that lemma, the projection of the
response space onto $H$ has dimension at least $m$ by
\eqref{ar:full} and Lemma~\ref{ar:chain}. Thus the
decomposition of Lemma~\ref{alg:move} has $H$ in a saturated
block $B$. It can be neither unreached nor reached only in
the hub line. The cost for one large star in that lemma is
$\widetilde O((m+b)b)$. No array for the internal entries
of $H$ is needed.

The other reached blocks can all be handled as ordinary
saturated calls. We construct the corresponding flag for
$B$ with its own source $f_B$ and deletions $D_B$. By the
outgoing-edge description of $f_B$ it satisfies the same
conditions on deletions as in Proposition~\ref{ar:flag}.
In particular $B$ is saturated before deletion. The
coordinate property for $B$ will permit the final removal
of the other members of $D$.

\paragraph{The prefix and last part of $B$.}
On its ordinary pairs alone use Lemma~\ref{ar:sources}
with rows $c_0,c_1,\ldots,c_m$ from $h,u_1,\ldots,u_m$.
Use $G_i,U,R$ from that lemma. Then
\begin{equation}\label{ar:hubzero}
                         K[h,R]=0 .
\end{equation}
Indeed $c_0$ annihilates every $L_Y c_j$. For $j=0$
use alternation, and for $j\ne0$ use the zero Pfaffian
of $Y$ together with $h,u_j$, expanding at those two
axes. Equation~\eqref{ar:comb} gives \eqref{ar:hubzero}.
It follows that the $c_j$ for $j\ne0$ suffice to span on
$R$ as in \eqref{ar:many}. Moreover an axis $d\in D\cap R$
has its mate in $R$. Otherwise the row at $d$ on $R$ is
zero, and all $c_j$ vanish there. A nonempty selection
containing its pair can then give a response only in the
direction of $d$, since a row of the odd bordered matrix
is zero there. The other axis of the pair cannot be
generated, contrary to fullness.

Use the $G_i$ in order as initial blocks. Split $U$ as
in Lemma~\ref{ar:split}, taking a single pair directly if
necessary, and append the resulting blocks. Call these two
lists together the prefix. Leave $H$ and $R$ together at
the end. For every prefix block its defining hyperplane
is orthogonal to all later axes. This uses
Lemma~\ref{ar:sources} on the $G_i$ and the orthogonality
of $U$ to $R,H$ on the other blocks. Every prefix block
is saturated with a defining form from one exterior
coordinate or a permitted one-pair form. Construct its
ordered flag with its own deletions as in
Proposition~\ref{ar:flag}.

Form the transit positions and extra complementary columns
of the prefix as before, with input rows $f_B,g$.
The prefix is a proper part of $B$. If some prefix blocks are not reached at any position,
their hyperplanes are orthogonal to all other axes and
annihilated by $f_B$. The complementary row of a reached
prefix block is available, and all later axes, including
$H,R$, are orthogonal to the unreached hyperplanes. This
contradicts Lemma~\ref{ar:isolate}. As a result, every
position with a nonzero numerical entry in its column,
including an extra column at the end, is ordinary.
Use \eqref{ar:transfer} through this prefix and denote
the two resulting polynomial rows by $F,G$.

\paragraph{The comparisons with $h$.}
For a selection in $H,R$ using $h,u_j$ and a set $Y$ of
pairs of $R$ the alternating cofactor, up to sign, is
\begin{equation}\label{ar:hterminal}
        h\wedge v,\qquad
        v=
        \begin{cases}
              u_j & Y=\varnothing,\\
              L_Y(c_j|_R) & Y\ne\varnothing .
        \end{cases}
\end{equation}
In the last part the hub row is zero by
\eqref{ar:hubzero}, so the hub must be left unmatched.
With $Y\ne\varnothing$, leaving $u_j$ unmatched too gives
the vanishing internal Pfaffian of $Y$. Expansion at $u_j$
on the other terms gives the stated response.

Construct the several-source flag of
Proposition~\ref{ar:flag}(ii) on $R$ for $c_1,\ldots,c_m$
in arm order with its internal deletions. First compare
$h$ to the vectors of that flag in their preferred order.
Next compare $h$ to $u_1,\ldots,u_m$ in that order.
All are extra columns with zero transit rows, using the
contacts of the two inputs and of the prefix. Put $h$
after the transit positions but before all $u_j$ in the
position order. The target order just prescribed is
independent of the position order for extra columns.

In fact $F(h)$ is not the zero polynomial. If it were
zero, then for any $g$ reading just one arm of $H$, the
determinants in \eqref{ar:hterminal} would vanish
coefficientwise. Indeed $G(h)=0$ for this $g$, since
its initial values on the prefix are zero. Thus no genuine
response could have any component on the arms of $H$,
using \eqref{ar:coef} for the prefix. This contradicts
saturation of $B$ before projection since $m\ge2$.

If all these comparisons fail then
\begin{equation}\label{ar:hidentity}
 F(h)G(v)-G(h)F(v)=0
                  \quad (v\in\mathbb F^{H\cup R})
\end{equation}
as a polynomial identity. This follows by the determinant
interpretation of the coefficients for each terminal and
by spanning on $R$. The deleted axes in $R$ are annihilated
by both rows, since their only contacts are inside $R$.
The nonvanishing of $F(h)$ makes the two rows proportional
on $H\cup R$ over the fraction field. Consequently
$F L_Y G^\top=0$ also for all selections using just $R$
at the end. This covers all nonempty choices in the last
part, including those that did not use the star.

\paragraph{The remaining comparisons.}
Next test the prefix blocks as last blocks in decreasing
order. Each time use the ordered labels of a block with
its complementary column. For blocks of $U$, the proof
of \eqref{ar:lastblock} applies with the previous $G_i$
included in the earlier segment and $H,R$ included in
$T$. The necessary zero contact between $U$ and $H,R$
holds by Lemma~\ref{ar:sources}. For a block $G_i$ use
$X=G_i$, $Y$ all later axes, $P$ all earlier ones and
$T=\varnothing$. The cross matrix is $g_i r^\top$
for a nonzero $r$ by the nonzero row assertion in that
lemma. For a fixed permitted selection in $Y$, including
the choice of one arm if the star is used, the
factorization \eqref{ar:factor} applies. Each selection
on both $X$ and $Y$ has already failed, with all choices
in $P$, giving \eqref{ar:cross} for the two response
spaces with sources $g_i,r$.

For this application one must check nonvanishing on
the second space even in the presence of a star.
That space is nonzero because $r\ne0$ hits a pair
or a possible hub-arm selection. If $F_P$ were
identically zero on it, the constant and path terms
would again show that it was annihilated by $f_B$ and
orthogonal to $P$, in addition to its orthogonality
to $X$ from $r$. The one-source decomposition on $Y$
has mutually orthogonal reached spaces orthogonal to
the unreached part. A hub-only reached space is allowed
here. On the two selected star axes it still has
codimension one. These spaces would be a nonempty
isolated family in $B$ missing at least $G_i$, contrary
to Lemma~\ref{ar:isolate}. Thus the proportionality
argument in \eqref{ar:lastblock} applies also to $G_i$.

\paragraph{Projection and designated choices.}
Together the prefix columns and complementary positions
form a basis on the prefix after the child deletions. The
additional terminal columns of $H$ and of the flag on $R$
are a basis on the remaining coordinates after deleting
$D\cap R$. Thus deletions at $B$ for the first time again
just fix distinct input symbols at zero. To see this,
a newly deleted axis must lie in a prefix block. It is
a pure column there, by the coordinate property or by the
choice of its complement according to the defining row.
This proves that one can use Lemma~\ref{ar:reader} with
its independence test on the entire ordered list of
comparisons. An axis with its mate outside $B$ and on
which $f_B$ vanishes lies in a prefix block and is
a pure column there, since the defining form is taken
inside $B$ or at a coordinate outside $D$. It is private,
so its symbol is only printed separately. Saturation of
$B$ forces this print, proving the coordinate property.

For a first success use the prescribed local selections
in all transit blocks and at the terminal. A terminal
from the flag on $R$ supplies both the nonempty choice in
$R$ and its arm number. A terminal $u_j$ uses the star
with no choice in $R$. Expanding the designated
responses in \eqref{ar:hterminal}, any term with a better
label from the flag on $R$ has already failed at the
terminal. Any term improving just transit labels has a
preferred transit set and has also failed. A strict
extension that improves the arm with nonempty $R$, or
enlarges the choice in $R$, gives only better labels
there by Proposition~\ref{ar:flag}(ii). With initially
empty $R$, adding any part of $R$ gives only labels tested
before the $u_j$. Improving the arm alone gives an earlier
$u$ comparison. A terminal in the prefix uses the proof
of \eqref{ar:lastblock}, with the established failure
of all choices in the last part, including those with no
star. Hence adding a new star there or making $R$
nonempty there also fails. This verifies the first-success
criterion including all strict extensions.

Use the longest paths of Lemma~\ref{ar:path} and do the
final deletions as in Proposition~\ref{ar:flag}(i).
If the block $B$ is used in a suffix the chosen local
edge response still has no passing strict extension,
now including a change to a higher arm. When $B$ comes
first, the path only contributes a nonzero factor to its
chosen response. Thus concatenation preserves the local
order in $B$, discarding only the pure deleted columns.
By Lemma~\ref{ar:chain} this gives the required flag in
the original coordinates, with the order on stars.
Assign to a deleted tier coordinate the opposite price
to that of its sole neighbor. All defining forms of the
blocks are homogeneous, including the rows from $H$
used for $R$. The price argument of
Proposition~\ref{ar:flag} therefore gives homogeneous
outputs here too.

\paragraph{Which comparisons involve large data?}
The transit positions in the comparison on $B$ number
$O(b)$. Apart from $h,u_1,\ldots,u_m$ there are only
$O(b)$ extra columns. Apply Lemma~\ref{ar:reader} with
one further storage convention. The $u_i$ are terminals
only, and each is compared just once, with $h$. The
position $h$ is ordinary by the nonvanishing of $F(h)$.
Every $u_i$ is isolated from the previous operations until
its comparison, since its transit row is zero. At the end
of this comparison under the printed vanishings, $u_i$
has either been deleted as private or joined to the class
of $h$ with a representative earlier than $u_i$. The row
of $u_i$ is never needed. We may therefore omit all the
$u_i$ from stored transit sets, masks and class lists,
keeping their numerical columns separately and introducing
only the one currently compared. No future comparison
needs to distinguish any of the omitted members. The
class assertions still apply to them since all class
changes are unions.

This implements every recursive step with $O(b)$ work,
including the tree lists for restorations. The initial
$u_i$ columns require $O(mb)$ entries. There are $O(m+b)$
steps by the class count. The separate flag on $R$ takes
$\widetilde O((m+b)b)$ preprocessing and has a circuit of
size $\widetilde O(b)$. The same time bound covers its
evaluation on all complementary rows of the prefix and
the source. The ordinary flags of the prefix and other
reached blocks have total circuit size $\widetilde O(b)$.
The several-source decomposition, the topological orders,
the remaining tables and the $O(b)$ evaluations on rows
needed to select path suffixes are all within
$\widetilde O((m+b)b)$. To recover one support, recover
the selected prefix and terminal indices and at most one
local support per selected block. This includes at most
one retrieval on $R$. The final scan to substitute the
last labels of the side tiers costs $O(b)$.

\paragraph{Which outputs can stay in their slots?}
Mark a comparison with $u_i$ as exceptional if, besides
the possible addition of $u_i$ to the class of $h$, it
merges any of the previously existing classes or deletes
a previously existing private position. Only $O(b)$ such
comparisons can occur. Every binary branch takes in an
extra class, and every continuation after a private print
deletes a private position. Thus the total number of
recursive steps at exceptional comparisons is also $O(b)$.
All comparisons away from the $u_i$ similarly use only
$O(b)$ steps, since none of the omitted terminal positions
can be encountered.

An unmarked comparison of a private $u_i$ prints just
$g(u_i)$. An unmarked ordinary comparison prints at most
one form, a linear combination of $g(u_i)$ and $g(r_i)$
where $r_i$ is the current representative of the class
of $h$, read in the original coordinates after projection.
The representative lies on the hub or the side axes.
The coefficient of $g(u_i)$ must be nonzero. Indeed take
$g$ to read just this arm. It annihilates every previous
print and for the present comparison
\[
              F(h)G(u_i)-G(h)F(u_i)=F(h)\ne0.
\]
At least one determinant passes. This proves both the
nonzero coefficient and retention of the form. Normalize
it to \eqref{ar:update}, using $\lambda_i=0$ for a private
position. The same reasoning applies after all final
deletions since the arm survives them.

The representative can change only at a merger with one
of the $O(b)$ other classes. Unmarked $u_i$ entries
are never used as representative entries nor do they
enter any later expressions, since failure inherits the
representative of the merged class. Consequently all
other outputs and all needed representative entries
can be calculated on the side axes, the hub and the marked
arms alone, by a circuit of size $\widetilde O(b)$. This
includes the flags on the other blocks. If $k,p$ or
additional specified slots were unmarked arms, include
them in $J$ and use their one extra operation inside
that circuit. Assign the remaining exceptional outputs
in order to the available exceptional slots except $k$,
using a list of these slots and scanning the priority
list once. The equality of counts follows from
\eqref{ar:full}. Place the specified scaled coordinate
at $k$. This proves the theorem.
\end{proof}

\subsection{The earlier spans and the ends of the order}

We record the properties of the preceding construction
that control how often a large child can be modified.
For an inherited slot $u_i$ write $W_{<i}$ for the span
of the parent outputs strictly preceding $z_i$, and
$W_{\le i}=W_{<i}+\langle z_i\rangle$. The pivot column
at $k$ is not part of these spans. These are spaces after
the side tier projections and \emph{before} deleting the
parent pivot coordinate. Use ordinary coordinates on
$H$ and on the side stars. Thus the tests annihilating
an earlier span can be used directly as input to the
comparison procedure by adjoining zeros on the deleted
tier axes.

\begin{lemma}[Earlier spans]\label{ar:profiles}
For each inherited $u_i$ the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every parent response using $h,u_j$ with $j<i$
lies in $W_{<i}$. Every response using $h,u_i$ lies in
$W_{\le i}$. The side choices in both assertions are
arbitrary. They may also use arbitrary linear combinations
of the arms of a used side child.
\item All vectors in $W_{<i}$ have zero $u_i$ coordinate.
A test annihilating $W_{<i}$ can be made to annihilate
$W_{\le i}$ by changing just its value on $u_i$.
\item A nonzero correction term in \eqref{ar:update} may
use a current representative $r_i$. At every later
inherited comparison $j$ the old representative satisfies
\begin{equation}\label{ar:ratio}
             r_i-\theta_{ij} r_j\in W_{<j}
\end{equation}
where $r_j$ denotes the current representative even when
no correction is required there. The representative has a
known freedom bit saying whether it is outside $W_{<i}$.
One can record the bits and the ratios from all earlier
representatives at each comparison, within the
preprocessing bound of Theorem~\ref{ar:heavy}.
\end{enumerate}
\end{lemma}

\begin{proof}
Represent a side choice by a prefix in its tiers, so it is
a selection for the path formula. If the first used reached
block precedes $B$ then the response is in that block's
projected space. Otherwise a nonzero response with the
large child used must start in $B$, and the suffix only
multiplies it. Inside $B$ the comparisons with the flag
on $R$ have examined all terminal cases with nonempty
$R$ and the star, by \eqref{ar:hterminal}. The one
comparison with $u_j$ has examined all cases with
$h,u_j$ and empty $R$. In each case every choice in
the prefix has been tested in the sense of vanishing
of all coefficients in \eqref{ar:coef}. Hence every row
annihilating the prints through the comparison with
$u_j$ annihilates all these responses. The span of those
prints is unchanged when dependent ones are discarded,
and under the final projection the discarded pure axes
are zero. This proves (i) for basis labels. Multilinearity
extends it to the stated side choices.

No $u_i$ symbol is read before its comparison, and the
first coordinate in \eqref{ar:update} has coefficient
one. This gives (ii). For (iii), the class of $h$ can
only grow, so the old representative is a member of the
new class. Apply the external proportionality to the
variable input for any row annihilating $W_{<j}$. Such a
row gives all previous vanishings in $B$, including those
of the projected-out prints. This proves \eqref{ar:ratio}.
The scalar is obtained from the nonzero external
numerical entry of $r_j$ by reading the same row for
the old representatives. Only $O(b)$ distinct old
representatives need be examined.

The freedom test must allow exactly the rows of the
projected problem. If some coordinates of $D\cap B$ have
their mate outside $B$, perform the independence calculation
of Lemma~\ref{ar:reader} again on the recorded comparisons,
setting their symbols to zero as well. Each such coordinate
is a pure column in the initial table of the prefix. Its
block form is supplied by a row within $B$ or chosen off
$D$, so vanishes there. This holds even if $f_B$ itself
uses that coordinate. Thus all these restrictions are
individual initial symbol restrictions. The retained earlier
span on the restricted row space is precisely the span of
the projections of the previous prints. Any such row in
$B$ extends by zero to earlier reached blocks. The
representative freedom assertion of Lemma~\ref{ar:reader}
therefore gives the required bit, with no larger time bound.
\end{proof}

Call an inherited slot \emph{active} in this calculation
if some test $g$ annihilating $W_{\le i}$ has
$g(u_i)\ne0$. This is equivalent to
\[
                   \lambda_i\ne0,\qquad r_i\notin W_{<i}.
\]
Indeed if these hold, choose a test annihilating the earlier
span with $g(r_i)\ne0$ and use part (ii) of
Lemma~\ref{ar:profiles}. The representative has zero
$u_i$ entry, so the changed test has
$g(u_i)=-\lambda_i g(r_i)\ne0$. The converse follows
from the same equality. For inactive slots the whole
correction can be set to zero. This only changes the
output by a vector in the preceding span and so preserves
every initial span and \eqref{ar:tri}.

\begin{lemma}[Grouping the corrections]\label{ar:ends}
For the statements about prices assume the price hypotheses of
Theorem~\ref{ar:heavy}(iii). The active inherited slots can
be grouped, in priority
order, into $O(b)$ disjoint closed priority intervals.
Each interval starts and ends at an active inherited slot.
Within one interval every inherited correction is a multiple
of a single exceptional-space vector of one price, and a
nonzero coefficient occurs only at that price. An interval
may contain inactive inherited slots with coefficient zero.
Exceptional slots are excluded throughout. For two distinct
intervals in order, if the earlier one ends at $i$ and
the later one starts at $j$, then
\begin{equation}\label{ar:apart}
        g\perp W_{\le j}\quad\Longrightarrow\quad g(u_i)=0.
\end{equation}
All changes to the outputs are by additions of earlier
vectors, so priorities and designated supports can be kept.

If the first or last interval has price $q_h$ or $\alpha$,
one may instead address it on \emph{all} inherited slots
of that price by filling in zero coefficients. This gives
at most two price intervals in addition to the remaining
disjoint priority intervals. Finally, for an output of
price $\beta$ whose designated choice is just the label
$u_y$ at the large child,
\begin{equation}\label{ar:singleton}
     (\alpha=q_h\ \text{and}\ \beta=q_{u_y})
          \quad\text{or}\quad
     (\alpha=q_{u_y}\ \text{and}\ \beta=q_h).
\end{equation}
All the data can be produced within the bound of
Theorem~\ref{ar:heavy}.
\end{lemma}

\begin{proof}
Scan the active slots in priority order. Begin a group
with representative $r$ at its first active slot. At a new
active slot $j$, evaluate the ratio from $r$ to $r_j$.
If nonzero, replace $\lambda_j r_j$ by
$(\lambda_j/\theta)r$ with that ratio $\theta$. The
difference is in the earlier span by \eqref{ar:ratio}.
If zero, close the old group at its last active slot
and start a new group with $r_j$. Close the final group at
its last active slot. All intermediate inactive slots
require zero coefficients. A nonzero ratio requires equal
prices by a shared nonzero numerical row. Each source has
the price of all its active destinations, since these
destinations have nonzero homogeneous corrections.

At a change of group the previous source belongs to
$W_{<j}$ and hence to all subsequent earlier spans.
The last output of that group already belongs to
$W_{<j}$. Subtracting its correction shows that $u_i$
itself belongs to $W_{<j}$, proving \eqref{ar:apart}
for any two groups in order. A source once lost in this
way cannot start another group, so the number of groups
is bounded by the number of distinct representatives.
The stated change of addressing at the ends leaves the
computed values unaltered.

For \eqref{ar:singleton} the genuine response is up to
sign $f(h)u_y-f(u_y)h$. The earlier span is generated by
homogeneous vectors. In the quotient by that span the
response has a nonzero component of price $\beta$ by
\eqref{ar:tri}. A term of this price in the displayed
response must have nonzero coefficient. Applying the
price condition on $f$ gives the two alternatives.
One scan per interval suffices even if the coefficients
are written as full arrays. This costs $O((m+b)b)$ in
addition to the operations of Lemma~\ref{ar:profiles}.
\end{proof}

\section{Small stars and bases of realized responses}\label{sm:main}

A useful choice of priorities in a small star is to count the
real pairs in a response. Several independent responses can
first appear at the same count. We keep their heights equal.
This choice makes the number of tiers traversed in a star
payable by the number of real pairs in a selected support.

Consider an exposed positive component on $a$ axes in the
price forest, with no nonempty neutral. Its leaves are real
pairs. At each internal branch we have the local equality
contacts and the equal-price part of the fan in the
coordinates just below that branch. We assume the full spans
of Section~\ref{sc:scale}. We use the actual coordinates
of the forest, including the designated hub at each branch.
By Lemmas~\ref{sc:response} and~\ref{sc:neutral} the
nonempty equality responses are $h\wedge v_Y$, where
$Y$ is a set of real pairs and $v_Y$ is in the arm space.
A vector or a nonzero multiple of it will represent the
same response direction. The zero vector is allowed in
the family but will never be selected for a basis.

\begin{theorem}[Realized bases]\label{sm:small}
For this component one can compute a basis of actual response
directions with their real supports. For every integer $t$,
the basis members with $|Y|\ge t$ form a basis of
\begin{equation}\label{sm:threshold}
                \Span\{v_Y:Y\ne\varnothing,\ |Y|\ge t\}.
\end{equation}
In particular one obtains a flag as in
Definition~\ref{ar:ordered}, with height at most $|Y|$
for each selected support, and with the hub unchanged.
The vectors, the heights and all the supports may be given
by explicit arrays.

Here $n\ge a$ is the ambient size. In addition to
$\preceq na+a^{21/8}$ operations, the algorithm uses
weighted optimization calls with positive weights
at most $a$. A call on $i$ pairs uses $2i$ compulsory axes
and the special unique-completion input of
Corollary~\ref{sc:gauge}. It must return the final prices,
signed fees, basis information and forest described there.
For the list of calls, with repetitions, we have
\begin{equation}\label{sm:calls}
        i\le a,\qquad
        \sum_{\rm calls}(1+i)^{5/2}
                 =O(a^{5/2}\log(2+a)).
\end{equation}
Thus if each such call costs at most $c(1+i)^{5/2}$,
the total cost satisfies
\begin{equation}\label{sm:bound}
               \preceq na+a^{21/8}+c\,a^{5/2}.
\end{equation}
There is no dependence on the height of the component.
\end{theorem}

We prove the theorem in several steps. The same tree
calculation also has an unweighted version. It only
requires an arbitrary basis of realized directions, and
makes \emph{no} weighted calls. It will be used at the
end of a single-source motion inside the construction
of the weighted version. The dimension induction
justifying the numerical hypothesis on $c$ is given in
Section~\ref{sec:finish}.

\subsection{Thresholds and simultaneous cofactors}

Here is the criterion for all thresholds. Suppose each
vector $v_Y$ has an integer reward $r(Y)$. A list of
actual supports suffices to span at every reward threshold
if and only if, for every row $g$ with some nonzero
$g(v_Y)$, at least one listed support attains
\begin{equation}\label{sm:row}
                    \max_{Y:\ g(v_Y)\ne0}r(Y)
\end{equation}
with nonzero test. In one direction apply the spanning
property at this maximum. In the other direction, if a
span at any threshold is too small, extend a basis of
the smaller span by a missing vector and choose a row
zero on the smaller span and nonzero on that vector.
This contradicts \eqref{sm:row}. The criterion also
works for an arbitrary collection of vectors with
attached rewards, allowing repeated vectors and rewards.

From any such list we can obtain a basis by sorting in
decreasing reward and keeping a vector if it is independent
of its predecessors. This means taking a rank profile of
the matrix of vectors in the sorted order. Every prefix
of the list retains its span, in particular every complete
reward level and everything above it. Scalar comparisons
suffice for sorting, for instance by recursively halving
a list and merging in a linear scan per level. Lemma~\ref{alg:mm}
gives the rank calculation. With all rewards zero the
criterion is just ordinary spanning.

The following subroutine is what allows the use of true
directions after the supports have been found. Constructing
a separate dense inverse on each support would be too
expensive.

\begin{lemma}[Simultaneous cofactors]\label{sm:batch}
Let $K$ be a neutral-free ordinary table on $d$ axes.
Given $r=O(d)$ sets of pairs, one can compute two vectors
$x_Y,y_Y$ per nonempty set on the list such that
$x_Y\wedge y_Y$ represents $L_Y$ up to a nonzero scalar.
If $L_Y=0$ the exterior product is zero. For a given
source $f$ the same bound provides all $L_Y f$ up to
nonzero scalars. The cost is $\preceq d^{21/8}$.
\end{lemma}

\begin{proof}
Use a bit for membership of each pair in each query.
Apply Lemma~\ref{ar:split} recursively until individual
pairs. The lists at a node partition it into blocks
$A_i$ of at most half its size, and for every $i$ the
matrix across the cut to later blocks factors as
\[
          K[A_i,A_{>i}]=f_i r_i^\top,\qquad
          r_i^\top=K[p_i,A_{>i}],\quad f_i(p_i)=1.
\]
An empty suffix needs no row. The split construction
over the tree costs $\widetilde O(d^2)$, since on every
level node sizes sum to at most $d$ and there are
$O(\log(2+d))$ levels. Index lists and sublists can be
obtained by marking and scanning. Larger arrays of
zeros, when used, will be charged below.

At each node compute the two vectors per query on the
intersection of the query with this node. Use a separate
empty marker for the empty intersection. At a selected
leaf take the two unit vectors of the pair. To combine
child answers, sweep the child list from right to left.
A child with empty answer changes nothing. A nonempty
child encountered with empty suffix initializes the suffix
by that child. Otherwise write $x,y$ for the current
child's two vectors and $p,q$ for the nonempty suffix.
Replace the two suffix vectors by
\begin{equation}\label{sm:sweep}
       p' = p(r_i^\top q)-q(r_i^\top p),\qquad
       q' = x(f_i^\top y)-y(f_i^\top x),
\end{equation}
extending both by zero on the other block. This is
\eqref{ar:factor} with a possible sign change.
The update involves no division. A zero cofactor on
a nonempty side must still use this update, since
the combined cofactor then vanishes as required.

For speed take a single integer $T$ of order $d^{5/8}$,
for example the least positive one with $T^8\ge d^5$,
found by incrementing a counter. Divide each list from
the left into groups of $T$ children, the last group
possibly shorter. Process the groups from the right,
as required by the sweep. In a group freeze the vectors
$p_0,q_0$ of the suffix \emph{before} this group for
each query. For all the $r_i$ of the group and all
queries compute $r_i^\top p_0,r_i^\top q_0$ by two
matrix products. The rows are restricted to the frozen
suffix, and the query vectors are columns. For a group
at the right end the products are zero and no product
is performed. For every other group allow square padding
to size $O(d)$ and charge $\preceq d^{9/4}$, including
gathering the entries and writing the zeros. At each
tree depth there are at most $d/T$ such groups, since
each contains $T$ different children.

Within the group keep for each query a two-by-two matrix
and two vectors on the processed part of the group.
These describe the current $p,q$ as
\[
   [\,p\ q\,]=[\,p_0\ q_0\,]A+[\,\Delta_1\ \Delta_2\,].
\]
Initially $A$ is the identity and the second term is
zero. For empty suffixes keep zero vectors with their
separate markers. To apply $r_i^\top$ to these columns,
use the two precomputed numbers times $A$ plus two
ordinary dot products on the processed part. Compute
the two $f_i$ products by scanning the current child.
In \eqref{sm:sweep} use the coefficients of $p,q$ in
$p'$ to combine the two columns of $A$ and of the
local part into the new first columns. Set the second
frozen column to zero and store $q'$ on the new child
as the second local column, zero elsewhere. Set the
new first column to zero on the new child. For the
first nonempty child when the suffix is empty, the
whole frozen part is zero and one copies its answer
to the local part. These rules implement all updates
using only data in the group after the two products.
At the end materialize both columns across the full
node by applying $A$ at the frozen coordinates and
copying the local entries.

For a node of $a'$ axes, the updates inside groups
take $O(a'T)$ per query since each group has at most
$T$ updates, each at most linear in its number of axes.
Materialization costs $O(a'(1+a'/T))$ per query. This
is $O(a'T)$ because $d\le T^2$. One can use ordinary
arrays in local axis order, with a stored global index
per entry to access $K$ or the query. Thus a depth costs
\[
         \preceq d^2 T + (d/T)d^{9/4}
                    \preceq d^{21/8}.
\]
At the root one more scan per query takes the two
products with $f$ and forms the vector given by
$(x_Y\wedge y_Y) f$. The depth factor is absorbed in
the bound.
\end{proof}

\subsection{A local basis from ordinary-pair supports}

Call a support list for a source $f$ in an ordinary
neutral-free table a \emph{covering list} when it satisfies
\eqref{sm:row} for $v_Y=L_Y f$ and the given rewards.
For the ordinary problems the reward is a sum over selected
pairs. The list may contain zero responses, which are
discarded when extracting a basis. It always suffices to
give $O(d)$ entries on $d$ axes in the algorithms below.

For zero rewards we already have such an algorithm.
Apply Lemma~\ref{ar:all} without projection. A test
nonzero on some response is nonzero on the first flag
vector it hits, and therefore on the designated response
there by \eqref{ar:tri}. This produces a covering list
in $\widetilde O(d^2)$ time. The positive reward version
will be given in Lemma~\ref{sm:walk}. To keep the
dependencies explicit we next give the tree algorithm
assuming the corresponding ordinary-pair lists.

\begin{lemma}[Copying the hubs]\label{sm:core}
On a neutral-free table of stars with $d$ axes, give
every arm a reward. Take the sum of the chosen rewards
for a local support, with at most one arm chosen per
star, and take $L_Y f$ in the coordinates of that table.
From one ordinary covering list on at most $d$ pairs
one can find a basis of realized directions spanning at
every threshold, in extra time $\preceq d^{21/8}$.
This also holds when all rewards are zero.
\end{lemma}

\begin{proof}
Make one ordinary pair for each arm with a separate
copy of its hub, and assign the arm reward to the pair.
Let $P$ send each pair to its hub and arm, and use
$P^\top K P,P^\top f$. Two pairs of the same star give
two identical hub columns in every tested matrix with
the test also pulled back. Thus such a choice gives
zero projected response. The ordinary matrix has no
neutral, since repeated hubs give singularity and the
other supports are legal star selections.

Use the list and compute all its response directions
by Lemma~\ref{sm:batch}. Apply $P$ to each one, adding
the entries of copies of a hub. An ordinary test by
$P^\top g$ is exactly the test by $g$ after this projection.
Hence for tests of projected vectors the covering list
attains all the required maxima. Scan each support for
its reward and its chosen labels, dropping any support
with repeated hubs. Extract the basis in decreasing
reward order by the threshold criterion. The projection,
subset scans, table construction and sorting cost
$\widetilde O(d^2)$, and the rank profile costs
$\preceq d^{9/4}$.
\end{proof}

At a branch with a very large child we have to apply
Lemma~\ref{sm:core} to a much smaller table. We next
describe this reduction. It is independent of the flag
method used for a large child in Theorem~\ref{ar:heavy}.

\begin{lemma}[Reducing the largest child]\label{sm:reduce}
Let the local star axes number $a'$, and assume the
nonzero source and fullness in \eqref{ar:full}. Choose
a child with hub $h$ and arms $u_1,\ldots,u_m$,
$m\ge1$. Let $S$ be the set of all other axes together
with $h$, and put $b=|S|$. A slot $k$ of the table is
specified for the parent hub. The table is available
by entries on $S$ against all axes. The remaining block
is zero. A reward is supplied for each label, with all
rewards zero also permitted.

The problem of selecting a basis of realized directions
spanning at every threshold reduces to one instance of
Lemma~\ref{sm:core} on a set $C$ of $O(b)$ of the axes
containing $S$ and $k$, with extra cost
\[
                     \preceq a' b^{5/4} + b^{21/8}.
\]
The result has one label per slot except $k$. For slots
of $C$ the directions and choices use only $C$.
An omitted arm $u_p$ keeps its own slot, its direction
is $u_p$ plus a vector on $S$, and its choice consists
of itself and a common set of side labels. In particular
all output directions and choices have descriptions of
total size $O(a'b)$.
\end{lemma}

\begin{proof}
For each large-child arm take the following column of
length $b+2$,
\begin{equation}\label{sm:signature}
        \sigma_p=\bigl(\eta_p,\ f(u_p),\ K[S,u_p]^\top\bigr)^\top,
 \qquad
 \eta_p=\begin{cases}
  1 & k\in S,\\
  [k=u_p] & k\notin S .
 \end{cases}
\end{equation}
Here the entries of $K[S,u_p]$ are listed as individual
coordinates and brackets denote the indicator in
$\mathbb F$. In decreasing order of rewards keep a
column if independent of the columns kept so far.
Break ties by the slot order. At least one is kept,
by the first entry. If $k$ is a large-child arm it is
kept because no other column has that first entry.
Write $R$ for the retained arms and $C=S\cup R$,
identifying each arm with its index in sums over $R$.
For each omitted arm we have
\begin{equation}\label{sm:linear}
            \sigma_p=\sum_{j\in R}\beta_{pj}\sigma_j,
       \qquad \beta_{pj}\ne0\Longrightarrow r_j\ge r_p ,
\end{equation}
where $r_p$ is the reward of $u_p$. Indeed dependence
at the time of omission uses only earlier columns and
the final expansion is unique.

The source on $C$ is nonzero, since its vanishing there
would imply vanishing everywhere by \eqref{sm:linear}.
The restricted problem is still full. To see this, extend
a test $g$ on $C$ annihilating all local responses there
by setting
$g(u_p)=\sum_{j\in R}\beta_{pj}g(u_j)$.
In the bordered Pfaffian the row of the single selected
large-child arm now depends linearly on the retained rows
with exactly these coefficients. Therefore the extended test
annihilates every response of the original problem.
By \eqref{ar:full} it is proportional to $f$. This proves
that the annihilator on $C$ is just the line of the
restricted source. The restricted problem is neutral-free
by restriction.

Use Lemma~\ref{sm:core} on $C$. Its basis has
$|C|-1$ members. Assign them to the slots of
$C\setminus\{k\}$. If there is no omission we are done.
For a set $J$ of labels from side children, at most one
per child, put
\[
 I_J=(h,\ \text{the hub and arm of each label in }J),\qquad
 \Omega_J=\begin{pmatrix}0&f[I_J]^\top\\-f[I_J]&K[I_J]\end{pmatrix}.
\]
A choice of $J$ and $u_p$ has nonzero response at the
coordinate $u_p$ exactly when $\Omega_J$ is regular.
Indeed the coordinate test there leaves precisely this
Pfaffian. When regular, normalize that response to have
value one at $u_p$ and write it as
\begin{equation}\label{sm:normal}
                         z_J(p)=u_p+D_J\sigma_p .
\end{equation}
The fixed map $D_J$ takes values on $I_J\subseteq S$.
To compute it, append $u_p$ to $\Omega_J$ to obtain the
odd bordered matrix on the source, $I_J$ and that arm.
The appended column above the diagonal is
$d_p=(f(u_p),K[I_J,u_p]^\top)^\top$.
The kernel column with last entry one has first entries
$-\Omega_J^{-1}d_p$. This column is the normalized odd
cofactor by Lemma~\ref{alg:pf}. Its source entry is zero
by the no-neutral assumption. Delete that entry and use
the coordinates of $I_J$ for $D_J\sigma_p$. This proves
\eqref{sm:normal}.

Such a regular $\Omega_J$ exists. For an omitted arm
the coordinate test cannot be proportional to $f$,
since the latter is nonzero on $C$. It therefore passes
some choice by \eqref{ar:full}, and that choice must
use this arm. Now fix any retained arm $u_j$. A test
reading $u_j$ on the restricted problem passes a choice
of $J$ and $u_j$ precisely for the same regular
$\Omega_J$, independently of $j$. The basis on $C$
spans at every threshold. Among its members hit by
this test, choose one of maximum reward. Removing the
label $u_j$ from its choice gives a side set $J_*$ with
\begin{equation}\label{sm:bestside}
      r(J_*)=\max\{r(J):\Omega_J\text{ regular}\}.
\end{equation}
This needs just a scan of the computed basis and its
lists. For every omitted $u_p$ add $z_{J_*}(p)$ with
that arm and $J_*$ as the chosen labels.

The added vectors have an identity matrix on the omitted
coordinates, so the combined list is independent. To
prove all the threshold claims, suppose a test $g$
passes on $J,u_p$ with $u_p$ omitted. If $\Omega_J$
is singular, the term in $g(u_p)$ in the test is zero,
as its factor is $\Pf\Omega_J$. The remaining entries
at $u_p$ obey \eqref{sm:linear}. By Pfaffian
multilinearity some retained $u_j$ with $\beta_{pj}\ne0$
therefore passes with $J$, giving at least as much
reward. If $\Omega_J$ is regular, the same conclusion
suffices whenever such a retained arm passes with $J$.
Otherwise \eqref{sm:normal} gives
\[
 g(u_p)-\sum_{j\in R}\beta_{pj}g(u_j)
      =g(z_J(p))-\sum_{j\in R}\beta_{pj}g(z_J(j))\ne0 .
\]
The left side is independent of $J$. Applying the
identity at $J_*$ now yields a passing choice at
$J_*$ with $u_p$ or with a retained $u_j$ of nonzero
coefficient. Equations~\eqref{sm:linear} and
\eqref{sm:bestside} give the required reward in both
cases. Every passing retained choice is itself covered
by the restricted basis. The criterion \eqref{sm:row}
proves the assertion.

For the cost, read the $O(a'b)$ entries of
\eqref{sm:signature}. Find the ordered column profile
in groups of $b+2$ new columns, each time placing
the previously kept columns first. Applying
Lemma~\ref{alg:mm} to this array takes $\preceq b^{9/4}$
per group. Choose independent rows of the final kept
columns, invert their square submatrix and apply the
inverse to the corresponding rows of all columns.
This gives all of \eqref{sm:linear}, including zeros
for later kept columns in the unique representations.
Products with $O(b)$ rows or columns and one long
dimension $a'$ can be split into $O(1+a'/b)$ square
products of order $O(b)$. This also computes
\eqref{sm:normal} simultaneously for all omitted columns
using one inverse for $J_*$. Hence this part costs
$\preceq a'b^{5/4}$. The remaining work, including
copying the restricted table, writing the indicated
support labels and summing rewards, fits the bound.
\end{proof}

\subsection{Changing bases along the whole tree}

We apply the reduction at every branch. A second issue
arises on a long chain. Recomputing the complete contact
table at each branch would be too costly even if every
reduced problem had constant size. We describe the
simultaneous procedure, including the support arrays.

\begin{lemma}[Tree calculation]\label{sm:assemble}
Given the ordinary covering lists as subroutines, one
can perform the tree calculation for
Theorem~\ref{sm:small} in additional time
$\preceq na+a^{21/8}$. The calls on ordinary tables
satisfy \eqref{sm:calls}. If all rewards are set to zero,
this gives an arbitrary basis of realized responses
with their supports in total time $\preceq na+a^{21/8}$.
The same assertion holds for a forest of total size $a$,
returning a separate basis at each root.
\end{lemma}

\begin{proof}
Choose as heavy child one with most axes, resolving
ties by the fixed order. At an internal branch $v$ put
$a_v$ equal to its axis count and $b_v$ equal to one
plus the total count of its other children. The branch nodes
of the exposed tree have at least two children by
Definition~\ref{sc:forest}. Thus
\begin{equation}\label{sm:mass}
       \sum_v b_v=O(a\log(2+a)),\qquad
       \sum_v b_v^\mu=O(a^\mu\log(2+a))\quad(\mu\ge1).
\end{equation}
There are $O(a)$ branch nodes and an axis contributes
to a nonheavy child at most $\log_2 a$ times, since
on every such descent the subtree size at least halves.
The second inequality follows by multiplying the first
by $a^{\mu-1}$.

\paragraph{Correctness of the local rule.}
Start at a leaf pair with its one arm, its singleton
pair support and reward one. In zero-reward mode use
zero here and at all branches. At a branch use the
computed child bases as coordinates for the local
choice problem in Lemma~\ref{sc:response}. Child hubs
stay as given, and contacts are restricted to sums
of prices zero \emph{before} any change to these arm
bases. The local source is the equal-price part of
the prescribed fan, expressed on the child bases.
Multilinearity and the span and no-neutral properties
in Lemmas~\ref{sc:response} and~\ref{sc:neutral}
give precisely the hypotheses of Lemma~\ref{sm:reduce}.

Apply that lemma with child rewards the actual counts
of pairs in their designated supports, or zero in the
unweighted calculation. For each output, apply the
local coordinate change back to the given forest
coordinates. Then delete the coordinate of the parent
hub, the readout of Lemma~\ref{sc:response}. A choice
of child labels yields a genuine response up to a
nonzero scalar by multilinearity. The real support is
the disjoint union of the supports of these labels.
Its size is the sum of the counts, so the computed
reward is exact in the weighted calculation.

Conversely, take any real response with its support
partitioned among the children. An empty child gives
the scalar one. Each nonempty child's arm lies in the
span of its computed directions of reward at least its
own, by the inductive threshold property. This assertion
includes a child giving zero. Expand the response in
these directions one child at a time. Each term uses a
choice with total reward at least that of the original
support. Lemma~\ref{sm:reduce} and the linearity of the
readout put the result in the span of the computed
directions for that threshold. The reverse inclusion
follows from genuine realization. Independence follows
since the coordinate change is invertible, and deleting
the hub is injective on the hyperplane of the defining
row in the given coordinates. This proves the local
rule in both modes by induction.

\paragraph{Representing the calculation.}
Number the $a$ slots once. Process the tree with children
before parents and with each subtree processed as a single
consecutive list. Keep an $a$-by-$a$ matrix $E$, initially
the identity. For a completed component, the rows of its
block are the hub unit row and the realized arm directions
in the given coordinates at its top, written as rows with
zero hub entry. Thus just before joining the children
of $v$, its block of $E$ is block diagonal on those
children. Entries outside that block are unchanged by
processing $v$. Store also the current rewards and
the supports of the labels as rows of a bit array,
with the bit of a real pair repeated on its two slots.
A hub row has empty support and reward zero. At a leaf
the matrix is already correct up to a nonzero scalar
on the arm, and the only required writes assign the
arm reward and the two bits.

Fix a branch $v$. In the following formulas restrict to
its axes and abbreviate $b_v$ by $b$. Write $K^0$ for
its table of equality contacts in the given child
coordinates with the diagonal child blocks zero, and
$f^0$ for the equal-price part of the fan. The data
for the local rule are
\begin{equation}\label{sm:pull}
                    E K^0 E^\top,\qquad E f^0 .
\end{equation}
They depend on earlier outputs, but there are only
$b+1$ products of $E$ with fixed vectors that we
will need at this branch.

Indeed request $E f^0$ and all the columns of
$E K^0[:,S]$ with $S$ as in Lemma~\ref{sm:reduce}.
Each row of $E$ indexed by $S$ is supported on $S$.
This uses that the heavy hub is the actual hub, whose
row is its unit row. Right multiplication by
$E[S,S]^\top$ therefore supplies all columns of
$E K^0 E^\top$ at $S$. By alternation this suffices
for the rows there too, and the remaining block is
zero. Implement lookup in the local rule by one of
these two orientations or by zero, using index arrays.
This costs $\preceq a_v b^{5/4}$ by square blocking
and avoids materializing the full local square.

For a retained output write its local direction
as a row on $C$ from Lemma~\ref{sm:reduce}. For an
omitted output write its correction as a row on $C$,
zero outside $S$. Let $Z$ be the resulting array
with $a_v$ rows and $|C|$ columns and a zero row at
the parent hub $k$. The new block of $E$ is obtained
by the following operations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Form $Z E[C,:]$, adding the old row itself in
each omitted slot.
\item Set the column of $k$ to zero and set the row
of $k$ to the unit row of $k$.
\end{enumerate}
Only the rows and columns indexed by $C$ need be
calculated. Indeed the added part of an omitted row
uses only rows of $E$ in $S$, so only columns of $S$,
and $k\in C$. Obtain the columns by the product
$Z E[C,C]$ and the rows by $Z[C,:]E[C,:]$. After
the indicated direct additions and unit-row operations
these products give the corresponding portions of the
array. Their cost is $\preceq a_v b^{5/4}$. All needed
old coordinates are available in the explicitly
maintained table. Compute both products before writing
their answers.

Maintain support bits without a matrix multiplication.
For each output and each child record which one of
its labels is selected, or that none was selected.
There are $O(b)$ children and the local lists have total
length $O(a_v b)$. Initialize the records individually
and scan the lists to fill them using child numbers.
The new bit at row $i$, column $j$ is copied from
the old bit in column $j$ of the selected row of the
child containing $j$, or is zero if that child is
unused. For $i,j$ both outside $C$ the child is heavy
and its selected label is $i$ itself, so the bit is
unchanged. Compute the needed rows and columns of this
array in temporary storage in $O(a_v b)$ time, then
write them back. The local reward array needs $O(a_v)$
writes.

\paragraph{Products in chronological order.}
It remains to provide the fixed vector products of
\eqref{sm:pull}. We describe the computation to account
for the fact that the positions of the retained arms
are determined during the algorithm. The quantities
$a_v,b_v,S$ and all the $b_v+1$ requested input vectors
are known from the tree before the computation. Pad these
vectors on the other slots by zeros. For each branch
record all its requests before its changes to $E$.
The changes just described can be recorded as
$O(b_v)$ rank-one additions on the $a$ by $a$ matrix,
with both factors available when the branch is processed.
Indeed write all changed rows first, using the unit
column at a row and the difference of the new and
old row. Then write the changed columns using the
analogous differences after the row writes. The support
of the changed rows and columns need only be known at
this time. Storing both factors explicitly costs
$O(a b_v)$. Leaf operations require no change to $E$.

Attach an accumulator to each request, initially its
own input column since $E$ starts at the identity.
Bisect the ordered list of branch and leaf operations
by number of operations. Recursively execute the left
half, add the effect of its changes to the accumulators
in the right half, and then execute the right half.
On reaching a single operation its requests have
exactly their required answers. At that point the
explicit table still holds all earlier writes and
is used and updated as described above. This claim
follows by induction since each change preceding a
request contributes at exactly the split separating
the two for the first time.

With changes $u_i v_i^\top$ from the left and fixed
input columns $w_j$ from the right, the contribution
matrix is
\[
                 [u_i]\bigl([v_i]^\top[w_j]\bigr)
\]
where brackets list columns. This is the dense
chronological multiplication argument of
Lemma~\ref{alg:time}, here with fixed test vectors in
place of row positions. More explicitly, if $d$ is
the sum of the numbers of changes and requests, an
empty product is skipped. Otherwise block the long
dimension $a$ in pieces of at most $d$ for the first
product and use row blocks of size at most $d$ for
the second. By Lemma~\ref{alg:mm} this costs
$\preceq(a+d)d^{5/4}$, including construction of the
panels and additions to the accumulators. The sum of
the $d$ at any recursion depth is $O(a\log(2+a))$
by \eqref{sm:mass}. Thus the total for this computation
is $\preceq a^{9/4}$, even including the logarithmic
depth and list traversals.

\paragraph{Total cost.}
To prepare the ordered list, visit the tree once in
the indicated order, enumerating child parts and their
sizes from the forest. Even a scan of the ambient $n$
slots per node or per child to extract a list and
construct its inverse index array costs $O(na)$ in
all. The input columns are filled by scanning $a$
coordinates per request, looking up individual fan
entries, prices and cross entries. Equality of prices
or of a price sum with zero is tested separately at
each entry. Thus preparing the columns and the rank-one
records costs $\widetilde O(na)$, including all
initializations. For the local work we have
\[
 \sum_v a_v b_v^{5/4}
       \le a^{5/4}\sum_v b_v,\qquad
 \sum_v b_v^{21/8}=O(a^{21/8}\log(2+a)).
\]
Each node needs at most one ordinary list on $i\le a_v$
pairs, with $i=O(b_v)$. This gives \eqref{sm:calls}.
All zero-reward ordinary lists can be made in total
$\widetilde O(a^2)$ by Lemma~\ref{ar:all}. The bounds
and the proof are unchanged for a forest, by taking
the ordered lists of the trees consecutively.
\end{proof}

\subsection{Weighted lists from one terminal motion}

We now supply the ordinary-pair lists required by
Lemma~\ref{sm:assemble}. The optimization call will
have a unique complete solution. The information used
here lies in its final prices and contact representation.

\begin{lemma}[Weighted ordinary list]\label{sm:walk}
Let $K_0$ be a neutral-free alternating table on $i$
ordinary pairs, let $f$ be a source and let positive
integer rewards $r_j$ be given. A covering list of
$O(i)$ sets of pairs can be found in
$\preceq i^{21/8}$ operations in addition to one
call to the optimization algorithm of
Corollary~\ref{sc:gauge} on $i$ pairs with costs $r_j$.
The tracking expense of that corollary is included
in the cost of the call. When $i=0$ return an empty list.
\end{lemma}

\begin{proof}
Run the optimization on the table
\[
                         \begin{pmatrix}
                              K_0&\id\\-\id&0
                          \end{pmatrix}
\]
with all axes of $K_0$ compulsory and the $i$ new pairs
optional. The compulsory axes have copies in the new
pairs in the original pair order. Expansion at the unit
contacts shows that using all the optional pairs is the
only completion. With notation from
Corollary~\ref{sc:gauge}, the final ordinary table in
the physical coordinates at this origin is
\[
              K_1=\eta_0 P_0^\top K_0 P_0,\qquad
              f_1=P_0^\top f .
\]
Here $\eta_0\ne0$ and $P_0$ is invertible and block
diagonal on pairs. In particular $K_1$ has no nonempty
regular set of pairs. For every old test $g$ put
$g_1=P_0^\top g$. For every fixed nonempty support
$Y$, the test with $f_1,g_1$ on $K_1$ is nonzero
exactly when the test with $f,g$ on $K_0$ is nonzero.
In fact congruence by $P_0$ gives a nonzero determinant
factor on $V(Y)$ and the scalar $\eta_0$ contributes
$\eta_0^{|Y|-1}$, since the source and test each
require one of the old axes.

Let $\sigma_j$ be the final signed fees and put
$\ell(Y)=2\sum_{j\in Y}\sigma_j$, in physical price
units. The strict comparison in
Corollary~\ref{sc:gauge} says
\[
            r(Y)>r(Y')\quad\Longrightarrow\quad
                           \ell(Y)<\ell(Y').
\]
Consequently for every test it suffices to find some
passing choice at minimum $\ell$, even if equal rewards
have been distinguished by the fees.

Obtain all join entries from the returned bases and $K_1$
by Lemma~\ref{alg:fans} if they were not retained.
This costs $\preceq i^{9/4}$, including the cross blocks
between the current top parts. The one-source procedure
will itself return the updated join entries.
Adjoin a singleton with row $f_1^\top$ on $K_1$, and
a second, inert singleton with zero row. There is no
direct contact between them. Only the first price is
to be lowered. The old forest on the pairs remains
valid. To install the row at the top, evaluate it on
the current basis of the pairs and leave the old
cross contacts unchanged. For instance, apply the
two-by-two leaf maps and the successive fans to a
single external row from the leaves up. Each fan
takes a linear scan of its own support by
\eqref{sc:fan}. This costs $O((1+i)^2)$ over the
forest. Give the singleton an initial even price
$-t_0$ at least the maximum absolute value of the
top prices on the pairs, taking twice this maximum.
We may give the inert singleton the same price.
These choices make every new contact permissible.
Put $Q$ equal to the largest absolute initial top
price including singletons and
$B=\sum_j |2\sigma_j|$. Lower the source price by
\[
                   t-t_0=B+Q+|t_0|+2 .
\]
Rounding the duration up to an even integer is harmless.
All these parameters are obtained by scalar scans.

This motion is legal for its whole duration. There
is one active singleton and no partner with a contact.
By Theorem~\ref{alg:fastmove} it costs
$\preceq i^{5/2}$ regardless of duration. Use an
unsealed forest with no clipping requirement on these
branches. We restate the consequence of
Lemma~\ref{alg:gauge} that we need. If there is a
passing choice for $g_1$, let $\rho$ be its minimum
$\ell$ and express the test in the final top basis,
writing $\bar g$ for its entries on the pair axes.
Then
\begin{equation}\label{sm:tight}
             \rho=\min_{j:\bar g_j\ne0}(t+q_j).
\end{equation}
Here $q$ denotes the final price in that basis. The
test has zero direct entry at the source.

For this one test, give the inert singleton the row
$-g_1^\top$ in the physical coordinates and price
$t-\rho$. This is a way to interpret the final forest
and requires no changes during motion. Equation
\eqref{sm:tight} says all these new contacts have
nonnegative price sum. The two singleton prices sum
to $-\rho$. By Lemma~\ref{sc:star}, using only the
zero-sum entries on the final table, a nonzero scalar
is equivalent to a nonzero physical test on precisely
that real support with $\ell(Y)=\rho$. In particular
at least one choice passes in this table. Equivalently
one may restrict $\bar g$ to the axes at price $\rho-t$
and test the equality responses. All arguments here
are for arbitrary $g$. The algorithm does not enumerate
tests or compute their separate minima.

It remains to construct a single list that works for
all such restricted tests at once. The paired part of
the final forest has no neutral since $K_1$ has no
nonempty regular pair support. Thus every nonempty
input to any positive component has zero scalar by
Lemma~\ref{sc:neutral}. On this whole forest use the
zero-reward calculation of Lemma~\ref{sm:assemble},
in ambient size $O(i)$. It gives full bases of genuine
arms with the actual sets of pairs producing them.
At the root keep the zero-sum contacts between these
components and the zero-sum row from the moving source,
and change to the computed bases. This needs only
a constant number of square matrix products of order
$O(i)$ with the block diagonal basis matrices, costing
$\preceq i^{9/4}$. The equality table on the child
stars is neutral-free. Indeed any regular choice of
labels with no singleton would give a nonempty neutral
by substituting the genuine responses.

Apply Lemma~\ref{sm:core} at this root with the moving
source as fixed row and rewards zero. Its proof only
requires the ordinary flag and the simultaneous
cofactors. Thus it uses no further weighted call.
The resulting chosen label sets with their genuine
child supports are the desired list. To check this,
suppose \eqref{sm:tight} holds for a test. The equality
test just constructed passes for some physical choice.
Express the corresponding child arms in the computed
bases. By multilinearity at least one choice of labels
passes on the root table for this restricted test,
transformed to those bases. It uses some label because
the direct test at the source is zero. The basis of
Lemma~\ref{sm:core} supplies a listed choice passing
the same test. Replacing its child labels by their
actual responses multiplies the scalar by a product
of nonzero factors. The equality assertion therefore
gives a physical support of cost $\rho$, as required.

These are sets of toggled optional pairs at the final
origin. The congruence from $K_0$ to $K_1$ was on
exactly those pair indices, so the same sets are used
for the original test. The strict fee comparison proves
\eqref{sm:row} on $K_0$. The list contains $O(i)$ entries.
Recover all its supports by copying at most one selected
support per child of each entry, in total $O(i^2)$
operations. Both zero-reward computations cost
$\preceq i^{21/8}$, including the reconstruction of
directions on the root table. When using the list for
Lemma~\ref{sm:core} in the original problem, compute
the directions again by Lemma~\ref{sm:batch} there, on
the original matrix. This last computation is already
included in that lemma's cost. The passage through
motion has therefore selected the supports needed for
the original thresholds without assuming any equality
between the terminal and original cofactor vectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sm:small}]
Use Lemma~\ref{sm:assemble} in the weighted mode, with
the lists of Lemma~\ref{sm:walk}. Every local reward
is the number of pairs in a nonempty real support,
between one and $a$. The additional work in
Lemma~\ref{sm:walk} sums to $\preceq a^{21/8}$ by the
bounds $i=O(b_v)$ and \eqref{sm:mass}. The delegated
optimization calls have exactly the bounds in
\eqref{sm:calls}. This proves \eqref{sm:threshold}
and \eqref{sm:bound}.

At a root sort the distinct positive rewards of the
selected directions and replace their values by their
ranks, starting with rank one at the smallest value.
This rank is at most the original value. For any
selected support $Y$, a strict superset has strictly
larger reward and hence its direction lies in the span
of selected directions of strictly larger rank, by
\eqref{sm:threshold}. This holds also for a zero response.
The designated supports produce exactly the selected
directions up to nonzero multiples. This proves
\eqref{ar:tri} with the claimed height bound and no
gaps. Repeated heights need no tie breaking. The sorting
and rank assignment take $\widetilde O(a)$ time.
\end{proof}

\subsection{Changing the contact table at the root}

\begin{corollary}\label{sm:contact}
At a root of dimension at most $n$ choose disjoint
exposed stars of sizes at most $h$, where $1\le h\le n$.
Suppose the
cross entries are available in the physical top
coordinates, or in supplied bases with their local
coordinate matrices. For $n\ge2$ write
$\alpha=\log_n h$. Constructing the realized flags of
the chosen stars and putting their contacts, including
contacts to all other axes, in these coordinates costs
\begin{equation}\label{sm:all}
           \preceq n h^{13/8} + c n h^{3/2}
                                + n^{2+\alpha^2/4}
\end{equation}
with $c$ as in Theorem~\ref{sm:small} for calls on
at most $h$ pairs. One may apply the tied tier
expansion of Lemma~\ref{ar:chain} in this bound.
\end{corollary}

\begin{proof}
Sum \eqref{sm:bound} over $a\le h$ with $\sum a\le n$.
The term $na$ contributes at most $n^2$. For an
already represented star, if needed first invert its
old coordinate matrix and compose with its new one,
at cost $\preceq a^{9/4}$ by Lemma~\ref{alg:mm}.
Use the equality contact table as fixed at the root
before changing arm bases. Apply the changes to its
columns, then its rows, using the matrices in the
appropriate orientation. With $a=n^x$,
\eqref{eq:U} gives
\[
         U(1,x,x)=1+x+x^2/4 .
\]
Thus each product with $n$ external positions costs
$\preceq n a\, n^{\alpha^2/4}$, uniformly over the
sizes. A scan can gather and replace each panel, with
$O(na)$ accesses per star. Summing proves
\eqref{sm:all}. The new table after the tier expansion
has $O(n)$ axes since there is one pair per arm.
Writing each entry from the contact table and the
adjacency rule in \eqref{ar:tiers} costs $O(n^2)$
altogether. Each prefix used at a star has length
at most its chosen real support size, by the height
bound in Theorem~\ref{sm:small}.
\end{proof}

\section{Maintaining the physical table in the upper band}
\label{sec:large}

We give an aggregate bound for changes at the large branches.
Here and in the next two sections a \emph{marked} leaf at a
pivot means a real pair flipped in that pivot. A marked branch
contains such a leaf. These terms refer to a single pivot, even
though the integers in \eqref{sc:mark} persist between pivots.
Use clipped fans throughout. Store the entire alternating table
in the current top bases, including self blocks, and the prices
and fans of the forest. The efficient representation for finding
the pivot will be added in Section~\ref{sec:online}.

\begin{proposition}\label{lg:maintain}
Consider an upper epoch starting with large depth $H_{>,0}$.
Suppose there is no neutral before each tight pivot. Reprice
just the flipped pairs, with the increases of Lemma~\ref{alg:reprice}.
If $r$ pivots use a total of $k_*$ real pairs and $t_*$ singletons
and the intervening common moves have total physical duration
$B$, the total cost for the physical table is
\begin{equation}\label{lg:cost}
   \preceq n^2(1+r+H_{>,0}+B)+n^{3/2}(k_*+t_*).
\end{equation}
The bound includes the common movements and all external
actions. It excludes finding the tight sets and the dense
operations at the epoch boundaries.
\end{proposition}

All comparisons and traversals below are on explicit data. The
auxiliary terms of exterior products, test functionals certifying
their existence and accounting functions in the proof are used
only in the analysis.

\subsection{Simultaneous control of the marked branches}

Fix one pivot using $k$ real pairs $D$ and $t$ singletons.
Distinguish the forests before the pivot, immediately after
repair of the pivot, and after repricing. We call the middle
one the \emph{old} forest of the repricing and the last one
the \emph{new} forest. At any branch the loss of a nonzero
term of an exterior calculation is the sum of the decreases
in total price at contractions, fans and ascents, as in
Lemma~\ref{sc:star}.

\begin{lemma}\label{lg:together}
In the new forest one can take expansion terms using exactly
$D$ on the real pairs, with nonempty exposure at every marked
positive branch and with total loss at most the sum of the fee
increases. In the old forest and the forest before the pivot
the analogous assertion holds with zero loss.
\end{lemma}

\begin{proof}
Before the pivot use any nonzero term of the tight response,
expanding from nonzero intermediate coefficients downwards.
All branch losses vanish and nonempty inputs cannot give
a nonzero scalar by Lemma~\ref{sc:neutral}.

Work inside an old top component $C$ with $D_C=D\cap C$
nonempty. For a leaf there is no branch to control. For a
positive branch the functional reading the scalar before the
pivot takes value one on the empty input and vanishes on every
other equality response. Transport it to the old star by the
inverse of the score-preserving isomorphism in
\eqref{sc:comparison}. It is nonzero on the response to $D_C$
and zero on all other responses, by symmetric difference.
In particular it vanishes on the old empty response, so it is
an arm test. It is supported in a single price by preservation
of score. Clipping leaves the equality responses unchanged.

Use this test and the hub readout as two outside axes with
zero mutual entry. Take the negatives of their read prices as
their prices, of sum $\beta$. The contacts are admissible.
Regard both rows as fixed in the physical coordinates of $C$.
For $T\subseteq D_C$ let $p(T)$ be the physical Pfaffian
with these two tests and $T$, and $c(T)$ the old sum of
physical fees. By the preceding separation and the equality
rule,
\begin{align}
  p(D_C)&\ne0,\qquad c(D_C)+\beta=0,\notag\\
  T\subsetneq D_C,\quad p(T)&\ne0
              \quad\Longrightarrow\quad c(T)+\beta>0 .
                 \label{lg:separate}
\end{align}
Indeed at equality the contraction with the two rows reads
exactly the transported functional up to sign. Both rows remain
admissible in the new forest by Lemma~\ref{alg:reprice}.

Expand $p(D_C)$ in that forest. For a marked branch $A$ let
the event at $A$ be empty exposure. Prescribe any nonempty
family of these events. At each prescribed $A$ let $U_A$ be
its marks outside its maximal proper prescribed descendants,
and let $T$ be the marks outside all prescribed branches. The
sum with those events imposed is, up to a fixed ordering sign,
\begin{equation}\label{lg:factor}
                    p(T)\prod_A\Pf K[V(U_A)] ,
\end{equation}
using the physical matrix after the pivot. To see this, take
the innermost prescribed scalar first. In the calculation above
it the whole input to this subtree is now empty. Its scalar is
the unrestricted principal Pfaffian on the chosen pairs there,
by the physical contraction identity. Repeating from the bottom
proves the formula, including empty factors.

If all the internal factors are nonzero, each $U_A$ was a
regular real exchange already before the increases. Thus
$c(U_A)\ge0$. But $T\subsetneq D_C$ and
$c(T)+\beta=-\sum_A c(U_A)\le0$, forcing $p(T)=0$ by
\eqref{lg:separate}. All nonempty prescribed families therefore
have sum zero. Inclusion and exclusion over the field gives
sum $p(D_C)\ne0$ for the terms avoiding every event. Choose
one nonzero term. Its loss, including the last tests, is the
fee increase on $D_C$, by telescoping. Use the same proof with
increase zero for the old forest. The separate top components
are disjoint, and repricing does not join them to each other.
\end{proof}

\subsection{Applying an interval of fans}

On an upward chain of branches add the distance $t$ already
traversed on this chain to all prices. Only the hub moves in
these shifted coordinates. For branch $i$ with base hub
price $q_i$ and length $l_i$ it traverses the interval
\[
                       I_i=[q_i+t,q_i+t+2l_i].
\]
A coordinate entering the chain has a fixed shifted price
until used as a hub. Start a new copy of the label each time
it has been the hub, as in Lemma~\ref{tl:chain}. The fan
targets lie within $I_i$ by clipping. Write $D_0$ for the
maximum number of these intervals containing any one point.

\begin{lemma}\label{lg:overlap}
On any consecutive piece of a marked chain,
\[
                   D_0=O(1+j+e),
\]
where $j$ counts joins receiving marks from two or more
children, and $e$ is the loss there and on the rest of this
piece of the term in Lemma~\ref{lg:together}.
\end{lemma}

\begin{proof}
Discard the first branch, the $j$ branching joins and the
ascents with loss at least two. There are $O(1+j+e)$ discards.
By nonempty exposure and \eqref{sc:loss} each remaining ascent
carries exactly two indices, one the hub. On consecutive
remaining ascents the side children are empty, so we can follow
the two indices. A change of label at a fan can only jump down
in shifted price, by an amount charged to the loss. Apply the
running-maximum argument of Lemma~\ref{tl:chain} on each such
run. At most $e$ traversals in all start strictly below a
previous maximum, since each reduces the accumulated deficit
by at least one. Within a run the two remaining lists have
disjoint interiors separately, hence multiplicity at most
four including endpoints. The number of runs plus all discards
gives the bound. It uses no losses or joins outside this piece.
\end{proof}

\begin{lemma}\label{lg:apply}
Consider $h=\widetilde O(\sqrt n)$ such fans on $a\le n$ axes,
in either direction. They can be applied on $m\le n$ rows with
the following bounds.
\begin{enumerate}[label=(\roman*)]
\item For $a\ge c\sqrt n$ with fixed $c>0$, the cost on the
full table is $\preceq na+n^{3/2}D_0$.
\item If $D_0=O(1+p)$, the cost on $m$ specified rows is
$\preceq nm+n^{3/2}p$, given the nonzero coefficients and
their target copies.
\end{enumerate}
\end{lemma}

\begin{proof}
Omit an empty set of rows. In the chronological order, the
value at a hub just before use is the value at its preceding
use on that label, or the initial value, plus all contributions
since. The target copy for these additions is the copy now
ending. There are at most $D_0$ such contributions. In reverse
order use the copy on the other side and reverse the signs.
This gives $O(mh(1+D_0))$ work, or simply $O(mh^2+mh)$ by
testing all preceding hubs. To apply the resulting columns of
values to the targets, sort copies by price, retaining zeros
for times at which a copy is absent. Sum the changes to the
same label at the end. There are at most $a+h$ copies.

Partition consecutive targets into blocks of length $z$.
For each block group the intervals meeting it in batches of
$d$ and pad the last batch. The number of products with
dimensions $m,d,z$ is at most
\begin{equation}\label{lg:blocks}
 O\left(\left\lceil\frac{a+h}{z}\right\rceil
              (1+D_0/d)+h/d\right).
\end{equation}
At most $D_0$ intervals span a whole block and each interval
can meet only two other blocks at its ends. One can list
these incidences by binary searches for the ends and a loop
over the intervening blocks. For $1\le z\le m$ and
$d\le\sqrt z$ each product costs $\preceq mz$ by cutting rows
into strips of length $z$ and using Lemma~\ref{alg:mm}(i).
Filling the arrays and accumulating the answers fit that bound.

For (i) take $m=n$, $d=\max\{1,\lfloor a/\sqrt n\rfloor\}$
and $z=d^2$. The product cost from \eqref{lg:blocks} is
$\preceq na+n^{3/2}D_0$, since $h=\widetilde O(\sqrt n)$
and $z h/d=\widetilde O(a)$. Use the first bound for hub
values. Even a scan of $ah$ coefficients fits.
For (ii) with $m\ge\sqrt n$ use
$d=\lfloor m/\sqrt n\rfloor$ and $z=d^2$.
Here $mzh/d=\widetilde O(m^2)$ and
$m(a+h)D_0/d\preceq n^{3/2}(1+p)$. Use the second bound for
hub values. When $m<\sqrt n$ use the list of nonzero
coefficients directly. There are at most $(a+h)D_0$ by the
copy count. The cost is then $\preceq nm+n^{3/2}p$ as well.
Neither the loss nor $p$ has to be computed.
\end{proof}

\subsection{The pivot and the small subtrees}

Within each of the size bands $[A,4A/3)$, starting at $M$ and
multiplying the boundary by $4/3$, take the large branches.
Only sizes strictly greater than $M$ qualify, even in the
first band. They form disjoint chains. Indeed two children in the same
band cannot fit in their parent there. The sum of the sizes
of chain heads is $O(n\log(2+n))$ over all bands. Empty bands
are harmless. Exact comparisons use integer powers of $4$ and
$3$ obtained by successive multiplications. The branch count
bound of Lemma~\ref{sc:depth} applies even if the small subtrees
have arbitrarily long branches.

For the current pivot undo only marked large fans from the top
down. On a chain these form an outer segment. Use
Lemmas~\ref{lg:overlap} and~\ref{lg:apply}(i). The sum of
branching counts over the marked segments is at most $k-1$
for $k>0$, by contracting unary paths in the tree on the marks.
The terms before the pivot have loss zero. The constant per
nonempty segment costs $O(na)$ for head size $a$. Thus the
total cost is $\preceq n^2+n^{3/2}k$. The unmarked subtrees
can stay in their exit bases, since they are disjoint from
the pivot axes. Treat the maximal small components on the
marked paths by Corollary~\ref{tl:both}. Its hypotheses follow
from Lemmas~\ref{sc:neutral} and~\ref{tl:active}. Its total
charge here is $\preceq n^{3/2} k$ since each has size at most
$M$. In particular the small components need only supply their
repaired exits, with the self blocks and the external actions.

Here is the order of calculations for the common physical
pivot. Undo the indicated large and small changes, including
the leaf bases on the chosen pairs. Prepare the requisite
pre-pivot columns and perform the physical pivot once with
width $2k+t$. Include all self blocks. For the new hub choices
use \eqref{sc:border} on the marked branches. Its unknowns on
the real axes have support within the $2k$ endpoints. By
Lemma~\ref{alg:kernels} and Lemma~\ref{alg:mm}(iii), solving
all these equations and forming the required products, together
with the pivot, costs
\begin{equation}\label{lg:pivot}
          \preceq n^2+n^{3/2}(k+t),
\end{equation}
since $n k^{5/4}\le n^{3/2}k$ for $1\le k\le n$.
With $k=0$ no such equations are needed. Using an intact
subtree basis throughout amounts to a change of coordinates
on the untouched complement of the pivot. It transforms the
right-hand forms and cross products accordingly. Obtain the
old and new readouts by the direct depth bound of
Lemma~\ref{alg:fans}, $\widetilde O(n^2)$ here. Clip in
children-first order as in Lemma~\ref{tl:clip}. Since each
ancestor form can be updated only on the fan's own axes, the
same direct depth estimate applies to clipping.

Keep the physical readouts of the marked large branches of
the resulting old forest as $O(n)$ extra rows. Leave the
marked large fans unapplied. On the small components restore
the bases and reprice as in Corollary~\ref{tl:both}, transforming
the extra rows too. We now have the table for processing the
marked large branches from the bottom up, each with its fixed
source readout. The internal motions at these branches will
be the actual unit steps of Lemma~\ref{alg:reprice}.

\subsection{Charges for unit motion and opening}

For $\varphi_1(x)=x$, $\varphi_2(x)=x^2$ and
$\varphi_3(x)=x\log_2(2x)$ put
\[
              P_i=\sum_{|C|>M} l_C\varphi_i(|C|).
\]
These sums have no contributions from the lengths in a small
component. At a unit of repricing an old large $C$, let $G$
run through the lengthening positive branches, including new
ones, and let $F$ run through shortening branches. A pair
moving alone is omitted from both lists. Count a skipped
unchanged $C$ as growing by itself for its old length. The
decrease of $P_i$ over a complete repricing is the sum of
\begin{equation}\label{lg:release}
 \Delta_i=\varphi_i(|C|)-\sum_{|G|>M}\varphi_i(|G|)
                         +\sum_{|F|>M}\varphi_i(|F|)\ \ge0 .
\end{equation}
Indeed the first terms remove the old lengths and the other
two count the changes during construction. A small old component
cannot create a large branch. Nonnegativity follows by disjointness
and superadditivity. In an ordinary unit of common movement
$P_i$ increases by at most $\varphi_i(n)$, for the same reason,
and the pivot itself does not change it. Initially
$P_i\le H_{>,0}\varphi_i(n)$ by summing over axes. Hence
\begin{equation}\label{lg:budget}
               \sum\Delta_i\le (H_{>,0}+B)\varphi_i(n).
\end{equation}

We record three uses of these decreases.
\begin{itemize}
\item Opening $F$ when its length vanishes can be charged
$O(n|F|)$ to $n\Delta_1$. Even a small $F$ is disjoint from
the large growing groups and is covered by the difference of
the first two terms. Lone pairs changing basis are covered too.
\item Growth with $|G|\le2|C|/3$ can be charged $O(n|G|)$
to $n\Delta_3$. For a counted $G$ each axis contributes the
difference $\log_2(|C|/|G|)\ge\log_2(3/2)$, and an omitted
$G$ has the entire first contribution available.
\item All ordered pairs of axes in $C$ outside the squares
of the same large growing groups are counted by $\Delta_2$.
This includes the pairs together in a shortening group.
\end{itemize}

Consider one such unit starting with parts $B_i$ of sizes
$a_i$ and $a=\sum a_i=|C|$. Given the contacts between these
parts and the source row, the work apart from openings and the
action on outside rows is
\begin{equation}\label{lg:scan}
            \widetilde O\left(a+\sum_{i\ne j}a_i a_j\right).
\end{equation}
Indeed Lemma~\ref{alg:move} gives this bound by using a
largest $B_i$ as the distinguished part. The cross sum is
at least $a(a-\max_i a_i)$. At new joins retain the contacts
between children in their bases just before the fan. Update
the remaining cross entries and the source using the final
disjoint fans of this step. Each updated column is a combination
of at most two old ones. A further correction on a surviving
branch has the same hub. After shortening, clip the exposed
fan by dropping entries whose new upper bound is exceeded.
These are operations with that same hub, hence also fit
\eqref{lg:scan}. No self block is needed during the scan.

When a branch opens, recover the child contacts saved at its
formation. The children were untouched while the branch was
present. For a branch already present at the start, its full
self block in the starting basis is available. Undo the initial
fan there to recover the child blocks, carrying forward an
intact self block for any child that could open in turn.
Additional corrections of the same fan are recorded separately,
so do not require rewriting these self blocks. On the current
outside contacts undo the current fan. All this fits the
$O(n|F|)$ opening charge.

The linear terms in \eqref{lg:scan} sum to at most $nH_>$
per pivot, using the old large depth. For the cross terms fix
two axes in distinct starting parts of a unit. Unless they
enter the same large growing group, pay by $\Delta_2$. If
they do enter one, they stay together until a shortening step
involving both, since the forest of a repaired child passes
intact to its parent. Before the next cross charge on this
ordered pair use such a shortening step to pay the preceding
charge. Such a step is available also if several intervening
branches must first open. Allow the last unpaid occurrence
once per pivot. By \eqref{lg:budget}, all these scans,
openings and charges for the smaller growing groups cost
$\preceq n^2(1+r+H_{>,0}+B)$.

\subsection{Supplying the rows at the right time}

Applying every unit to all waiting rows would multiply the
large-depth allowance by the number of pivots. We describe
how to supply the inputs assumed in \eqref{lg:scan}.

Process marked large chains in increasing size bands. Fix
such a chain $C_1\subsetneq\cdots\subsetneq C_q$ in a band
$[A,4A/3)$, let $a=|C_q|$, and put $k_q=|D\cap C_q|$.
During this chain call a growing group \emph{wide} if it has
more than $2A/3$ axes. Other growing groups have already
been paid by $\Delta_3$. Two wide groups must intersect, so
at any one time there is at most one growing, and surviving
wide branches are nested. Some may have size at most $M$ in
the first band. Their size is still $\Omega(\sqrt n)$.

\begin{lemma}\label{lg:unmarked}
The number of units growing an unmarked wide group on this
chain is $O(k_q)$.
\end{lemma}
\begin{proof}
Fix a mark $z$ in $C_1$. Consider repricing through the end of
$C_q$, before any higher old branch. For every real axis $x$
in $C_q$ outside the pair $z$, apply \eqref{tl:units} to
its leaf and $z$. The total on the right is $O(k_q)$. Restrict
the sum of nonnegative terms on the left to this chain.
Whenever $x$ belongs to an unmarked wide growing group, the
current $C_i$ contains both leaves, and the summand is one.
Each such unit accounts for more than $2A/3$ axes, while
$a<4A/3$. Summing over $x$ proves the lemma.
\end{proof}

Consider a consecutive interval of the computation along this
chain. Children joining at a later step may be placed in their
own input bases from the start, untouched until their turn.
After solving the interval internally we want the map from its
input bases to its output bases on $m$ further rows. Compare
the endpoint forests by branch identities, ending an identity
on opening even if the support is immediately reused.
\begin{enumerate}
\item Undo, from the top, the initial fans of branches which
opened in this interval. This is the opening charge.
\item For initial branches which survived but were exposed
and changed, apply the difference between the old and new
fans. Such branches have fixed hubs and are disjoint, since
no descendant of a survivor was exposed. Combine all leaf
changes as well. These differences cost $O(ma)$.
\item Apply from the bottom the fans formed in the interval
and still present at the end. Pay for the nonwide ones first
by their formation charge. The remaining wide ones form
one chain. Apply Lemma~\ref{lg:apply} there.
\end{enumerate}
This comparison suffices since an exit basis is the product of
its surviving factors in tree order. A temporary branch absent
at both endpoints contributes no factor. A child exposed by
an opening can occur in the second step even if a new ancestor
was later formed over it.

The length of the last chain of fans at \emph{any} interval
endpoint is at most $\sum_{i=1}^q l_{C_i}$. In fact each
new wide branch has a distinct first unit of growth, since
only one wide group can grow in a unit. Each such unit spends
one unit of an old length on this chain. The sum is at most
the old large depth, so Lemma~\ref{lg:apply} applies even
when some of the new wide branches will later open.

Bound the overlap of this chain by $O(1+p)$ as follows. Use the actual intervals at the end of this computation
interval. Look forward in the proof to the end of the \emph{whole}
repricing.
\begin{itemize}
\item Charge one to $p$ for each of the new wide branches
that will open. Its opening pays $O(n^{3/2})$ since its size
is $\Omega(\sqrt n)$.
\item Charge one per unmarked new wide branch still present.
Lemma~\ref{lg:unmarked} bounds these by counting formation units.
\item Among the survivors at most the outermost one can have
its length or fan subsequently altered, since every other one
has a surviving ancestor. Allow this one in the constant.
\end{itemize}
The remaining marked survivors form a consecutive chain in the
final forest. Between two of them any intervening branch was
formed after the inner and before the outer one. It was wide,
marked and unable to open under that surviving outer branch.
The shifted prices on this chain differ from those used at
the interval endpoint only by a common translation. Apply
Lemma~\ref{lg:overlap}, adding to $p$ the branching count and
loss of just this chain.

In a disjoint family of computation intervals each formation
is used once at most, including over the different old chains.
Thus, apart from charges to openings, the total of the $p$'s
is $O(k\log(2+n))$ per pivot. Indeed $\sum k_q$ has this bound
by the bands, there are at most $k-1$ branching joins for
$k>0$, and Lemma~\ref{lg:together} bounds the total loss by
$8k$. No future event is queried in computing a product.

\paragraph{The recursion.}
At the start of the chain, its smaller-band descendants have
already been processed in the full table. For $C_1$ start
with the axes of all its children. At step $i>1$ add the side
axes in $C_i\setminus C_{i-1}$ to the forest just returned.
The row $f_{C_i}$ is first used at this step. Bisect the
sequence of steps. Solve the lower half recursively, then
take as the $m$ rows all side axes and first-used source forms
entering in the upper half. Apply the endpoint comparison of
the lower half to these rows on the axes of the lower half.
Now solve the upper half. A one-step call performs the actual
unit scans. Contacts of two side axes not yet used have not
changed, and the induction supplies all contacts to parts
already present. The first half needs no row first used in
the second, so all maps have been determined when applied.
At return keep the contacts between the current top parts.

At any recursion depth $\sum m=O(a)$ on this chain. Over all
chains $\sum a=O(n\log(2+n))$. Lemma~\ref{lg:apply}(ii)
therefore costs $\preceq n^2+n^{3/2}k$ per depth, in addition
to the opening and formation charges. The disjoint computation
intervals at this depth justify the preceding bound on $p$.
To prepare their lists, record changed prices, fans, births and
openings by visiting the affected axes at each unit. This costs
$O(\sum_{|C|>M}|C|l_C)=O(nH_>)$ entries per pivot. Compare birth
and opening positions against the endpoints and use the last
coefficient list recorded for each changed fan. Changes on a
survivor can be accumulated at its fixed hub. A scan of the
interval's own records plus $O(n)$ per interval suffices,
with logarithms for sorting copies. In particular no repeated
dense enumeration of zeros is required when $m$ is small.
There are $O(n)$ intervals at a depth and logarithmically
many depths.

Finally, for the entire chain replay the same comparison on
the saved input. For this purpose keep just the rows and
columns touching the chain head and the corresponding panel
of test entries, at a cost of $O(na)$ writes per chain.
Use both sides on the alternating matrix, one
side on test rows, and Lemma~\ref{lg:apply}(i) for the wide
fans. The fixed charge now is $\preceq na$ per chain,
including both self and outside blocks and the constant of
the overlap bound. Treat these replays as one extra depth.
This produces exactly the entry data for subsequent bands.

\begin{proof}[Conclusion of Proposition~\ref{lg:maintain}]
The last recursion, \eqref{lg:pivot} and the local and chain
calculations charge $\preceq n^2+n^{3/2}(k+t)$ per pivot,
plus the decreases in \eqref{lg:release} used a polylogarithmic
number of times. Their sum is bounded by \eqref{lg:budget}.
A unit of common movement is a scan with disjoint updates,
including any openings and clipping, in
$\widetilde O(n^2)$ time by Lemma~\ref{alg:width}. Equivalently
one may use the sites separately as in Lemma~\ref{sc:individual}.
The large depth grows by at most the physical duration on any
path, and does not increase under repricing by
Lemma~\ref{alg:reprice}. This verifies the hypotheses of
Lemma~\ref{sc:depth} used throughout and proves \eqref{lg:cost}.
\end{proof}

We will use one consequence of this accounting. During a
repricing, a branch without a mark can lose its identity only
by opening, or by a change of the basis of a single leaf.
The total of $n$ times the sizes of such losses due to units
at large old branches is covered by $n\sum\Delta_1$. In a
common movement the corresponding cost, including changes
on the exposed parts, is $O(n^2)$ per unit. Inside a marked
maximal small subtree we will count losses of unmarked
branches by \eqref{tl:units}, as in the proof of
Proposition~\ref{tl:small}.

\section{How much work can one inherited arm require?}
\label{sec:flags}

Theorem~\ref{ar:heavy} gives a fast operation at a single
join. Applying that operation separately to every external
row at every ancestor would be costly. Here we identify
which additions can be grouped, and prove that repeated
additions to the same inherited arm force the use of real
pairs. The implication holds for the \emph{actual} support
of a tight change, even if it does not use the inherited
arm in question.

In this section we work at a position without a neutral.
All flags used in the forest have distinct priorities and
span the entire arm space. At a branch choose a largest
child $H$ with hub $h$ and arms $u_1,\ldots,u_m$ in order
of decreasing priority. Other children are called side
children. Put $b=1+$ the number of side axes. The homogeneous
source $f$ at the bottom of the branch has price $\alpha$,
meaning that the coordinates it reads have that price.
The price of a coordinate $x$ will be denoted by $q_x$.
First work before deleting the parent hub.

\subsection{A polynomial measure of the number of side children}

Give the arm $v_{ij}$ of each side child $i$ a separate
indeterminate $x_{ij}$. A side choice $Y$ uses at most one
arm with its hub in each child. Write $x^Y$ for the product
of the variables used. For a list $I$ of test or large-child
axes write
\[
        [I]=\sum_Y x^Y\Pf K[I,V(Y)] ,
\]
where the indices in the Pfaffian are concatenated, with
the axes of $I$ first. The contacts are the equality contacts,
and blocks within children are zero. Use a test row $e$ and
source $f$, with zero direct contact to each other. Take both
rows in the indicated orientation, so $[e,u_i](0)=e(u_i)$.
Write $\nu$ for the least total degree of a nonzero monomial
and set $\nu(0)=+\infty$. The degree counts used side children
even when a child has many tiers.

\begin{lemma}\label{fl:identity}
With
\[
 F=[f,h],\quad P_i=[f,u_i],\quad
 G_e=[e,h],\quad Q_{ei}=[e,u_i],
\]
one has
\begin{equation}\label{fl:four}
               A_{ei}:=[f,h,e,u_i]=FQ_{ei}-P_iG_e .
\end{equation}
The coefficient of $x^Y$ in $A_{ei}$ tests by $e$ the
response using $h,u_i$ and $Y$, up to a fixed sign.
$G_e$ does not involve any $e(u_i)$. If there is an
inherited slot, $F\ne0$.
\end{lemma}

\begin{proof}
In the side table put one pair per child, with columns its
hub and $\sum_j x_{ij}v_{ij}$, adding one to their mutual
entry. Expanding in the added entries gives the polynomials
above by multilinearity, since omitting two adjacent positions
has positive sign. With no tests, the Pfaffian is identically
one. Every nonconstant coefficient vanishes by
Lemma~\ref{sc:neutral}. Schur-eliminating the side table over
the rational function field therefore gives exactly $[i,j]$
as the entry between two remaining indices. Also $[h,u_i]=0$
by the same absence of neutrals. Expansion on the four remaining
indices gives \eqref{fl:four}. The coefficient interpretation
follows from \eqref{eq:pf-test} by exchanging the middle axes
and choosing the test sign. The formula for $G_e$ uses only
the hub and side entries of $e$. Finally the coordinate at
$u_i$ of a response is zero unless this arm was used, and
when used it is, up to sign, the cofactor with $u_i$ removed.
These cofactors are the coefficients of $F$. An inherited
output has a nonzero $u_i$ coordinate in the response span,
proving the last assertion.
\end{proof}

Use the priority intervals from Lemma~\ref{ar:ends} before
any change to addressing by price. Write $W_{<i},W_{\le i}$
as in Lemma~\ref{ar:profiles}. An active slot is one with
a necessary nonzero correction in \eqref{ar:update}.
Assume there is at least one and put $r=\nu F$.

\begin{lemma}\label{fl:rank}
For an active slot $i$ the integer
\begin{equation}\label{fl:d}
        d_i=r-\nu P_i=\min_{e\perp W_{<i}}\nu G_e
                           \quad\text{lies in }[0,r].
\end{equation}
It is nondecreasing in priority order and increases strictly
between successive correction intervals. If $d_i=0$ the
slot has price $q_h$. If $d_i=r$ it has price $\alpha$.
\end{lemma}

\begin{proof}
For $e\perp W_{<i}$ change just $e(u_i)$ to kill $z_i$,
writing $\bar e$ for the new test. It now annihilates all
responses with $h,u_i$ by Lemma~\ref{ar:profiles}, so
$P_iG_e=FQ_{\bar e i}$. Since the correction
$\lambda_i r_i$ is necessary, choose the original test with
$e(r_i)\ne0$. Then $\bar e(u_i)=-\lambda_i e(r_i)\ne0$.
Thus $Q_{\bar e i}$ has valuation zero. In particular $P_i$
is nonzero. The valuation of a product of nonzero polynomials
is the sum, since the product of their first homogeneous
parts is nonzero. This proves \eqref{fl:d}, using the equality
for this test and the inequality for every other test.
The minimizing test can be chosen at the price of $u_i$
because $r_i$ has that price and the earlier span is graded.
If $d_i=0$ then $G_e(0)=e(h)\ne0$, giving the first price
assertion. If $d_i=r$ then $P_i(0)=f(u_i)\ne0$, giving
the second one.

The earlier spans are nested, giving monotonicity. If the
last active $i$ of one interval and the first active $j$ of
the next have equal values, use a test killing $W_{\le j}$
with $\nu G_e=d_j$, as just constructed. Then $A_{ei}=0$,
hence $\nu Q_{ei}=\nu P_i+d_j-r=0$. This says $e(u_i)\ne0$,
contrary to \eqref{ar:apart}.
\end{proof}

\subsection{Which changes can be frequent?}

If the first interval has price $q_h$, address it by that
price. If the last has price $\alpha$, address it by that
price, omitting any interval already removed. A price selector
can include every inherited slot at that price, filling unused
coefficients with zeros. Number the remaining intervals
$1,\dots,D$ from the beginning, and also from the end.
For the interval with numbers $s,t$ in the two orders put
\[
                    g=\min\{s,t\}.
\]
At each of its active slots, $d_i\ge s$ and $r-d_i\ge t$.
Indeed \eqref{fl:d} and the strict increases give these
inequalities after removing a zero or a terminal value.
When the corresponding end was not removed, it already has
distance at least one from that extreme. Repeatedly we use
the following distinction at an inherited $i$. Call an
incoming arm $y$ \emph{earlier} if it is in the span of the
$u_j$ for $j<i$, and an outgoing arm earlier if it is in
$W_{<i}$, using the natural isomorphism after projection.

\begin{lemma}\label{fl:through}
Let a response use the large child with nonempty arm $y$
and $j$ nonempty side children, and write $w$ for the result.
At every inherited slot earlier input implies earlier output.
At a slot in a remaining interval with numbers $s,t$ one
also has
\begin{align*}
         j<s &\quad\Longrightarrow\quad
                                \text{the output is earlier},\\
 \text{earlier input and }j<t
              &\quad\Longrightarrow\quad w=0 .
\end{align*}
These conclusions include inherited slots with zero
coefficient inside the interval.
\end{lemma}

\begin{proof}
Earlier input gives earlier output by Lemma~\ref{ar:profiles}
and linearity. For active $i$, every $e\perp W_{<i}$ has
$\nu G_e\ge d_i$. For every $k$, \eqref{fl:four} gives
$\nu A_{ek}\ge d_i\ge s$. Expanding the used children in
their arm bases does not change their number, since nonempty
responses have no scalar part. Thus $j<s$ forces $e(w)=0$
for every such $e$. In the opposite direction choose one
$e_0\perp W_{<i}$ with $\nu G_{e_0}=d_i$. For $k<i$,
$A_{e_0 k}=0$ so $\nu P_k\ge r-d_i\ge t$.
Now \eqref{fl:four} gives $\nu A_{ek}\ge t$ for \emph{all}
$e$ and all $k<i$. This proves the second assertion by
linearity. For an inactive interior slot, use the first
active slot of its interval for the first assertion and
the last active slot for the second. Both implications
pass to the stated slot by nesting.
\end{proof}

Follow a largest child along a chain. A \emph{copy} of an
arm lasts while its slot is inherited. Cut the copy when
the slot is exceptional, even if its name is reused. Along a
copy the relative priority of coexisting inherited slots is
fixed. For a dyadic integer $L\ge1$ group the remaining
priority intervals by $L\le g<2L$. In one layer, meaning
one positive branch of the chain, there are at most $2L$
such intervals for a given $L$. Also put the price selectors
and the physical fan interval described below in group $L=1$.
For overlap counts take all slots in an interval, including
slots with zero coefficient. Only copies present and inherited
in that layer are counted.

\begin{lemma}[Repeated coverage]\label{fl:count}
Let $I$ be any consecutive piece of a chain of marked branches
just before a tight pivot, with no neutral. Let $p_I$ count
the marked side children, summed over its layers. For each
$L$, the number of coverings of any one copy by intervals
in group $L$ over $I$ is at most
\begin{equation}\label{fl:load}
                       C_* (1+p_I/L)
\end{equation}
for an absolute constant $C_*$. A fan interval at a layer
of length $l$ is the price range $[\alpha,\alpha+2l]$.
\end{lemma}

\begin{proof}
Restrict to the lifetime of the copy in $I$. Except possibly
at the first layer, the large child contains a mark. The
actual response passes nontrivially at each stage by
Lemma~\ref{sc:neutral} and tightness. By
Lemma~\ref{fl:through}, once the actual arm is earlier it
continues earlier. Projection at the parent is injective
on the source kernel, and the next layer uses the resulting
ordered basis. Thus a layer covered by a priority interval
of group $L$ with fewer than $L$ marked side children has
earlier output and cannot have earlier input. This transition
occurs at most once. All other such layers use at least $L$
side children each. This proves the required priority count
even if the slot plays no role in the actual chosen subset.

For the price count divide at the first layer and at each
layer with a marked side child. On a remaining run the
incoming real response has the form $h\wedge y$ with $y$
homogeneous, and the outgoing arm before projection is
\[
                        f(h)y-f(y)h\ne0 .
\]
Thus the price used by the source is that of one of the two
incoming factors, and the other is the price of the outgoing
arm at the base. If both terms occur the two prices coincide.
Add the distance traversed on the chain to the prices as in
Lemma~\ref{lg:overlap}. One of the two shifted prices advances
along $[\alpha+t,\alpha+t+2l]$, the other stays fixed. In
these shifted coordinates the price of an inherited slot
is constant. The intervals of the two advancing prices have
disjoint interiors separately, so a fixed point lies in at
most four fan intervals on this run. The shifted price of
$\alpha$ is a left endpoint, and that of $h$ is the preceding
right endpoint, with one initial exception. This bounds all
price selectors by a constant per run. Adding the dividing
layers proves \eqref{fl:load}.
\end{proof}

All variables and valuations used in this proof can be
discarded. The algorithm only groups the intervals from
Lemma~\ref{ar:ends} by their positions and by two scalar price
comparisons. In particular the proof places no lower bound on
the cardinality of the field.

\section{Maintaining full ordered flags between searches}
\label{sec:online}

We now implement the upper epoch. In addition to the physical
table of Proposition~\ref{lg:maintain}, keep a second table for
the search. It holds all ordered flag columns together with
a small number of saved columns at each branch. This lets us
undo an operation by using its saved inputs. In particular we
will not need a fast inverse for an arbitrary linear circuit.

\subsection{A physical representation of a flag}

At each exit keep one hub and a full ordered basis of arms.
The columns in this representation and those in the physical
price forest are two bases of the same physical space. Give
each new column a price. We require that, when written in the
physical exit basis, it have no entries above this price and
that the matrix of equal-price entries be invertible. We call
this matrix its leading change of basis. In the leading change
the hub is the original hub and the arms use only arms. The
two requirements imply equality of the filtrations by triangular
elimination in price order. Consequently readings of least
price and contacts of price sum zero are transformed by the
leading changes alone, whenever the starting contacts are
admissible. The full bases are needed for later changes of
origin.

At a pair keep its basis and either designated hub, with the
one arm of height one. At a join write $X$ for the matrices
of the new child bases expressed in the physical child bases,
in direct sum, and $X_0$ for their leading change. In these
formulas columns are vectors. Let $\phi^\top$ be the
\emph{full} physical hub row of the new branch at its base,
of minimum price $\alpha$. In the stored child coordinates use
\[
         g^\top=\phi^\top X,\qquad
         f_i=[q_i=\alpha]g_i .
\]
Thus $f^\top$ is the leading part of $\phi^\top$ applied to
$X_0$. Use Theorem~\ref{ar:heavy} with this source on the
zero-sum child table. Its hypotheses hold by
Lemmas~\ref{sc:response} and~\ref{sc:neutral} and invertibility
of the leading changes. Use the physical hub label as blank
slot, calling it $k$. The label of a column can be changed
by a permutation in the exceptional set. In particular the
old and new hub labels and any slot displaced by this choice
are among the $O(b)$ exceptional slots. Choose $p$ with
$f_p\ne0$ and put $v_0=e_p/f_p$. For an arm output $v$ of
base price $\tau$ and branch length $l$, install the following
columns in the stored child basis,
\begin{equation}\label{on:lift}
        v_0,\qquad v-\eta(v)v_0,\qquad
        \eta(v)=[\alpha<\tau\le\alpha+2l]\,g^\top v .
\end{equation}
The hub price is $\alpha+l$ and the arm price is $\tau-l$.

\begin{lemma}\label{on:leading}
Equation~\eqref{on:lift} satisfies the two basis requirements.
The resulting flag has the properties of
Definition~\ref{ar:ordered} for the real leaves, with leading
columns expressed in the physical top coordinates.
\end{lemma}

\begin{proof}
The old physical fan changes the coordinate value at $k$
to $\phi^\top$ of the vector, keeping the nonhub values.
Thus the new hub column has physical hub coordinate one
and other entries strictly below its top price. For $v$
we have $f^\top v=0$. If $\tau\le\alpha$ then $g^\top v=0$.
If $\alpha<\tau\le\alpha+2l$ the subtraction kills the
hub coordinate since $g^\top v_0=1$. If $\tau>\alpha+2l$
that coordinate is strictly below $\tau-l$ at the top.
On the nonhub coordinates the subtraction affects only
entries of base price less than $\tau$. The leading arm
column is therefore $X_0 v$ with coordinate $k$ deleted.
On $\ker f^\top$ this is an isomorphism to the physical arm
space by Lemma~\ref{sc:response}. The endpoint $\alpha+2l$
is included in the subtraction to exclude a tie at the hub.
This proves the basis assertions. They also show that the
responses on the equality table are exactly the physical
ones in these leading coordinates. Apply the flag substitution
of Lemma~\ref{ar:chain} at every join. This gives
\eqref{ar:tri} for actual supports by induction.
\end{proof}

We detail the costs and the data that are saved. Put $a_C=|C|$
and $b_C=1+$ the size outside a largest child. Empty estimates
for a leaf use constant time. At a join, forming the cross
entries with the side axes in hand, preparing the flag and
grouping its intervals, including \eqref{on:lift}, cost
$\widetilde O(a_C b_C)$. For the last step run the row circuit
on $g^\top$ once. Store the multiplier $\eta$ for each output.
A single subsequent row takes $\widetilde O(a_C)$ time.
Summing the local preparation over the entire tree costs
$\widetilde O(n^2)$, since each axis occurs outside a largest
child at most $\log_2 n$ times. One retrieval of a specified
designated support at each of any disjoint set of components
has the same total bound. Descend using the local choices
of Theorem~\ref{ar:heavy} and only the used children. This
visits every node at most once and has the same local charge.

At a layer with exceptional set $J$ save a separate copy of
each input column in $J$. The exceptional outputs, the hub
and the correction sources are all computable from these
inputs by a circuit of size $\widetilde O(b_C)$, using
Theorem~\ref{ar:heavy}. The effect of the physical subtraction
on an exceptional output adds one operation up to a constant.
An inherited slot undergoes just the additions
\begin{equation}\label{on:single}
               u_i\gets u_i+\lambda_i r_i-\eta_i v_0 .
\end{equation}
Thus forward processing saves the input of the exceptional
slots, evaluates the circuit and installs the new values.
Backward processing recovers the exceptional inputs from
their saved positions, evaluates the sources on them,
subtracts the two additions and clears the saved positions.
Both directions have identical interval lists. In particular,
there is no need to recover an exceptional input by solving
a linear system. Each slot without an inherited output ends
one copy and begins a new one if used again.

There are $O(\sum_C b_C)=O(n\log(2+n))$ saved positions.
Reserve this many positions with a free list. One can reserve
a constant number per axis for each depth of side descent
using the doubling count above. Keep the full alternating
table on live columns and saved columns, setting unused
positions to zero. If $Z$ lists the corresponding physical
vectors, including singletons and saved copies, this table
is
\begin{equation}\label{on:table}
                            Z^\top K Z .
\end{equation}
Every linear change is applied on both sides, to retain
columns against all other columns including saved ones. This
also applies to copying and clearing. The table need not be
regular. Its logarithmic enlargement is harmless in
$\preceq$ estimates, by splitting into strips of $n$ rows.
The table is separate from the physical one, which continues
to use the original fans.

\subsection{Delivering a sequence of additions}

Use the same size bands $[A,4A/3)$ as in
Section~\ref{sec:large}, now including all sizes down to two.
One can start at two and generate the endpoints upwards in
each use of bands. Write a chain in a band from the bottom
up. Its size $a$ is the size of its head, comparable to $A$.
The number of layers is $\widetilde O(M)$ by
Lemma~\ref{sc:depth}. Along the chain the largest child is
the preceding layer when it exists. Thus $\sum b_C=O(a)$
within a chain, and there are $O(a)$ copies in total.
All prepared coefficients, prices and ranks can be indexed
by layer and slot, using $O(a)$ entries per layer for ranks
and prices. A list of the intervals with coefficients per
layer can use $O(a b_C)$ entries. The costs of recording
them are already allowed.

For a contiguous piece $I$ and dyadic $L$ let $D(I,L)$ be
the maximum, over single copies, of the number of coverings
of that copy by group $L$ during the piece. A copy need be
present only for the times being counted. Set empty maxima
to zero. Include the physical subtractions and price selectors
in $L=1$ as in Lemma~\ref{fl:count}. Use a fixed constant
$C_0'\ge C_*$ and put
\begin{equation}\label{on:debt}
 \begin{split}
  \xi(I,L)&=\max_{\mathcal P}
        \sum_{J\in\mathcal P}\bigl(D(J,L)-C_0'\bigr)_+,\\
  \Psi_A(I)&=\sum_L \min\{n A,n^{3/2} L\}\,\xi(I,L).
 \end{split}
\end{equation}
The maximum is over partitions into consecutive pieces.
We use the zero value on the empty list and need only powers
of two up to $O(n)$. These quantities measure work that can
be charged to the stored layers. They are not maintained by
the algorithm.

\begin{lemma}\label{on:split}
For adjacent pieces $I,J$ of the same chain,
\[
 \xi(I,L)+\xi(J,L)\le\xi(IJ,L)
           \le\xi(I,L)+\xi(J,L)+C_0' .
\]
One has $\xi(I,L)=O(|I|)$, counting layers. On a piece of
marked branches as in Lemma~\ref{fl:count},
\[
                   \Psi_A(I)=\widetilde O(n^{3/2}p_I).
\]
\end{lemma}
\begin{proof}
Concatenate partitions for the lower bound. A single copy on
a piece crossing a cut is a copy on the two restrictions for
the relevant times, so the coverage maximum is subadditive.
At most one member of a partition crosses the cut. Splitting
that member loses at most the subtracted constant, proving
the upper bound. Each layer covers any copy a bounded number
of times. Finally, \eqref{fl:load} gives
$\xi(I,L)\le C_* p_I/L$ by additivity of the count of marked
side children. Multiply by at most $n^{3/2}L$ and sum.
\end{proof}

\begin{lemma}[Applying a chain]\label{on:send}
After the choices of its layers have been determined, any
consecutive piece $I$ can be applied to $m\le n$ rows, in
either direction, with cost
\begin{equation}\label{on:batch}
                        \preceq ma+\Psi_A(I)
\end{equation}
apart from preparation of the position lists. For the whole
chain on all rows, or for the applications to future rows in
the bisection below, the position lists cost only
$\widetilde O(a^2)$ in total per chain.
\end{lemma}

\begin{proof}
Run the layers in the desired time direction. An inherited
slot can receive additions for many steps before its value
is next read. The possible sources at each step are computed
entirely from exceptional inputs. Put a balanced bisection
tree on the times in $I$. For each copy partition its
addition-only lifetime into disjoint nodes of this tree.
Use the maximal nodes contained in the lifetime. There are
at most two per depth, since only the nodes containing the
two ends can have partially included children. At the end
of processing a node apply all its additions to just the
copies assigned there. At exceptional slots make the local
changes, saves or restorations immediately. In the reverse
direction the saved inputs produce each source before its
position is cleared. In either direction a copy's last such
delivery precedes its next use, since any exceptional use
ends the lifetime. This proves inductively that the computed
values are those of immediate execution. The exceptional
circuits and copies cost $\widetilde O(m\sum b_C)$.

Consider the $s>0$ recipient copies at one node $J$. They
survive throughout $J$. Their shifted price order is fixed,
and their priority order is fixed by Theorem~\ref{ar:heavy}.
The intersections of group intervals with these recipients
are therefore intervals, in one of the two orders. Process
the two orders separately. For a given $L$ there are
$\widetilde O(ML)$ sources by the layer count and the
$O(L)$ bound per layer. Write $D=D(J,L)$, $v=\min\{m,s\}$
and omit $m=0$. If $v<ML$ evaluate each covered entry
directly. The cost of the additions is $O(msD)$, and
$ms\le\min\{na,nML\}$. Otherwise put
\[
             d=\lfloor v/(ML)\rfloor,\qquad z=d^2 .
\]
We have $z\le v$ because $v\le n\le M^2$. Apply the product
partition of \eqref{lg:blocks} with $s$ targets. Including
the final incomplete batches the cost is
\[
       \preceq ms(1+D/d)+mz\,ML/d .
\]
Here $mz\,ML/d\le mv\le ms$, and $ms/d$ is bounded by
both $ms$ and $2ML\max\{m,s\}$. Thus in either case the
cost is
\begin{equation}\label{on:delivery}
           \preceq ms+
              \min\{n A,n^{3/2}L\}\,(D(J,L)-C_0')_+ .
\end{equation}
The constant part of the coverage is included in $ms$.
At a fixed depth the sum of the $s$'s is $O(a)$ and the
time nodes are disjoint. Complete them to a partition to
bound the second terms by \eqref{on:debt}. Sum over depths
and groups. This gives \eqref{on:batch}.

The arrays recording each layer's coefficients use the
positions of the input slots. For a recipient list use its
order at any one time of the node. Store a copy's slot as
long as it is inherited. Binary searches using the rank
or price at the time of a source find both ends of that
source's intersection with the list. Coefficients read to
fill a rectangular product or to perform direct additions
are already charged. Lists can be built by sorting the
recipients and scanning the sources once per node, including
empty intersections. Per depth of an application there are
$O(a)$ copies and $O(\sum b_C)=O(a)$ sources, with logarithms
for the searches. One can even scan the $O(a)$ slot positions
per layer afresh for lifetimes. At a fixed depth of an
outer bisection the applied pieces are disjoint. Thus their
position work sums to $\widetilde O(a^2)$, as claimed.
\end{proof}

\begin{lemma}[Building and removing a chain]\label{on:build}
A chain piece $I$ in band $A$ can be installed, including
construction of its ordered flags, or removed, for
$\preceq na+\Psi_A(I)$, given the input table with the
required child bases and the physical hub forms. The cost
also includes the resulting change of \eqref{on:table} on
both sides.
\end{lemma}

\begin{proof}
Removal and the final application for installation are
Lemma~\ref{on:send} on all rows twice, once in each orientation
of the table. There are only logarithmically many strips of
$n$ rows. During construction the layers are determined
adaptively. The first layer needs its own side rows, the
remaining ones the rows first entering from the side at
their respective joins. If the chain starts above a retained
child, use that child's stored basis. At a join the block
within the largest child is zero in the equality calculation,
so the side rows and the source suffice for the whole
calculation. Cross contacts between two side children can
be read when both enter.

Bisect the list of layers. Prepare the lower half, apply
its now fixed operation to the side rows and source rows
first entering in the upper half, and then prepare that
half. A row indexed by a future side coordinate needs only
the change on the preceding columns because its own column
is still untouched. A prescribed physical test is a row
with the same one-sided change. Thus the induction delivers
the required data at every layer. Keep the original table
intact during this bisection. For the local work copy only
the entering side and source rows on the slots of this piece,
including its temporary and saved slots. There are $O(a)$
such rows and $O(a)$ such slots. For the final application,
update the affected columns of the original table and then the
affected rows, using temporary slices on each side. The
reads and writes cost $\widetilde O(na)$ even with the saved
columns.
At a fixed depth the sum of the future row counts is $O(a)$.
The pieces being applied are disjoint, so by
Lemma~\ref{on:split} their $\Psi_A$ sum to at most
$\Psi_A(I)$. The local work is $\widetilde O(a^2)$ including
the position lists. This proves the assertion.

For clarity, supplying the initial physical forms in the
right bases can also be done independently of this recursion.
In one update of the forest, obtain all physical forms in
leaf coordinates by the direct depth calculation of
Lemma~\ref{alg:fans}. Carry them through already prepared
child changes by their row circuits. For each node act on
just its ancestors' forms, on its own support. With $H$
the maximum branch count on a path, the sum is
$\widetilde O(n(1+H)^2)=\widetilde O(n^2)$ for the entire
update, using \eqref{sc:path}. During construction the same
bound permits supplying each stage's $g$ just before use
by applying all its descendant circuits directly. In this
version omit the future source rows in the bisection.
\end{proof}

\subsection{Keeping the unaffected part of the table}

Use an update for a successful search step including its pivot
and repricing, or for a common movement. At each endpoint the
forest is neutral-free by Lemma~\ref{sc:blocks}. In the physical
calculation track the identities of old positive branches until
opening, using fresh identities at creation. All old marked
branches are removed at a pivot. Keep the other identities
when possible, including all their descendants. We describe
precisely the test of whether one can keep the data.

\begin{lemma}\label{on:keep}
An old unmarked positive branch surviving without opening
keeps its equality data at its base. In particular every such
branch whose own length and full fan are unchanged can keep
its stored columns and local realization procedure if all its
descendants were retained. The sum, over an upper epoch, of
$n|C|$ for the removed \emph{unmarked} old branches is
\begin{equation}\label{on:opening}
   \preceq n^2(1+r+H_{>,0}+B)+n^{3/2}k_* ,
\end{equation}
with the notation of Proposition~\ref{lg:maintain}. Here we
may remove a survivor when its own length or fan is changed.
\end{lemma}

\begin{proof}
A surviving branch protects its descendants from movement
and from fee changes. Its own fan corrections at positive
height and clipping keep the equal-price row at the base,
as observed after Lemma~\ref{sc:neutral}. The point to check
is a pivot outside the branch. Use the original physical
exit coordinates on $C$. Since $H_C=\varnothing$ in
Proposition~\ref{sc:repair}, the old bases can be used there
and \eqref{sc:comparison} is the shear corresponding to the
additional self block $Z$. In particular $Z$ has nonnegative
price sums at the exit. Its effect on the star is
$(d,v)\mapsto(d+Z_0[h,v],v)$.

Before the pivot, nonempty responses on $C$ have zero scalar.
Immediately after it and before repricing they still have
zero scalar. Otherwise such a scalar would give a neutral
exchange inside $C$, using none of the flipped pairs.
It would remain neutral after repricing, contrary to the
endpoint hypothesis. By fullness, $Z_0[h,v]=0$ for every
arm $v$. Moving $Z$ back to the base, a pair of nonhub
positions has its price sum increased by $2l>0$, and a pair
with the hub already had no nonzero entry at equality.
Thus all nonzero entries at the base have strictly positive
price sum. Undoing the fan preserves strict positivity, as
does moving down through all descendants. This proves
preservation of every equality contact required locally.
The realization procedure uses only this equality data.
The physical columns in \eqref{on:lift} also agree when the
full row, length and children are unchanged. Cross contacts
to the outside and the full self block may of course change
and must be updated.

In a movement, each unit opens or alters only disjoint exposed
parts up to a bounded multiplicity, at cost $O(n^2)$ for that
unit. In a pivot update, among the unmarked survivors only
inclusion-maximal ones can have been exposed. Dropping their
top layer when changed costs at most $O(n^2)$ in total.
All unmarked openings during large old repairs are covered by
\eqref{lg:release} and \eqref{lg:budget}. Inside a maximal
small old component with $a$ axes and $k_C>0$ marks, take
each unmarked leaf $x$ and a mark $z$ in its lowest marked
old ancestor. Any old repair affecting $x$ is at an ancestor
of both. In a unit opening an unmarked branch containing
$x$ they cannot be together in a growing group. Therefore
the summand $1-s_C(x,z)$ of \eqref{tl:units} is at least
one. At most one such branch opens on the path in a unit.
Summing first over units and then over axes bounds the
sum of sizes by $O(a k_C)$. This costs $O(n^{3/2} k_C)$.
This argument counts actual openings even when the internal
implementation jumps across long final intervals, since
the jump uses just one lengthening group. A small opening
during a large old repair was already paid above.
\end{proof}

One can identify the retained subtrees by a children-first
scan. Give each opened branch a new identity on any subsequent
creation. The first and last records of a survivor suffice to
compare its support, fan and length. Inside a small component
one can also match by support, hub and full data including all
child matches, retaining any additional exact matches with the
same equality data. To index supports within a forest use
the first leaf in a fixed input order together with the size.
Two distinct components containing the same leaf are nested
and have different sizes. Compare the actual membership arrays
as well. These scans, tests and array initializations fit
$O(n^2)$ per update. One can keep identities directly during
the physical motion, so equality tables of all possible
matches need never be recomputed.

\paragraph{One update.}
After recording what is retained, remove all other layers
of the old flag table, from the root down, using
Lemma~\ref{on:build}. The kept subtrees stay in their bases.
Restore every uncovered leaf in the physical axes, in
$\widetilde O(n^2)$ time by the two-column changes. At a
pivot, every axis of its support is now present in its own
physical coordinates. All other columns of \eqref{on:table},
including the saved columns, have zero entries on that support.
Pivot the table on those positions and discard the consumed
singletons. This gives exactly the table for the new physical
matrix in the retained columns. Indeed in split order the
column map is the identity on the pivot and a rectangular
map on its complement, so each block in \eqref{eq:pivot}
commutes with the latter change by direct multiplication.
No independence is needed on the complement. The cost is
\eqref{lg:pivot} with a logarithmic enlargement, by splitting
outer dimensions into strips. Fee changes leave the physical
matrix fixed. Supply new leaf bases outside the retained
subtrees and construct the missing layers from the bottom up.
On each side of the update the layers involved in one band
chain form its outer segment. All lower layers of a retained
branch are retained. Changes that have no positive layer,
including joining numerical sites, only require a scan of
the parts and the root entries.

\subsection{The aggregate cost of rebuilding}

There is a difficulty with charging an insertion to the last
pivot. Its new layers need not contain any of the last
pivot's pairs. We charge by the \emph{next removal}, dealing
with chains that survive the epoch by their final depth.
The argument is a bound for every finite sequence, with no
need for the algorithm to know which removal will occur.

Let $\Psi$ be the sum of \eqref{on:debt} over the current
whole band chains, using their band endpoints $A$. Keep
the same band boundaries throughout an epoch. At any time
\begin{equation}\label{on:reserve}
            \Psi\ \preceq\
             n\sum_{\text{positive }C}|C|
             \ \le\ n^2(H_>+M).
\end{equation}
This follows from $\xi=O(\#\text{layers})$. The charge for the
last display at a boundary is $\preceq n^{5/2}$. The contents
of a retained piece that matter to $\xi$ are the same on
both sides. In particular a change in shifted price origin is
a common translation, and an address change does not alter
incidences of copies and intervals.

Do all removals before insertions. For an insertion let $I$
be the inserted segment of a final chain. It extends at most
one retained segment in the same band. By Lemma~\ref{on:split}
the increase in $\Psi$ is at least $\Psi_A(I)$. At a removal
of an outer segment $J$ the decrease is at most
\[
                     \Psi_A(J)+O(n A\log(2+n)).
\]
Indeed, at most one partition member per group crosses the
cut. A retained segment cannot split into two or be joined
to another retained segment in its band, since the retained
subtrees are closed under descent and a band admits at most
one child of the same band. Summed over updates, the
$\Psi_A(I)$ of insertions are consequently bounded by the
terminal value of $\Psi$ plus the sum of these removal bounds.
This is the sign of the accounting that permits building
the full ordered bases immediately.

In a removed old chain segment, the marked part is itself
an outer segment and the rest is unmarked. Use one more cut
of Lemma~\ref{on:split}. On the marked segment use
Lemma~\ref{fl:count} and \eqref{on:debt}, giving
$\preceq n^{3/2}p_J$. The total of $p_J$ in a pivot is
$O(k\log(2+n))$, since each marked side child can be charged
to a marked leaf in it and the containing size doubles at
each such charge. On the unmarked segment bound $\xi$ by a
constant per layer and use the first weight $nA$ in
\eqref{on:debt}. This is $\preceq n\sum_C|C|$ over the
unmarked losses in that segment and is covered by
\eqref{on:opening}. All fixed and cut costs $\preceq n a$
per affected chain sum to $\preceq n^2$ per update. The
same argument at a common movement has only the unmarked
part. At initialization build all layers from the physical
chart, and at release one may simply discard the second
table. Converting the full physical table to or from leaf
coordinates at a boundary costs $\preceq n^{9/4}$ by
Lemma~\ref{alg:fans}. This accounts for every application
of Lemma~\ref{on:build}, including both directions.

\subsection{The upper search cost}

\begin{proposition}\label{on:upper}
An upper epoch satisfies parts (i) and (ii) of
Proposition~\ref{sc:costs} with $C_0=O(1)$ and
$C_1=O(1+c n^{-1/8})$, where $c$ bounds the coefficient
for the recursive instances in Theorem~\ref{sm:small} on
at most $n^{3/4}$ pairs. Here and in these coefficients the
arbitrarily small slack of $\preceq$ is separate.
\end{proposition}

\begin{proof}
At the entrance perform the full observation of
Corollary~\ref{alg:observe} and clip by Lemma~\ref{tl:clip}.
Use the preceding construction. In subsequent upper-band
updates use the unit scans of Proposition~\ref{lg:maintain}.
Clip along the changed paths and at affected exposed roots,
keeping the hubs and bases of untouched subtrees. This is
the convention used in Lemma~\ref{on:keep}.
At any call with cap $G$,
the contacts at the root are read from \eqref{on:table},
keeping the equalities and zeroing the self blocks. The
leading-basis assertion of Lemma~\ref{on:leading} proves
that this gives the required ordered inputs to
Theorem~\ref{rt:consume}. Its larger-child retrievals cost
$\widetilde O(n^2)$ in total per call by the disjoint descent
proved above.

For a smaller child of size $a\le h$ in that theorem we
also need its physical equality tables and the leading change
to the stored coordinates. Use the physical self block from
Proposition~\ref{lg:maintain}. Undo the subtree basis and read
all its join entries by Lemma~\ref{alg:fans} in $\preceq a^{9/4}$
time. For the leading change run the stored subtree on rows
of the identity, and express its columns in the physical
exit basis. At a node this means applying its flag operation
and, in the opposite calculation, undoing its physical fan.
Each action on one row costs $\widetilde O(|C|)$, including
the ordinary leaf changes. Thus all $a$ rows take
$\widetilde O((1+H)a^2)$ with $H\le H_>+M$. Retain just
entries of equal prices. This gives the invertible matrix
required by Corollary~\ref{sm:contact}, which charges the
conversion to the realized smaller-child flags and the
necessary search-table products. Use temporary copies,
leaving the stored ordered flags intact.
The additional cost summed over these children is
\[
   \preceq n h^{5/4}+n^{3/2} h \ \preceq\ n^2\sqrt G ,
\]
since $h\le n^{3/4}$ and $h\le\sqrt{nG}$. There is no such
cost for $h=0$.

Theorem~\ref{rt:consume} now supplies precisely the choices
of the upper search, with cost \eqref{rt:capcost}. The proof
of Lemma~\ref{sc:blocks} applies at each success and ensures
the absence of neutrals at the next request. In particular
the actual support passed to Lemma~\ref{fl:count} may have
been obtained from a different, tied flag for a smaller
child. The lemma was proved for every passing real input.
By Proposition~\ref{lg:maintain} and the preceding aggregate
bound, the maintenance cost is \eqref{sc:upper-cost}, plus
$\preceq n^{5/2}$ at boundaries. Indeed $r$ is at most the
number of requests, $B$ is at most twice the number of
common moves, and $t_*=\sum 2g$. Unsuccessful requests cost
no update. Individual movements, maximum unmarked
consumption, initialization and carry use
Corollary~\ref{alg:dense}. This proves both assertions.
\end{proof}

\section{The lower band}\label{tl:section}

We give the procedures used when $t\le128M$. In the smallest
band, a dense calculation per consumption is affordable. In
the medium band this would already cost too much. There we
keep the top contact table but defer some choices of origin.
A deferred choice may itself contain a previous deferred
choice. We will show how to return through any number of
these boundaries in one principal pivot.

All prices in this section are physical prices. In particular
a real pair has fee $2\sigma_i$, and a numerical movement
of width $\delta$ has physical duration $2\delta$. A positive
branch in the medium band is \emph{large} if its size in
axes is at least $M$. A small part is a pair or a subtree
of size less than $M$. Here $M>2$ by \eqref{sc:threshold}.
The equality case belongs to the small parts in the upper
band, where the strict threshold in Lemma~\ref{sc:depth}
is needed for Rule~3. The two classifications are independent.
We start from an ordinary forest at each change of band and
require clipping on ordinary small branches. We use the bound $\preceq$
with the same convention as before. The dependence on the
fixed parameter $d$ in \eqref{sc:threshold} is made explicit
when summing the costs.

\subsection{What may be deferred}\label{tl:pending}

\paragraph{A reference for regularity.}
Maintain one saved membership bit for each real pair. Begin
the epoch with the actual origin in these bits. The bits may
later cease to describe a regular support. To make the invariant
precise, start with the graph of the epoch-entry matrix on the
pairs and the then live singletons. Interchange both axes of
every pair whose saved membership has changed from entry.
On each singleton consumed since entry interchange $z_i,p_i$,
set the new $z_i=0$ and project away both coordinates. Denote
the resulting subspace on the remaining axes by $\mathcal H$.
The eliminations have unique lifts on this subspace, as we
will verify. This reference is for the proof. The computation
will store a display of it.

For a set $J$ of real pairs, now interpreted as changes to
the saved bits, and a set $U$ of live singletons, the physical
regularity test is
\begin{equation}\label{tl:test}
                 \mathcal H\cap M_{V(J)\cup U}=\{0\}.
\end{equation}
In fact, before projection the equations on the consumed
coordinates are just the original conditions $p_i=0$ for
selection. The interchange on the changed pairs translates
selection by symmetric difference. Unique lifting makes
triviality of the intersection equivalent before and after
projection. Thus this tests exactly the epoch-entry support
obtained with these pair memberships and with the consumed
singletons and $U$ taken.

\paragraph{Displays.}
Keep the leaves, joins and positive lengths of a price forest.
A join stores its alternating matrix of contacts between
different child exits, before its fan. Each unordered pair of
axes occurs at most once among such blocks, including the root
and pair interiors. Denote the split-space transformations by
\[
  C(A)(z,p)=(z,p-Az),\qquad
  L(T)(z,p)=(Tz,T^{-\top}p),\qquad
  \tau_j(z,p)=\text{interchange of }z_j,p_j .
\]
For a set of indices use the product of its interchanges.
An ordinary join with contact table $A$ and fan $F$ uses
$L(F)C(A)$ on its child coordinates. At the root use only
the clearing. A special additional transformation described
below is permitted at a large positive branch. The product
of all transformations including the root clearing takes
$\mathcal H$ onto $p=0$. Equivalently, in the top child
coordinates $\mathcal H$ is the graph of the root contact
matrix. This gives the alternating tables used by the algorithm
even when $\mathcal H$ is not itself a graph in the saved
physical orientation.

At every positive branch keep the full star property. To
say what equality means, let $S$ be the set of pairs with
saved bit one. Write $\sigma_i$ relative to $S$ and the current
marked costs $\omega$. Every special transformation has an
offset, and their sum is denoted by $\Gamma$. At a component
$C_0$ denote their sum within it by $\Gamma_{C_0}$. Each
coefficient at monomial $I$ of the exterior image of
$\mathbf e_{V(J)}$ at this component must satisfy, if nonzero,
\begin{equation}\label{tl:cost}
                   q(I)\le 2\sigma(J)-\Gamma_{C_0}.
\end{equation}
Here $J$ lies within $C_0$. The terms of equality are its
response, and span the star as $J$ varies. At the root add
$-2\lambda(U)$ on the right for singleton input $U$. There
are no special transformations on singletons.

\paragraph{The stored transformation.}
We call a branch with such a record \emph{sealed}. Retain its
original child forest, contact table, fan and hub $a$. These
child data, possibly already containing seals, are frozen.
Let $w$ be the base prices of this original branch and set
$r_a=-w_a$, $r_i=w_i$ otherwise. In addition to the original
join put, just before the ascent, the transformation
\begin{equation}\label{tl:packet}
  \tau_b C(W)L(T)\tau_a,\qquad
  \begin{cases}
     T\text{ invertible},\quad T_{ij}\ne0\ \Rightarrow\ r_i\le r_j,\\
     W\text{ alternating},\quad W_{ij}\ne0\ \Rightarrow\ r_i+r_j>0 .
  \end{cases}
\end{equation}
Here $b$ is the current hub. The current base prices are $r_i$
with the sign of $r_b$ reversed. With branch length $l>0$ the
exit prices and the offset are
\begin{equation}\label{tl:offset}
 q_b^{+}=-r_b+l,\qquad q_i^{+}=r_i-l\quad(i\ne b),
       \qquad \gamma_{C_0}=w_a+r_b .
\end{equation}
Newly sealed branches start with $a=b$, $T=I$, $W=0$.
A seal can be viewed from above as a leaf with self block
zero and allowed inputs
\[
           \varnothing,\quad \{b,i\}\quad(i\ne b),
\]
with fees given by sums of exit prices. We call these the
virtual inputs. Their use keeps all exit coordinates available
for contacts.

\begin{lemma}[Sealed branches]\label{tl:seal}
The record \eqref{tl:packet} preserves the bound
\eqref{tl:cost} and fullness. One may use virtual inputs at
disjoint sealed exits for deciding existence of a tight
realization, including with the choices outside the seals
prescribed. A realization of the current origin exists with
all memberships outside the seals equal to the saved ones,
and every such tight origin has twice the cost
\begin{equation}\label{tl:value}
                              2\omega(S)+\Gamma .
\end{equation}
As long as a sealed branch stays positive, its length may be
changed, further filtered fans at its hub can be applied, and
admissible self contacts can be cleared there without opening
it. A selected virtual pair can also be interchanged, with
the corresponding change to the outside table. Of these
operations only clearing self contacts can add an exceptional
row to $T-I$, at most one per clearing.
\end{lemma}

\begin{proof}
Use the exterior operators from \eqref{sc:spin}. At $\tau_a$
a monomial's price sum changes by $-w_a$ regardless of whether
$a$ was present. The following basis change cannot increase
price and any nontrivial contraction by $W$ strictly decreases
it. Just before $\tau_b$ the degree is odd. For an odd set $I$
there the exit price is
\[
            q^{+}(I\triangle\{b\})
                     =r(I)-r_b-(|I|-1)l .
\]
Thus equality requires degree one and gives precisely the
offset in \eqref{tl:offset}. With the sign convention of
Section~\ref{sc:prices}, $\tau_a$ takes $d+e_a\wedge v$ to
$d e_a-v$, and $\tau_b$ takes a one-vector $x$ to
$x_b-e_b\wedge x$. Between them the equality map on one-vectors
is the part of $T$ acting within equal prices. It is invertible
because $T$ is block triangular by price. Hence the equality
responses after the change span every price layer of the new
star. This argument only uses the original join's full span
on the child stars. At a higher branch the span required
from a changed child is still its entire current star.

The constant coefficient at the root is nonzero precisely for
\eqref{tl:test} by Lemma~\ref{sc:projection}. At equality,
each seal contributes only through its equality response.
Each such response is a linear combination of the virtual
inputs of its own fee, and each virtual input is a linear
combination of genuine responses at that fee after subtracting
the offsets. Expand the multilinear contraction at all the
disjoint boundaries. A nonzero result in either family implies
a nonzero term in the other family with all outside choices
fixed. In particular, take every virtual input and every
outside leaf empty. Ordinary fans and clearings preserve the
empty monomial. Its resulting constant is one and the fee in
the cut forest is zero. Lifting gives the claimed physical
origin at cost \eqref{tl:value}. It is not necessary that an
individual virtual vector be the response to one real set.

For clarity, the corresponding criterion for singleton input
$U$ gives a physical support of twice the cost
$2\omega(S)+\Gamma+2\lambda(U)$. This is exactly the tight
value at the stated origin. A change in the representation
preserving \eqref{tl:value} and the singleton set can therefore
change the witnessing support by a neutral exchange. If a
fee is changed by observation, we will require the observed
bit to be fixed at an actual lift. We never observe an
unresolved bit just from its saved value.

For the updates, changing $l$ alone leaves the displayed
operator unchanged. A fan with the same hub, on coordinate
values $I+e_b u^\top$ with $u_b=0$, is incorporated by
\[
                         W\gets W+u e_b^\top-e_b u^\top .
\]
Indeed conjugating this fan by $\tau_b$ sends $p_b$ to
$p_b+u^\top z$ and $p_i$ to $p_i-u_i z_b$ for $i\ne b$.
For a fan at positive height $v$, $u_i\ne0$ requires
$r_i+r_b\ge2v>0$. One can accumulate the row $u$ separately
until the next change to the record. This takes no access
to the original child forest.

Let the exterior supply an alternating self block $H$ with
nonnegative sums at the exit. Denote its $b$-th row by
$h^\top$, and by $H_0$ the matrix with that row and column
set to zero. Put $D=I-e_b h^\top$. Then
\[
                     \tau_b C(H)\tau_b=L(D)C(H_0).
\]
For example its new $z_b$ is $z_b-h^\top z$, and the other
momenta are changed by $h p_b-H_0 z$. Moving this clearing
from the outer table to the record therefore gives
\begin{equation}\label{tl:absorb}
      T\gets DT,\qquad W\gets D^{-\top}(H_0+W)D^{-1}.
\end{equation}
The row $h^\top$ uses only indices with $r_i\ge r_b$, and
$H_0$ uses sums at least $2l$. Both $D$ and $D^{-1}=I+e_b h^\top$
are filtered. The congruence preserves the strict-sum
condition since each new column uses old columns of no higher
price. Only row $b$ of $T$ can change. This calculation on
$m$ axes costs $O(m^2)$ by rank-one products, and the
accumulated fan can likewise be incorporated within that
bound.

Finally an interchange on a virtual pair $\{b,i\}$ postcomposes
the displayed transformation with $\tau_i\tau_b$. It replaces
$b$ by $i$, reverses the two exit prices and increases the
offset by $r_i-r_b=q_b^++q_i^+$. Symmetric difference by this
pair maps the old virtual inputs bijectively to the new ones.
The interchanges cancel the corresponding changes in the outer
coordinates. As with an ordinary leaf pivot, ancestor branches
must still be repaired when present. We give this repair next.
\end{proof}

The \emph{clearance} is greater than $\theta$ if on each path
to a seal the cumulative length through the first seal, down
to its base, exceeds $\theta$. With no seal the condition is
vacuous. A motion of duration at most $\theta$ needs no opening
of a seal. A path loses at most the duration in total length,
and a new branch containing one of the seals can only add
to this length. Thus the exit has clearance greater than
$\theta$ minus the duration. The only operations at the seal
itself during a motion are changes of length and fan additions
using its current hub. This is the representation used for
the sealed case in Theorem~\ref{alg:fastmove}.

\subsection{Choosing inputs when removing seals}\label{tl:recover}

To \emph{unseal} a branch means to remove its special
transformation while retaining a positive branch of the same
size and length. This is distinct from opening a branch whose
length reaches zero. Choose a cut by descending from the root,
stopping on a disjoint collection of large branches and otherwise
continuing down to real pairs. At these stops use virtual inputs,
installing identity records if necessary. All seals traversed
above the cut are to be removed. Let $p$ be their number,
$r$ the number of large stops, $a_C$ the number of axes at
a removed seal $C$. For the ensuing computation each real pair
or large stop is called a terminal part. The live singletons
remain separately at the root.

We use two modes. In a search, obtain a tight choice of two
singletons if one exists. In a preparation or release, use
no singletons and retain the memberships on real pairs which
were outside every seal and which remain exposed. Write $k$
for the number of terminal real pairs flipped. Their identities
are part of the result and $k$ is not known to the algorithm
in advance.

\begin{lemma}[Selections down to the cut]\label{tl:selection}
The choice in either mode can be made so that it has a nonzero
root constant and is at equality for the terminal fees,
subtracting the offsets of all removed seals. It is active
in each fully ordinary small subtree of the exposed part.
The time for the selections and responses is
\begin{equation}\label{tl:selcost}
              \preceq n^2+n^{3/2}(k+r+p)+\sum_C a_C^2 ,
\end{equation}
including failure detection. A decision on existence alone
takes $O(n^2)$ time. Here the input includes all join entries
down to the cut.
\end{lemma}

\begin{proof}
At the root use the copied hubs and the contacts of sum zero
as in Lemma~\ref{alg:realize}. The copied table includes one
pair for each possible arm coordinate. Its singleton search
by Proposition~\ref{alg:short} is the decision procedure by
Lemma~\ref{tl:seal}. For a positive decision take a shortest
choice and fix the two selected singletons. In the other mode
start with all children empty. This passes the root test since
the constant is one. No pair is initially selected in that mode.

We describe the recursive computation at a join. At the root
the computation starts with the choices just specified. At
another join we are given a nonvanishing linear test on its
output star, on a single layer of its prices. If this join
is a removed seal, pull the test back by the invertible
equal-price transformation of Lemma~\ref{tl:seal}, accounting
for its constant offset. Use the ordinary fan and the original
child table for the join below that record. A test in the
unsealed star has the form $a_0d+g^\top v$. Use the two
axes of Lemma~\ref{sc:response}, giving $g$ zero coefficient
at the hub. On the copied table of children, choose as few
children as possible with a nonzero result. Use empty inputs
everywhere if $a_0\ne0$. Otherwise this is a shortest
two-singleton problem, and it has a solution by fullness.
At a real pair one can just test empty and the single real
choice, in this order. At a terminal seal take the empty or
a single coordinate pair passing the test.

All these tests use a single price layer. In fact, if the
prescribed sum at the branch is $c$, and its base hub price
is $\alpha$, the first test row has support at price $\alpha$
and the second at $c-\alpha$. The mutual entry $a_0$ can be
nonzero only for $c=0$. The singleton prices for the two rows
can therefore be taken to be $-\alpha$ and $\alpha-c$.
Every nonzero contraction term uses only contacts of sum zero.
Holding the other inputs at their individual sums thus leaves
one prescribed sum for a variable child. At the root the same
reasoning uses the actual singleton prices. This proves the
layer assertion inductively and also shows why the output of
a resolved child is returned at its entire equality response
on that layer, including any scalar part.

\paragraph{Which children to process.}
Represent each current child by its hub and one column equal
to the arm combination plus $d$ times a private coordinate
touching only that hub, with entry one from the hub. This is
the two-column implementation of $d+h\wedge v$. Process just
the provisionally selected children and every child whose
subtree contains a seal to be removed. Unprocessed children
can stay empty. For a child to be processed fix all other
inputs at their current choices and compute its linear test
by varying its second column. Recurse to obtain a passing
choice and its actual response, then substitute this response.
The current Pfaffian stays nonzero. In particular the test
passed to a provisionally empty child accepts its empty
response. All choices use a fixed order, with a largest
child first when it has to be processed.

If the test passed to an ordinary join accepts empty, the
minimum there is zero. Below this join a previously exposed
ordinary path therefore continues with tests accepting empty
until reaching a seal, or ends in an empty real pair. This
proves the assertion on retained memberships when there are
no singletons in the request. Inside a fully ordinary small
part a test accepting empty leads to no selected pairs there.
Consequently a nonempty choice in such a part has a nonzero
arm response at every branch it meets, proving activity.

Let $m$ count the processed children of this join. Then
\begin{equation}\label{tl:number}
                             m\le k+r+2p .
\end{equation}
Indeed expand the final nonzero Pfaffian in the empty and pure
coordinate responses of all its children. Some term passes.
Only children with a nonzero arm need be selected in that term.
A child returning a nonzero arm must have below it a flipped
real pair, a virtual stop, or a removed seal. Otherwise the
sole input was empty and every transformation ordinary.
Below distinct children these resources are disjoint. The
provisional minimum is therefore at most $k+r+p$, and at most
$p$ more children need be processed. This argument allows
the actual returned column to differ from the initial trial
column and requires no restart.

\paragraph{Finding the provisional minimum.}
For a join on $a$ axes let $b$ be the sum of the sizes of
all children except a largest. At the root take $a=b=n$ and
omit the distinction of a largest child. Elsewhere $b\ge2$.
When testing for a nonempty selection, divide the coordinate
arms of the largest child into groups of at most $b$ and run
Proposition~\ref{alg:short} separately with each such group
and all the other children. A passing choice uses at most one
of these arms, so the minimum over the groups is the true
minimum. This includes choices not using the largest child.
The $O(1+a/b)$ tables of size $O(b)$ take $O(ab)$ operations
to prepare and search. A within-child zero block can always
be accessed by labels. With just singleton input at the root,
include its search in the $O(n^2)$ term.

\paragraph{Paying for substitutions.}
Only $m$ current children and the two test axes need be present
in the matrix on which nonzero Pfaffian is being maintained.
A fixed empty child contracts to the scalar one. Include a
private dummy for a processed empty child as above. The selected
matrix $B$ has size at most $2m+2$. If varying a column at
position $j$ to the contact column $w$ of a candidate, its
new Pfaffian divided by the current one is
$e_j^\top B^{-1}w$. The irrelevant entry at $j$ has coefficient
zero. This is the variation formula in Lemma~\ref{alg:realize}.
For the largest child form its complete test first by one
inversion and direct products with its $O(a)$ choices. Fix
its returned column before proceeding. This takes
$\preceq (1+m)^{9/4}+ab$ since $m=O(b)$, including the
evaluation of its contacts with the other offered columns.

For the remaining children use an ambient alternating table
of size $O(b)$. It includes the current chosen columns, the
offered coordinates of the remaining children with their
private dummies, and one initially unused zero slot per
replacement. These entries are just contacts of the indicated
columns. Coincident copies are allowed outside the chosen
principal submatrix. Pivot on the current choices, with the
fixed test axes included. The cost, including preparation, is
$\preceq b^2+b^{3/2}(1+m)$ by \eqref{eq:pivotcost}. At each
substitution a row of the pivot table gives the coefficients
of the linear test up to common sign. Indeed the cross block
of a pivot is the product with the inverse of the pivot block,
up to sign. For the returned linear combination of the offered
coordinates, form the corresponding column in the current pivot
table and its negative row, and put them in the child's unused
slot. This is valid since a basis addition on unpivoted
coordinates commutes with the current pivot. The entry to the
old chosen slot is nonzero by the passing test. Pivot on
these two slots to replace the old choice by the returned one,
by the symmetric-difference rule of Lemma~\ref{alg:pivot}.

Here are the update costs. Keep the table and pending outer
products as at the end of Section~\ref{sec:arithmetic}, with
width $\lceil\sqrt b\rceil$. Installing the new row and column
and pivoting on two axes use a bounded number of outer products.
For the pivot this follows by writing its Schur correction
with inner dimension two and separately replacing the two
rows and columns. Reading a whole row costs $O(b^{3/2})$.
A combination of $e$ offered columns costs
$O(be+b^{3/2})$, using the materialized table on those columns
and applying the pending factors to the coefficient vector.
The sum of $e$ is $O(b)$ over these substitutions. Refreshing
after each group of $\Theta(\sqrt b)$ products costs
$\preceq b^2$ per group by the thin bound of Lemma~\ref{alg:mm}.
Thus all substitutions cost
$\preceq ab+b^2+b^{3/2}(1+m)$ at this join.

Finally use the inverse row of the test axis as in
Lemma~\ref{alg:realize} to obtain the full response, up to
a common nonzero factor. The current inverse is on the
selected block of the pivot table. Each trial coordinate
of the response uses at most $O(1+m)$ terms, costing $O(ab)$
in total. A removed seal uses $O(a_C^2)$ additional work on
its test and returned vector, with the within-price part
of its stored matrix. This also handles a test accepting the
scalar. If all children are empty and nothing needs to be
removed one may simply return the empty response.

Every join is visited at most once. The sum of $b$ is
$O(n\log(2+n))$ by charging axes outside largest children.
Using \eqref{tl:number} at every join gives \eqref{tl:selcost}.
The choices are now fixed at all terminal parts, so the
nonzero coefficient and the price equality follow by the
substitutions just proved.
\end{proof}

\subsection{One pivot for nested records}\label{tl:pivot}

We next show how to use a choice from
Lemma~\ref{tl:selection}. Temporarily regard each terminal seal
as an independent virtual leaf in its current exit coordinates.
On the remaining axes use physical pair coordinates and the
singleton coordinates. Call all these the \emph{terminal
coordinates}. Write $J$ for the full set of selected terminal
axes, including the singleton set $U$. The selected space on
the terminal split space is $M_J$.

\paragraph{Pulling back the graph.}
Start with the root contact matrix and go from the top towards
the terminal coordinates, undoing the displays. For each
$C(A)$ encountered on the way back add $A$ to the graph
matrix. For $L(T)$ take the congruence $K\gets T^\top KT$,
extending the change by identity on the other indices. Indeed
in the old graph equation substitute $z^{\rm out}=Tz^{\rm in}$
and $p^{\rm out}=T^{-\top}p^{\rm in}$. For an interchange
$\tau_b$ use a fresh auxiliary coordinate $v$. Move the old
row and column $b$ to $v$, zero the old row and column at
$b$ and set
\begin{equation}\label{tl:turn}
                           K_{bv}=1,\qquad K_{vb}=-1 .
\end{equation}
Impose $p_v=0$ and leave $z_v$ free. The equations are
$p_b^{\rm in}=z_v=z_b^{\rm out}$ and
$0=p_b^{\rm out}-z_b^{\rm in}$. They enforce exactly the
positive interchange. All old equations are preserved and the
new auxiliary variable is uniquely determined by the input
coordinates. This proves by induction that the resulting
graph equations with the indicated auxiliary conditions
represent the pulled-back subspace, with unique auxiliary
values.

For a removed seal $C$ introduce in succession $v_b^C,v_a^C$
for the current and original hub turns of \eqref{tl:packet}.
They are distinct fresh indices even if $a=b$. In between,
add $W$ and take the congruence by $T$. Then undo the original
fan and add the original join entries, continuing to the
children. No turns are introduced for an ordinary branch.
Denote the set of these $2p$ compulsory auxiliaries by $Z$.
We will also use some auxiliary test indices, with their
$z$ coordinates zero except in a particular kernel calculation.
Write $K^*$ for the final alternating matrix, with the auxiliary
indices included.

\begin{lemma}[Simultaneous return]\label{tl:return}
The block $K^*[Z\cup J]$ is regular. Its principal pivot,
followed by deletion of $Z$, the auxiliary tests and the
consumed singletons, gives the graph matrix at the new
terminal coordinates. One can put back all the traversed
ordinary branches and all the removed seals as ordinary
branches of the same sizes and lengths. The remaining seals
stay in place with their virtual selections incorporated.
The change in \eqref{tl:value}, at fixed costs, is
$2\lambda(U)$. In particular this return realizes a legitimate
tight step, possibly without consuming any singleton.
\end{lemma}

\begin{proof}
The nonzero constant in Lemma~\ref{tl:selection} says by
Lemma~\ref{sc:projection} that the pulled-back subspace meets
$M_J$ trivially. The kernel on $Z\cup J$ imposes precisely
this intersection, with $z$ zero off $Z\cup J$ and $p$ zero
on it. Unique auxiliary values show that even a vector
supported only on $Z$ cannot be in the kernel unless it is
zero. The pivot interchanges these coordinates, and deleting
$Z$ from the graph sets the old $p_Z$ to zero. The remaining
displayed graph therefore represents exactly the interchange
on $J$ in terminal coordinates. This argument does not pivot
on $Z$ alone. The real pair interchanges change their saved
bits. The virtual ones are incorporated at the cut by
Lemma~\ref{tl:seal}. Thus only the real interchanges change
the corresponding physical reference for the pairs.

In this new graph we may set the interchanged singleton
coordinates $z_U$ to zero and discard them. The remaining
variables determine the deleted momenta uniquely by the
graph equation. Since the maps across the cut act on pair
parts alone, the same uniqueness holds in the underlying
reference $\mathcal H$. This verifies the lifting property
used in \eqref{tl:test}, starting from the ordinary chart at
the beginning of the epoch.

\paragraph{The base and exit levels.}
We give the construction of the new branches, including which
lines determine their fans. Work before deleting $U$, reversing
their prices in the new graph. In an old traversed subtree $C$
let $R_C$ denote the whole display from its terminal coordinates
to its exit, treating terminal seals as identity there. Thus
$R_C$ can contain several records. Both directions of the
base map from the child exits preserve levels. This holds also
for \eqref{tl:packet}, since each turn reverses the corresponding
price, $T$ and its inverse are filtered, and $W$ has strictly
positive sums. The branch above the map still raises only
the current hub price in $z$.

For each such $C$ the selected input has a nonzero equality
response, since its loss could never be recovered at the
root. At a branch this response is supported on the empty
set and pairs containing its current hub. Apply the
straightening argument of Proposition~\ref{sc:repair} to
$R_C M_{J\cap C}$, choosing one of its nonzero equality
monomials. The proof of \eqref{sc:glide} applies at both
ends with the bound now given by the selected terminal fees
minus the offsets removed in $C$. Thus the selected space
can again be made vertical by an isomorphism at both ends.
At the base, the quotient levels are the direct sum of those
of the children. At a terminal virtual part use the selected
interchange and reverse its two prices if selected, and at
a real pair use the old basis or its inverse transpose as in
Proposition~\ref{sc:repair}. In the quotient of a positive
branch the rule is precisely \eqref{sc:quotient}. It remains
to find the rising linear form without explicitly multiplying
the split-space matrices.

\paragraph{Reading the lines by bordered kernels.}
At the time the downward calculation arrives at the exit of
$C$, let $B$ be the self block there with all outside and
earlier auxiliary $z$ coordinates set to zero. Its contacts
have nonnegative sums in the exit prices. Here is an induction
for this assertion, also needed for the kernels. It starts
with zero at a root child. For an ordinary ascent no sum of
two distinct prices decreases on descent. Pulling through the
fan preserves nonnegativity, as does adding the child join
entries. For a seal with current hub $b$, removing the new
auxiliary $v_b^C$ from the self restriction leaves $B$ with
row and column $b$ zeroed. Its nonzero sums in $r$ are at
least $2l$. Adding $W$ and taking the congruence by $T$
leaves nonnegative sums in $r$. Removing $v_a^C$ zeroes the
row and column at $a$, so one can read the prices as the old
$w$ instead of $r$. The ordinary fan and join calculation now
applies. This proves the assertion at the entrance to every
child. It also proves that the self block above an exposed
ordinary small part can be incorporated there as described
after Lemma~\ref{sc:neutral}.

Since $C(B)$ preserves levels at both ends of $C$, we can
use it in addition to $R_C$ in the line calculation. At
equality it adds a functional of the arm to the scalar and
does not change the arm. In particular the selected response
remains nonzero. In the old displayed coordinates we seek
the intersection of $R_C M_{J\cap C}$ with
\begin{equation}\label{tl:flat}
       z_b=0,\qquad (p-Bz)_i=0\quad(i\ne b),
\end{equation}
where at an ordinary branch $b$ is its hub. This is a line.
Indeed in the straightened coordinates for $C(B)R_C$ it is
the intersection of the decreasing half with the vertical
space, namely the line on the dual of the new rising index.
As in Proposition~\ref{sc:repair}, the straightening shear
preserves that half because its alternating matrix has zero
diagonal. Polar pairing with the line gives, up to scale,
the rising form for this straightening. It therefore realizes
the required levels in \eqref{sc:quotient}. The form used for
this purpose need not be unique across different choices of
straightening.

Let $J_C$ consist of $J\cap C$ and the two compulsory auxiliaries
for each removed seal \emph{strictly} below $C$. Its size is
even. Use the following additional index $v_C$.
\begin{enumerate}[label=(\roman*)]
\item For a removed seal use $v_C=v_a^C$ and leave out
$v_b^C$. Indeed $z_b=0$ at the exit is the condition
$z_{v_b^C}=0$ after the first turn. The equation at $v_b^C$
is omitted, since $p_b$ in \eqref{tl:flat} is free. Below
that turn we need exactly the equations for the remaining
maps, including the second turn.
\item For an ordinary branch add, just before pulling back
its fan, a test index $v_C$ with sole contact $K_{b v_C}=1$
and its opposite. Carry this column and row through all
further transformations. Imposing $p_{v_C}=0$ sets $z_b=0$,
and $z_{v_C}$ supplies the free scalar in $p-Bz$. This test
index is unused in the physical pivot.
\end{enumerate}
In each case the equations at the terminal coordinates and the
auxiliary equations are the kernel equations on
$L_C=J_C\cup\{v_C\}$ in $K^*$. All omitted indices have $z=0$
and impose no equation. Operations on sibling parts affect
only their own rows and columns and cross entries incident
to them. They do not alter this principal restriction. The
auxiliary values are unique given the vector on the line,
by \eqref{tl:turn} and the single free coordinate just
identified. Conversely the equations recover precisely
\eqref{tl:flat}. Thus this odd principal block has nullity
one, including when $J_C$ is empty.

For a nonzero kernel vector $v$, the rising form in the
new terminal coordinates has coefficients proportional to
\begin{equation}\label{tl:read}
               \begin{cases}
                 v_i,& i\in J\cap C,\\
                 K^*[i,L_C]v,& i\in C\setminus J .
               \end{cases}
\end{equation}
In fact on the selected terminal space $M_{J\cap C}$ the
new dual coordinate is the old $z_i$ at an interchange,
and the old $p_i$ otherwise. The indicated product computes
that momentum including the border. Pairing with this
vertical vector is the desired form. Use the child bases
in these rows from bottom to top. A least-price nonzero
entry specifies the hub, and division by it specifies the
fan. This gives the required bases and levels by
\eqref{sc:quotient}. The common parity at each join is
unchanged by reversals of signs and by retaining all lengths.

\paragraph{Admissibility of the new contacts.}
The section given by the actual graph after the pivot is
filtered at the root for the quotient by the selected space.
Indeed in the old root display the graph was $p=0$ and the
selected space projected invertibly to $p$. Its straightening
was a shear $z\gets z-B_0p$ preserving $p=0$. The graph
therefore gives minimum-level representatives. At a join
whose section is filtered at the exit, use the straightened
coordinates with the newly found quotient basis. The section
has the form $p=Z_0z$ and is filtered exactly when every
contact of $Z_0$ has nonnegative price sum. It is then filtered
at the base because distinct price sums cannot decrease on
descent. The child sections are obtained by setting the other
quotient inputs to zero and restricting the output. They are
filtered at the child exits by the direct sum of levels there.
Subtracting the direct sum of the child sections from the
parent section gives the contact blocks between children
in their new bases, with nonnegative sums. This proves
admissibility throughout, including at a remaining virtual
part, where the new self contact can be absorbed by
\eqref{tl:absorb}. At a real leaf use ordinary contact
clearing. These section changes are isomorphisms of the
filtrations and allow the new display in place of the
straightened display.

\paragraph{Equality and the value.}
For each subtree let $c_C$ be the sum of the selected terminal
fees there, including singleton prices if present, minus its
removed offsets. Changing an input by symmetric difference
with the selection changes its price bound by $-c_C$. On
a terminal virtual part this uses the bijection in
Lemma~\ref{tl:seal}. The total of the $z$ prices at either
end changes by $-2c_C$. To check this, terminal sign reversals
contribute minus twice the selected fees, and deleting each
record removes a shift $-2\gamma_{C_0}$ in the sum of prices
from the two turns of \eqref{tl:packet}. Ascent contributes
$(2-|C|)l$ in both displays. The score bounds
\eqref{sc:score} thus agree. The change consisting of undoing
the old display, interchanging the selected terminal axes and
applying the new display is filtered in both directions at
the exit by the quotient and section construction. Its
exterior action and inverse are triangular by score. Their
score-preserving parts are inverses and take equality
responses to the corresponding new ones, up to nonzero
factors. This is the fullness argument of
\eqref{sc:comparison}, now with the offsets included.
Consequently every restored branch has full span. When
incorporating a self block in a terminal part, the action on
its equality star is invertible, so it still supplies the
entire span used at its ancestors. The physical membership
bits on the unresolved parts remain unchanged.

At the root $c_C=0$ by the selection. Changing the saved
real memberships changes $2\omega(S)$ by the sum of their
old signed physical fees. The offset changes by the sum of
the selected virtual fees minus the removed offsets. Their
combined change is $2\lambda(U)$ because the selected
singleton prices were $-2\lambda_i$. Lemma~\ref{tl:seal}
provides a common lift with the new exposed memberships.
With any old lift of the stated value the new lift differs
by a tight change, by the physical regularity criterion
\eqref{tl:test} and this value identity. This proves the
lemma.
\end{proof}

\subsection{Cost of the simultaneous return}

Store each visible join by its interval of descendant leaves
in a traversal order, its hub, fan, length, base and exit
prices, and the cross blocks at that join. The order can be
renewed on a traversal. Child labels for a given join and
pointers to the appropriate blocks can be tabulated by scans
of its axes. There are $O(n)$ joins and $O(n^2)$ such incidences
even in a chain. In addition to the cross blocks one may
retain a full table in the current top bases. For small
ordinary parts all their internal join data can be converted
to and from their full internal table in those bases within
$O(n^2)$ total time. In fact a part on $a$ axes takes $O(a^3)$
by applying each fan to the internal matrix on both sides.
Undoing a clearing adds its join entries back. In the reverse
direction read and remove those entries before applying the
fan. For maximal disjoint small parts $\sum a^3\le M^2n$.

\begin{proposition}[Returning through a cut]\label{tl:pull}
Suppose there are at most $H$ traversed large branches per
path, excluding the terminal stops, where $1\le H\le M$.
At a removed seal $C$ let $r_C$ be the number of stored
exceptional rows of $T-I$. Put
\[
               m=k+r+\sum_C(1+r_C).
\]
The entire selection and return, including rebuilding the
contact blocks and restoring clipped fans on small ordinary
branches, cost
\begin{equation}\label{tl:pullcost}
              \preceq n^2\sqrt H+n^{3/2}m+\sum_C a_C^2 .
\end{equation}
For a full release with no bound on $H$ the first term may
be replaced by $n^{9/4}$. The estimates allow the addition of
$O(n)$ rows of tests to be carried through the basis changes
after the pivot.
\end{proposition}

\begin{proof}
In addition to \eqref{tl:selcost} we account for the downward
table, the kernels, the pivot and the new bases.

\paragraph{Down to the small parts.}
For now stop the downward table calculation at each maximal
small part, with its full exit coordinates. There are no seals
inside such a part. Schedule the operations in the proof of
Lemma~\ref{tl:return} including a probe for each ordinary
large branch. Two compulsory slots per removed record and
one test per ordinary branch take $O(n)$ extra indices. Use
the order of the real axes from a traversal, with auxiliary
indices separate. An ordinary fan is one hub addition in each
side of a congruence, on the interval of the branch. There
are $O(n)$ such additions, with interval overlap $O(H)$.
Both changes of position in a record can use the swaps of
Lemma~\ref{alg:time} and the two entries in \eqref{tl:turn}.
For a congruence by $T$, first apply one side and then the
other. For $D_0=T-I$ and the stored exceptional row set $E$
the formulas on an array $A$ are
\[
       AT=A+\sum_{i\in E}A[:,i]D_0[i,:],\qquad
       T^\top A=A+\sum_{i\in E}D_0[i,:]^\top A[i,:] .
\]
Read all the indicated columns or rows on one side before
its additions. These operations and swaps need
$O(\sum_C(1+r_C))$ general additions and reads. All cross
entries, probe entries and the matrices $W$ are independent
entry additions at specified times, $O(n^2+\sum_C a_C^2)$ in
total. Producing each of the indicated vectors by a scan
costs $O(n)$. Lemma~\ref{alg:time} with $y=1/2$ bounds this
calculation by
\[
                \preceq n^2 H^{1/4}
                              +n^{3/2}m+\sum_C a_C^2 .
\]
Use $H\le n$ for a full release.

\paragraph{The interface to small parts.}
For a small part $A$ the downward table now has a self block
$B$ with nonnegative price sums. The physical internal block
at the bottom of this calculation is
\[
                K_A+P_A^{-\top} B P_A^{-1},
\]
where $K_A$ is the internal matrix represented before this
extra block and $P_A$ the exit basis. We can incorporate
this change inside $A$ by the calculation after
Lemma~\ref{sc:neutral}. Neither the bases nor the arm
coordinates of equality responses change. In particular the
activity from Lemma~\ref{tl:selection} still holds. The
complete local calculation in every small part, including
those with no flips, takes $O(\sum_A |A|^3)=O(n^2)$ before
the local solves.

Use the partial undoing in Corollary~\ref{tl:both}, starting
with the internal block just described in exit coordinates.
At every flipped real pair the selected coordinates are now
physical. On every maximal untouched subtree the coordinates
may still use its exit basis. In these mixed coordinates the
table is exactly the congruence of $K^*$ by the untouched
basis changes, omitting probes internal to small parts.
In particular on $J\cup Z$ and on the probes for large
branches there is no change. For the products in
\eqref{tl:read}, the entries of the resulting forms on
untouched axes are simply in the untouched bases, by the
transpose on the left of this congruence. All this works
because a small part contains no turn with a compulsory
auxiliary. The external costs on both sides of the pivot
are bounded by $\preceq n^{3/2}k$ in
Corollary~\ref{tl:both}. Its internal kernel calculation uses
the displayed physical internal block with $B$ incorporated.
This is exactly \eqref{tl:flat} for these subtrees, since
propagating $B$ to the leaves is the downward calculation
within them. For an untouched small part one keeps its old
bases and updates its internal entries after the pivot, within
the same total $O(n^2)$ allowance. Its changed contacts are
included even when no real pair was selected in it.

\paragraph{Large kernels and pivot.}
Put $b=|J|+|Z|=O(1+m)$, also $O(n)$. For the large branches
the sets $J_C$ are nested or disjoint and their total ground
set has size at most $b$. A compulsory index may be the
border at its own branch and be inside a larger request.
This is allowed in Lemma~\ref{alg:kernels} since each request
has its own border. Along a largest-child chain the sets
are prefixes after ordering, and each index, including an
auxiliary assigned to its creating branch, occurs in the
largest set of $O(\log(2+n))$ chains. Thus the required
kernels cost $\preceq n(1+b)^{5/4}$. Multiply $K^*$ by
their vectors padded by zeros on the $b$ positions. This
takes a product of dimensions $O(n),b,O(n)$. Each extra
border contribution is a scaled column added in $O(n)$
time. Together with the principal pivot the cost is
$\preceq n^2+n^{3/2}m$ by \eqref{eq:pivotcost}, since also
$n(1+b)^{5/4}=O(n^2+n^{3/2}b)$. All probes and compulsory
indices can then be discarded. Include the resulting large
readouts as external rows when restoring the small bases.
A remaining terminal seal keeps its axes, with its selected
interchange and self block incorporated as in
Lemma~\ref{tl:seal}. These disjoint operations and forming
any new terminal records cost $O(n^2)$.

\paragraph{Returning upwards.}
The large hub forms are now in the new coordinates at the
bottom of the large part of the calculation. Use the
short-height procedure of Lemma~\ref{alg:fans} to choose
the new hubs and rows. Specifically, one fan on a set of
$a$ axes changes at most $H$ ancestor readouts and uses
$O(aH)$ operations there. The sum of $a$ is at most $nH$.
The resulting $O(nH^2)$ cost fits \eqref{tl:pullcost}
since $H\le M$. Apply the fans to the actual table and
obtain the join entries using the interval schedule of
Lemma~\ref{alg:time}. As in Lemma~\ref{tl:clip}, reading the
rows outside a largest child suffices at each join, costing
only $O(n\log(2+n))$ whole rows. Alternatively, in a full
release use the dense adaptive procedure of
Lemma~\ref{alg:fans} for both choices and application, at
cost $\preceq n^{9/4}$. Its inputs here are the line readouts
already computed, just as after ordinary bordered solves.
The ordinary small fans have been clipped during the local
calculation. This proves all the stated bounds.
\end{proof}

\subsection{Repairing the upper part after a fee increase}\label{tl:weaksection}

In a preparation we expose more than the portion on which
fees will change. This allows us to replace the high part of
the price forest, keeping every remaining record closed. A
separate full repricing at each of the many ancestors would
not give the needed bound.

We measure height here by \emph{total length}. Fix an ordinary
upper part of the forest, down from the root, of height at
most $H$. The disjoint remaining components, called bottoms,
may have further ordinary structure and sealed descendants.
A bottom can itself be sealed. Temporarily set aside the live
singletons at the root. The bottom exits supply a direct sum
of spaces of $z$ coordinates. Use a common underlying vector
space $V$ for this sum throughout the repair. For example,
treat the current seals as the virtual leaves of
Lemma~\ref{tl:seal} and use the real axes elsewhere. In
this orientation all changes on $V$ will be basis changes.
Even a fan added at a virtual leaf is just such a change,
fixing its hub and its allowed exterior inputs. There are no
pivots in this repair. Write $K(x,y)$ for the alternating
form in this common space obtained from the join entries,
including those within the ordinary bottoms. In particular
we may use its contacts across any partition into bottoms.

\begin{proposition}[Repair using restricted prices]\label{tl:weak}
Assume $1\le H\le M$ in the medium band. The upper part has
only ordinary branches. Some disjoint small bottoms have
received fee increases and are repaired by
Proposition~\ref{tl:small}. All other bottoms are unchanged.
Suppose the original clearance is greater than
$300 b(n) H$. In addition to the small repairs and their
external action, one can restore a full price forest in
$\preceq n^2\sqrt H$ operations. The levels on $V$ at its
exit dominate the original exit levels. The live singleton
prices and the current realization are unchanged, ordinary
small branches are clipped, and the new clearance exceeds
$2H$.
\end{proposition}

\begin{proof}
We first describe the weaker price information retained as
a target. It can be restricted to arbitrary subsets of the
bottoms. Write $P_0$ for the maximum of the child levels
in a join and $P_1$ for the exit level. Retain these conditions.
\begin{enumerate}[label=(\roman*)]
\item A nonzero contact between vectors of distinct children
requires that their two child levels sum to a nonnegative
number.
\item At an old branch with physical hub readout $f$, base
hub price $\alpha$ and length $l$, retain $f$ as a fixed
linear form on the sum of the spaces below the branch.
Require $P_0(x)\ge\alpha$ when $f(x)\ne0$ and take
\begin{equation}\label{tl:target}
 P_1(x)=\max\{P_0(x)-l,\ \alpha+l\text{ if } f(x)\ne0\}.
\end{equation}
\end{enumerate}
The latter formula held in the original forest by
\eqref{sc:fan}--\eqref{sc:rise}. At a root of length zero
use the direct sum. Replace each bottom level by the level
at its repaired exit. Each replacement is increasing, so the
two conditions are valid with the same $f,\alpha,l$ by upward
induction, and all target levels dominate the original ones.
The form $K$ has not changed. In restricting to a subset of
bottoms, set the other coordinates to zero in these formulas.
Keep a branch even if only one child survives. It is possible
that $f$ vanishes on the remaining space. In that case all
levels on this branch decrease by $l$. The restricted exit
level is exactly the restriction of the level before removing
the other bottoms.

A basis adapted to a level has the property that each vector's
level is the maximum price of a basis term used with nonzero
coefficient. Given child bases adapted to $P_0$, if $f\ne0$
choose a least-price index $j$ seeing $f$, of price
$\beta\ge\alpha$. Normalize $f$ there and perform the fan.
Its basis change preserves the base filtration. Give $j$
the price $\max\{\beta-l,\alpha+l\}$ and all other axes their
old prices less $l$. This gives an adapted basis for
\eqref{tl:target}. For $f=0$ omit the fan. In both cases at
most one price can rise, and it rises by at most $l$ while
the others decrease by $l$. Hence, as in \eqref{sc:loss},
the price sum in any even exterior term cannot increase on
the ascent. Clearing cross contacts and using the fan cannot
increase it either. From the valid bottoms upwards we therefore
have the upper bound on price sums of all even exposed terms
by their input fees. This assertion needs no full span in
the restricted target.

\paragraph{Moving tests.}
A full forest with ordinary pairs and retained virtual leaves
may be subjected to a family of temporary singleton tests.
In this paragraph a selection has fee equal to the sum of the
physical fees of its real pairs and the exit sums of its chosen
virtual pairs. Give the tests mutual entries zero. Suppose
their target prices are $a_i$ and their starting prices are
$a_i+B$, with all starting contacts admissible. Suppose also
that for every two distinct tests, every regular selection
with exactly these two tests satisfies
\begin{equation}\label{tl:safe}
                       \text{selection fee}+a_i+a_j\ge0 .
\end{equation}
Then the tests may be lowered to target in two applications
of Corollary~\ref{wm:weak}, by grouping the tests according
to the parity of their starting price. Each call has duration
$B$. During the first call the other tests stay at their
starting prices, and during the second the first group
stays at target. At every earlier time of either call a pair
containing an active test has strict slack by \eqref{tl:safe}.
This gives the required absence of a tight pair both among
the active tests and after adding any one other test. The
reasoning remains valid after basis changes because regularity
of the tests with a selection is invariant under those changes.
In particular a fan at a retained virtual leaf changes neither
the allowed exterior vectors nor their fees. The two calls
can lower the level of a vector by at most $2B$ in total,
using the two-sided bound of Theorem~\ref{alg:fastmove}.
Afterwards discard the tests. We shall check the available
clearance and the bound on the durations below.

Two applications of this principle are needed.

\smallskip
\noindent\emph{Exit readouts.}
Let $P$ be a target level at a root and $p_i$ the prices of
an adapted basis. Take its coordinate readouts as the test
rows and target prices $a_i=-p_i$. The bound on even exterior
terms proves \eqref{tl:safe}. In fact for two tests to give
a nonzero constant they must contract with two exposed axes,
precisely those indexed by the two readouts, with price sum
$p_i+p_j$. When the tests reach target, the actual level
dominates $P$. Each actual basis vector has price at least
every $p_i$ of a readout detecting it, and linearity gives
the assertion for any vector.

\smallskip
\noindent\emph{Cross contacts.}
Let $D$ be the sum of a selection of whole children of one
join in the target tree, with $U_0$ the entire remaining
space. Let $P_D$ be the direct sum of the child exit levels
there. For vectors $x_i\in D$ use rows $K(x_i,\cdot)$ on
$U_0$, with $a_i\ge P_D(x_i)$. Use no contact between the
tests. To see \eqref{tl:safe}, take any selection on $U_0$
and do the target calculation up to that join. Introduce
the two test vectors there as a two-vector on the omitted
child spaces. Clear contacts to the other children, omitting
all contacts between omitted children. Continue to the top
with the target operations. The two vectors have no possible
earlier contractions with the retained inputs. At subsequent
joins they come from a single child and no further contraction
within that child is made. Thus the calculation is the
physical contraction for the two test rows, with no mutual
entry. This follows also by expanding $x_i,x_j$ in the
adapted child bases and using multilinearity and the contact
clearing formula \eqref{sc:contraction}. The introduced
price sum is at most $a_i+a_j$ and the exposure is even at
each subsequent ascent. A nonzero final constant gives
\eqref{tl:safe}. This argument treats two tests of the same
kind. We will use the two kinds in separate motions.

\paragraph{The recursion.}
Each problem specifies a set of bottoms and a target root above
them. It must return a full forest on those same axes with
exit level at least the target. With no bottoms, return the
empty forest without a test. With only one bottom, the
remaining target may still include a chain of total length
at most $H$. Its exit level is at most the bottom level plus
$H$. In the exit-readout operation one may therefore start
the tests at $-p_i+H$, which ensures admissible contacts, and
use $B=H$. This solves the problem.

For more than one bottom, place one unit of mass at each
remaining bottom. Starting from the specified root, descend
while some child has more than two thirds of the total mass.
At the stopping join choose one child or a union of children,
denoted by $D$, with mass between one third and two thirds.
If no single child suffices, each is smaller than one third
and we add them in order up to the first crossing of one
third. The join has enough mass for this by its choice.
Take $U_0$ to be everything else. Solve independently on $D$
with target the direct sum $P_D$ at the chosen child exits,
and on $U_0$ with target the restriction $P|_{U_0}$ of the
old problem's root level $P$. The outputs have levels
$Q_D\ge P_D$ and $Q_U\ge P|_{U_0}$.

To put the two solutions together first use the cross-contact
tests on $U_0$ from all the new exit basis vectors $x_i$ of
$D$, with target prices $Q_D(x_i)$. We claim $B=2H$ suffices.
For any $x\in D$, $y\in U_0$ with $K(x,y)\ne0$,
\begin{equation}\label{tl:cross}
                        P_D(x)+P(y)\ge-2H .
\end{equation}
Indeed split $y$ into its components at the other children of
the chosen join and the side children of successive ancestors.
One of these components has nonzero contact with $x$. At their
first common join the level of $x$ on its side is at most
$P_D(x)+H$, by \eqref{tl:target}. At the chosen join itself
one uses the maximum of the selected child levels for $x$.
On the opposite side, the relevant component of $y$ has
level at most $P(y)+H$, since levels can drop by at most
the length on going up, and a direct sum takes the maximum.
The cross-contact condition proves \eqref{tl:cross}. It
ensures admissibility with the indicated starting prices.
Having lowered the tests, replace them by the actual solved
forest on $D$. Its internal conditions still hold and all
contacts between its exits and the new exits on $U_0$ are
admissible by the tests. This yields a full forest on the
union.

Its new level $Q$ is a direct sum, equal to $Q_D$ on $D$
and at least $Q_U-4H$ on $U_0$. For $x\in D,y\in U_0$ we
have
\[
 P(x+y)\le\max\{P_D(x)+H,P(y)\}\le Q(x+y)+4H .
\]
Now perform the exit-readout operation for $P$ on the whole
problem with $B=4H$. The last inequality ensures admissible
starting contacts, and at target the required domination holds.
This completes the induction. At the top, restore the live
singletons at their unchanged prices. Their mutual contacts
are unchanged and the other contacts are admissible by
domination of the old exit level.

\paragraph{Independent problems at one depth.}
At a given recursion depth, form a direct sum of the problems
performing each one kind of test. Use no off-block contacts
in this temporary sum. In \eqref{tl:safe}, a singleton from
each of two distinct problems would give two odd blocks,
so cannot succeed. With both tests in the same block the
other blocks contribute only nonnegative fees, by the
even-term bound with no tests. Thus one can use the two
parity calls on the whole direct sum. By
Corollary~\ref{wm:weak} the basis changes do not mix
problems and idle parts without a moving test can stay
unchanged. Real contacts to other problems are carried as
external data. They play no role in deciding these motions.

At most $14H$ duration is needed at a recursion depth,
allowing both parities for each of $H,2H,4H$. Each recursive
child has at most two thirds of the parent's mass, so the
number of depths is at most $2b(n)+2$, using $(2/3)^2<1/2$.
Removing the old upper branches at the start costs at most
$H$ of clearance along any path. Splitting problems separates
whole bottoms. The joins between solutions are at a common
root of length zero. Thus no seal loses more clearance than
\[
                   H+14H(2b(n)+2)
\]
during the entire procedure. The hypothesis gives the
required margin before each call and more than $2H$ of
clearance afterwards. In the medium band $4H\le4M\le n$
by \eqref{sc:threshold}. Each call meets the duration and
clearance hypotheses of Corollary~\ref{wm:weak}. Supply $M$
as the clipping threshold at every call. The old small branches
and the outputs of the small repairs are clipped, so this
convention gives the required clipped ordinary branches by
induction. The small bottom repairs occur only in ordinary
parts containing no seal. They require no allowance from
this margin.

\paragraph{Computing and updating all test rows.}
We detail the work because forming an arbitrary dense product
at each join of the recursion would invalidate the bound.
Precompute the fixed forms $f$ in the common coordinates of
the bottom exits. Undo the old upper fans from top to bottom,
multiplying each ancestor readout through the fan it crosses
as in Lemma~\ref{tl:clip}. A fan on $a$ axes has at most $H$
ancestors and $\sum a\le nH$, so explicit row updates cost
$O(nH^2)$. Also pull the root contact table back to the
bottom exits by undoing these fans and adding the join
entries, with no turns in this upper part. As in the proof
of Proposition~\ref{tl:pull}, this costs $\preceq n^2H^{1/4}$.
Include the fixed readouts and the contacts to all other
bottoms and to singletons as external rows in the small
repairs. Henceforth use these repaired bottom coordinates
as common coordinates.

Determine the entire recursive partition in advance. At one
depth each old branch is used in at most one target tree.
Indeed when separating $D$ only the branches of the selected
children and their descendants are transferred to $D$, and
none of these is in the restriction to $U_0$. The chosen
join itself stays only on the $U_0$ side, even if only one
child survives there. Additional direct sums need no fans.
There are $O(n)$ branches at that depth, with at most $H$
per path. The partitions and their restricted forms can be
made by scanning the lists of descendants and copying the
needed entries in $O(n^2)$ per depth.

Before performing any test motions, compute for each depth the
adapted target bases by the construction after \eqref{tl:target}.
Restrict the fixed rows to the specified coordinates. On
choosing a fan, update the rows of the ancestors using
$O(nH^2)$ work in total at that depth. To get all the exit
readouts in bottom coordinates, apply the inverse list of
basis changes on the right of an identity matrix. The fan
supports are intervals in a traversal of the restricted forest,
so this costs $\preceq n^2H^{1/4}$ by Lemma~\ref{alg:time}.
The total list has $O(n\log(2+n))$ rows. Keep these readouts
available during the recursive solutions by carrying them as
external tests, in blocks of $O(n)$ rows, through every
motion of the current recursion depth. Use the paid action
on external rows in Theorem~\ref{alg:fastmove}. In particular
if the actual coordinate change is $A$, the new test table
for $E$ is $EA^{-1}$. The unused cross contacts are updated
on both sides by the same operation, using transposition.
Since independent problems never mix, their off-block data
can be carried in a separate square array with unused diagonal
blocks. Thus at every merge the contact tests on $U_0$ are
already the current cross block against the basis of $D$.
Reading, copying or reordering these entries takes at most
quadratic time per depth, apart from the logarithmic number
of test arrays. This includes putting back the saved singleton
contacts after their corresponding basis changes.

Each motion and each use of the external action costs
$\preceq n^2\sqrt H$, with a bounded number of motions and
a logarithmic number of arrays at one depth. Also
$nH^2=O(n^2)$ and $H^{1/4}\le\sqrt H$. The logarithmic
number of depths therefore gives the stated bound.
\end{proof}

\subsection{The medium-band schedule}\label{tl:schedule}

Recall $T,L,R,\rho,s_*$ from \eqref{sc:threshold} and the
band definitions there. The following cut is used repeatedly.
For $h\ge0$ start at the root and descend through large
branches whose cumulative length to the base is at most $h$,
including equality. At the first large branch exceeding $h$
stop and keep a virtual leaf there. If a small part is reached,
go through it down to the real pairs. All these small parts
are ordinary because a seal requires a large branch. At a
large stop keep an existing seal or install a new one.
Remove every seal traversed above the cut, by the single return
of Proposition~\ref{tl:pull}. The number of traversed large
branches per path is at most $h$, and the resulting clearance
is greater than $h$. The branch sets and lengths do not
change in this return. The test for where to stop uses the
stored lengths, child sizes and one running sum down each path.

Call a flip of a saved real bit a \emph{candidate} when the
new bit differs from the last observation in the epoch, or
when it has never been observed in this epoch. A switch at a
virtual leaf makes no change to saved real bits below it. The
remembered memberships used in this definition are separate
from the saved bits of \eqref{tl:test}.

\paragraph{Consumption.}
First decide if two singletons are available. On failure keep
the table. On success use the cut $h=0$ and the selection
with two singletons. Thus the large root children are
terminal, and every actual flip of a saved bit occurs in an
ordinary small root child. Observe all the candidates among
these flips. The saved bits involved were exposed before the
change and remain exposed, so the corresponding real pairs
have flipped in the witnessing tight change. The simultaneous
observations can use the same lift at all these indices.
Each increases a signed physical fee by eight. The post-pivot
repair of the small root children uses
Proposition~\ref{tl:small}, with all their flipped pairs
tagged, including the noncandidates with zero increase.
There are no ordinary ancestors to repair except for the
root cross contacts, which are included in the external
action. Its monotonicity preserves admissibility.

\paragraph{Preparing for a common move.}
This step starts at a stopped state. All returns in this step
use no singletons. Save a copy of the entry bits. Set $s=8L$,
make the cut $s$, and count its candidates $P_s$ by comparison
with the entry bits and the observation record. Continue
as follows.
\begin{enumerate}[label=\arabic*.]
\item Keep the bits just obtained for $s$. From the current
state make the deeper cut $Rs$, and count the candidates
$P_{Rs}$ from the same entry bits.
\item If
\begin{equation}\label{tl:trial}
                         P_{Rs}>R^d\max\{1,P_s\},
\end{equation}
replace $s$ by $Rs$ and repeat step 1. Otherwise keep the
state reached at $Rs$ and observe just the candidates counted
at $s$.
\end{enumerate}
There is no observation before the last test. The deeper
cut exposes every previously exposed real terminal.
Lemma~\ref{tl:selection} keeps all those bits unchanged.
Consequently each real bit flips at most once in the preparation,
and the comparisons with the entry bits give the cumulative
counts. The shallower candidates still give the observed
values at a single lift of the last cut. All returns before
these observations are neutral in the sense of
Lemma~\ref{tl:return}. Their composition is a tight change
without singletons.

After $i$ continuations we have
\[
            s=8LR^i,\qquad (R^i)^d\le\max\{1,P_s\}\le n .
\]
The second inequality follows inductively from
\eqref{tl:trial}. It proves termination after $O(\log(2+n))$
cuts and, at every attempted deeper cut,
\begin{equation}\label{tl:reach}
                    Rs\le 8LR\rho=s_* L\le M
\end{equation}
by \eqref{sc:fit}. All powers in the continuation test have
the fixed exponent $d$. A scan of the individual bits,
remembered values and marks and a bounded number depending
on $d$ of scalar operations suffice at a trial.

To reprice, temporarily take off the ordinary upper part
consisting of the large branches through depth $s$. The only
bottoms to reprice are small, since the shallower candidates
were exposed there. Use Proposition~\ref{tl:small} in each
of these bottoms on the entire set of its real flips in the
preparation. This use of activity deserves some care. The
first cut to reach a small bottom reaches the entire bottom.
At that return its real selection was active and remains
active in the reverse direction by Lemma~\ref{tl:active}.
Every later return before the observation keeps all of these
real bits. With no flip there, the old bases can be retained.
The only internal changes come from self contacts descending
from above, of nonnegative sums at the relevant exit by
the downward calculation for \eqref{tl:flat}. They preserve
the arm responses throughout the bottom. This shows that
the same return selection is active at the instant of the
increase. No restriction on the number of neutrals in the
other bottoms is needed.

The current clearance is greater than $Rs$. Use
Proposition~\ref{tl:weak} with $H=s$, including its rule for
transporting the old readouts through the small repairs.
The returned clearance is greater than $2s\ge 2L$. In
particular all these motions and the following width trial
can be made without opening a seal. The paid and unpaid
candidate choices have the following precise relation.
If $c$ marks are changed in the preparation, then
\begin{equation}\label{tl:charges}
               P_s=c,\qquad P_{Rs}\le R^d(1+c) .
\end{equation}

\paragraph{Width, motion and release.}
The state is still stopped. Indeed neutral changes preserve
the possible tight singleton sets, and each observation only
increases the relative cost of a competitor differing at the
observed index. Test the width at the \emph{new} prices.
Use Corollary~\ref{wm:common} with cap $L$ and make the common
move. We explain why the stopping tests in this corollary
also have their physical meaning in the cut representation.
At each integer trial time through which the current forest
has been maintained, \eqref{tl:cost} gives the physical lower
bound for every support, and equality for two specified
singletons is equivalent to the root test by
Lemma~\ref{tl:seal}. This holds on a restriction to the
selected singleton positions as well, since the other
singletons are prescribed empty. Consequently before the
first physical equality the test cannot stop the scan,
and at that equality it must detect a choice if the scan
continues. This uses only the equality assertion for the
virtual inputs. It does not require the minimum cost of a
strictly slack selection of virtual inputs to be attained
by a real choice. The trial and the actual movement preserve
the saved bits and the offsets. They change no real
memberships. As in the ordinary case, the resulting common
movement is the one of Lemma~\ref{sc:width}.

At release return all the way to the real pairs with no
singleton and no observation. This removes all records.
The saved bits now give an actual regular origin, since
with no records the all-empty input represents its own
lift. The ordinary forest gives its matrix by undoing the
ordinary basis changes and adding back the join entries.
If the release was for Rule~3, use
Corollaries~\ref{wm:dense} and~\ref{alg:dense} on this
ordinary state. The resulting unmarked consumption is
maximum and ends the epoch.

\begin{theorem}[Lower-band implementation]\label{tl:tail}
The lower stages and releases of Section~\ref{sc:digit} have
the stated numerical interpretation for every finite prefix.
Their implementation satisfies parts (i) and (iii) of
Proposition~\ref{sc:costs} for the lower band with $C_0=O(1)$.
In particular their total cost in a digit is
$\preceq s_* n^{5/2}$, including full releases, unsuccessful
searches and all width trials.
\end{theorem}

\begin{proof}
Start each medium epoch with the ordinary representation,
clipped on the small branches by Lemma~\ref{tl:clip}. The
construction above preserves its conditions, including
\eqref{tl:test} and the common lift of visible bits. More
explicitly, from any current witnessing origin of the
prescribed value, a return gives another such origin related
by a tight pivot or by retaining that origin. All required
observations can be made at the new one, and every motion
preserves the selected physical origin. This proves the
finite-prefix assertion by induction, and permits the use
of Proposition~\ref{sc:budget} and Lemma~\ref{sc:tail}
throughout the following counts.

\paragraph{Saved-bit flips.}
For a medium epoch let $P$ count all candidates, including
those on which no observation was made, up to the final
release. Before release every real flip is counted in a
consumption or a preparation. A flip which is not a candidate
ends at the remembered bit. There is no intervening change
to the remembered bit before the next real flip of that pair,
since the only observations are on candidates, and a virtual
interchange does not change the saved bit. Thus the next
real flip at that index is a candidate. This also holds
across changes of which parts are sealed. It gives
\[
                  \sum k\le 2P+n
\]
before the final release. At most $n$ further real flips
are possible in the release. By \eqref{tl:charges}, and by
observing every candidate in a consumption, we have
\[
              P\le R^d\left(\#\text{stages}+\sum c\right),
\]
where $c$ counts the mark changes of a stage. Since $d$ is
fixed, $R^d$ is a power of a logarithm up to a constant.
This accounts for the real-flip terms of \eqref{tl:pullcost}
and \eqref{tl:patch} by
$\preceq n^{5/2}+n^{3/2}\sum c$, using the stage count of
Lemma~\ref{sc:tail}.

\paragraph{Records and their stored rows.}
There are $\widetilde O(T)$ cut operations in an epoch since
each stage uses at most logarithmically many. At one cut the
large stops are disjoint and number at most $n/M$. Their
sizes sum to at most $n$, their squared sizes to at most
$n^2$. Only at these stops need we install records or absorb
a new self block into a retained record. One absorption per
stop suffices because there is just one graph after the
simultaneous pivot. Even if a retained record receives
a fan increment several times, this accumulates in its
single row and creates no exceptional row of $T-I$.
No operation at a stop changes any record below it.
The repair of Proposition~\ref{tl:weak} and the common
motion use no pivot or new seal. Thus over all the cuts,
including the full release, the sums of $r$ and of
$\sum_C(1+r_C)$ from Proposition~\ref{tl:pull} are
$\widetilde O(Tn/M)=\widetilde O(n)$. Indeed a removed
record is charged once to its creation, and each of its
exceptional rows to one of its absorptions. The sum of
$\sum_C a_C^2$ for removed records is
$\widetilde O(Tn^2)=\widetilde O(n^{5/2})$, by charging the
squared size to creation.

These counts include the cost of storing and recovering
the data. At a new stop create the two matrices and the
exceptional-row list by local initialization. The original
child arrays are retained by references. Below a seal they
are left unchanged until the operation returning through
that seal. When retained beneath another seal, their records
stay with their own branches. A traversal can use pointers
to the children with one indicator for a seal and its record
at the branch, skipping its descendants whenever it stops.
Replacing a record at the same branch uses its previous
matrices for \eqref{tl:absorb} before discarding them. No
past version is used again. All scans, temporary copies and
reorderings of the exposed forest outside the large records
take at most quadratic work per cut or motion, by the
representation before Proposition~\ref{tl:pull}. If a motion
is tried and then repeated from its entrance, one can copy
this exposed part and the currently accumulated fan rows,
sharing the unchanged matrices of the seals. They are only
read or updated when actually processing the respective
stops or removing the records. This explains in particular
why a long chain of nested seals does not require copying
all their full matrices at every trial.

\paragraph{The remaining terms.}
In a consumption use $H=1$ in \eqref{tl:pullcost}.
In a preparation the maximum traversed large-branch count
per path is at most the cutoff $Rs\le s_*L$, since all
lengths are positive integers. Thus the first term in
\eqref{tl:pullcost} over the trials of one stage is
$\preceq n^2\sqrt{s_* L}$. This also covers the weak repair
and the common motion by Proposition~\ref{tl:weak} and
Corollary~\ref{wm:common}. Decision alone is quadratic.
The dense first term at release, and a possible individual
move and maximum consumption, fit $\preceq n^{5/2}$.
This proves the claimed medium service bounds, in aggregate.

In a smallest-band epoch keep the ordinary clipped forest
throughout. Use Corollary~\ref{alg:dense} for each
two-singleton search and any resulting pivot and repair.
Clip again as necessary by Lemma~\ref{tl:clip}. Their cost
$\preceq n^{9/4}$ is at most $\preceq n^2u$.
Use Corollary~\ref{wm:common} with no cap for the common
moves, paying $\preceq n^2\sqrt{1+\delta}$ at the actual
width. There are no observations or saved records in this
band, and Rule~3 has the same dense allowance as before.
This proves the smallest-band bound. Summing as in
Proposition~\ref{sc:costs} gives the result.
\end{proof}

\section{Proof of the main theorem}\label{sec:finish}

We assemble the algorithm and close the recursion. The distinction
between two size parameters is useful. The size of a completed
problem will mean the number $m$ of optional pairs. In
\eqref{eq:completed} and in Corollary~\ref{sc:gauge} there are
$2m$ mandatory axes at the sign digit. The working dimension
bound $n$ of the digit procedure can always be taken between
$1+m$ and $K(1+m)$ for an absolute $K$, including padding
for \eqref{sc:carry-floor}. A recursive call starts with a fresh
bound computed from its own pair count.

\subsection{The complete procedure}

Given the two representations and the integer weights, do the
following, with the fixed orders for resolving ties from
Section~\ref{sec:arithmetic}.
\begin{enumerate}
\item Form the alternating lift \eqref{eq:lift}, pair the
public decisions and give private decisions unconstrained
partners. Make the completion matrix and costs
\eqref{eq:completed}. Retain the label lists from the reduction.

\item Run the signed digit loop of Theorem~\ref{sc:scaling}
on these costs. Initialize the first digit at the sign
entrance. At each later digit form the entrance by
Proposition~\ref{sc:carry}, updating the residues and
resetting the marks. Within a digit use the stages and
the epoch test \eqref{sc:stay} of Section~\ref{sc:digit}.
In particular the order within a stage is search, reduction
and crossing test, followed when required by movement. Use
the following implementations.
\begin{itemize}
\item With more than $128M$ singletons at entry, observe
all pairs, install the ordered flags and use the capped
search of Theorem~\ref{rt:consume}. Apply each success and
observe its flipped pairs immediately. Maintain the two
tables by Proposition~\ref{on:upper}.
\item In either lower band use Theorem~\ref{tl:tail}.
Search for two singletons at a time. Prepare for the
capped common move in the medium band, and use the
uncapped width in the smallest band.
\item At Rule~3 release the current representation, move
the selected sites through their individual widths and
use the dense maximum consumption of
Corollary~\ref{alg:dense}. At every epoch end return to
an ordinary forest for the next entrance or for the carry.
\end{itemize}

\item Read the optional pairs in the final origin. If a
penalty slot was used, report infeasibility. Otherwise return
the complement on the original slots decoded by
Proposition~\ref{prop:reduction}.
\end{enumerate}
An internal call from Theorem~\ref{sm:small} uses step 2 alone
on the input of Corollary~\ref{sc:gauge} and retains the
indicated chart, prices, sign and pair basis changes. No
internal call needs witnesses for a projected intersection.

\subsection{Uniformity and termination of the recursion}

\begin{lemma}\label{fin:recursion}
For every sufficiently small $\delta>0$ the completed problems
of step 2 with integer costs of absolute value at most $P$
can be solved, including the extra output for a recursive call,
in
\begin{equation}\label{fin:time}
                C(1+m)^{5/2+\delta}\log(2+P)
\end{equation}
unit-cost operations. Here $C$ depends on $\delta$ alone.
\end{lemma}

\begin{proof}
Fix $0<\delta<1/16$. Choose the integer $d$ of
\eqref{sc:threshold} with $1/d<\delta/8$. Use fixed
multiplication formulas and sufficiently small positive slack
for every use of $\preceq$ outside the recursive calls. There
are only finitely many estimates to compose at one level.
Their logarithmic factors are powers of $\log(2+n)$ except
for the displayed number of digits. In particular the number
of bits of a recursive weight is accounted for at the
recursive call.

The only recursive optimization calls are in the smaller
children in Theorem~\ref{rt:consume}. By its definition of
$h$ and \eqref{sm:calls}, each such call has
\[
                        i\le h\le n^{3/4}
\]
pairs and weights bounded by $n$. For all sufficiently large
$m$ this gives $i<m$. Fix a constant cutoff, to be increased
below. For $m$ below the cutoff there is a direct version of
step 2. Keep the full price forest. In a capped search enumerate
all subsets of the singletons and pairs, discarding gains
above the cap. Test regularity by elimination and equality
by scalar sums. Maximize the number of singletons and then
the number of pairs. This gives both required inclusion
conditions. In a lower search enumerate supports for two
singletons, with no optional observations or changes of
representative. Use full movement and width trials, dense
repair and the same carry. Enumeration branches twice per
index using a membership array and takes a bounded number
of operations at bounded $m$. The bound on the other work per
digit is independent of the magnitudes of prices by
Lemmas~\ref{alg:jump}, \ref{alg:width} and~\ref{alg:reprice}
and the finite-prefix bounds of Section~\ref{sc:account}.
This base case produces the chart too.

Induct on $m$. Assume \eqref{fin:time} for the smaller calls,
so they terminate and give the required data by
Corollary~\ref{sc:gauge}. Thus all subroutines used during
a stage terminate on their prescribed inputs. The hypotheses
of Proposition~\ref{sc:budget} are maintained by
Theorems~\ref{sc:scaling}, \ref{rt:consume} and~\ref{tl:tail},
with the upper and dense implementations just proved. Its
finite-prefix argument gives termination and optimality in a
digit. The signed prefix loop terminates and returns an
optimum at the original costs by Theorem~\ref{sc:scaling},
also when $P=0$. The additional chart calculation takes
$O((1+m)^2)$ per digit.

For the time bound, the inductive coefficient to be inserted
for $c$ in \eqref{sm:bound} is at most
\[
                   C(1+n^{3/4})^\delta \log(2+n).
\]
By Proposition~\ref{on:upper}, Theorem~\ref{tl:tail} and
Proposition~\ref{sc:costs}, the per-digit cost is
$\preceq (s_*+1+c n^{-1/8})n^{5/2}$.
There are $O(\log(2+n(1+P)))$ digits, and
$\log(2+n(1+P))=O(\log(2+n)\log(2+P))$.
Using $s_*=O_d(n^{1/d}\log(2+n))$ and allocating the
remaining slack and logarithms within $\delta/2$, the total
is at most
\begin{equation}\label{fin:induction}
       C' n^{5/2}\log(2+P)
           \left(n^{\delta/2}
                     + C n^{\delta/2-1/8+3\delta/4}\right),
\end{equation}
where $C'$ is independent of $C,m,P$ and the field. The
multiplication constants are uniform by Lemma~\ref{alg:mm}.
The estimate is obtained before choosing the induction
constant. Both powers in parentheses are strictly less
than $\delta$. Increase the cutoff so that above it the
coefficient of $C$ in \eqref{fin:induction} is at most half
of $(1+m)^{5/2+\delta}\log(2+P)$, using $n\le K(1+m)$.
Then choose $C$ large enough for the remaining term and all
base cases. This proves \eqref{fin:time} with the same
parameters at every recursive level.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given $\varepsilon>0$, choose
$0<\delta<\min\{1/16,\varepsilon/2\}$.
Proposition~\ref{prop:reduction} gives $m=O(N)$ and
$P\le1+2|E|W$. Its two correspondences and the penalty
test show that the optimum found in step 2 yields exactly
the required answer in step 3. Lemma~\ref{fin:recursion}
proves termination and bounds the cost by
\[
      O_\delta\!\left(
        N^{5/2+\delta}\log(2+N)\log(2+W)\right).
\]
Absorb $\log(2+N)$ into $O_\varepsilon(N^{\varepsilon-\delta})$
and include the quadratic reduction and decoding. Every
operation used in a search has been given over the original
field. The formal variables of the span and valuation arguments
are absent from the procedure. This gives a deterministic
algorithm for all the stated inputs, with the asserted cost.
\end{proof}

\subsection{Formal verification}\label{sec:verification}

The file \path{FastLDMI/Main.lean} states Theorem~\ref{thm:main} in Lean~4 as
\begin{center}
\small\path{FastLDMI.weighted_linear_delta_matroid_intersection}.
\end{center}
For each positive $\varepsilon$ the
theorem gives a deterministic program for all valid inputs.
Its execution supplies both the answer and the cost. The theorem
proves termination, optimality with both private witnesses or a
correct report of infeasibility, and the stated bound on unit-cost
operations. The bound concerns the pseudocode. It does not measure
bit complexity or the time taken to check the proof.

The project directory in \href{https://github.com/tomabou/math}{\texttt{tomabou/math}} is
\begin{center}
\small\path{weighted-linear-delta-matroid-intersection-scaling}.
\end{center}
Its \path{VERIFICATION.md} describes the version~26 kernel check
and identifies the checked sources. The mathematical proof
above and in Appendix~\ref{app:integral} can be read independently
of the formalization.

\paragraph{Use of AI.}
OpenAI Codex assisted in developing the algorithm and its proofs,
writing the manuscript, and constructing and checking the Lean
formalization.

\appendix
\section{Integral formulas for rectangular matrix multiplication}\label{app:integral}

We give the upper-bound argument of~\cite{oai} in the form used
in Section~\ref{sec:arithmetic}. Two features of the argument
matter here. It gives a bound for each rectangular shape, and
the final formulas have integer coefficients. Consequently the
same finite tables can be used in every characteristic.

\begin{proposition}[Integral rank bound]\label{app:rank}
Let $x,y,z>0$ be real and let $s>U(x,y,z)$, with $U$ given
by~\eqref{eq:U}. For some integer $m\ge2$ the multiplication
tensor of shape
\[
  \bigl(\lceil m^x\rceil,\lceil m^y\rceil,\lceil m^z\rceil\bigr)
\]
is a sum of strictly fewer than $m^s$ simple tensors over
$\mathbb Z$.
\end{proposition}

For shape $(a,b,c)$ this tensor is
\[
  M(a,b,c)=
    \sum_{i=1}^a\sum_{j=1}^b\sum_{k=1}^c
       e_{ij}\otimes e_{jk}\otimes e_{ik}.
\]
The first two legs give the coefficients of the linear forms
multiplied together, and the third leg gives the contribution
to all output coordinates. A simple tensor is the tensor product of
three vectors. By rank over a commutative ring we mean
the minimum number of simple tensors with entries in that ring
whose sum equals the given tensor.

We first work over $\mathcal O$, the ring of algebraic integers
in $\overline{\mathbb Q}$. This ring allows arbitrarily long
interpolation with invertible Vandermonde matrices. After a
comparison argument in the spirit of Strassen's asymptotic
spectrum~\cite{strassen}, we bound the possible values of a
multiplicative, additive measure on the three pairings in a
matrix product. The key is to use polynomial multiplication with
one input shared across several blocks. We give the comparison,
the cost of separating these blocks and the growth argument
explicitly. We return to $\mathbb Z$ at the end.

\subsection{Tensor comparison}

All tensors here have three finite coordinate sets, called
$X,Y,Z$ when their order matters. Write $A\le_{\rm r}B$ if
$A$ can be obtained from $B$ by separate $\mathcal O$-linear
maps on the three legs. This is a preorder by composition.
The direct sum uses disjoint coordinates on each leg, and
the product pairs corresponding legs, with entries
$(AB)_{(i,u),(j,v),(k,w)}=A_{ijk}B_{uvw}$. Up to renaming coordinates these operations
make the collection of tensors a commutative semiring.
Indeed, different parenthesizations, exchanges of factors and
distribution over a direct sum simply relabel the underlying
coordinates on each leg. In this semiring use $+$ and juxtaposition
for these operations. The zero has empty coordinate sets and the
unit has one entry, $1$. Both operations preserve $\le_{\rm r}$
in each argument, by direct sums and products of the three maps.
The zero maps show $0\le_{\rm r}A$. The natural number $d$ is
the direct sum of $d$ units. Thus $A\le_{\rm r}d$ says exactly
that $A$ has rank at most $d$ over $\mathcal O$, by taking the
columns of the three maps as the vectors of the summands.
For each $A$ fix a finite such upper bound $R_A$, for instance
the number of entries.

A \emph{character} is a function $f$ from this semiring to
$\mathbb R_{\ge0}$ preserving $0,1$, addition, multiplication and
the preorder. In particular $f(A)\le R_A$. For a tensor containing
a unit entry, projection onto it and rescaling give $f(A)\ge1$.

\begin{lemma}[Strict comparison]\label{app:comparison}
If $T$ is a tensor, $d\ge1$ an integer and $f(T)<d$ for every
character, there is a constant integer $H\ge1$ such that
$T^k\le_{\rm r}H d^k$ for all integers $k\ge1$.
\end{lemma}

\begin{proof}
Temporarily enlarge the preorder by putting
\[
 A\le_* B\quad\Longleftrightarrow\quad
  A+T C\le_{\rm r} B+d C\quad\text{for some tensor }C.
\]
For transitivity add the witnesses, applying one comparison after
the other. Addition preserves the relation, and multiplication
by $E$ multiplies its witness by $E$. It contains $\le_{\rm r}$
and gives $d\le_* T$ by the witness $1$.

We claim there is a tensor $D$ such that $D+1\le_*D$.
Suppose there is none. We first construct a \emph{state}, an
additive real function on the tensors which is monotone for
$\le_*$ and takes $1$ to $1$. Its values necessarily belong to
$[0,R_A]$ at $A$, since additivity gives the value zero on $0$.

Use a rational vector space with basis $[A]$, one symbol for each
tensor in the semiring. Form the cone of finite nonnegative
rational combinations of
\[
 [B]-[A]\quad(A\le_*B),\qquad
 \pm\bigl([A+B]-[A]-[B]\bigr).
\]
It cannot contain $-[1]$. Otherwise, on clearing denominators and
expanding multiplicities, we would have
\[
 -r[1]=\sum_i([B_i]-[A_i])+\sum_j(U_j-V_j),
 \qquad r\ge1,
\]
where $A_i\le_*B_i$, and $U_j,V_j$ are the two sides of one of
the additive identities in either order. Move all negative terms
to the other side. This is an equality of multisets of symbols.
Taking their direct sums gives
\[
 \sum_i A_i+D_0=r+\sum_i B_i+D_0
\]
with the same $D_0$ on both sides, since the two sums represented
by $U_j,V_j$ agree. This implies $D+1\le_*D$ with
$D=\sum_i B_i+D_0$, a contradiction.

The functional $[1]\mapsto1$ is therefore nonnegative on the
part of the cone in its one-dimensional domain. Extend it one
basis element $v=[A]$ at a time. For the preorder on vectors defined
by the cone, the value of $v$ must be at least the values of all
old vectors below it and at most the values of all old vectors
above it. These bounds are compatible by transitivity, and
$0\le v\le R_A[1]$ by the generators (in particular $[0]$ and
$-[0]$ belong to the cone). Choose any real value in the resulting
closed interval. For a new vector $w+t v$ in the cone, $w$
old, the condition on its value is a lower bound from
$-w/t\le v$ if $t>0$, an upper bound from $v\le-w/t$ if
$t<0$, and already satisfied if $t=0$. This construction
exhausts the basis, since the ring and hence the family of finite
tensors up to relabeling are countable. Applied to the symbols,
the extended functional is a state.

We next obtain a multiplicative state. The set $K$ of states is
convex and compact in the topology of pointwise convergence,
being closed in a countable product of compact intervals.
Equivalently one can extract convergent subsequences by a
diagonal argument. For each $z=1+A$ the transformation
\[
    L_z f(B)=f(zB)/f(z)
\]
preserves $K$, since multiplication preserves $\le_*$ and
$f(z)\ge1$. We show that any nonempty compact convex subset
of $K$ preserved by $L_z$ contains a state with
$f(zB)=r f(B)$ for all $B$ and some $r\ge1$.

Take $g$ in this subset, put $a_j=g(z^j)$ and
$r=\limsup_{j\to\infty}a_j^{1/j}$. We have
$1\le a_j\le R_z^j$. For $\delta>0$ put
$\rho=r/(1+\delta/2)$ and $S_N=\sum_{j=0}^N a_j\rho^{-j}$.
Then $S_N\to\infty$ and
$\limsup S_N^{1/N}=1+\delta/2$, by bounding the terms above
by geometric sequences with any larger rate and using the last
term for the lower bound. There are arbitrarily large $N$ with
\[
    a_{N+1}\rho^{-N-1}\le \delta S_N,
\]
since otherwise the sums would eventually grow by a factor
exceeding $1+\delta$ at each step. Choose such an $N$ with
$S_N\ge1/\delta$. The state
\[
   f_\delta(B)=\frac{1}{S_N}\sum_{j=0}^N \rho^{-j}g(z^j B)
\]
belongs to the subset, being a convex combination of
$L_z^j g$ with weights $a_j\rho^{-j}/S_N$.
Subtracting the two shifted sums gives
\[
 \left|f_\delta(zB)-\rho f_\delta(B)\right|
 \le \frac{\rho R_B}{S_N}
       \bigl(a_{N+1}\rho^{-N-1}+1\bigr)
 \le 2\rho R_B\delta,
\]
where $g(z^j B)\le a_j R_B$. A limit point as $\delta$ tends
to zero has the asserted property.

Keep the states satisfying these equations for this fixed $r$.
They form a nonempty compact convex set preserved by every
$L_w$ with $w=1+E$, since $zw=wz$. Starting with $K$, repeat
for the countably many $1+A$ and take the intersection of the
nested compact sets. For a resulting state $f$, evaluation at
$B=1$ identifies each eigenvalue with $f(1+A)$. Subtracting
$f(B)$ from $f((1+A)B)$ gives $f(AB)=f(A)f(B)$. Thus $f$ is
a character, yet $d\le_*T$ implies $d\le f(T)$. This proves
the claim about $D$.

Finally lift $D+1\le_*D$ to the original comparison. For a
single $C$ we have $D+1+TC\le_{\rm r}D+dC$. Using this
inequality $l$ times with the same summand $D$ gives
\[
  D+l+T(lC)\le_{\rm r}D+d(lC).
\]
Choose $l$ large enough that $T(D+1)\le_{\rm r}l$, and set
$E=lC+D+1$. Then
\[
 TE\le_{\rm r}D+l+T(lC)\le_{\rm r}D+d(lC)\le_{\rm r}d E.
\]
It follows that $T^k\le_{\rm r}T^k E\le_{\rm r}d^k E$,
by successive use of this comparison with one copy of $E$.
Taking $H\ge\max\{1,R_E\}$ proves the lemma.
\end{proof}

\subsection{Pairings, interpolation and sharing}

Fix a character $f$. On legs $X,Y,Z$ let $D_X(d)$ have a
singleton first leg and the identity pairing of length $d$ on
the other two legs, so its entries are $\mathbf 1_{j=k}$.
Define $D_Y,D_Z$ with the indicated singleton leg. For $d\ge1$,
\begin{equation}\label{app:dots}
   f(D_X(d))=d^{p_X},\qquad
   f(D_Y(d))=d^{p_Y},\qquad
   f(D_Z(d))=d^{p_Z}
\end{equation}
with the three exponents in $[0,1]$. Indeed the values are
nondecreasing under increasing $d$, between $1$ and $d$, and
multiplicative in $d$ by pairing indices. Take
$p_X=\log_2 f(D_X(2))$ and bound the value at $d^j$ by the
values at the two powers of two bracketing $d^j$. Taking $j$th
roots and passing to the limit proves the assertion for $X$,
and this reasoning applies to each leg. In particular
\[
   f(M(a,b,c))=c^{p_X}a^{p_Y}b^{p_Z},
\]
since the shared indices $k,i,j$ in the three pairs of legs
give respectively $D_X(c), D_Y(a), D_Z(b)$ in the tensor product.

\begin{lemma}[Interpolation]\label{app:interpolation}
For every $l\ge1$ there are $l$ units of $\mathcal O$ with all
pairwise differences units. Let $P(t)$ be a tensor whose entries
are polynomials over $\mathcal O$ of degree at most $l-1$.
If $P(t)\le_{\rm r}T$ for all units $t$, then each coefficient
tensor is a restriction of $lT$, and $f(P(0))\le f(T)$.
\end{lemma}

\begin{proof}
Starting with $S=\{0\}$, adjoin a root of
$\prod_{\alpha\in S}(t-\alpha)-1$ in $\overline{\mathbb Q}$.
The new element is integral over $\mathcal O$ and hence over
$\mathbb Z$. Indeed one can adjoin the finitely many coefficients
to $\mathbb Z$ and then the root, obtaining a finitely generated
$\mathbb Z$-module by successive use of the monic relations.
For the column $v$ of its generators, multiplication by any
element $\beta$ gives $\beta v=Bv$ with $B$ integral.
Multiplying by the adjugate of $\beta I-B$ gives
$\det(\beta I-B)=0$ since $v\ne0$. All the differences with the old
elements have product one, so are units. Repetition supplies
the desired nonzero nodes.

The Vandermonde determinant is a unit, so each coefficient is
the same $\mathcal O$-linear combination of the evaluations
at these nodes in every entry. Such a combination is a
restriction of the direct sum of $l$ copies of $T$. Use the
local maps for each evaluation on its own copy, scaling the
first map by the interpolation coefficient, and sum their
images into the common target on each leg. There are no terms
from unequal copy indices. Apply this assertion to the tensor
power $P(t)^j$ of degree at most $j(l-1)$, whose unit evaluations
are restrictions of $T^j$ and whose constant term is $P(0)^j$.
It gives
\[
 f(P(0))^j\le \bigl(j(l-1)+1\bigr)f(T)^j.
\]
Take $j$th roots and let $j$ tend to infinity.
\end{proof}

In particular one may assign integer weights to the coordinates
of each leg, provided every nonzero entry has nonnegative total
weight. Keeping just the entries of total weight zero cannot
increase $f$. Multiply coordinates by the respective powers
of $t$ for a unit $t$, and apply Lemma~\ref{app:interpolation}
to the resulting polynomial array. Its degree is bounded by
the largest supported weight. This use of interpolation requires
no continuity of $f$.

Let $l\ge1$ and let $A_0,\ldots,A_{l-1}$ have the same first leg. Place their
second legs on disjoint sets of coordinates, and do the same
with their third legs, while keeping the first coordinates
shared. Denote the resulting tensor by $S$. Thus
\[
 S(x,(h,y),(j,z))=
 \begin{cases}
  A_h(x,y,z)&h=j,\\
  0&h\ne j .
 \end{cases}
\]
The coordinate ranges of $y,z$ may depend on the label.
The following inequality is the reason to distinguish this
construction from a direct sum on all three legs.

\begin{lemma}[A shared leg]\label{app:shared}
If $p_X>0$, then
\[
      f(S)^{1/p_X}\ \ge\ \sum_{h=0}^{l-1} f(A_h)^{1/p_X}.
\]
\end{lemma}

\begin{proof}
We first give an explicit separation for $l\ge1$. It yields
\begin{equation}\label{app:separate}
    l^{p_X}\sum_h f(A_h)\le 6l\, f(S).
\end{equation}
Duplicate the first coordinates to $(g,x)$, the second to
$(h,y,u)$ and the third to $(j,z,v)$, where $g,u,v$ run from
$0$ to $l-1$. These duplications are linear maps. For a unit
$t$ give these three kinds of coordinates the factors
\[
       t^{3l+2g},\qquad t^{u-h},\qquad t^{-v-j},
\]
respectively. A supported entry has $j=h$, so the total
exponent is $3l+2g+u-v-2h$, between $0$ and $6l-1$.
By extracting coefficient $3l$ we can retain exactly the
entries with
\[
        j=h,\qquad 2(g-h)+u-v=0
\]
using $6l$ full copies of $S$, by Lemma~\ref{app:interpolation}.
On this array now use weights
\[
       g^2,\qquad hu-h^2,\qquad -jv.
\]
On the retained entries the total is $(g-h)^2$. Keeping the
zero-weight part thus forces $g=h=j$ and $u=v$. The result is
the full direct sum of the tensors $A_h D_X(l)$. Additivity,
multiplicativity and~\eqref{app:dots} give~\eqref{app:separate}.

To remove the fixed loss take $S^N$. Its shared blocks are
indexed by words of length $N$ on the $l$ labels. Each block
is the product of the tensors indexed by its letters. Fix
multiplicities $c=(c_0,\ldots,c_{l-1})$ of the letters, with
sum $N$, and let $L_c$ be the number of words with these
multiplicities. By projecting on the second and third legs we
can keep just these $L_c$ blocks, sharing the whole first leg.
Their character values all equal $\prod_h f(A_h)^{c_h}$.
Use~\eqref{app:separate} with $l$ there replaced by $L_c$ and
cancel the count of equal values to obtain
\[
       L_c^{p_X}\prod_h f(A_h)^{c_h}\le 6 f(S)^N.
\]
Taking $1/p_X$ powers and summing over the at most $(N+1)^l$
multiplicity vectors now gives
\[
   \left(\sum_h f(A_h)^{1/p_X}\right)^N
   =\sum_c L_c\prod_h f(A_h)^{c_h/p_X}
   \le (N+1)^l\,6^{1/p_X}f(S)^{N/p_X}.
\]
Taking $N$th roots and passing to the limit proves the lemma.
\end{proof}

\subsection{Two filtrations of convolution}

For $m,n\ge0$ integral, let $P_{XY}(m,n)$ be the coefficient
tensor of polynomial multiplication with input degrees at most
$m,n$ on $X,Y$ and output on $Z$. Thus its entries are
$\mathbf 1_{i+j=k}$, with $0\le i\le m$, $0\le j\le n$,
$0\le k\le m+n$. Subscripts on $P$ can be any two different
legs, leaving the third for the output. Interchanging the order
of the two named inputs and the two degrees gives the very same
array. Write
\[
    F_{XY}(m,n)=f(P_{XY}(m,n)).
\]
For each orientation the analogue of Lemma~\ref{app:shared}
holds with the exponent of its shared leg, since all the
coordinate maps in that proof can be made with permuted leg
names. Also
\begin{equation}\label{app:polyprice}
    1\le F_{XY}(m,n)\le m+n+1 .
\end{equation}
The tensor has a unit entry. For the upper bound evaluate the
two input polynomials at $m+n+1$ of the nodes of
Lemma~\ref{app:interpolation}, multiply corresponding values
and interpolate, using the inverse Vandermonde matrix over
$\mathcal O$.

Fix $m$ and suppose $p_X>0$. Define sequences
\[
  A(n)=F_{XY}(m,n)^{1/p_X},\qquad
  B(n)=F_{XZ}(m,n)^{1/p_X}.
\]
We prove
\begin{align}
  A(n+2)+A(n)&\le2A(n+1), \label{app:concavity}\\
  2A(n)+B(n)&\le A(3n+m+2). \label{app:triple}
\end{align}
They also hold with $A,B$ exchanged, by making the other
choice for the second input in the constructions below.

For~\eqref{app:concavity} use the tensor
$P_{XY}(m,n+1)D_X(2)$. It takes a polynomial $a$ on the
first leg and a pair $(b,c)$ on the second, and gives
$(ab,ac)$. Write $V_i$ for polynomials of degree at most
$i$ in the indeterminate $u$. On $V_{i+1}\oplus V_{i+1}$,
use the quotient and kernel coordinates given by
\[
 (b,c)\longmapsto b+u c\in V_{i+2},
   \qquad \ker=\{(-u h,h):h\in V_i\}.
\]
This is a split quotient over $\mathcal O$. Lift the monomials
of degree at most $i+1$ into the first component, and lift
$u^{i+2}$ to $(0,u^{i+1})$. Use this splitting at $i=n$ on
the input and at $i=m+n$ on the output. The changes are
invertible integral linear maps on the corresponding legs
(with the input change acting by substitution). Multiplication
by $a$ sends kernel to kernel by $h\mapsto ah$, and acts
on the quotient by the same polynomial multiplication.
Thus in the order quotient followed by kernel,
the two diagonal blocks are
$P_{XY}(m,n+2)$ and $P_{XY}(m,n)$ and the only possible
extra block goes from quotient input to kernel output.
Give the kernel input weight $-1$ and the kernel output weight
$1$, all other weights zero. The extra block has weight one,
so retaining the weight-zero part gives the two diagonal blocks
sharing $X$. Lemma~\ref{app:shared} bounds their sum of
$1/p_X$ powers by
\[
    \bigl(F_{XY}(m,n+1)\,2^{p_X}\bigr)^{1/p_X}
       =2A(n+1).
\]

For~\eqref{app:triple} put $h=n+1$. In
$P_{XY}(m,3n+m+2)$ split the second input and the output into
three consecutive intervals of respective lengths
\[
 \begin{array}{c|ccc}
        &\text{left}&\text{middle}&\text{right}\\ \hline
   Y    &h&h+m&h\\
   Z    &h+m&h&h+m .
 \end{array}
\]
Every term from a left input goes to a left output, since the
index increases by at most $m$. The two right intervals start
at the same index $2h+m$, so every term from a right input
goes to a right output. Give the middle $Y$ interval weight
$1$, the middle $Z$ interval weight $-1$, all other coordinates
weight zero. The nonzero terms have weight zero or one.
The weight-zero part consists of the three matching blocks,
the outer two being copies of $P_{XY}(m,n)$ after translations.
In the middle the supported index pairs satisfy
\[
    i+(h+k)=h+m+j,\qquad
    0\le k<h+m,\quad 0\le j<h .
\]
This is $(m-i)+j=k$. Hence the middle block alone has the
character value of $P_{XZ}(m,n)$, by reversal of its first
index. The reversal is used to identify this individual
value, with the common first coordinates unchanged during
the splitting. Apply Lemma~\ref{app:shared} to the three blocks
to obtain~\eqref{app:triple}.

\subsection{Growth in three directions}

The three pairing exponents of any character satisfy
\begin{equation}\label{app:quadratic}
  4(p_X b c+p_Y a c+p_Z a b)\le(a+b+c)^2
  \qquad(a,b,c>0).
\end{equation}
If, for example, $p_X=0$, the left side is at most
$4a(b+c)$, which suffices. The same argument works when
either other exponent vanishes. Hence take all three positive.
It suffices to prove~\eqref{app:quadratic} for positive
integers, by homogeneity and continuity.

First consider the two sequences at fixed $m$.
Write $\Delta A(t)=A(t+1)-A(t)$ and likewise for $B$.
The differences are nonincreasing by~\eqref{app:concavity},
so~\eqref{app:triple} gives
\[
   (2t+m+2)\Delta A(t)
    \ \ge\ A(3t+m+2)-A(t)
    \ \ge\ A(t)+B(t).
\]
The same lower bound holds for $(2t+m+2)\Delta B(t)$.
In particular all differences in the two sequences up to and
including index $t$ are at least
\[
                 L=\frac{A(t)+B(t)}{2t+m+2}>0 .
\]

Take any $j,k\ge0$ and $b,c\ge1$ integral, and set
$t=j+b+k+c$, $V=A(j+b)$ and $W=B(k+c)$.
Use the lower bound on differences to go from both end
indices $j+b,k+c$ up to $t$. It gives
\[
       V+W\le A(t)+B(t)-tL=(t+m+2)L .
\]
On the original two intervals the increments are at least
$bL,cL$. Since $\log v-\log u\ge(v-u)/v$ for positive $u,v$,
\[
 \frac{\log V-\log A(j)}{b}
 +\frac{\log W-\log B(k)}{c}
 \ \ge\ \frac{L}{V}+\frac{L}{W}
 \ \ge\ \frac{4L}{V+W}\ \ge\ \frac{4}{t+m+2}.
\]
Put $Q_{XY}=\log F_{XY}$ for each ordering of the two inputs.
Multiplication by $p_X b c$ gives
\begin{equation}\label{app:increments}
 \begin{aligned}
 c\bigl(Q_{XY}(m,j+b)-Q_{XY}(m,j)\bigr)
  &+b\bigl(Q_{XZ}(m,k+c)-Q_{XZ}(m,k)\bigr)\\
  &\ge \frac{4p_X b c}{m+j+b+k+c+2}.
 \end{aligned}
\end{equation}

For positive integers $a,b,c$ put $D=a+b+c$ and
\[
   \Phi(l)=cQ_{XY}(la,lb)+bQ_{XZ}(la,lc)+aQ_{YZ}(lb,lc).
\]
Apply~\eqref{app:increments} with $j=lb$, $k=lc$, once with
$m=la$ and once with $m=(l+1)a$. Each right side is at least
$4p_X b c/((l+3)D)$. Repeat with $Y$ and $Z$ as fixed first
input and the corresponding permutations of $a,b,c$.
The six left sides add to $2(\Phi(l+1)-\Phi(l))$.
Indeed for each term, say $cQ_{XY}$, they include changing
the $Y$ degree at both $X$ endpoints and changing the $X$
degree at both $Y$ endpoints, all with multiplier $c$ since
$Q_{YX}(j,m)=Q_{XY}(m,j)$. These are the two orders of
moving between opposite corners, with each order accounting
for its full increment. It follows that
\[
 \Phi(l+1)-\Phi(l)\ge
 \frac{4(p_X b c+p_Y a c+p_Z a b)}{(l+3)D}.
\]
Sum from $l=0$ to $N-1$, using
$\sum_{l=0}^{N-1}1/(l+3)\ge\log(N+3)-\log 3$.
On the other hand, \eqref{app:polyprice} gives
$\Phi(N)\le D\log((N+3)D)$. Divide by $\log(N+3)$ and
let $N$ tend to infinity. This proves~\eqref{app:quadratic}.

\subsection{From the character bound to integer coefficients}

\begin{proof}[Proof of Proposition~\ref{app:rank}]
For arbitrary $\alpha,\beta,\gamma>0$, substitute
$(a,b,c)=(\beta\gamma,\alpha\gamma,\alpha\beta)$
in~\eqref{app:quadratic}. We obtain
\[
 \begin{aligned}
 \alpha p_X+\beta p_Y+\gamma p_Z
   &\le \frac{(\alpha\beta+\alpha\gamma+\beta\gamma)^2}
                  {4\alpha\beta\gamma}\\
   &=\alpha+\beta+
      \frac{\bigl((\alpha+\beta)\gamma-\alpha\beta\bigr)^2}
           {4\alpha\beta\gamma}.
 \end{aligned}
\]
If $\gamma<\alpha\beta/(\alpha+\beta)$, increase $\gamma$ to
that threshold before applying the inequality. The left side
can only increase, and the new right side is $\alpha+\beta$.
Permuting the three labels together with their exponents
allows us to put the least coefficient last. Thus the original
left side is at most $U(\alpha,\beta,\gamma)$.

For an integer $N\ge2$ let
\[
        T=M(\lceil N^x\rceil,\lceil N^y\rceil,\lceil N^z\rceil).
\]
By~\eqref{app:dots} and $0\le p_X,p_Y,p_Z\le1$, every character
satisfies
\[
       f(T)\le 8N^{z p_X+x p_Y+y p_Z}\le 8N^{U(x,y,z)}.
\]
Choose $N$ large enough for there to be an integer $d$ strictly
between $8N^{U(x,y,z)}$ and $N^s$. By
Lemma~\ref{app:comparison} and a sufficiently large fixed $k$
there is a decomposition of $T^k$ into $r\le H d^k<N^{sk}$
simple tensors over $\mathcal O$.

To descend this bound, let $B$ be the subring of
$\mathcal O$ generated over $\mathbb Z$ by all the finitely
many entries of those vectors. Each generator satisfies a
monic integer equation, so products of their powers with each
exponent below its equation degree span $B$ over $\mathbb Z$.
As a finitely generated torsion-free abelian group $B$ has an
integral basis $\omega_1,\ldots,\omega_e$. In particular there is a
$\mathbb Z$-linear map $\pi:B\to\mathbb Z$ with $\pi(1)=1$.
One such map sends $b$ to the first coordinate of $b\omega_1$ in
this basis.

Take the $q$th tensor power of the chosen decomposition. All
entries of its $r^q$ summands still belong to the same ring
$B$. Applying $\pi$ entrywise to the sum fixes it since
$T^{kq}$ has integer entries. For one simple summand with
vectors $u,v,w$, write $u=\sum_i u_i\omega_i$ and
$v=\sum_j v_j\omega_j$ in the basis, with $u_i,v_j$ integral
coefficient vectors. Its entrywise image is
\[
      \sum_{i,j=1}^e
       u_i\otimes v_j\otimes \pi(\omega_i\omega_j w),
\]
where the map in the third factor acts coordinate by coordinate.
Thus the integer rank is at most $e^2 r^q$, strictly below
$N^{skq}$ for large enough $q$.

Finally $T^{kq}$ is a multiplication tensor with its three
dimensions raised to the $kq$th power, by using tuples
for the three indices in the defining sum. For $m=N^{kq}$ these
dimensions are at least $\lceil m^x\rceil,\lceil m^y\rceil,
\lceil m^z\rceil$ respectively. Project onto the corresponding
initial ranges of each pair of indices on the three legs.
This is an integral restriction and proves the asserted bound.
\end{proof}

For the rational grid of Section~\ref{sec:arithmetic}, take
$s$ rational as well. There is even a terminating search for
the fixed formulas. At stage $l=2,3,\ldots$ try $2\le m\le l$
and all lists of at most $l$ simple integer tensors at the
required dimensions, with vector entries in $[-l,l]$. Check the
length against $m^s$ and the sum entry by entry. The powers
and ceilings in these comparisons can be tested with integer
powers, since the exponents are rational. The proposition ensures
success at a finite stage depending only on the grid point and
slack, independently of all instance data.

\clearpage
\begingroup
\small
\newcommand{\artdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\phantomsection
\endgroup


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt plus 1pt minus 1pt}

\bibitem{bouchet}
A.~Bouchet.
Greedy algorithm and symmetric matroids.
\emph{Mathematical Programming} 38 (1987), 147--159.
\artdoi{10.1007/BF02604639}.

\bibitem{bmatch}
A.~Bouchet.
Matchings and $\Delta$-matroids.
\emph{Discrete Applied Mathematics} 24 (1989), 55--62.
\artdoi{10.1016/0166-218X(92)90272-C}.

\bibitem{gs}
H.~N. Gabow and M.~Stallmann.
An augmenting path algorithm for linear matroid parity.
\emph{Combinatorica} 6 (1986), 123--150.
\artdoi{10.1007/BF02579169}.

\bibitem{gt}
H.~N. Gabow and R.~E. Tarjan.
Faster scaling algorithms for general graph matching problems.
\emph{Journal of the ACM} 38 (1991), 815--853.
\artdoi{10.1145/115234.115366}.

\bibitem{gim}
J.~F. Geelen, S.~Iwata and K.~Murota.
The linear delta-matroid parity problem.
\emph{Journal of Combinatorial Theory, Series B} 88 (2003), 377--398.
\artdoi{10.1016/S0095-8956(03)00039-X}.

\bibitem{hi}
K.~Hamada and S.~Iwata.
A shortest augmenting path algorithm for linear matroid parity.
Preprint (2026).
\href{https://arxiv.org/abs/2610.03030v2}{arXiv:2610.03030v2}.

\bibitem{hk}
J.~E. Hopcroft and R.~M. Karp.
An $n^{5/2}$ algorithm for maximum matchings in bipartite graphs.
\emph{SIAM Journal on Computing} 2 (1973), 225--231.
\artdoi{10.1137/0202019}.

\bibitem{ik}
S.~Iwata and Y.~Kobayashi.
A weighted linear matroid parity algorithm.
\emph{SIAM Journal on Computing} 51 (2022), STOC17-238--STOC17-280.
\artdoi{10.1137/17M1141709}.

\bibitem{kt}
N.~Kakimura and M.~Takamatsu.
Matching problems with delta-matroid constraints.
\emph{SIAM Journal on Discrete Mathematics} 28 (2014), 942--961.
\artdoi{10.1137/110860070}.

\bibitem{kw}
T.~Koana and M.~Wahlstr\"om.
Faster algorithms on linear delta-matroids.
In \emph{42nd International Symposium on Theoretical Aspects of
Computer Science (STACS 2025)}, LIPIcs 327, 62:1--62:19.
\artdoi{10.4230/LIPIcs.STACS.2025.62}.

\bibitem{kolmogorov}
V.~Kolmogorov (contributor).
A blossom algorithm for weighted edge CSPs over even delta-matroids.
Preprint (2026). \hexref{2612.02980v1}.

\bibitem{lovasz}
L.~Lov\'asz.
The matroid matching problem.
In \emph{Algebraic Methods in Graph Theory}, Vol.~II,
Colloquia Mathematica Societatis J\'anos Bolyai 25,
North-Holland (1981), 495--517.

\bibitem{matoyaGraphic}
K.~Matoya (contributor).
A deterministic algorithm for graphic matroid parity.
Preprint (2026). \hexref{2612.10384v1}.

\bibitem{matoyaLDMI}
K.~Matoya (contributor).
A deterministic strongly polynomial algorithm for weighted linear
delta-matroid intersection.
Preprint (2026). \hexref{2612.04675v2}.

\bibitem{matoyaParity}
K.~Matoya (contributor).
Improved deterministic time bounds for linear matroid parity over
arbitrary fields.
Preprint (2026). \hexref{2612.04817v1}.

\bibitem{matoyaWitness}
K.~Matoya (contributor).
Fast witness recovery for weighted linear delta-matroid intersection.
Preprint (2026). \hexref{2612.09200v1}.

\bibitem{oai}
OpenAI.
Exact square and rectangular matrix multiplication exponents over every
field (2026).
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/docs/107.md}
{Statement and accompanying papers}, and
\href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/LinearAlgebra/MatrixExponent/Integral}
{integral upper bound}, revision \texttt{0a7d702}.

\bibitem{strassen}
V.~Strassen.
The asymptotic spectrum of tensors.
\emph{Journal f\"ur die reine und angewandte Mathematik}
384 (1988), 102--152.
\artdoi{10.1515/crll.1988.384.102}.

\end{thebibliography}
\end{document}